%% file: main.tex
\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=24mm,bottom=22mm,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\input{preamble}
\renewcommand{\ENtitle}{\emph{The Sea of Reckoning}}
\begin{document}
\pagestyle{nila}
\input{front}
\input{contents}
\clearpage
\input{body}
\WideText
\input{notes}
\input{words}
\Ptitle{original}{The Ge\82\277ez text}{THE ORIGINAL}{The Geʿez text}{}{}\Full{The numbers are those of the passages. A click on one leads to the English. The small marks give the pages of the manuscript.}\input{original}
\input{readings}
\input{backmatter}
\end{document}

%% file: preamble.tex
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{multicol}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{devasource}
\input{style}\input{page}\input{own}\input{chars}
\input{sa-glyphs}\input{chapters}

%% file: page.tex
\makeatletter
\Bothfalse\newif\ifWithSa\newif\ifSan
\renewcommand{\ENset}{\normalfont\fontsize{11.4}{16.4}\selectfont\parindent=0pt\parskip=0pt\tolerance=900\emergencystretch=1.8em\relax}
\renewcommand{\SAset}{\normalfont\fontsize{12}{18.8}\selectfont\parindent=0pt\parskip=0pt\tolerance=3000\emergencystretch=1.6em\hyphenpenalty=20\exhyphenpenalty=5000\spaceskip=.31em plus .2em minus .09em\relax}
\newcommand{\WideText}{\newgeometry{left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=16pt,headsep=14pt,footskip=28pt}}
\renewcommand{\RowC}[2]{\ifSan#2\else#1\fi\vskip\RowGap}
\newcommand{\InBar}[1]{\vskip 6pt{\color{Ochre}\Barred{#1}}\vskip 13pt}
\newcommand{\VerseSa}[3]{{\SAset\fontsize{#1}{#2}\selectfont\color{Ink}\raggedright\hyphenpenalty=5000\interlinepenalty=10000\noindent\strut#3\strut\par}}
\renewcommand{\VerseA}[2]{\needspace{6\baselineskip}\ifSan\InBar{\VerseSa{13.6}{21}{#2}}\else\InBar{{\let\PrSa\@gobbletwo\VerseSa{13.4}{20.6}{#2}}\nobreak\vskip 4pt{\ENset\fontsize{13}{18}\selectfont\color{Ink}\interlinepenalty=10000\noindent\strut#1\strut\par}}\fi}

\renewcommand{\HeadGap}[2]{\vskip #1pt\needspace{#2\baselineskip}}

\renewcommand{\HeadC}[6]{\HeadGap{20}{10}\ifSan\SAhead{\Drop{s-#1}{2}{#2}{\fontsize{11}{15}\selectfont\color{Ochre}#5}\\\fontsize{15}{22}\selectfont\color{Ink}#6}\else\ENhead{\Drop{#1}{1}{#2}{\sffamily\fontsize{9.4}{12}\selectfont\color{Ochre}#3}\\*[1pt]\fontsize{14}{18}\selectfont\bfseries\color{Ink}#4}\fi\nobreak\vskip\RowGap}

\newcommand{\Beside}[1]{\vadjust{\vbox to 0pt{\vss\hbox to\hsize{#1}\kern\dp\strutbox}}}

\renewcommand{\PrSa}[2]{\leavevmode\AtKey{sa#1}\Beside{\llap{\normalfont\fontsize{9}{10}\selectfont\hyperlink{en#1}{\color{Ochre}\SN{#2}}\hskip 3mm\hskip\PrOut}\hfil}}
\newcommand{\Label}[2]{\hyperlink{#1}{\color{Faint}#2}}
\newcommand{\Mk}[5]{\leavevmode\AtKey{#1}\Beside{\hfil\rlap{\hskip 3.5mm\normalfont\sffamily\fontsize{7.4}{9}\selectfont\ifnum#2>0 \Label{nt#2}{\ifnum#2=#3 note #2\else notes #2--#3\fi}\ifnum#4>0 \enspace\fi\fi\ifnum#4>0 \Label{ft#4}{\ifnum#4=#5 formula #4\else formulas #4--#5\fi}\fi}}}
\newcommand{\NtHead}[3]{\par\addvspace{14pt}\needspace{6\baselineskip}\ENhead{{\sffamily\fontsize{9.4}{12}\selectfont\Go{#1}{#2}}\enspace\bfseries\color{Ink}#3}\nobreak\vskip 5pt}
\newcommand{\AtNum}[2]{\noindent\llap{\AtKey{#1}\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 3mm}}
\newcommand{\OnPage}[1]{\unskip\nobreak\hskip .5em plus .1em{\sffamily\fontsize{8}{10}\selectfont\hyperlink{#1}{\color{Faint}p.\,\PageFor{#1}}}}
\newcommand{\Nt}[4]{\par{\ENset\fontsize{10.4}{14.4}\selectfont\AtNum{nt#1}{#1}\ifx\relax#3\relax\else{\bfseries\color{Ink}#3}\hskip .5em plus .3em\relax\fi\emergencystretch=4em\relax#4\OnPage{#2}\par}\vskip 4pt}

\renewcommand{\RdP}[1]{\par\noindent\llap{\hbox to 6mm{\normalfont\sffamily\scriptsize\color{Ochre}#1\hss}}}

\makeatother

%% file: chars.tex
\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{ē}{\Uni{0113}{\={e}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{Ḥ}{\Uni{1E24}{\DotB{H}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{Ṭ}{\Uni{1E6C}{\DotB{T}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{ḫ}{\Uni{1E2B}{\BrB{h}}}
\newunicodechar{Ḫ}{\Uni{1E2A}{\BrB{H}}}
\newunicodechar{ǧ}{\Uni{01E7}{\v{g}}}
\newunicodechar{ʿ}{\Uni{02BF}{\textquoteleft}}
\newunicodechar{ʾ}{\Uni{02BE}{\textquoteright}}
\newunicodechar{…}{\Uni{2026}{\ldots}}
\newunicodechar{ə}{\Uni{0259}{\rotatebox[origin=c]{180}{e}}}
\newunicodechar{Ə}{\Uni{018F}{\scalebox{1.38}{\rotatebox[origin=c]{180}{e}}}}
\newunicodechar{ʷ}{\Uni{02B7}{\textsuperscript{w}}}
\newunicodechar{ś}{\Uni{015B}{\'s}}

%% file: sa-glyphs.tex
\GlyphSourceBegin{TC}{0}{HWZPMX+AbyssinicaSIL-Regular}{0 -120 1000 880}{880}{-120}{1 [533] 2 [780] 3 [607] 4 [500] 5 [553] 6 [693] 7 [566] 8 [773] 9 [800] 10 [520] 11 [720] 12 [740] 13 [860] 14 [793] 15 [973] 16 [960] 17 [800] 18 [793] 19 [933] 20 [1160] 21 [986] 22 [820] 23 [933] 24 [853] 25 [833] 26 [766] 27 [706] 28 [960] 29 [580] 30 [686] 31 [573] 32 [753] 33 [693] 34 [586] 35 [680] 36 [553] 37 [753] 38 [786] 39 [553] 40 [700] 41 [553] 42 [566] 43 [660] 44 [680] 45 [659] 46 [793] 47 [659] 48 [653] 49 [720] 50 [693] 51 [987] 52 [533] 53 [760] 54 [760] 55 [533] 56 [726] 57 [733] 58 [533] 59 [725] 60 [725] 61 [725] 62 [826] 63 [725] 64 [725] 65 [707] 66 [626] 67 [860] 68 [773] 69 [653] 70 [566] 71 [886] 72 [934] 73 [386] 74 [566] 75 [506] 76 [573] 77 [500] 78 [546] 79 [660] 80 [613] 81 [853] 82 [860] 83 [720] 84 [600] 85 [600] 86 [566] 87 [780] 88 [793] 89 [566] 90 [780] 91 [601] 92 [553] 93 [786] 94 [700] 95 [893] 96 [666] 97 [653] 98 [653] 99 [940] 100 [726] 101 [546] 102 [786] 103 [786] 104 [587] 105 [720] 106 [500] 107 [580] 108 [493] 109 [720] 110 [473] 111 [673] 112 [633] 113 [433] 114 [560] 115 [587] 116 [693] 117 [633] 118 [660] 119 [840] 120 [780] 121 [620] 122 [820] 123 [720] 124 [460] 125 [700] 126 [700] 127 [660] 128 [593] 129 [620] 130 [553] 131 [813] 132 [1060] 133 [686] 134 [566] 135 [686] 136 [566] 137 [806] 138 [526] 139 [713] 140 [540] 141 [493] 142 [733] 143 [433] 144 [493] 145 [580] 146 [700] 147 [720] 148 [706] 149 [813] 150 [700] 151 [726] 152 [580] 153 [718] 154 [593] 155 [734] 156 [506] 157 [466] 158 [487] 159 [400] 160 [586] 161 [499] 162 [559] 163 [653] 164 [492] 165 [446] 166 [639] 167 [667] 168 [633] 169 [472] 170 [666] 171 [672] 172 [852] 173 [480] 174 [453]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{69A5095DD4A32CDE79B722F852A8125E9ECBD4FC538BCDB2EDC0AD3CA25B62313737D37EADBAD357F6BCDB406F1F5D7EA7D4325170CAF2F5E2F92CD2FEA3E3E04B74E4C5503564DFD24AD5C3E98E6954CAE8B35F9AFFCB07AC4796FF482E61AC2EA186899931D2054CD602E776EB4DC05A358BD3602FCB1F889A9E997FF7DD56C9ABEB4D11481F2F35354A6B08B64852EC5A35EDC7FD6844C544F7236FAF3492809BBEA87DBB028B5037E8620D420C9C88A8ECA7C4A8725C5BBC0F80331DC3D68045AABA6BA0E246AC5495484BF44CCFECDCEB2E2F6A15C956340D93A6E4D444C2211B5691BA2B445F1F34C7C488FEF0A4D4F4C500DF55A2750C6A00585A60F7354C0FEA6870E0D1312D023629A58C84189C8AE66CEB82085C4FE29C1A639944863240912DB00C096019E0296CDA4A529AE8F524F3FFB855298C4E20262ADC475EFC5EF9C3CB4F7A985A33D63C224585D19FCDDA41E44610AD2AAE4C1C2C918F70C9C8D24DB97790E1D08E2A78D50E7C94BF9F5F7AAF530AA2308B7B58041F0FE00DF70BB50A885D731CE6CEC626842E1021602E0F789E8B95586DD7A56F18359E6705AEA1801531C18AB4D36E0244872A445D86ADA13B669FEF7DB9F7B50ED5F9DA0BF15F318713C7EA6025ACCCD12A440D1C0B7680B3C0AC5992A302529F5CBC1F90D22DAD3826C4A35F7195B6327A131A02D3D28E81961A85448AA418A1B1A1796EA9CFC12139CF1F1F2338A14CF2AAF0D29AF71E828DA69E6F34839CF6823D8CCDFE8C5EBE9AA022196B86D44454ACFBA8441152A002153A21A7592DFC95C02D2A05FE4181BFB5B0CBEBC6A6D060857A5DDC5237B54D73C34DC1268622158AFEF635FA7AB013E36165A6F50BDDDA8653C356FBA62781D13897E3EBF5DB9D3C6F75FB746BEA8DDDA133B0C7E6C4989933738F3277DDDD19FDC5FCACE8A41B9FF6A8EED99DE42E73B8EBDAD3EACC1E6A5D91EA4A711D2CE0AB24B08060A1580C4BED9CCA2D2356C0025AAA55B53477679DE67D321752888554DC4F87FD744665D3687797BEF8BF6AE9E141}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0001> <1200>
<0002> <1201>
<0003> <1202>
<0004> <1203>
<0005> <1205>
<0006> <1206>
<0007> <1208>
<0008> <1209>
<0009> <120A>
<000A> <120B>
<000B> <120C>
<000C> <120D>
<000D> <120E>
<000E> <1210>
<000F> <1211>
<0010> <1214>
<0011> <1215>
<0012> <1216>
<0013> <1218>
<0014> <1219>
<0015> <121A>
<0016> <121B>
<0017> <121C>
<0018> <121D>
<0019> <121E>
<001A> <1220>
<001B> <1223>
<001C> <1225>
<001D> <1228>
<001E> <1229>
<001F> <122A>
<0020> <122B>
<0021> <122C>
<0022> <122D>
<0023> <122E>
<0024> <1230>
<0025> <1231>
<0026> <1232>
<0027> <1233>
<0028> <1234>
<0029> <1235>
<002A> <1236>
<002B> <1240>
<002C> <1241>
<002D> <1242>
<002E> <1243>
<002F> <1245>
<0030> <1246>
<0031> <1248>
<0032> <124C>
<0033> <124D>
<0034> <1260>
<0035> <1261>
<0036> <1262>
<0037> <1263>
<0038> <1264>
<0039> <1265>
<003A> <1266>
<003B> <1270>
<003C> <1271>
<003D> <1272>
<003E> <1273>
<003F> <1274>
<0040> <1275>
<0041> <1276>
<0042> <1280>
<0043> <1281>
<0044> <1282>
<0045> <1283>
<0046> <1285>
<0047> <1286>
<0048> <128D>
<0049> <1290>
<004A> <1291>
<004B> <1292>
<004C> <1293>
<004D> <1294>
<004E> <1295>
<004F> <1296>
<0050> <12A0>
<0051> <12A1>
<0052> <12A2>
<0053> <12A4>
<0054> <12A5>
<0055> <12A6>
<0056> <12A8>
<0057> <12A9>
<0058> <12AA>
<0059> <12AB>
<005A> <12AC>
<005B> <12AD>
<005C> <12AE>
<005D> <12B5>
<005E> <12C8>
<005F> <12C9>
<0060> <12CA>
<0061> <12CB>
<0062> <12CC>
<0063> <12CD>
<0064> <12CE>
endbfchar
74 beginbfchar
<0065> <12D0>
<0066> <12D1>
<0067> <12D2>
<0068> <12D3>
<0069> <12D4>
<006A> <12D5>
<006B> <12D6>
<006C> <12D8>
<006D> <12DA>
<006E> <12DB>
<006F> <12DC>
<0070> <12DD>
<0071> <12E8>
<0072> <12E9>
<0073> <12EB>
<0074> <12ED>
<0075> <12EE>
<0076> <12F0>
<0077> <12F1>
<0078> <12F2>
<0079> <12F3>
<007A> <12F5>
<007B> <1300>
<007C> <1308>
<007D> <1309>
<007E> <130A>
<007F> <130B>
<0080> <130C>
<0081> <130D>
<0082> <1313>
<0083> <1320>
<0084> <1322>
<0085> <1325>
<0086> <1333>
<0087> <1335>
<0088> <1338>
<0089> <133A>
<008A> <133B>
<008B> <133D>
<008C> <133E>
<008D> <1340>
<008E> <1341>
<008F> <1343>
<0090> <1345>
<0091> <1346>
<0092> <1348>
<0093> <1349>
<0094> <134B>
<0095> <134C>
<0096> <134D>
<0097> <134E>
<0098> <1361>
<0099> <1362>
<009A> <1364>
<009B> <1368>
<009C> <1369>
<009D> <136A>
<009E> <136B>
<009F> <136C>
<00A0> <136D>
<00A1> <136E>
<00A2> <136F>
<00A3> <1370>
<00A4> <1371>
<00A5> <1372>
<00A6> <1373>
<00A7> <1374>
<00A8> <1375>
<00A9> <1376>
<00AA> <1377>
<00AB> <1378>
<00AC> <1379>
<00AD> <137A>
<00AE> <137B>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{1200}{0001}{533}%
\GC{1201}{0002}{780}%
\GC{1202}{0003}{607}%
\GC{1203}{0004}{500}%
\GC{1205}{0005}{553}%
\GC{1206}{0006}{693}%
\GC{1208}{0007}{566}%
\GC{1209}{0008}{773}%
\GC{120A}{0009}{800}%
\GC{120B}{000A}{520}%
\GC{120C}{000B}{720}%
\GC{120D}{000C}{740}%
\GC{120E}{000D}{860}%
\GC{1210}{000E}{793}%
\GC{1211}{000F}{973}%
\GC{1214}{0010}{960}%
\GC{1215}{0011}{800}%
\GC{1216}{0012}{793}%
\GC{1218}{0013}{933}%
\GC{1219}{0014}{1160}%
\GC{121A}{0015}{986}%
\GC{121B}{0016}{820}%
\GC{121C}{0017}{933}%
\GC{121D}{0018}{853}%
\GC{121E}{0019}{833}%
\GC{1220}{001A}{766}%
\GC{1223}{001B}{706}%
\GC{1225}{001C}{960}%
\GC{1228}{001D}{580}%
\GC{1229}{001E}{686}%
\GC{122A}{001F}{573}%
\GC{122B}{0020}{753}%
\GC{122C}{0021}{693}%
\GC{122D}{0022}{586}%
\GC{122E}{0023}{680}%
\GC{1230}{0024}{553}%
\GC{1231}{0025}{753}%
\GC{1232}{0026}{786}%
\GC{1233}{0027}{553}%
\GC{1234}{0028}{700}%
\GC{1235}{0029}{553}%
\GC{1236}{002A}{566}%
\GC{1240}{002B}{660}%
\GC{1241}{002C}{680}%
\GC{1242}{002D}{659}%
\GC{1243}{002E}{793}%
\GC{1245}{002F}{659}%
\GC{1246}{0030}{653}%
\GC{1248}{0031}{720}%
\GC{124C}{0032}{693}%
\GC{124D}{0033}{987}%
\GC{1260}{0034}{533}%
\GC{1261}{0035}{760}%
\GC{1262}{0036}{760}%
\GC{1263}{0037}{533}%
\GC{1264}{0038}{726}%
\GC{1265}{0039}{733}%
\GC{1266}{003A}{533}%
\GC{1270}{003B}{725}%
\GC{1271}{003C}{725}%
\GC{1272}{003D}{725}%
\GC{1273}{003E}{826}%
\GC{1274}{003F}{725}%
\GC{1275}{0040}{725}%
\GC{1276}{0041}{707}%
\GC{1280}{0042}{626}%
\GC{1281}{0043}{860}%
\GC{1282}{0044}{773}%
\GC{1283}{0045}{653}%
\GC{1285}{0046}{566}%
\GC{1286}{0047}{886}%
\GC{128D}{0048}{934}%
\GC{1290}{0049}{386}%
\GC{1291}{004A}{566}%
\GC{1292}{004B}{506}%
\GC{1293}{004C}{573}%
\GC{1294}{004D}{500}%
\GC{1295}{004E}{546}%
\GC{1296}{004F}{660}%
\GC{12A0}{0050}{613}%
\GC{12A1}{0051}{853}%
\GC{12A2}{0052}{860}%
\GC{12A4}{0053}{720}%
\GC{12A5}{0054}{600}%
\GC{12A6}{0055}{600}%
\GC{12A8}{0056}{566}%
\GC{12A9}{0057}{780}%
\GC{12AA}{0058}{793}%
\GC{12AB}{0059}{566}%
\GC{12AC}{005A}{780}%
\GC{12AD}{005B}{601}%
\GC{12AE}{005C}{553}%
\GC{12B5}{005D}{786}%
\GC{12C8}{005E}{700}%
\GC{12C9}{005F}{893}%
\GC{12CA}{0060}{666}%
\GC{12CB}{0061}{653}%
\GC{12CC}{0062}{653}%
\GC{12CD}{0063}{940}%
\GC{12CE}{0064}{726}%
\GC{12D0}{0065}{546}%
\GC{12D1}{0066}{786}%
\GC{12D2}{0067}{786}%
\GC{12D3}{0068}{587}%
\GC{12D4}{0069}{720}%
\GC{12D5}{006A}{500}%
\GC{12D6}{006B}{580}%
\GC{12D8}{006C}{493}%
\GC{12DA}{006D}{720}%
\GC{12DB}{006E}{473}%
\GC{12DC}{006F}{673}%
\GC{12DD}{0070}{633}%
\GC{12E8}{0071}{433}%
\GC{12E9}{0072}{560}%
\GC{12EB}{0073}{587}%
\GC{12ED}{0074}{693}%
\GC{12EE}{0075}{633}%
\GC{12F0}{0076}{660}%
\GC{12F1}{0077}{840}%
\GC{12F2}{0078}{780}%
\GC{12F3}{0079}{620}%
\GC{12F5}{007A}{820}%
\GC{1300}{007B}{720}%
\GC{1308}{007C}{460}%
\GC{1309}{007D}{700}%
\GC{130A}{007E}{700}%
\GC{130B}{007F}{660}%
\GC{130C}{0080}{593}%
\GC{130D}{0081}{620}%
\GC{1313}{0082}{553}%
\GC{1320}{0083}{813}%
\GC{1322}{0084}{1060}%
\GC{1325}{0085}{686}%
\GC{1333}{0086}{566}%
\GC{1335}{0087}{686}%
\GC{1338}{0088}{566}%
\GC{133A}{0089}{806}%
\GC{133B}{008A}{526}%
\GC{133D}{008B}{713}%
\GC{133E}{008C}{540}%
\GC{1340}{008D}{493}%
\GC{1341}{008E}{733}%
\GC{1343}{008F}{433}%
\GC{1345}{0090}{493}%
\GC{1346}{0091}{580}%
\GC{1348}{0092}{700}%
\GC{1349}{0093}{720}%
\GC{134B}{0094}{706}%
\GC{134C}{0095}{813}%
\GC{134D}{0096}{700}%
\GC{134E}{0097}{726}%
\GC{1361}{0098}{580}%
\GC{1362}{0099}{718}%
\GC{1364}{009A}{593}%
\GC{1368}{009B}{734}%
\GC{1369}{009C}{506}%
\GC{136A}{009D}{466}%
\GC{136B}{009E}{487}%
\GC{136C}{009F}{400}%
\GC{136D}{00A0}{586}%
\GC{136E}{00A1}{499}%
\GC{136F}{00A2}{559}%
\GC{1370}{00A3}{653}%
\GC{1371}{00A4}{492}%
\GC{1372}{00A5}{446}%
\GC{1373}{00A6}{639}%
\GC{1374}{00A7}{667}%
\GC{1375}{00A8}{633}%
\GC{1376}{00A9}{472}%
\GC{1377}{00AA}{666}%
\GC{1378}{00AB}{672}%
\GC{1379}{00AC}{852}%
\GC{137A}{00AD}{480}%
\GC{137B}{00AE}{453}%
\GlyphFace{TC}

%% file: chapters.tex
\AddChapter{about}{About this book}{}
\AddChapter{contents}{Contents}{}
\AddChapter{s0}{The epact and the matqe}{ነጽር፡ለዝንቱ፡መጽሐፍ፡በዘተአምር፡አበቅቴ፡}
\AddChapter{s1}{The names of the feasts, and the beginning of the sun}{በዘተአምር፡ጥንትዮን፡}
\AddChapter{s2}{The gates of the sun, the hours, and the growing moon}{ወካዕበ፡ለእመ፡ፈቀድከ፡ታእምር፡ዑደተ፡ፀሐይ፡}
\AddChapter{s3}{The weekday of any day, and why the rules hold}{ለእመ፡ፈቀድከ፡ታእምር፡ዕለተ፡ዮሐንስ፡}
\AddChapter{s4}{The evangelists, day and night, and the great tables}{ወለእመ፡ፈቀድከ፡ታእምር፡ዓመተ፡ወንጌላውያን፡}
\AddChapter{s5}{From the matqe to the feasts, and from one feast to the next}{በሆሣዕና፡ለእመ፡ኮነ፡ፍሥሕ፡}
\AddChapter{s6}{The feasts once more, with the reasons and the bounds}{}
\AddChapter{s7}{The cycle of 532 years, and the nineteen years of the epact}{አንቀጽ፡አበቅቴ፡ዘ፲ወ፱ዓመት፡}
\AddChapter{s8}{Thirteen great cycles, the Sundays of 7,000 years, and the order of the months}{በዘተአምር፡ኍልቈ፡ዓመታት፡ዘ፲ወ፫አቅማር፡}
\AddChapter{s9}{The epacts by evangelist, the Syrian months, and Sibyl}{}
\AddChapter{s10}{The world week, and the sons of Noah}{}
\AddChapter{s11}{The years from Adam to the time of the writer}{}
\AddChapter{notes}{Notes}{}
\AddChapter{words}{Glossary}{}
\AddChapter{original}{The Geʿez text}{}
\AddChapter{readings}{Readings}{}
\AddChapter{earlier}{Who worked on these texts before}{}
\AddChapter{made}{How the English was made}{}
\AddChapter{edition}{Text, sources, and credits}{}

%% file: front.tex
\WideText\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{Bahra Hasab, The Sea of Reckoning}
\ENhead{\Series{GEʿEZ AND ENGLISH}}\vskip 8mm\SAhead{\fontsize{25}{36}\selectfont\color{Ink}\SA{ባሕረ፡ ሐሳብ}}\vskip 4mm\ENhead{\fontsize{25}{30}\selectfont\color{Ink}Baḥra Ḥasāb}\vskip 3pt\ENhead{\fontsize{18}{23}\selectfont\color{Ink}The Sea of Reckoning}\vskip 4pt\ENhead{\fontsize{12.4}{16.4}\selectfont\color{Ink}An Ethiopian handbook of the calendar and the feasts, with tables for 532 years and a chronicle of the world, after a manuscript in Munich}\vskip 5mm\Rule\vskip 5mm
{\ENset\fontsize{11}{15.6}\selectfont\noindent How does one find Easter for any year, past or to come, with a few numbers and nothing written down? In Ethiopia it has been taught for centuries from handbooks like this one. It is written in Geʿez, the old language of Ethiopia. One divides the number of the year by 19, by 4, and by 7, and what is left over gives everything: the age of the moon, the weekday on which the year begins, the fasts and feasts of the Christians and of the Jews. The book tells how the sun passes through its six gates and how the moon fills with light, evening by evening. It has tables for 532 years, after which everything begins again, and two for telling the hour by one’s own shadow. It ends with the years of the world, from Adam to the kings of Ethiopia.\par}\vskip 6mm
\begin{multicols}{2}\raggedcolumns\textwidth\linewidth
\CRow{about}{0}{About this book}{}{0}
\CRow{contents}{0}{Contents}{}{0}
\CRow{s0}{0}{The epact and the matqe}{}{0}
\CRow{s4}{0}{The tables of the great cycle}{}{0}
\CRow{s5}{0}{From the matqe to the feasts}{}{0}
\CRow{s7}{0}{The great cycles}{}{0}
\CRow{s10}{0}{The years of the world}{}{0}
\CRow{notes}{0}{Notes}{}{0}
\CRow{words}{0}{Glossary}{}{0}
\CRow{original}{0}{The Geʿez text}{}{0}
\CRow{readings}{0}{Readings}{}{0}
\CRow{earlier}{0}{Who worked on these texts before}{}{0}
\CRow{made}{0}{How the English was made}{}{0}
\CRow{edition}{0}{Text, sources, and credits}{}{0}
\end{multicols}
\vfill\Rule\vskip 6pt{\ENset\sffamily\fontsize{8.6}{11.4}\selectfont\color{Ink}\noindent\textbf{Earlier work.} The manuscript was described by Veronika Six (2018). A shorter treatise of this kind was printed in Geʿez with a Latin translation by Joseph Scaliger in the sixteenth century, and short pieces with a French one by Sylvain Grébaut (1918–1921). Otto Neugebauer explained the whole subject in English (1979). A translation of this manuscript is not known to us. See \Go{earlier}{Who worked on these texts before}.\par\vskip 5pt\noindent\textbf{Generated under the coordination of Floris Alderliefste.} Geʿez text and tables AI-transcribed from photographs of the manuscript, glossary, calculations, and first English translation by Google Gemini 4 Carbon (effort high). English read beside the Geʿez, and the whole text read twice more from the photographs, by Anthropic Claude Opus 5.6 (effort high). Decisions between the readings, comparison of all tables with the photographs and with the calculation, notes, and glossary by Claude Opus 5.6 (effort extra high). Division into passages, comparison with the older printed texts, corrections, and typesetting by Claude Opus 5.6 (effort max).\par}\clearpage
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About this book}{}{}\Full{\textbf{The question.} Easter is the first Sunday after the first full moon of spring. To find it one has to know three things for every year: where the sun stands, how old the moon is, and which day of the week it is. The three do not fit together. Twelve moons are eleven days shorter than a year, and a year is one day longer than fifty-two weeks. But after 19 years the moon comes back to the same days, after 28 years the weekdays do, and after 19 times 28, or 532 years, both. On this the Christians of Alexandria built a reckoning with small whole numbers. The churches of Egypt and Ethiopia use it to this day, and the churches of the West used it until 1582.}
\Full{\textbf{The book.} It stands in a small parchment manuscript of 24 leaves in the Bavarian State Library in Munich, copied perhaps around 1800. The text is older and has grown in layers. The writer of the chronicle at the end says that he wrote in the thirtieth year of King Zarʾa Yāʿqob, which is 1463 or 1464. A later hand counted on to King ʾƏskəndər, and passage 42 names King Za-Dəngəl, who came to the throne in 1603. In Ethiopia this knowledge is called \emph{baḥra ḥasāb}, the sea of reckoning; the manuscript itself has no title. The passages from 21 on belong in large part to a treatise that is known from other manuscripts as \emph{Ḥasāba rətuʿ}, the right reckoning.}
\Full{\textbf{What it teaches.} Passages 1 to 10 explain the numbers from which everything follows: the \emph{epact}, which says by how many days the moon has run ahead of the sun; the \emph{matqe}, from which all feasts are counted; and the \emph{tentayon}, which stands for the weekday on which the year begins. Passages 11 to 13 describe the sky, after the Book of Enoch. Passages 14 to 20 find the weekday of any day, the evangelist to whom the year belongs, and the length of day and night; then come the tables for 532 years. Passages 21 to 40 lead from the matqe to the fasts and feasts, 41 to 52 deal with the great cycles and the order of the months, and 53 to 62 with the ages and the history of the world. Two tables for the hour close the book.}
\Full{\textbf{How to follow it.} One year serves as the example in all the notes: the year 7500 of the world, which began in September 2007. In the notes to passage 40 it is calculated from the beginning to the end. To “cast out” thirties means to divide by 30 and keep what is left. Whoever can do this with 4, 7, 19, and 30 can find Easter for any year.}
\Full{\textbf{Signs in the text.} The manuscript writes numbers with signs, and here they stand as figures. Square brackets hold what we have added. Beside a number they give the right value where the scribe has made a slip. The small mark \Leaf{4v} shows where a new page of the manuscript begins; r is the front of a leaf and v the back. A click on the number of a passage leads to the Geʿez, and the labels at the right lead to the notes.}
\Full{\textbf{Names.} Geʿez names are written with the usual letters of scholars. An ə is the short vowel in the second syllable of “garden,” ḫ is the \emph{ch} of “Bach,” ʿ and ʾ are sounds of the throat, and a dot below a letter means that it is spoken with more force. For \emph{maṭqəʿ} and \emph{ṭəntəyon}, which come on every page, the English has \emph{matqe} and \emph{tentayon}.}

%% file: contents.tex
\Ptitle{contents}{Contents}{BEFORE THE TEXT}{Contents}{}{}
\CRow{about}{0}{About this book}{}{.5}
\CRow{s0}{0}{The epact and the matqe}{}{.5}
\CRow{s1}{0}{The names of the feasts, and the beginning of the sun}{}{.5}
\CRow{s2}{0}{The gates of the sun, the hours, and the growing moon}{}{.5}
\CRow{s3}{0}{The weekday of any day, and why the rules hold}{}{.5}
\CRow{s4}{0}{The evangelists, day and night, and the great tables}{}{.5}
\CRow{s5}{0}{From the matqe to the feasts, and from one feast to the next}{}{.5}
\CRow{s6}{0}{The feasts once more, with the reasons and the bounds}{}{.5}
\CRow{s7}{0}{The cycle of 532 years, and the nineteen years of the epact}{}{.5}
\CRow{s8}{0}{Thirteen great cycles, the Sundays of 7,000 years, and the order of the months}{}{.5}
\CRow{s9}{0}{The epacts by evangelist, the Syrian months, and Sibyl}{}{.5}
\CRow{s10}{0}{The world week, and the sons of Noah}{}{.5}
\CRow{s11}{0}{The years from Adam to the time of the writer}{}{.5}
\CRow{notes}{0}{Notes}{}{.5}
\CRow{words}{0}{Glossary}{}{.5}
\CRow{original}{0}{The Geʿez text}{}{.5}
\CRow{readings}{0}{Readings}{}{.5}
\CRow{earlier}{0}{Who worked on these texts before}{}{.5}
\CRow{made}{0}{How the English was made}{}{.5}
\CRow{edition}{0}{Text, sources, and credits}{}{.5}

%% file: body.tex
\HeadC{s0}{The epact and the matqe}{Passages 1–4}{The epact and the matqe}{}{ነጽር፡ለዝንቱ፡መጽሐፍ፡በዘተአምር፡አበቅቴ፡}
\OrigHead{\SA{ነጽር፡ለዝንቱ፡መጽሐፍ፡በዘተአምር፡አበቅቴ፡}}
\Guide{The year of the moon is eleven days shorter than the year of the sun. From this difference the text draws two numbers for every year: the epact, and the matqe, by which all the fasts and feasts are found.}
\Pr{\AtKey{eC01}\Mk{mC01}{1}{4}{0}{0}}{\hyperlink{oC01}{\color{Ochre}1}}{\Leaf{4r}Look at this book, by which you know the epact: take the Years of the World up to where you are in it, and cast out nineteens of years, which is the cycle of the epact. After this, from what remains to you out of 19, remove 1 year; and further, take from it, for each single year, 11 days, sum it all together, and cast out thirties, which is the cycle of the moon; and what remains to you out of 30, that too is the epact, whose interpretation is remainder of the year, and it is also called number. In the first year there is no epact until that year is completed, and 11 days remain from it for the second year that comes.}
\Pr{\AtKey{eC02}\Mk{mC02}{5}{11}{0}{0}}{\hyperlink{oC02}{\color{Ochre}2}}{And when there is no epact, then the night count is reckoned by the day of the month and by the halves, which is the shortfall of the moon; for the moon shines for 28 days at a time, and once for 29 at a time. And if it is for 28, on the 29th falls the day of extinction; and if it is for 29, on the 30th falls the day of extinction. Now the shortfall of the moon occurs on the 29th when it is the day of extinction, because it has not filled out 30, and instead on its 30th day another moon is born; and those that fall short are 6 in 1 year. But if it happens that on its 30th day falls the day of extinction, it is not called a shortfall, because it has filled out 30 like the days of the sun. And in that year the epact is born from Naḥase: you cast it out and do not carry it over to a 20th year, because according to the count of the hollow month, the birth of the epact does not fall below the 8th of Naḥase and does not exceed the 5th of Pāgʷəmen, and there do not remain 11 days from each single one of these 18 years; for as for the moon, the number of the days of its year \Leaf{4v}is 354 days, whereas for the sun its days are 365 days. Before the sun completes the cycle of its year, the moon begins another year in it 11 days earlier, which are the 6 of the shortfall of the moon and the 5 of Pāgʷəmen. Thus it happens in every year, and they make those days the additive increment of the epact. And the 1 year that you remove is indeed the year in which you are, which has just begun, because at that time it has no additive increment and its labor is not yet completed. You take from it 1 half at a time from every 2 months until it is completed; and this is the rule of the epact that holds forever.}
\Pr{\AtKey{eC03}\Mk{mC03}{12}{15}{0}{0}}{\hyperlink{oC03}{\color{Ochre}3}}{So that you may know, if you wish, whence the matqe comes: after you have cast out all the Years of the World by nineteens, and after you have removed 1 year from it, multiply it by 19 days each, sum it all so that you know how much it has become, and cast out thirties as before; and what remains out of 30, that is indeed the matqe. And the interpretation of the name of matqe means gatherer: for just as a gong of bronze or of stone gathers people together, even so does this too gather together the fasts and the feasts of the whole year. And it falls upon 19 days: 11 days of Maskaram and 8 days of Ṭəqəmt; and these 19 days they make the additive increment for bringing out the matqe. Further, they say: between the matqe that has passed and the matqe that is to come there are 19 days each time, and sometimes 49, and they cast out the 30 and 19 days remain, and these become the additive increment. And further, the epact and the matqe, the two of them together, are never more and never less than 30.}
\Pr{\AtKey{eC04}\Mk{mC04}{16}{16}{0}{0}}{\hyperlink{oC04}{\color{Ochre}4}}{Further, the Paschal full-moon terminus, by the day of the month, does not fall below the 25th of Magābit \Leaf{5r}and does not exceed the 23rd of Miyāzyā; and by the night count it falls always on the 14th.}
\HeadC{s1}{The names of the feasts, and the beginning of the sun}{Passages 5–10}{The names of the feasts, and the beginning of the sun}{}{በዘተአምር፡ጥንትዮን፡}
\OrigHead{\SA{በዘተአምር፡ጥንትዮን፡}}
\Guide{First the text says what the Fast of the Jews, Tabernacles, the Passover, and the “2 days of the sages” mean. Then follows the rule for the tentayon, a number that stands for the weekday on which the year begins.}
\Pr{\AtKey{eC05}\Mk{mC05}{17}{17}{0}{0}}{\hyperlink{oC05}{\color{Ochre}5}}{Fast of the Jews means: when Joseph was sold, Jacob fasted 1 day; and they, saying, “Our father Jacob fasted,” fast 1 day each year.}
\Pr{\AtKey{eC06}\Mk{mC06}{18}{18}{0}{0}}{\hyperlink{oC06}{\color{Ochre}6}}{Feast of Tabernacles means Feast of Shading; Feast of Shading means shade; shade means: when God brought Israel out from the bondage of Pharaoh (“A cloud was over us, and amidst themselves too God beforehand did kindness to our fathers”), God made a memorial of His word so that it might not be left behind; saying thus, inside leafy boughs and upon them, having gone out from their houses, for 7 days eating and drinking, they keep the feast.}
\Pr{\AtKey{eC07}\Mk{mC07}{19}{22}{0}{0}}{\hyperlink{oC07}{\color{Ochre}7}}{Paschal terminus means Pascha; Pascha means passing over; passing over means: saying, “We went out from the bondage of Pharaoh, and passed over, and were separated,” they kept the feast on each day. It does not go outside Passion Week, and it does not go out past Abolished Saturday toward the joy, for what reason? The Jews, crucifiers of God, are separated from us: what is grief to them is joy to us, and what is joy to us is grief to them; they are learned in the Law.}
\Pr{\AtKey{eC08}\Mk{mC08}{23}{23}{0}{0}}{\hyperlink{oC08}{\color{Ochre}8}}{The 2 days of the sages means: the beginning is the day of Sunday; having passed over Sunday and Monday, Tuesday; for he spoke of the 2 days of the sages because it was said that God revealed computation to him on Tuesday.}
\Pr{\AtKey{eC09}\Mk{mC09}{24}{26}{0}{0}}{\hyperlink{oC09}{\color{Ochre}9}}{By which you know the tentayon, which is the beginning of the sun: take the Years of the World up to when you wish, and divide it into 4 parts. If the division comes out equal and nothing remains, add to it 1 further part equal to a fourth part. But if there is in it 1 year or 2 remaining to you, set that aside by itself, and after this cast out sevens, which is the cycle of weekdays, until you finish all 5 parts; and onto what remains out of 7, add to it that remainder of the division which you set aside, and remove 1 from it; and what remains out of 7 is the \Leaf{5v}tentayon.}
\Pr{\AtKey{eC10}\Mk{mC10}{27}{27}{0}{0}}{\hyperlink{oC10}{\color{Ochre}10}}{As for tentayon: when John falls on Wednesday, tentayon is 1, because on that day took place the beginning of the creation of the sun, on Tuesday evening toward the dawning of Wednesday in the direction of the west. When John falls on Thursday, tentayon is 2; on Friday, 3; on Saturday, 4; on Sunday, 5; on Monday, 6; on Tuesday, 7; and its circuit is completed, and it returns to its former course. Because of this they cast out sevens.}
\HeadC{s2}{The gates of the sun, the hours, and the growing moon}{Passages 11–13}{The gates of the sun, the hours, and the growing moon}{}{ወካዕበ፡ለእመ፡ፈቀድከ፡ታእምር፡ዑደተ፡ፀሐይ፡}
\OrigHead{\SA{ወካዕበ፡ለእመ፡ፈቀድከ፡ታእምር፡ዑደተ፡ፀሐይ፡}}
\Guide{The sun rises and sets through six gates on the horizon. The day of twelve hours is divided into sixty small parts, and with these the text measures how far the moon falls behind the sun, and how much of it is lit, from the first evening to the full moon.}
\Pr{\AtKey{eC11}\Mk{mC11}{28}{33}{0}{0}}{\hyperlink{oC11}{\color{Ochre}11}}{And again, if you wish to know the revolution of the sun and its cycle: through 6 gates, going for 6 months and 3 days toward the north and turning back toward the south, it completes 12 months and 5 days in 1 year. And there are 6 gates, and in each single gate there are 60 kentros. And there are 6 gates in the east through which the sun, the moon, and the stars come forth, and 6 gates in the west through which they set; and in each single gate there are 60 kentros from east to west. Into each single gate the sun enters twice: into the first gate, which is at the extremity of the south, it enters in Tāḫśāś and in Ṭərr; into the second gate, in Ḫədār and in Yakkātit; into the third gate, in Ṭəqəmt and in Magābit; into the fourth gate, in Miyāzyā and Maskaram; into the fifth gate, in Gənbot and in Naḥase; and into the sixth gate, which is at the extremity of the north, in Sane and in Ḥamle. Thus it revolves continually, and it never departs from this forever. And in 1 kentros, in 91 days, it stays 2 days. As for the moon, it completes the 6 gates in 1 month, going crosswise and not going straight like the sun; for this reason the revolution of the sun is swifter than the moon by day and by night by 4 kekros each time.}
\Pr{\AtKey{eC12}\Mk{mC12}{34}{34}{0}{0}}{\hyperlink{oC12}{\color{Ochre}12}}{And if you wish to know the count of the kekros, whose interpretation is a great part of an hour of the day \Leaf{6r}and of the night: its count from east to west is 60, and the sun, the moon, and the stars travel through it continually and complete it every single day. And the order of its division is thus: 5 kekros is 1 hour; 10 kekros is 2 hours; 15 kekros, 3 hours; 20 kekros, 4 hours; 25 kekros, 5 hours; 30 kekros, 6 hours; 35 kekros, 7 hours; 40 kekros, 8 hours; 45 kekros, 9 hours; 50 kekros, 10 hours; 55 kekros, 11 hours; 60 kekros, 12 hours. By day and by night it is thus.}
\Pr{\AtKey{eC13}\Mk{mC13}{35}{41}{0}{0}}{\hyperlink{oC13}{\color{Ochre}13}}{And another kind of division, at the time when the moon is born: as the sun sets, the moon appears behind it at 4 kekros, and shines on that day with 1 part each out of 15 parts of its own light, and 10 [1] out of the light of the sun, 100 and 500 [105] parts. On the second day it draws farther from the sun and appears at 8 kekros, and shines with 2 parts out of 15 parts of its light, and 1 part out of 98 of the light of the sun. On the third day, at 12 kekros, it shines with 3 parts out of 15 parts of its light, and 1 part out of 91 of the light of the sun. On the fourth day, at 16 kekros, it shines with 4 parts out of 15 parts of its light, and 1 part out of 84 parts of the sun. On the fifth day it appears at 20 kekros, and shines with 5 parts out of 15 parts of its light, and 1 part out of 77 parts of the sun. On the sixth day it appears at 24 kekros, and shines with 6 parts out of 15 parts of its light, and 1 part out of 70 of the light of the sun. On the seventh day it appears at 28 kekros, and shines with 7 parts out of 15 parts of its light, and 1 part out of 63 parts of the sun. On the eighth day it appears at 32 kekros, and shines with 8 parts out of 15 parts of its light, and 1 part out of 56 parts of the sun. On the ninth day it appears at 36 kekros, and shines with 9 parts out of 15 parts of its light, and 1 part out of 39 [49] parts of the sun. On the 10th day it appears at 40 \Leaf{6v}kekros, and shines with 10 parts out of 15 parts of its light, and 1 part out of 42 parts of the sun. On the 11th day it appears at 44 kekros, and shines with 11 parts out of 15 parts of its light, and 1 part out of 35 parts of the sun. On the 12th day it appears at 48 kekros, and shines with 12 parts out of 15 parts of its light, and 1 part out of 28 of the light of the sun. On the 13th day it appears at 52 kekros, and shines with 13 parts out of 15 parts of its light, and 1 part out of 24 [21] parts of the sun. On the 14th day it appears at 56 kekros, and shines with 14 parts out of 15 parts of its light, and 1 part out of 14 parts of the sun. On the 15th day it appears at 60 kekros: it completes and fills out all its light, and shines with 1 part out of 6 [7] of the light of the sun. As the sun sets, the moon appears in the east; on that day [no] darkness appears in the whole world at evening and at dawn.}
\HeadC{s3}{The weekday of any day, and why the rules hold}{Passages 14–17}{The weekday of any day, and why the rules hold}{}{ለእመ፡ፈቀድከ፡ታእምር፡ዕለተ፡ዮሐንስ፡}
\OrigHead{\SA{ለእመ፡ፈቀድከ፡ታእምር፡ዕለተ፡ዮሐንስ፡}}
\Guide{After the full moon come two rules: one gives the weekday of any day of the year, the other the weekday on which the year begins. The text then explains why a fourth part is added to the four, why 1 is taken away, and why 2 is added.}
\Pr{\AtKey{eC14}\Mk{mC14}{42}{44}{0}{0}}{\hyperlink{oC14}{\color{Ochre}14}}{And again, by which you know Christian Sabbath and the weekday of a feast that has passed or that is to come: take the tentayon of that year, and the day of the month in the month that you have reached, and 2 days each from every single month that has passed (which is what remains of the months from 30 when you cast out sevens), and the 2 days of the sages; for all 4 of them cast out sevens. If 1 remains, it is Sunday; when 2 remains, Monday; 3, Tuesday; 4, Wednesday; 5, Thursday; 6, Friday; and 7, Saturday; and again it returns to the former.}
\Pr{\AtKey{eC15}\Mk{mC15}{45}{46}{0}{0}}{\hyperlink{oC15}{\color{Ochre}15}}{If you wish to know the Day of John, which is the root-day, and which they also call First Day of Thoth: take the Years of the World up to where you are, divide it into 4 parts, and add onto it 1 part equal to its fourth part, and cast out sevens from the whole; and onto what remains out of 7 add 2 days, and that is indeed the Day of John: if it is 1, Sunday; 2, Monday; and likewise up to Saturday.}
\Pr{\AtKey{eC16}\Mk{mC16}{47}{49}{0}{0}}{\hyperlink{oC16}{\color{Ochre}16}}{And again, if you wish to know whence \Leaf{7r}it comes and how the portion of the fifth part arises, which is added onto the count of the 4 divisions of the years: it was said because for the days of 1 year, which is 365, when you cast out sevens, 1 day remains. And that is the day of merya, which is the revolving one; and in 3 years 3 days remain. And if Pāgʷəmen has 6 days, in the 4th year 2 days remain, and then it is called sagr. These that remain make 5 days, and there falls to each 1 of the 5 parts 1 day apiece equally. In 8 years 10 days remain, and they receive 2 apiece; in every 40 years 50 days remain, and they become 10 apiece; and in 80 years 100 days remain, and from this too the 5 parts receive 20 days apiece. And thus it continues forever and ever.}
\Pr{\AtKey{eC17}\Mk{mC17}{50}{53}{0}{0}}{\hyperlink{oC17}{\color{Ochre}17}}{As for why you remove 1 from what remained, it is this: because in the first year of Adam, when God created the world, as the qamar was begun (whose interpretation in this respect means measure, which is 532 years), then dawned Maskaram, in which the Egyptians set the turning of their year because its daytime was equal, 12 hours, and its nighttime 12, on Tuesday. From that day, taking the count of days of all the Years of the World, you reach up to when you wish; and you discard that initial day of the qamar so that the beginning of the sun falls on its morrow, on Wednesday. Further, they say: the year that has now begun, they remove it because it is not yet completed. And these 2 days that are added to find the Day of John are those that preceded the day of the qamar, namely the days of \Leaf{7v}Sunday and Monday. When you seek the root-day, you go back and bring both of them and add them onto Tuesday, on which the qamar was begun, and you say: today, on this day, is 3 for the Day of John, 1 for the day of the qamar, and 7 for the tentayon of all the years.}
\HeadC{s4}{The evangelists, day and night, and the great tables}{Passages 18–20}{The evangelists, day and night, and the great tables}{}{ወለእመ፡ፈቀድከ፡ታእምር፡ዓመተ፡ወንጌላውያን፡}
\OrigHead{\SA{ወለእመ፡ፈቀድከ፡ታእምር፡ዓመተ፡ወንጌላውያን፡}}
\Guide{The years are named in turn after the four evangelists, and one year in four is a day longer. Then the hours of day and night are given for each month. After them stand the tables: 532 years one by one, and six tables that serve every year.}
\Pr{\AtKey{eC18}\Mk{mC18}{54}{55}{0}{0}}{\hyperlink{oC18}{\color{Ochre}18}}{And if you wish to know the year of the Evangelists: divide the Years of the World into 4 parts. If the division comes out equal and nothing remains, then it is John, and Pāgʷəmen is 6. If 1 remains, Matthew, and Pāgʷəmen is 5; if 2 remains, Mark, and Pāgʷəmen is 5; if 3 remains, Luke, and Pāgʷəmen is 5; and three follow one another with 5 each.}
\Pr{\AtKey{eC19}\Mk{mC19}{56}{57}{0}{0}}{\hyperlink{oC19}{\color{Ochre}19}}{And again, if you wish to know how daytime and nighttime lengthen: the month of Maskaram has 12 hours for its daytime, and its nighttime equal; Ṭəqəmt, 11 its daytime, 13 its nighttime; Ḫədār, 10 its daytime, 14 its nighttime; Tāḫśāś, 9 its daytime, 15 its nighttime; Ṭərr, 10 its daytime, 14 its nighttime; Yakkātit, 11 its daytime, 13 its nighttime; Magābit, 12 its daytime, and its nighttime equal; Miyāzyā, 13 its daytime, 11 its nighttime; Gənbot, 14 its daytime, 10 its nighttime; Sane, 15 its daytime, 9 its nighttime; Ḥamle, 10 [14] its daytime, 10 its nighttime; Naḥase, 13 its daytime, 11 its nighttime, with Pāgʷəmen.}
\Pr{\AtKey{eC20}\Mk{mC20}{58}{67}{0}{0}}{\hyperlink{oC20}{\color{Ochre}20}}{In the Sabbaths of Sabbaths, in 91 days you find it. As for Saint John: if it falls on Tuesday, take the 24th of Maskaram; on Wednesday, the 25th; on Thursday, the 26th; on Friday, the 27th; on Saturday, the 28th; on Sunday, the 29th; on Monday, the 30th. That by which the sun exceeds the moon: by 1 day, 52, and 30 [the rest of the line is rubbed out] and 1 kekros.}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 1 to 38}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.68mm}>{\raggedleft\arraybackslash}p{10.88mm}>{\raggedleft\arraybackslash}p{10.88mm}>{\raggedleft\arraybackslash}p{10.88mm}>{\raggedleft\arraybackslash}p{10.88mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.24mm}>{\raggedright\arraybackslash\hangindent=2mm}p{18.92mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{5.83mm}>{\raggedleft\arraybackslash}p{6.05mm}>{\raggedleft\arraybackslash}p{8.55mm}>{\raggedleft\arraybackslash}p{5.83mm}>{\raggedleft\arraybackslash}p{8.55mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Wed Matthew & none & 5 & 17 & 10 & 6 & 12 &  & Sat John & none & 1 & 21 & 10 & 2 & 16\\
Thu Mark & 11 & 2 & 9 & 29 & 3 & 4 &  & Sun Matthew & 11 & 5 & 6 & 29 & 6 & 1\\
Fri Luke & 22 & {}[1] & 18 [29] & 18 & 2 & 24 &  & Mon Mark & 22 & 4 & 26 & 18 & 5 & 21\\
Sun John & 3 & 1 [6] & 13 & 7 & 7 & 8 &  & Tue Luke & 3 & 1 & 18 & 7 & 2 & 13\\
Mon Matthew & 14 & 6 [3] & 5 & 26 & 4 & 30 &  & Thu John & 14 & 6 & 2 & 26 & 7 & 27\\
Tue Mark & 25 & 2 & 25 & 15 & 3 & 20 &  & Fri Matthew & 25 & 5 & 22 & 15 & 6 & 17\\
Wed Luke & 6 & 6 & 10 & 4 & 7 & 5 &  & Sat Mark & 6 & 2 & 14 & 4 & 3 & 9\\
Fri John & 17 & 6 & 29 & 23 & 7 & 24 &  & Sun Luke & 17 & 1 & 4 & 23 & 2 & 29\\
Sat Matthew & 28 & 3 & 21 & 12 & 4 & 16 &  & Tue John & 28 & 6 & 18 & 12 & 7 & 13\\
Sun Mark & 9 & 7 & 13 & 1 & 1 & 8 &  & Wed Matthew & 9 & 3 & 10 & 1 & 4 & 5\\
Mon Luke & 20 & 6 & 26 & 20 & 7 & 21 &  & Thu Mark & 20 & 2 & 30 & 20 & 3 & 25\\
Wed John & 1 & 4 & 17 & 9 & 5 & 12 &  & Fri Luke & 1 & 6 & 15 & 9 & 7 & 10\\
Thu Matthew & 12 & 1 & 9 & 28 M. & 2 & 4 &  & Sun John & 12 & 4 & 6 & 28 & 5 & 1\\
Fri Mark & 23 & 7 & 29 & 17 & 1 & 24 &  & Mon Matthew & 23 & 3 & 26 & 17 & 4 & 21\\
Sat Luke & 4 & 4 & 14 & 6 & 5 & 9 &  & Tue Mark & 4 & 7 & 18 & 6 & 1 & 13\\
Mon John & 15 & 2 & 5 & 25 M. & 2, 3 [3] & 30 &  & Wed Luke & 15 & 4 & 3 & 25 M. & 5 & 28 M.\\
Tue Matthew & 26 & 1 & 25 & 14 & 2 & 20 &  & Fri John & 26 & 4 & 22 & 14 & 5 & 17\\
Wed Mark & 7 & 5 & 10 & 3 & 6 & 5 &  & Sat Matthew & 7 & 1 & 14 & 3 & 2 & 9\\
Thu Luke & 18 & 4 & 30 & 20 [22] & 5 & 20 [25] &  & Sun Mark & 18 & 7 & 4 & 22 & 1 & 29\\
\bottomrule}{In the margin beside the heads stand the words “cycle of the sun”: with the first year a span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 39 to 76}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.30mm}>{\raggedleft\arraybackslash}p{8.20mm}>{\raggedleft\arraybackslash}p{6.58mm}>{\raggedleft\arraybackslash}p{9.81mm}>{\raggedleft\arraybackslash}p{6.36mm}>{\raggedleft\arraybackslash}p{15.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.77mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.45mm}>{\raggedleft\arraybackslash}p{8.30mm}>{\raggedleft\arraybackslash}p{6.36mm}>{\raggedleft\arraybackslash}p{6.58mm}>{\raggedleft\arraybackslash}p{9.07mm}>{\raggedleft\arraybackslash}p{6.36mm}>{\raggedleft\arraybackslash}p{9.05mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Mon Luke & none & 3 & 19 & 10 & 4 & 14 &  & Thu Mark & none & 6 & 16 & 10 & 7 & 11\\
Wed John & 11 & 1 & 10 & 29 & 2 & 5 &  & Fri Luke & 11 & 3 & 8 & 29 & 4 & 3\\
Thu Matthew & 22 & 7 & 30 & 18 & 1 & 25 &  & Sun John & 22 & 3 & 27 & 18 & 4 & 22\\
Fri Mark & 3 & 6 [4] & 15 & 7 & 5 & 10 &  & Mon Matthew & 3 & 7 & 19 & 7 & 1 & 14\\
Sat Luke & 14 & 1 & 7 & 26 & 2 & 2 &  & Tue Mark & 14 & 4 & 4 & 26 M. & 5 & 29\\
Mon John & 25 & 1 & 26 & 15 & 2 & 21 &  & Wed Luke & 25 & 3 & 24 & 15 & 4 & 19\\
Tue Matthew & 6 & 5 & 11 & 4 & 6 & 6 &  & Fri John & 6 & 1 & 15 & 4 & 2 & 10\\
Wed Mark & 17 & 4 & 1 & 23 & 5 & 26 &  & Sat Matthew & 17 & 7 & 5 & 23 & 1 & 30\\
Thu Luke & 28 & 1 & 23 & 12 & 2 & 18 &  & Sun Mark & 28 & 4 & 20 & 12 & 5 & 15\\
Sat John & 9 & 6 & 7 & 30 [1] & 7 & 2 &  & Mon Luke & 9 & 1 & 12 & 1 & 2 & 7\\
Sun Matthew & 20 & 5 & 27 & 20 & 6 & 22 &  & Wed John & 20 & 1 & 1 & 20 & 2 & 26\\
Mon Mark & 1 & 2 & 19 & 9 & 3 & 14 &  & Thu Matthew & 1 & 5 & 16 & 9 & 6 & 11\\
Tue Luke & 12 & 6 & 4 & 28 M. & 7 & 28 M. [29] &  & Fri Mark & 12 & 2 & 8 & 28 & 3 & 3\\
Thu John & 23 & 6 & 23 & 17 & 7 & 18 &  & Sat Luke & 23 & 1 & 28 & 17 & 2 & 23\\
Fri Matthew & 4 & 3 & 15 & 6 & 4 & 10 &  & Mon John & 4 & 6 & 12 & 6 & 7 & 7\\
Sat Mark & 15 & 7 & 7 & 25 & 1 & 2 &  & Tue Matthew & 15 & 3 & 4 & 25 & 4 & 29\\
Sun Luke & 26 & 6 & 20 & 14 & 7 & 15 &  & Wed Mark & 26 & 2 & 24 & 14 & 3 & 19\\
Tue John & 7 & 4 & 11 & 3 & 5 & 6 &  & Thu Luke & 7 & 6 & 9 & 3 & 7 & 4\\
Wed Matthew & 18 & 3 & 1 & 22 & 4 & 26 &  & Sat John & 18 & 6 & 28 & 22 & 7 & 23\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 77 to 114}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.45mm}>{\raggedleft\arraybackslash}p{6.50mm}>{\raggedleft\arraybackslash}p{6.73mm}>{\raggedleft\arraybackslash}p{11.55mm}>{\raggedleft\arraybackslash}p{6.50mm}>{\raggedleft\arraybackslash}p{9.20mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.91mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.59mm}>{\raggedleft\arraybackslash}p{8.45mm}>{\raggedleft\arraybackslash}p{6.50mm}>{\raggedleft\arraybackslash}p{6.73mm}>{\raggedleft\arraybackslash}p{11.55mm}>{\raggedleft\arraybackslash}p{6.50mm}>{\raggedleft\arraybackslash}p{11.55mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Sun Matthew & none & 2 & 20 & 10 & 3 & 15 &  & Wed John & none & 5 & 17 & 10 & 6 & 12\\
Mon Mark & 11 & 6 & 5 & 19 [29] & 7 & 30 &  & Thu Matthew & 11 & 2 & 9 & 28 [29] & 3 & 4\\
Tue Luke & 22 & 5 & 25 & 18 & 6 & 20 &  & Fri Mark & 22 & 1 & 29 & 18 & 2 & 24\\
Thu John & 3 & 3 & 16 & 7 & 4 & 11 &  & Sat Luke & 3 & 5 & 14 & 7 & 6 & 9\\
Fri Matthew & 14 & 7 & 8 & 26 & 1 & 3 &  & Mon John & 14 & 3 & 5 & 26 & 4 & 30\\
Sat Mark & 25 & 6 & 21 & 15 & 7 & 16 &  & Tue Matthew & 25 & 2 & 25 & 15 & 3 & 20\\
Sun Luke & 6 & 3 & 13 & 4 & 4 & 8 &  & Wed Mark & 6 & 6 & 10 & 4 & 7 & 5\\
Tue John & 17 & 3 & 2 & 23 & 4 & 27 &  & Thu Luke & 17 & 5 & 30 & 23 & 6 & 25\\
Wed Matthew & 28 & 7 & 24 & 12 & 1 & 19 &  & Sat John & 28 & 3 & 21 & 12 & 4 & 16\\
Thu Mark & 9 & 4 & 9 & 1 & 5 & 4 &  & Sun Matthew & 9 & 7 & 13 & 1 & 1 & 8\\
Fri Luke & 20 & 3 & 29 & 20 & 4 & 24 &  & Mon Mark & 20 & 6 & 26 & 20 & 7 & 24 [21]\\
Sun John & 1 & 1 & 20 & 9 & 2 & 15 &  & Tue Luke & 1 & 3 & 18 & 9 & 4 & 13\\
Mon Matthew & 12 & 5 & 5 & 28 & 6 & 30 &  & Thu John & 12 & 1 & 9 & 28 & 2 & 4\\
Tue Mark & 23 & 4 & 25 & 17 & 5 & 20 &  & Fri Matthew & 23 & 7 & 29 & 17 & 1 & 24\\
Wed Luke & 4 & 1 & 17 & 6 & 2 & 12 &  & Sat Mark & 4 & 4 & 14 & 6 & 5 & 9\\
Fri John & 15 & 6 & 1 & 25 & 7 & 26 &  & Sun Luke & 15 & 1 & 6 & 25 & 2 & 1\\
Sat Matthew & 26 & 5 & 21 & 14 & 6 & 16 &  & Tue John & 26 & 1 & 25 & 14 & 2 & 20\\
Sun Mark & 7 & 2 & 13 & 3 & 3 & 8 &  & Wed Matthew & 7 & 5 & 10 & 3 & 6 & 5\\
Mon Luke & 18 & 1 & 3 & 22 & 2 & 28 &  & Thu Mark & 18 & 4 & 30 & 22 & 5 & 25\\
\bottomrule}{In the margin beside the year 85 (the 9th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 115 to 152}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.31mm}>{\raggedleft\arraybackslash}p{6.37mm}>{\raggedleft\arraybackslash}p{6.59mm}>{\raggedleft\arraybackslash}p{11.42mm}>{\raggedleft\arraybackslash}p{6.37mm}>{\raggedleft\arraybackslash}p{9.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.78mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.46mm}>{\raggedleft\arraybackslash}p{8.31mm}>{\raggedleft\arraybackslash}p{6.37mm}>{\raggedleft\arraybackslash}p{6.59mm}>{\raggedleft\arraybackslash}p{11.42mm}>{\raggedleft\arraybackslash}p{8.21mm}>{\raggedleft\arraybackslash}p{11.42mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Fri Luke & none & 7 & 22 & 10 & 1 & 17 &  & Mon Mark & none & 3 & 19 & 10 & 4 & 14\\
Sun John & 11 & 5 & 6 & 29 M. & 6 & 1 &  & Tue Luke & 11 & 7 & 11 & 29 M. & 1 & 6\\
Mon Matthew & 22 & 4 & 26 & 18 & 5 & 21 &  & Thu John & 22 & 7 & 30 & 18 & 1 & 28 [25]\\
Tue Mark & 3 & 1 & 18 & 7 & 2 & 13 &  & Fri Matthew & 3 & 4 & 15 & 7 & 5 & 10\\
Wed Luke & 14 & 5 & 3 & 26 & 6 & 28 M. &  & Sat Mark & 14 & 1 & 7 & 26 & 4 [2] & 2\\
Fri John & 25 & 5 & 22 & 15 & 6 & 17 &  & Sun Luke & 25 & 7 & 27 & 15 & 1 & 22\\
Sat Matthew & 6 & 2 & 14 & 4 & 3 & 9 &  & Tue John & 6 & 5 & 11 & 4 & 6 & 6\\
Sun Mark & 17 & 1 & 4 & 23 & 2 & 29 &  & Wed Matthew & 17 & 4 & 1 & 23 & 5 & 26\\
Mon Luke & 28 & 5 & 19 & 12 & 6 & 14 &  & Thu Mark & 28 & 1 & 23 & 12 & 2 & 18\\
Wed John & 9 & 3 & 10 & 1 & 4 & 5 &  & Fri Luke & 9 & 5 & 8 & 1 & 6 & 3\\
Thu Matthew & 20 & 2 & 30 & 20 & 3 & 25 &  & Sun John & 20 & 5 & 27 & 20 & 6 & 22\\
Fri Mark & 1 & 6 & 15 & 9 & 7 & 10 &  & Mon Matthew & 1 & 2 & 19 & 9 & 3 & 14\\
Sat Luke & 12 & 3 & 7 & 28 M. & 4 & 2 &  & Tue Mark & 12 & 6 & 4 & 28 M. & 7 & 29 M.\\
Mon John & 23 & 3 & 26 & 17 & 4 & 21 &  & Wed Luke & 23 & 5 & 24 & 17 & 6 & 19\\
Tue Matthew & 4 & 7 & 18 & 6 & 1 & 13 &  & Fri John & 4 & 3 & 15 & 6 & 4 & 10\\
Wed Mark & 15 & 4 & 3 & 20 [25] & 5 & 28 &  & Sat Matthew & 15 & 7 & 7 & 20 [25] & 1 & 2\\
Thu Luke & 26 & 3 & 23 & 14 & 4 & 18 &  & Sun Mark & 26 & 6 & 20 & 14 & 7 & 15\\
Sat John & 7 & 1 & 14 & 3 & 2 & 9 &  & Mon Luke & 7 & 3 & 12 & 3 & 4 & 7\\
Sun Matthew & 18 & 7 & 4 & 22 & 1 & 29 &  & Wed John & 18 & 3 & 1 & 22 & 4 & 26\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 153 to 190}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{6.12mm}>{\raggedleft\arraybackslash}p{11.17mm}>{\raggedleft\arraybackslash}p{7.79mm}>{\raggedleft\arraybackslash}p{7.96mm}>{\raggedleft\arraybackslash}p{8.81mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.53mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.21mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{7.96mm}>{\raggedleft\arraybackslash}p{6.34mm}>{\raggedleft\arraybackslash}p{9.57mm}>{\raggedleft\arraybackslash}p{7.96mm}>{\raggedleft\arraybackslash}p{11.17mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Thu Matthew & none & 6 & 16 & 10 & 4 [7] & 11 &  & Sun John & none & 2 & 20 & 10 & 3 & 15\\
Fri Mark & 11 & 3 & 8 & 29 & 4 & 3 &  & Mon Matthew & 11 & 6 & 5 & 29 & 7 & 30 M.\\
Sat Luke & 22 & 2 & 28 & 18 & 3 & 23 &  & Tue Mark & 22 & 5 & 25 & 18 & 6 & 20\\
Mon John & 3 & 7 & 19 & 7 & 1 & 14 &  & Wed Luke & 3 & 2 & 17 & 7 & 3 & 12\\
Tue Matthew & 14 & 4 & 4 & 26 & 5 & 29 &  & Fri John & 14 & 7 & 8 & 26 M. & 1 & 3\\
Wed Mark & 25 & 3 & 24 & 15 & 4 & 19 &  & Sat Matthew & 25 & 6 & 21 & 15 & 7 & 16\\
Thu Luke & 6 & 7 & 16 & 4 & 1 & 11 &  & Sun Mark & 6 & 3 & 13 & 4 & 4 & 8\\
Sat John & 17 & 7 & 5 & 23 & 4 [1] & 30 &  & Mon Luke & 17 & 2 & 3 & 23 & 3 & 28\\
Sun Matthew & 28 & 4 & 20 & 12 & 5 & 15 &  & Wed John & 28 & 7 & 24 & 12 & 1 & 19\\
Mon Mark & 9 & 1 & 12 & 1 & 2 & 7 &  & Thu Matthew & 9 & 4 & 9 & 1 & 5 & 4\\
Tue Luke & 20 & 7 & 2 & 20 & 1 & 27 &  & Fri Mark & 20 & 3 & 29 & 4 [20] & 2 [4] & 10 [24]\\
Thu John & 1 & 5 & 16 & 9 & 6 & 11 &  & Sat Luke & 1 & 7 & 21 & 9 & 1 & 16\\
Fri Matthew & 12 & 2 & 8 & 28 & 3 & 3 &  & Mon John & 12 & 5 & 5 & 28 M. & 6 & 30\\
Sat Mark & 23 & 1 & 28 & 17 & 2 & 23 &  & Tue Matthew & 23 & 4 & 25 & 17 & 5 & 20\\
Sun Luke & 4 & 5 & 13 & 6 & 6 & 8 &  & Wed Mark & 4 & 1 & 17 & 6 & 2 & 12\\
Tue John & 15 & 3 & 4 & 25 & 4 & 29 &  & Thu Luke & 15 & 5 & 2 & 25 M. & 6 & 27\\
Wed Matthew & 26 & 2 & 24 & 14 & 3 & 19 &  & Sat John & 26 & 5 & 21 & 14 & 6 & 16\\
Thu Mark & 7 & 6 & 9 & 3 & 7 & 4 &  & Sun Matthew & 7 & 2 & 13 & 3 & 3 & 8\\
Fri Luke & 18 & 5 & 20 [29] & 22 & 6 & 24 &  & Mon Mark & 18 & 2 [1] & 3 & 22 & 2 & 28\\
\bottomrule}{In the margin beside the year 169 (the 17th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 191 to 228}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.42mm}>{\raggedleft\arraybackslash}p{6.48mm}>{\raggedleft\arraybackslash}p{6.70mm}>{\raggedleft\arraybackslash}p{11.53mm}>{\raggedleft\arraybackslash}p{8.32mm}>{\raggedleft\arraybackslash}p{11.53mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.89mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.57mm}>{\raggedleft\arraybackslash}p{8.42mm}>{\raggedleft\arraybackslash}p{6.48mm}>{\raggedleft\arraybackslash}p{6.70mm}>{\raggedleft\arraybackslash}p{8.15mm}>{\raggedleft\arraybackslash}p{8.32mm}>{\raggedleft\arraybackslash}p{9.19mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Tue Luke & none & 4 & 18 & 10 & 5 & 13 &  & Fri Mark & none & 7 & 22 & 10 & 5 [1] & 17\\
Thu John & 11 & 2 & 9 & 19 [29] & 3 & 4 &  & Sat Luke & 11 & 4 & 7 & 29 & 5 & 2\\
Fri Matthew & 22 & 1 & 29 & 18 & 3 [2] & 24 &  & Mon John & 22 & 4 & 26 & 18 & 5 & 21\\
Sat Mark & 3 & 5 & 14 & 7 & 6 & 9 &  & Tue Matthew & 3 & 1 & 18 & 7 & 2 & 13\\
Sun Luke & 14 & 2 & 6 & 26 & 3 & 1 &  & Wed Mark & 14 & 5 & 3 & 26 & 6 & 28 M.\\
Tue John & 25 & 2 & 25 & 15 & 3 & 20 &  & Thu Luke & 25 & 4 & 23 & 15 & 5 & 18\\
Wed Matthew & 6 & 6 & 10 & 4 & 7 & 5 &  & Sat John & 6 & 2 & 14 & 4 & 3 & 9\\
Thu Mark & 17 & 5 & 30 & 23 & 6 & 25 &  & Sun Matthew & 17 & 1 & 4 & 23 & 2 & 29\\
Fri Luke & 28 & 2 & 22 & 12 & 3 & 17 &  & Mon Mark & 28 & 5 & 19 & 12 & 6 & 14\\
Sun John & 9 & 7 & 13 & 1 & 1 & 8 &  & Tue Luke & 9 & 2 & 11 & 1 & 3 & 6\\
Mon Matthew & 20 & 6 & 26 & 20 & 7 & 11 [21] &  & Thu John & 20 & 2 & 30 & 20 & 3 & 25\\
Tue Mark & 1 & 3 & 18 & 9 & 4 & 13 &  & Fri Matthew & 1 & 6 & 15 & 9 & 7 & 10\\
Wed Luke & 12 & 7 & 10 & 28 & 1 & 5 &  & Sat Mark & 12 & 3 & 7 & 28 & 4 & 2\\
Fri John & 23 & 7 & 29 & 17 & 1 & 24 &  & Sun Luke & 23 & 2 & 27 & 17 & 3 & 22\\
Sat Matthew & 4 & 4 & 14 & 6 & 5 & 9 &  & Tue John & 4 & 7 & 18 & 6 & 1 & 13\\
Sun Mark & 15 & 1 & 6 & 25 & 2 & 1 &  & Wed Matthew & 15 & 4 & 3 & 25 & 5 & 28 M.\\
Mon Luke & 26 & 7 & 26 & 14 & 1 & 21 &  & Thu Mark & 26 & 3 & 23 & 14 & 4 & 18\\
Wed John & 7 & 5 & 10 & 3 & 6 & 5 &  & Fri Luke & 7 & 7 & 15 & 3 & 1 & 10\\
Thu Matthew & 18 & 4 & 30 & 22 & 5 & 25 &  & Sun John & 18 & 7 & 4 & 22 & 1 & 29\\
\bottomrule}{In the margin beside the year 197 (the 7th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins. In the margin beside the year 225 (the 16th row on the right) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 229 to 266}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.38mm}>{\raggedleft\arraybackslash}p{6.44mm}>{\raggedleft\arraybackslash}p{6.66mm}>{\raggedleft\arraybackslash}p{9.15mm}>{\raggedleft\arraybackslash}p{6.44mm}>{\raggedleft\arraybackslash}p{9.15mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.85mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.53mm}>{\raggedleft\arraybackslash}p{8.38mm}>{\raggedleft\arraybackslash}p{6.44mm}>{\raggedleft\arraybackslash}p{9.89mm}>{\raggedleft\arraybackslash}p{11.49mm}>{\raggedleft\arraybackslash}p{6.44mm}>{\raggedleft\arraybackslash}p{11.49mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Mon Matthew & none & 3 & 19 & 10 & 4 & 14 &  & Thu John & none & 6 & 16 & 10 & 7 & 11\\
Tue Mark & 11 & 7 & 11 & 29 & 1 & 6 &  & Fri Matthew & 11 & 3 & 8 & 29 & 4 & 3\\
Wed Luke & 22 & 6 & 24 & 18 & 7 & 19 &  & Sat Mark & 22 & 2 & 28 & 18 & 3 & 23\\
Fri John & 3 & 4 & 15 & 7 & 5 & 10 &  & Sun Luke & 3 & 6 & 13 & 7 & 7 & 8\\
Sat Matthew & 14 & 1 & 7 & 26 & 2 & 2 &  & Tue John & 14 & 4 & 4 & 26 M. & 5 & 29\\
Sun Mark & 25 & 7 & 27 & 15 & 1 & 22 &  & Wed Matthew & 25 & 3 & 24 & 15 & 4 & 19\\
Mon Luke & 6 & 4 & 12 & 4 & 5 & 7 &  & Thu Mark & 6 & 7 & 16 & 4 & 1 & 11\\
Wed John & 17 & 4 & 1 & 23 & 5 & 26 &  & Fri Luke & 17 & 6 & 29 & 23 & 7 & 24\\
Thu Matthew & 28 & 1 & 23 & 12 & 2 & 18 &  & Sun John & 28 & 4 & 20 & 12 & 5 & 15\\
Fri Mark & 9 & 5 & 8 & 1 & 6 & 3 &  & Mon Matthew & 9 & 1 & 12 & 1 & 2 & 7\\
Sat Luke & 20 & 4 & 28 & 20 & 5 & 23 &  & Tue Mark & 20 & 7 & 2 & 20 & 1 & 17 [27]\\
Mon John & 1 & 2 & 19 & 9 & 3 & 14 &  & Wed Luke & 1 & 4 & 7 [17] & 9 & 5 & 12\\
Tue Matthew & 12 & 6 & 4 & 28 M. & 7 & 29 M. &  & Fri John & 12 & 2 & 8 & 28 & 3 & 3\\
Wed Mark & 23 & 5 & 24 & 17 & 6 & 19 &  & Sat Matthew & 23 & 1 & 28 & 17 & 2 & 23\\
Thu Luke & 4 & 2 & 16 & 6 & 3 & 11 &  & Sun Mark & 4 & 5 & 13 & 6 & 6 & 8\\
Sat John & 15 & 7 & 7 & 25 & 1 & 2 &  & Mon Luke & 15 & 2 & 5 & 25 & 3 & 30 M.\\
Sun Matthew & 26 & 6 & 20 & 14 & 7 & 15 &  & Wed John & 26 & 2 & 24 & 14 & 3 & 19\\
Mon Mark & 7 & 3 & 12 & 3 & 4 & 7 &  & Thu Matthew & 7 & 6 & 9 & 3 & 7 & 4\\
Tue Luke & 18 & 2 & 2 & 22 & 3 & 27 &  & Fri Mark & 18 & 5 & 29 & 20 [22] & 6 & 24\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 267 to 304}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.23mm}>{\raggedleft\arraybackslash}p{8.13mm}>{\raggedleft\arraybackslash}p{9.73mm}>{\raggedleft\arraybackslash}p{7.96mm}>{\raggedleft\arraybackslash}p{8.13mm}>{\raggedleft\arraybackslash}p{9.00mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.70mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.38mm}>{\raggedleft\arraybackslash}p{8.23mm}>{\raggedleft\arraybackslash}p{6.28mm}>{\raggedleft\arraybackslash}p{6.51mm}>{\raggedleft\arraybackslash}p{11.34mm}>{\raggedleft\arraybackslash}p{8.13mm}>{\raggedleft\arraybackslash}p{8.98mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Sat Luke & none & 1 & 21 & 10 & 2 & 16 &  & Tue Mark & none & 4 & 18 & 10 & 5 & 13\\
Mon John & 11 & 6 & 5 & 29 & 7 & 30 M. &  & Wed Luke & 11 & 1 & 10 & 29 & 2 & 5\\
Tue Matthew & 22 & 5 & 25 & 18 & 3 [6] & 20 &  & Fri John & 22 & 1 & 29 & 18 & 2 & 24\\
Wed Mark & 3 & 2 & 17 & 7 & 3 & 12 &  & Sat Matthew & 3 & 5 & 14 & 7 & 6 & 9\\
Thu Luke & 14 & 6 & 2 & 26 & 7 & 27 &  & Sun Mark & 14 & 2 & 6 & 26 & 3 & 1\\
Sat John & 25 & 6 & 21 & 15 & 7 & 16 &  & Mon Luke & 25 & 1 & 26 & 15 & 2 & 21\\
Sun Matthew & 6 & 3 & 13 & 4 & 4 & 8 &  & Wed John & 6 & 6 & 10 & 4 & 7 & 5\\
Mon Mark & 17 & 2 & 3 & 23 & 3 & 28 &  & Thu Matthew & 17 & 5 & 30 & 23 & 6 & 25\\
Tue Luke & 28 & 6 & 18 & 12 & 7 & 13 &  & Fri Mark & 28 & 2 & 22 & 12 & 3 & 17\\
Thu John & 9 & 2 [4] & 16 [9] & 1 & 5 & 4 &  & Sat Luke & 9 & 6 & 7 & 1 & 7 & 2\\
Fri Matthew & 20 & 3 & 29 & 20 & 4 & 24 &  & Mon John & 20 & 6 & 26 & 20 & 7 & 21\\
Sat Mark & 1 & 7 & 21 & 9 & 1 & 16 &  & Tue Matthew & 1 & 3 & 18 & 9 & 4 & 13\\
Sun Luke & 12 & 4 & 6 & 28 & 5 & 1 &  & Wed Mark & 12 & 7 & 10 & 20 [28] & 6 [1] & 5\\
Tue John & 23 & 4 & 25 & 17 & 5 & 20 &  & Thu Luke & 23 & 6 & 23 & 17 & 7 & 18\\
Wed Matthew & 4 & 1 & 17 & 6 & 2 & 12 &  & Sat John & 4 & 4 & 14 & 6 & 5 & 9\\
Thu Mark & 15 & 5 & 2 & 25 & 6 & 27 M. &  & Sun Matthew & 15 & 1 & 6 & 25 & 2 & 1\\
Fri Luke & 26 & 4 & 22 & 14 & 5 & 17 &  & Mon Mark & 26 & 7 & 26 & 19 [14] & 6 [1] & 21\\
Sun John & 7 & 2 & 13 & 3 & 3 & 8 &  & Tue Luke & 7 & 4 & 11 & 3 & 5 & 6\\
Mon Matthew & 18 & 1 & 3 & 22 & 2 & 28 &  & Thu John & 18 & 4 & 30 & 22 & 5 & 25\\
\bottomrule}{In the margin beside the year 281 (the 15th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 305 to 342}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.49mm}>{\raggedleft\arraybackslash}p{6.55mm}>{\raggedleft\arraybackslash}p{6.77mm}>{\raggedleft\arraybackslash}p{8.22mm}>{\raggedleft\arraybackslash}p{6.55mm}>{\raggedleft\arraybackslash}p{9.26mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.64mm}>{\raggedleft\arraybackslash}p{8.49mm}>{\raggedleft\arraybackslash}p{6.55mm}>{\raggedleft\arraybackslash}p{9.99mm}>{\raggedleft\arraybackslash}p{11.60mm}>{\raggedleft\arraybackslash}p{8.39mm}>{\raggedleft\arraybackslash}p{9.26mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Fri Matthew & none & 7 & 22 & 10 & 1 & 17 &  & Mon John & none & 3 & 19 & 10 & 4 & 14\\
Sat Mark & 11 & 4 & 7 & 29 & 5 & 2 &  & Tue Matthew & 11 & 7 & 11 & 29 & 1 & 6\\
Sun Luke & 22 & 3 & 27 & 18 & 4 & 22 &  & Wed Mark & 22 & 6 & 24 & 17 [18] & 7 & 19\\
Tue John & 3 & 1 & 18 & 7 & 2 & 13 &  & Thu Luke & 3 & 3 & 16 & 7 & 4 & 11\\
Wed Matthew & 14 & 5 & 3 & 26 & 6 & 28 M. &  & Sat John & 14 & 1 & 7 & 26 & 2 & 2\\
Thu Mark & 25 & 4 & 23 & 15 & 5 & 18 &  & Sun Matthew & 25 & 7 & 27 & 15 & 1 & 22\\
Fri Luke & 6 & 1 & 15 & 4 & 2 & 10 &  & Mon Mark & 6 & 4 & 12 & 4 & 5 & 7\\
Sun John & 17 & 1 & 4 & 23 & 2 & 29 &  & Tue Luke & 17 & 3 & 2 & 23 & 4 & 27\\
Mon Matthew & 28 & 5 & 19 & 12 & 6 & 14 &  & Thu John & 28 & 1 & 23 & 12 & 2 & 18\\
Tue Mark & 9 & 2 & 11 & 1 & 3 & 6 &  & Fri Matthew & 9 & 5 & 8 & 1 & 6 & 3\\
Wed Luke & 20 & 1 & 1 & 20 & 2 & 26 &  & Sat Mark & 20 & 4 & 28 & 20 & 5 & 23\\
Fri John & 1 & 6 & 15 & 9 & 7 & 10 &  & Sun Luke & 1 & 1 & 20 & 9 & 2 & 15\\
Sat Matthew & 12 & 3 & 7 & 28 & 4 & 2 &  & Tue John & 12 & 6 & 4 & 28 & 7 & 29 M.\\
Sun Mark & 23 & 2 & 27 & 17 & 3 & 22 &  & Wed Matthew & 23 & 5 & 24 & 17 & 8 [6] & 19\\
Mon Luke & 4 & 6 & 12 & 6 & 7 & 7 &  & Thu Mark & 4 & 2 & 16 & 6 & 3 & 11\\
Wed John & 15 & 4 & 3 & 25 & 5 & 28 M. &  & Fri Luke & 15 & 6 & 1 & 20 [25] & 2 [7] & 26 M.\\
Thu Matthew & 26 & 3 & 23 & 14 & 4 & 18 &  & Sun John & 26 & 6 & 20 & 14 & 7 & 15\\
Fri Mark & 7 & 7 & 15 & 3 & 1 & 10 &  & Mon Matthew & 7 & 3 & 12 & 3 & 4 & 7\\
Sat Luke & 18 & 6 & 28 & 22 & 7 & 23 &  & Tue Mark & 18 & 2 & 28 [2] & 22 & 7 [3] & 27\\
\bottomrule}{In the margin beside the year 309 (the 5th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins. In the margin beside the year 337 (the 14th row on the right) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 343 to 380}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{8.83mm}>{\raggedleft\arraybackslash}p{8.73mm}>{\raggedleft\arraybackslash}p{7.11mm}>{\raggedleft\arraybackslash}p{8.56mm}>{\raggedleft\arraybackslash}p{6.89mm}>{\raggedleft\arraybackslash}p{9.60mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.30mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.98mm}>{\raggedleft\arraybackslash}p{8.83mm}>{\raggedleft\arraybackslash}p{8.73mm}>{\raggedleft\arraybackslash}p{7.11mm}>{\raggedleft\arraybackslash}p{8.56mm}>{\raggedleft\arraybackslash}p{6.89mm}>{\raggedleft\arraybackslash}p{9.60mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Wed Luke & none & 5 & 17 & 10 & 6 & 12 &  & Sat Mark & none & 4 [1] & 21 & 10 & 2 & 16\\
Fri John & 11 & 3 & 8 & 29 & 4 & 3 &  & Sun Luke & 11 & 5 & 6 & 29 & 6 & 1\\
Sat Matthew & 22 & 2 & 28 & 18 & 3 & 23 &  & Tue John & 22 & 5 & 25 & 18 & 6 & 20\\
Sun Mark & 3 & 6 & 13 & 7 & 7 & 8 &  & Wed Matthew & 3 & 2 & 17 & 7 & 3 & 12\\
Mon Luke & 14 & 3 & 5 & 26 & 4 & 30 M. &  & Thu Mark & 14 & 6 & 2 & 26 & 7 & 27\\
Wed John & 25 & 3 & 24 & 15 & 4 & 19 &  & Fri Luke & 25 & 5 & 22 & 15 & 6 & 17\\
Thu Matthew & 6 & 7 & 16 & 4 & 1 & 11 &  & Sun John & 6 & 3 & 13 & 4 & 4 & 8\\
Fri Mark & 17 & 6 & 29 & 23 & 7 & 24 &  & Mon Matthew & 17 & 2 & 3 & 23 & 3 & 28\\
Sat Luke & 28 & 3 & 21 & 12 & 4 & 16 &  & Tue Mark & 28 & 6 & 18 & 12 & 7 & 13\\
Mon John & 9 & 1 & 12 & 1 & 2 & 7 &  & Wed Luke & 9 & 3 & 10 & 1 & 4 & 5\\
Tue Matthew & 20 & 7 & 2 & 20 & 1 & 27 &  & Fri John & 20 & 3 & 29 & 20 & 4 & 24\\
Wed Mark & 1 & 4 & 17 & 9 & 5 & 12 &  & Sat Matthew & 1 & 7 & 21 & 9 & 1 & 16\\
Thu Luke & 12 & 1 & 9 & 28 & 2 & 4 &  & Sun Mark & 12 & 4 & 6 & 28 & 5 & 1\\
Sat John & 23 & 1 & 28 & 17 & 2 & 23 &  & Mon Luke & 23 & 3 & 26 & 17 & 4 & 21\\
Sun Matthew & 4 & 5 & 13 & 6 & 6 & 8 &  & Wed John & 4 & 1 & 17 & 6 & 2 & 12\\
Mon Mark & 15 & 2 & 5 & 25 & 3 & 30 M. &  & Thu Matthew & 15 & 5 & 2 & 25 & 6 & 27 M.\\
Tue Luke & 26 & 7 [1] & 25 & 14 & 2 & 20 &  & Fri Mark & 26 & 4 & 22 & 14 & 5 & 17\\
Thu John & 7 & 6 & 9 & 3 & 7 & 4 &  & Sat Luke & 7 & 1 & 14 & 3 & 2 & 9\\
Fri Matthew & 18 & 5 & 29 & 22 & 6 & 24 &  & Mon John & 18 & 1 & 3 & 22 & 2 & 28\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 381 to 418}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{7.92mm}>{\raggedleft\arraybackslash}p{5.98mm}>{\raggedleft\arraybackslash}p{6.20mm}>{\raggedleft\arraybackslash}p{11.03mm}>{\raggedleft\arraybackslash}p{7.82mm}>{\raggedleft\arraybackslash}p{8.67mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.39mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.07mm}>{\raggedleft\arraybackslash}p{7.92mm}>{\raggedleft\arraybackslash}p{5.98mm}>{\raggedleft\arraybackslash}p{10.56mm}>{\raggedleft\arraybackslash}p{11.03mm}>{\raggedleft\arraybackslash}p{5.98mm}>{\raggedleft\arraybackslash}p{12.16mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Tue Matthew & none & 4 & 18 & 10 & 5 & 13 &  & Fri John & none & 7 & 22 & 10 & 1 & 17\\
Wed Mark & 11 & 1 & 10 & 19 [29] & 2 & 5 &  & Sat Matthew & 11 & 4 & 7 & 29 M. & 5 & 2\\
Thu Luke & 22 & 7 & 30 & 18 & 1 & 25 &  & Sun Mark & 22 & 3 & 27 & 18 & 4 & 22\\
Sat John & 3 & 5 & 14 & 7 & 6 & 9 &  & Mon Luke & 3 & 7 & 19 & 7 & 1 & 14\\
Sun Matthew & 14 & 2 & 6 & 26 & 3 & 1 &  & Wed John & 14 & 5 & 3 & 26 M. & 6 & 28 M.\\
Mon Mark & 25 & 1 & 26 & 15 & 2 & 21 &  & Thu Matthew & 25 & 4 & 23 & 15 & 5 & 18\\
Tue Luke & 6 & 5 & 11 & 4 & 6 & 6 &  & Fri Mark & 6 & 1 & 15 & 4 & 2 & 10\\
Thu John & 17 & 5 & 30 & 23 & 6 & 25 &  & Sat Luke & 17 & 7 & 5 latest & 23 & 1 & 30 latest\\
Fri Matthew & 28 & 2 & 22 & 12 & 3 & 17 &  & Mon John & 28 & 5 & 19 & 12 & 6 & 14\\
Sat Mark & 9 & 6 & 7 & 1 & 7 & 2 &  & Tue Matthew & 9 & 2 & 11 & 1 & 3 & 6\\
Sun Luke & 20 & 5 & 27 & 20 & 6 & 22 &  & Wed Mark & 20 & 1 & 1 & 20 & 2 & 26\\
Tue John & 1 & 3 & 18 & 9 & 4 & 13 &  & Thu Luke & 1 & 5 & 16 & 9 & 6 & 11\\
Wed Matthew & 12 & 7 & 10 & 28 M. & 1 & 5 &  & Sat John & 12 & 3 & 7 & 28 & 4 & 2\\
Thu Mark & 23 & 6 & 23 & 17 & 7 & 18 &  & Sun Matthew & 23 & 2 & 27 & 17 & 3 & 22\\
Fri Luke & 4 & 3 & 15 & 6 & 4 & 10 &  & Mon Mark & 4 & 6 & 12 & 6 & 7 & 7\\
Sun John & 15 & 1 & 6 & 25 M. & 1 [2] & 1 &  & Tue Luke & 15 & 3 & 4 & 25 & 4 & 29 M.\\
Mon Matthew & 26 & 7 & 26 & 14 & 1 & 21 &  & Thu John & 26 & 3 & 23 & 14 & 4 & 18\\
Tue Mark & 7 & 4 & 11 & 3 & 5 & 6 &  & Fri Matthew & 7 & 7 & 15 & 3 & 1 & 10\\
Wed Luke & 18 & 3 & 1 & 22 & 4 & 26 &  & Sat Mark & 18 & 6 & 28 & 27 [22] & 7 & 23\\
\bottomrule}{In the margin beside the year 393 (the 13th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 419 to 456}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{7.87mm}>{\raggedleft\arraybackslash}p{7.77mm}>{\raggedleft\arraybackslash}p{10.97mm}>{\raggedleft\arraybackslash}p{7.59mm}>{\raggedleft\arraybackslash}p{5.92mm}>{\raggedleft\arraybackslash}p{10.97mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.01mm}>{\raggedleft\arraybackslash}p{7.87mm}>{\raggedleft\arraybackslash}p{5.92mm}>{\raggedleft\arraybackslash}p{10.97mm}>{\raggedleft\arraybackslash}p{8.64mm}>{\raggedleft\arraybackslash}p{5.92mm}>{\raggedleft\arraybackslash}p{10.97mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Sun Luke & none & 3 [2] & 20 & 10 & 3 & 15 &  & Wed Mark & none & 5 & 17 & 10 & 6 & 12\\
Tue John & 11 & 7 & 11 & 29 & 1 & 6 &  & Thu Luke & 11 & 2 & 9 & 29 & 3 & 4\\
Wed Matthew & 22 & 6 & 24 & 18 & 7 & 19 &  & Sat John & 22 & 2 & 29 [28] & 18 & 3 & 23\\
Thu Mark & 3 & 3 & 16 & 7 & 4 & 11 &  & Sun Matthew & 3 & 6 & 13 & 7 & 7 & 8\\
Fri Luke & 14 & 7 & 8 & 26 & 1 & 3 &  & Mon Mark & 14 & 3 & 5 & 26 & 4 & 30 M.\\
Sun John & 25 & 7 & 27 & 15 & 1 & 22 &  & Tue Luke & 25 & 2 & 25 & 15 & 3 & 20\\
Mon Matthew & 6 & 4 & 12 & 4 & 5 & 7 &  & Thu John & 6 & 7 & 16 & 4 & 1 & 11\\
Tue Mark & 17 & 3 & 2 & 23 & 4 & 27 &  & Fri Matthew & 17 & 6 & 24 [29] & 23 & 7 & 24\\
Wed Luke & 28 & 7 & 24 & 12 & 1 & 19 &  & Sat Mark & 28 & 3 & 21 & 12 & 4 & 16\\
Fri John & 9 & 5 & 8 & 1 & 6 & 3 &  & Sun Luke & 9 & 7 & 13 & 1 & 1 & 8\\
Sat Matthew & 20 & 4 & 28 & 20 & 5 & 23 &  & Tue John & 20 & 7 & 2 & 20 & 1 & 27\\
Sun Mark & 1 & 1 & 20 & 9 & 2 & 18 [15] &  & Wed Matthew & 1 & 4 & 17 & 9 & 5 & 12\\
Mon Luke & 12 & 5 & 5 & 28 & 6 & 30 M. &  & Thu Mark & 12 & 1 & 9 & 28 M. & 2 & 4\\
Wed John & 23 & 5 & 21 [24] & 17 & 6 & 19 &  & Fri Luke & 23 & 7 & 29 & 17 & 1 & 24\\
Thu Matthew & 4 & 2 & 16 & 6 & 3 & 11 &  & Sun John & 4 & 5 & 13 & 6 & 6 & 8\\
Fri Mark & 15 & 6 & 1 & 25 & 7 & 26 &  & Mon Matthew & 15 & 2 & 5 & 25 & 3 & 30 M.\\
Sat Luke & 26 & 5 & 21 & 14 & 6 & 16 &  & Tue Mark & 26 & 1 & 25 & 14 & 2 & 21 [20]\\
Mon John & 7 & 3 & 12 & 3 & 4 & 7 &  & Wed Luke & 7 & 5 & 10 & 3 & 6 & 5\\
Tue Matthew & 18 & 2 & 2 & 22 & 3 & 27 &  & Fri John & 18 & 5 & 29 & 22 & 6 & 24\\
\bottomrule}{In the margin beside the year 449 (the 12th row on the right) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\hss \TabPiece{165.10mm}{The great cycle: years 457 to 494}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.73mm}>{\raggedleft\arraybackslash}p{8.84mm}>{\raggedleft\arraybackslash}p{7.23mm}>{\raggedleft\arraybackslash}p{10.44mm}>{\raggedleft\arraybackslash}p{10.44mm}>{\raggedleft\arraybackslash}p{7.23mm}>{\raggedleft\arraybackslash}p{14.54mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{18.47mm}>{\raggedleft\arraybackslash}p{8.84mm}>{\raggedleft\arraybackslash}p{5.39mm}>{\raggedleft\arraybackslash}p{5.61mm}>{\raggedleft\arraybackslash}p{10.44mm}>{\raggedleft\arraybackslash}p{7.23mm}>{\raggedleft\arraybackslash}p{8.08mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Sat Matthew & none & 1 & 21 & 10 & 2 & 16 &  & Tue John & none & 4 & 18 & 10 & 5 & 13\\
Sun Mark & 11 & 5 & 6 & 29 & 6 & 1 &  & Wed Matthew & 11 & 1 & 10 & 29 & 2 & 5\\
Mon Luke & 22 & 4 & 26 & 18 & 5 & 21 &  & Thu Mark & 22 & 7 & 30 & 18 & 1 & 25\\
Wed John & 3 & 2 & 17 & 7 & 3 & 12 &  & Fri Luke & 3 & 4 & 15 & 7 & 5 & 10\\
Thu Matthew & 14 & 6 & 2 & 26 & 7 & 18 M. [27] &  & Sun John & 14 & 2 & 6 & 20 [26] & 3 & 1\\
Fri Mark & 25 & 5 & 22 & 18 [15] & 6 & 17 &  & Mon Matthew & 25 & 1 & 26 & 15 & 2 & 21\\
Sat Luke & 6 & 2 & 19 [14] & 4 & 3 & 9 &  & Tue Mark & 6 & 5 & 11 & 4 & 6 & 6\\
Mon John & 17 & 2 & 3 & 23 & 3 & 28 &  & Wed Luke & 17 & 4 & 1 & 23 & 5 & 26\\
Tue Matthew & 28 & 6 & 18 & 22 [12] & 7 & 13 &  & Fri John & 28 & 2 & 22 & 12 & 3 & 17\\
Wed Mark & 9 & 3 & 10 & 1 & 4 & 5 &  & Sat Matthew & 9 & 6 & 7 & 1 & 7 & 2\\
Thu Luke & 20 & 2 & 30 & 20 & 3 & 25 &  & Sun Mark & 20 & 5 & 27 & 20 & 6 & 22\\
Sat John & 1 & 7 & 21 & 9 & 1 & 16 &  & Mon Luke & 1 & 2 & 19 & 9 & 3 & 14\\
Sun Matthew & 12 & 4 & 6 & 28 & 5 & 1 &  & Wed John & 12 & 7 & 10 & 28 & 1 & 5\\
Mon Mark & 23 & 3 & 26 & 17 & 1 [4] & 21 &  & Thu Matthew & 23 & 6 & 23 & 17 & 7 & 18\\
Tue Luke & 4 & 7 & 18 & 9 [6] & 4 [1] & 13 &  & Fri Mark & 4 & 3 & 15 & 6 & 4 & 10\\
Thu John & 5 [15] & 2 [5] & 2 & 25 & 6 & 17 M. [27] &  & Sat Luke & 5 [15] & 7 & 7 & 6 [25] & 4 [1] & 2\\
Fri Matthew & 26 & 4 & 22 & 14 & 5 & 17 &  & Mon John & 26 & 7 & 26 & 14 & 1 & 21\\
Sat Mark & 7 & 1 & 14 & 3 & 2 & 9 &  & Tue Matthew & 7 & 4 & 11 & 3 & 5 & 6\\
Sun Luke & 18 & 7 & 4 & 22 & 1 & 29 &  & Wed Mark & 18 & 3 & 1 & 22 & 4 & 26\\
\bottomrule}{In the margin beside the year 477 (the 2nd row on the right) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\TabPiece{164.00mm}{The great cycle: years 495 to 532}{\TabType{\ENset}{8.2}{13.4}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.48mm}>{\raggedleft\arraybackslash}p{7.65mm}>{\raggedleft\arraybackslash}p{5.71mm}>{\raggedleft\arraybackslash}p{10.76mm}>{\raggedleft\arraybackslash}p{7.38mm}>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{11.89mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.12mm}>{\raggedright\arraybackslash\hangindent=2mm}p{18.80mm}>{\raggedleft\arraybackslash}p{7.65mm}>{\raggedleft\arraybackslash}p{5.71mm}>{\raggedleft\arraybackslash}p{10.76mm}>{\raggedleft\arraybackslash}p{10.76mm}>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{8.42mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter} &  & \TabHead{Cycle of qamar} & \TabHead{Epact} & \TabHead{Day} & \TabHead{Fast} & \TabHead{Term} & \TabHead{Day} & \TabHead{Easter}\\[2pt]\midrule
Thu Luke & none & 6 & 16 & 10 & 7 & 11 &  & Sun Mark & none & 2 & 24 [20] & 13 [10] & 7 [3] & 15\\
Sat John & 11 & 4 & 7 & 29 & 5 & 2 &  & Mon Luke & 11 & 6 & 5 & 29 M. & 7 & 30 M.\\
Sun Matthew & 22 & 3 & 27 & 18 & 4 & 22 &  & Wed John & 22 & 6 & 24 & 18 & 7 & 19\\
Mon Mark & 3 & 7 & 19 & 7 & 1 & 14 &  & Thu Matthew & 3 & 3 & 18 [16] & 7 & 4 & 11\\
Tue Luke & 14 & 4 & 4 & 26 & 5 & 29 M. &  & Fri Mark & 14 & 7 & 8 & 26 & 1 & 3\\
Thu John & 25 & 4 & 23 & 15 & 5 & 18 &  & Sat Luke & 25 & 6 & 21 & 15 & 7 & 16\\
Fri Matthew & 6 & 1 & 15 & 4 & 7 [2] & 10 &  & Mon John & 6 & 4 & 12 & 4 & 5 & 7\\
Sat Mark & 17 & 7 & 5 & 23 & 1 & 30 latest &  & Tue Matthew & 17 & 3 & 2 & 23 & 4 & 27\\
Sun Luke & 28 & 4 & 20 & 12 & 5 & 15 &  & Wed Mark & 28 & 7 & 24 & 12 & 1 & 19\\
Tue John & 9 & 2 & 21 [11] & 1 & 3 & 6 &  & Thu Luke & 9 & 4 & 9 & 1 & 5 & 4\\
Wed Matthew & 20 & 1 & 1 & 20 & 2 & 26 &  & Sat John & 20 & 4 & 28 & 20 & 5 & 23\\
Thu Mark & 1 & 5 & 16 & 9 & 6 & 11 &  & Sun Matthew & 1 & 1 & 20 & 9 & 2 & 15\\
Fri Luke & 12 & 2 & 8 & 28 & 3 & 3 &  & Mon Mark & 12 & 5 & 5 & 28 & 6 & 30 M.\\
Sun John & 23 & 2 & 27 & 17 & 3 & 22 &  & Tue Luke & 23 & 4 & 25 & 17 & 5 & 20\\
Mon Matthew & 4 & 6 & 12 & 6 & 7 & 7 &  & Thu John & 4 & 2 & 16 & 6 & 3 & 11\\
Tue Mark & 15 & 3 & 4 & 25 & 4 & 29 M. &  & Fri Matthew & 15 & 6 & 1 & 25 & 7 & 26 M.\\
Wed Luke & 26 & 2 & 24 & 14 & 3 & 19 &  & Sat Mark & 26 & 5 & 21 & 14 & 6 & 16\\
Fri John & 7 & 7 & 15 & 3 & 1 & 10 &  & Sun Luke & 7 & 2 & 13 & 3 & 3 & 8\\
Sat Matthew & 18 & 6 & 28 & 22 & 7 & 23 &  & Tue John & 18 & 2 & 2 & 22 & 3 & 27\\
\bottomrule}{In the margin beside the year 505 (the 11th row on the left) stands the mark of the cycle of the sun: a new span of 28 years begins.}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The nineteen years when the year begins on a Friday}{\TabType{\ENset}{9.8}{13.4}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{13.79mm}>{\raggedleft\arraybackslash}p{13.19mm}>{\raggedleft\arraybackslash}p{15.18mm}>{\raggedleft\arraybackslash}p{8.26mm}>{\raggedleft\arraybackslash}p{11.69mm}>{\raggedleft\arraybackslash}p{18.47mm}>{\raggedleft\arraybackslash}p{16.83mm}>{\raggedleft\arraybackslash}p{18.35mm}>{\raggedleft\arraybackslash}p{25.85mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Tentayon} & \TabHead{First Day of Thoth} & \TabHead{Epact} & \TabHead{Nineveh} & \TabHead{Entrance of the Fast} & \TabHead{Paschal terminus} & \TabHead{Day of the terminus} & \TabHead{Easter}\\[2pt]\midrule
1 & 3 & 6 & none & 8 & 22 & 10 & 1 & 17\\
2 & 3 & 6 & 11 & 24 & 8 & 29 & 4 & 3\\
3 & 3 & 6 & 22 & 15 & 29 & 18 & 2 & 24\\
4 & 3 & 6 & 3 & 1 & 15 & 7 & 5 & 10\\
5 & 3 & 6 & 14 & 24 & 8 & 26 & 1 & 3\\
6 & 3 & 6 & 25 & 8 & 22 & 15 & 6 & 17\\
7 & 3 & 6 & 6 & 1 & 15 & 4 & 2 & 10\\
8 & 3 & 6 & 17 & 15 & 29 & 23 & 7 & 24 M. [Miyāzyā]\\
9 & 3 & 6 & 28 & 8 & 22 & 12 & 3 & 17\\
10 & 3 & 6 & 9 & 24 & 8 & 1 & 6 & 3\\
11 & 3 & 6 & 20 & 15 & 29 & 20 & 4 & 24\\
12 & 3 & 6 & 1 & 1 & 15 & 9 & 7 & 10\\
13 & 3 & 6 & 12 & 24 & 8 & 28 & 3 & 3\\
14 & 3 & 6 & 23 & 15 & 29 & 17 & 1 & 14 [24]\\
15 & 3 & 6 & 4 & 1 & 15 & 6 & 4 & 10\\
16 & 3 & 6 & 15 & 17 & 1 & 25 & 7 & 26\\
17 & 3 & 6 & 26 & 8 & 22 & 14 & 5 & 17\\
18 & 3 & 6 & 7 & 1 & 10 [15] & 3 & 1 & 10\\
19 & 3 & 6 & 18 & 15 & 29 & 22 & 6 & 14 [24]\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The nineteen years when the year begins on a Saturday}{\TabType{\ENset}{9.8}{13.4}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{16.65mm}>{\raggedleft\arraybackslash}p{13.19mm}>{\raggedleft\arraybackslash}p{19.22mm}>{\raggedleft\arraybackslash}p{8.26mm}>{\raggedleft\arraybackslash}p{11.69mm}>{\raggedleft\arraybackslash}p{22.16mm}>{\raggedleft\arraybackslash}p{19.52mm}>{\raggedleft\arraybackslash}p{21.98mm}>{\raggedleft\arraybackslash}p{8.93mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Tentayon} & \TabHead{First Day of Thoth} & \TabHead{Epact} & \TabHead{Nineveh} & \TabHead{Entrance of the Fast} & \TabHead{Paschal terminus} & \TabHead{Day of the terminus} & \TabHead{Easter}\\[2pt]\midrule
1 & 4 & 7 & none & 7 & 21 & 10 & 2 & 16\\
2 & 4 & 7 & 11 & 23 Ṭ. & 7 & 29 & 5 & 2\\
3 & 4 & 7 & 22 & 14 & 28 & 18 & 3 & 23\\
4 & 4 & 7 & 3 & 30 Ṭ. & 14 & 7 & 6 & 9\\
5 & 4 & 7 & 14 & 23 & 7 & 26 & 2 & 2\\
6 & 4 & 7 & 25 & 8 [7] & 22 [21] & 15 & 7 & 16\\
7 & 4 & 7 & 6 & 30 Ṭ. & 14 & 4 & 3 & 9\\
8 & 4 & 7 & 17 & 21 & 5 & 23 & 1 & 30\\
9 & 4 & 7 & 28 & 8 [7] & 21 & 12 & 4 & 16\\
10 & 4 & 7 & 9 & 23 & 7 & 1 & 7 & 2\\
11 & 4 & 7 & 20 & 14 & 28 & 20 & 5 & 23\\
12 & 4 & 7 & 1 & 7 & 21 & 9 & 1 & 16\\
13 & 4 & 7 & 12 & 23 Ṭ. & 7 & 20 [28] & 4 & 2\\
14 & 4 & 7 & 23 & 14 & 28 & 17 & 2 & 23\\
15 & 4 & 7 & 4 & 30 Ṭ. & 14 & 6 & 5 & 9\\
16 & 4 & 7 & 15 & 23 Ṭ. & 7 & 25 & 1 & 2\\
17 & 4 & 7 & 26 & 7 & 21 & 11 [14] & 6 & 16\\
18 & 4 & 7 & 7 & 30 Ṭ. & 14 & 3 & 2 & 9\\
19 & 4 & 7 & 18 & 14 & 28 & 22 & 7 & 23\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The nineteen years when the year begins on a Sunday}{\TabType{\ENset}{9.8}{13.4}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{16.54mm}>{\raggedleft\arraybackslash}p{13.19mm}>{\raggedleft\arraybackslash}p{19.07mm}>{\raggedleft\arraybackslash}p{8.26mm}>{\raggedleft\arraybackslash}p{12.32mm}>{\raggedleft\arraybackslash}p{22.02mm}>{\raggedleft\arraybackslash}p{19.42mm}>{\raggedleft\arraybackslash}p{21.84mm}>{\raggedleft\arraybackslash}p{8.93mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Tentayon} & \TabHead{First Day of Thoth} & \TabHead{Epact} & \TabHead{Nineveh} & \TabHead{Entrance of the Fast} & \TabHead{Paschal terminus} & \TabHead{Day of the terminus} & \TabHead{Easter}\\[2pt]\midrule
1 & 5 & 1 & none & 6 & 20 & 10 & 3 & 15\\
2 & 5 & 1 & 11 & 22 & 6 & 29 & 6 & 1\\
3 & 5 & 1 & 22 & 13 & 27 & 18 & 4 & 22\\
4 & 5 & 1 & 3 & 29 & 13 & 7 & 7 & 8\\
5 & 5 & 1 & 14 & 2 [22] & 16 [6] & 26 & 3 & 1\\
6 & 5 & 1 & 25 & 13 & 27 & 15 & 1 & 22\\
7 & 5 & 1 & 6 & 29 & 13 & 4 & 4 & 8\\
8 & 5 & 1 & 17 & 20 & 4 & 23 & 2 & 29\\
9 & 5 & 1 & 28 & 6 & 20 & 12 & 5 & 15\\
10 & 5 & 1 & 9 & 9 [29] & 13 & 1 & 1 & 8\\
11 & 5 & 1 & 20 & 13 & 27 & 20 & 6 & 22\\
12 & 5 & 1 & 1 & 6 & 20 & 9 & 2 & 15\\
13 & 5 & 1 & 12 & 22 & 6 & 28 & 5 & 1\\
14 & 5 & 1 & 23 & 13 & 27 & 17 & 3 & 22\\
15 & 5 & 1 & 4 & 29 & 13 & 6 & 6 & 8\\
16 & 5 & 1 & 15 & 12 [22] & 26 [6] & 25 & 2 & 1\\
17 & 5 & 1 & 26 & 6 & 20 & 14 & 7 & 15\\
18 & 5 & 1 & 7 & 29 & 13 & 3 & 3 & 8\\
19 & 5 & 1 & 18 & 20 & 4 & 22 & 4 [1] & 29\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The nineteen years when the year begins on a Monday}{\TabType{\ENset}{9.8}{13.4}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{16.07mm}>{\raggedleft\arraybackslash}p{13.19mm}>{\raggedleft\arraybackslash}p{18.41mm}>{\raggedleft\arraybackslash}p{8.26mm}>{\raggedleft\arraybackslash}p{11.69mm}>{\raggedleft\arraybackslash}p{21.42mm}>{\raggedleft\arraybackslash}p{18.99mm}>{\raggedleft\arraybackslash}p{21.25mm}>{\raggedleft\arraybackslash}p{12.32mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Tentayon} & \TabHead{First Day of Thoth} & \TabHead{Epact} & \TabHead{Nineveh} & \TabHead{Entrance of the Fast} & \TabHead{Paschal terminus} & \TabHead{Day of the terminus} & \TabHead{Easter}\\[2pt]\midrule
1 & 6 & 2 & none & 5 & 19 & 10 & 4 & 14\\
2 & 6 & 2 & 11 & 21 & 5 & 29 & 7 & 30\\
3 & 6 & 2 & 22 & 12 & 23 [26] & 18 & 5 & 21\\
4 & 6 & 2 & 3 & 5 & 19 & 7 & 1 & 14\\
5 & 6 & 2 & 14 & 21 & 5 & 26 & 4 & 30 M.\\
6 & 6 & 2 & 25 & 12 & 26 & 15 & 2 & 21\\
7 & 6 & 2 & 6 & 28 & 12 & 4 & 5 & 7\\
8 & 6 & 2 & 17 & 19 & 3 & 23 & 3 & 28\\
9 & 6 & 2 & 28 & 5 & 19 & 12 & 6 & 14\\
10 & 6 & 2 & 9 & 28 & 12 & 1 & 2 & 7\\
11 & 6 & 2 & 20 & 12 & 26 & 20 & 7 & 21\\
12 & 6 & 2 & 1 & 5 & 19 & 9 & 3 & 14\\
13 & 6 & 2 & 12 & 21 & 5 & 28 & 6 & 30 M.\\
14 & 6 & 2 & 23 & 12 & 26 & 17 & 4 & 20 [21]\\
15 & 6 & 2 & 4 & 28 & 12 & 6 & 7 & 7\\
16 & 6 & 2 & 15 & 21 & 5 & 25 & 3 & 30\\
17 & 6 & 2 & 26 & 12 & 26 & 14 & 1 & 21\\
18 & 6 & 2 & 7 & 28 & 12 & 3 & 4 & 7\\
19 & 6 & 2 & 18 & 19 & 3 & 22 & 2 & 28\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The nineteen years when the year begins on a Wednesday}{\TabType{\ENset}{9.8}{13.4}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{16.07mm}>{\raggedleft\arraybackslash}p{13.19mm}>{\raggedleft\arraybackslash}p{18.41mm}>{\raggedleft\arraybackslash}p{8.26mm}>{\raggedleft\arraybackslash}p{11.69mm}>{\raggedleft\arraybackslash}p{21.42mm}>{\raggedleft\arraybackslash}p{18.99mm}>{\raggedleft\arraybackslash}p{21.25mm}>{\raggedleft\arraybackslash}p{12.32mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Tentayon} & \TabHead{First Day of Thoth} & \TabHead{Epact} & \TabHead{Nineveh} & \TabHead{Entrance of the Fast} & \TabHead{Paschal terminus} & \TabHead{Day of the terminus} & \TabHead{Easter}\\[2pt]\midrule
1 & 1 & 4 & none & 3 & 17 & 10 & 6 & 12\\
2 & 1 & 4 & 11 & 26 & 10 & 29 & 2 & 5\\
3 & 1 & 4 & 22 & 10 & 24 & 18 & 7 & 19\\
4 & 1 & 4 & 3 & 3 & 17 & 7 & 3 & 12\\
5 & 1 & 4 & 14 & 19 & 3 & 26 & 6 & 28 M.\\
6 & 1 & 4 & 25 & 10 & 24 & 15 & 4 & 19\\
7 & 1 & 4 & 6 & 26 & 10 & 4 & 7 & 5\\
8 & 1 & 4 & 17 & 17 & 1 & 23 & 5 & 26\\
9 & 1 & 4 & 28 & 10 & 24 & 12 & 1 & 19\\
10 & 1 & 4 & 9 & 26 & 10 & 1 & 4 & 5\\
11 & 1 & 4 & 20 & 17 & 1 & 20 & 2 & 26\\
12 & 1 & 4 & 1 & 3 & 17 & 9 & 5 & 12\\
13 & 1 & 4 & 12 & 26 & 10 & 28 & 1 & 5\\
14 & 1 & 4 & 23 & 10 & 24 & 17 & 6 & 19\\
15 & 1 & 4 & 4 & 3 & 17 & 6 & 2 & 16 [12]\\
16 & 1 & 4 & 15 & 19 & 13 [3] & 25 & 5 & 28 M.\\
17 & 1 & 4 & 26 & 10 & 24 & 14 & 3 & 19\\
18 & 1 & 4 & 7 & 26 & 10 & 3 & 6 & 5\\
19 & 1 & 4 & 18 & 17 & 1 & 22 & 4 & 26\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The nineteen years when the year begins on a Thursday}{\TabType{\ENset}{9.8}{13.4}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{15.97mm}>{\raggedleft\arraybackslash}p{13.19mm}>{\raggedleft\arraybackslash}p{18.26mm}>{\raggedleft\arraybackslash}p{8.26mm}>{\raggedleft\arraybackslash}p{12.32mm}>{\raggedleft\arraybackslash}p{21.28mm}>{\raggedleft\arraybackslash}p{18.88mm}>{\raggedleft\arraybackslash}p{21.12mm}>{\raggedleft\arraybackslash}p{12.32mm}}{\toprule \TabHead{Cycle of qamar} & \TabHead{Tentayon} & \TabHead{First Day of Thoth} & \TabHead{Epact} & \TabHead{Nineveh} & \TabHead{Entrance of the Fast} & \TabHead{Paschal terminus} & \TabHead{Day of the terminus} & \TabHead{Easter}\\[2pt]\midrule
1 & 2 & 5 & none & 2 & 16 & 10 & 7 & 11\\
2 & 2 & 5 & 11 & 25 & 9 & 24 [29] & 3 & 4\\
3 & 2 & 5 & 22 & 16 & 30 & 18 & 1 & 25\\
4 & 2 & 5 & 3 & 2 & 16 & 7 & 4 & 26 [11]\\
5 & 2 & 5 & 14 & 18 & 2 & 26 & 7 & 27 M.\\
6 & 2 & 5 & 25 & 9 & 23 & 15 & 5 & 18\\
7 & 2 & 5 & 6 & 2 & 16 & 4 & 1 & 11\\
8 & 2 & 5 & 17 & 16 & 30 & 23 & 6 & 25\\
9 & 2 & 5 & 28 & 2 [9] & 23 & 12 & 2 & 18\\
10 & 2 & 5 & 9 & 25 & 9 & 1 & 5 & 4\\
11 & 2 & 5 & 20 & 16 & 30 & 20 & 3 & 25\\
12 & 2 & 5 & 1 & 2 & 16 & 9 & 6 & 11\\
13 & 2 & 5 & 12 & 15 [25] & 29 [9] & 28 & 2 & 4\\
14 & 2 & 5 & 23 & 9 & 23 & 17 & 7 & 18\\
15 & 2 & 5 & 4 & 2 & 16 & 6 & 3 & 11\\
16 & 2 & 5 & 15 & 18 & 2 & 25 & 6 & 27 M.\\
17 & 2 & 5 & 26 & 9 & 23 & 14 & 1 [4] & 18\\
18 & 2 & 5 & 7 & 25 & 9 & 3 & 7 & 4\\
19 & 2 & 5 & 18 & 16 & 30 & 22 & 5 & 25\\
\bottomrule}{}\hss}
\HeadC{s5}{From the matqe to the feasts, and from one feast to the next}{Passages 21–28}{From the matqe to the feasts, and from one feast to the next}{}{በሆሣዕና፡ለእመ፡ኮነ፡ፍሥሕ፡}
\OrigHead{\SA{በሆሣዕና፡ለእመ፡ኮነ፡ፍሥሕ፡}}
\Guide{Short rules for daily use. Knowing one date, one adds a small number, casts out thirty, and has the next.}
\Pr{\AtKey{eC21}\Mk{mC21}{68}{68}{0}{0}}{\hyperlink{oC21}{\color{Ochre}21}}{\Leaf{17r}If the Paschal full-moon terminus falls on Hosanna, add 7, and you find Easter; on Monday, add 6; on Tuesday, add 5; on Wednesday, add 4; on Thursday, 3; on Friday, 2; on Saturday, add 1.}
\Pr{\AtKey{eC22}\Mk{mC22}{69}{69}{0}{0}}{\hyperlink{oC22}{\color{Ochre}22}}{So that you may know the age of the moon: onto the halves, the epact, and the day of the month, add the 2 days of the sages, and cast out 30; and what remains to you is the age of the moon.}
\Pr{\AtKey{eC23}\Mk{mC23}{70}{74}{0}{0}}{\hyperlink{oC23}{\color{Ochre}23}}{If the matqe falls on Saturday, add 22 and you find the entrance of the Fast; on Sunday, 21; on Monday, 20; on Tuesday, 19; on Wednesday, 18; on Thursday, 17; on Friday, 16. If the matqe falls on Saturday, add 19 and you find Mount of Olives; on Sunday, 18; on Monday, 17; on Tuesday, 16; on Wednesday, 15; on Thursday, 14; on Friday, 13. If the matqe falls on Saturday, add 17 and you find Easter; and likewise remove 1 down to Friday. If the matqe falls on Saturday, add 11 and you find Assembly of the Priests; and do likewise down to Friday. If the matqe falls on Saturday, add 26 and you find Feast of the Forty Days; and likewise remove down to Friday. If the matqe falls on Saturday, add 6 and you find Feast of the Fifty Days; and likewise remove down to Friday. If the matqe falls on Saturday, add 8 and you find Nineveh; and likewise remove 1 each down to Friday.}
\Pr{\AtKey{eC24}\Mk{mC24}{75}{80}{0}{0}}{\hyperlink{oC24}{\color{Ochre}24}}{If you have found the matqe, add 19 and you find the matqe to come; add 8 and you find that of its [second] year; add 10 and you find the Paschal full-moon terminus; add 11 and you find the matqe that has passed. If you have found the entrance of the Fast, add 27 and you find Mount of Olives. If you have found Mount of Olives, add 28 and you find Easter. If you have found Easter, add 24 and you find Assembly of the Priests. If you have found Assembly of the Priests, add 15 and you find Ascension. Ascension, \Leaf{17v}if you have found it, add 10 and you find Feast of the Fifty Days. If you have found Feast of the Fifty Days, add 3 and you find Rogation. If you have found the entrance of the Fast, add 25 and you find Easter. If you have found Easter, add 5 and you find the entrance of the Fast. If you have found the matqe, add 9 and you find the Fast of the Jews. If you have found the Fast of the Jews, add 5 and you find Tabernacles. If you have found the entrance of the Fast, add 4 and you find Ascension. If you have found the Paschal full-moon terminus, add 19 and you find the Paschal full-moon terminus to come. From the matqe to the Paschal full-moon terminus is 190 days.}
\Pr{\AtKey{eC25}\Mk{mC25}{81}{81}{0}{0}}{\hyperlink{oC25}{\color{Ochre}25}}{As for the entrance of the Fast, if it falls on Saturday, from the matqe to the entrance of the Fast is 142 days; if on Sunday, 141; and thus remove 1 by 1 down to Friday.}
\Pr{\AtKey{eC26}\Mk{mC26}{82}{82}{0}{0}}{\hyperlink{oC26}{\color{Ochre}26}}{The Preaching of the Nativity: if Elias falls on Tuesday, keep it on the 13th; if on Wednesday, on the 12th; on Thursday, the 11th; on Friday, the 10th; on Saturday, the 9th; on Sunday, the 8th; on Monday, the 7th.}
\Pr{\AtKey{eC27}\Mk{mC27}{83}{85}{0}{0}}{\hyperlink{oC27}{\color{Ochre}27}}{The matqe by the night count falls always on the 1st; the Fast of the Jews on the 10th; Tabernacles on the 15th; the Paschal full-moon terminus on the 14th; the Fast of Salvation falls on the 27th of Naḥase; and Judith falls always on the 10th, and Heart of the Earth on the 15th by the night count.}
\Pr{\AtKey{eC28}\Mk{mC28}{86}{86}{0}{0}}{\hyperlink{oC28}{\color{Ochre}28}}{In 1 qamar, the entrance of the Fast falls on the 1st of Yakkātit 4 times: in year 35, in year 130, in year 225, and in year 320. And Easter too falls on the 30th of Miyāzyā 4 times: in year 103, in year 198, in year 293, and in year 388.}
\HeadC{s6}{The feasts once more, with the reasons and the bounds}{Passages 29–40}{The feasts once more, with the reasons and the bounds}{}{}
\Guide{The same rules again, now with their reasons: each addition is a number of days with the thirties cast out. The earliest and latest dates of the feasts follow. In the notes to passage 40 a whole year is calculated from beginning to end.}
\Pr{\AtKey{eC29}\Mk{mC29}{87}{87}{0}{0}}{\hyperlink{oC29}{\color{Ochre}29}}{So that you may know the birth of the epact: cast out the Years of the World by 19, which is the cycle, and for what remains to you set 1 aside, then multiply by ten, and sum what you made tens together with \Leaf{18r}the units, and cast out thirties; and what remains to you out of 30 is the epact.}
\Pr{\AtKey{eC30}\Mk{mC30}{88}{88}{0}{0}}{\hyperlink{oC30}{\color{Ochre}30}}{And so that you may find the matqe: onto those that remain from the Years of the World, after you have removed 1 from them, add 18 [19] for each, and cast out thirties; and what remains to you out of 30 is the matqe. Now the matqe does not go below the 15th of Maskaram and does not pass beyond the 13th of Ṭəqəmt.}
\Pr{\AtKey{eC31}\Mk{mC31}{89}{89}{0}{0}}{\hyperlink{oC31}{\color{Ochre}31}}{If the matqe falls on Saturday, add 8 and you find Nineveh; on Sunday, 7; on Monday, 6; on Tuesday, 5; on Wednesday, 4; on Thursday, 3; on Friday, 2. Now Nineveh does not go below the 17th of Ṭərr and does not pass beyond the 21st of Yakkātit.}
\Pr{\AtKey{eC32}\Mk{mC32}{90}{90}{0}{0}}{\hyperlink{oC32}{\color{Ochre}32}}{When the epact and the Paschal full-moon terminus are greatest, they make 40, and when they are least, 10.}
\Pr{\AtKey{eC33}\Mk{mC33}{91}{92}{0}{0}}{\hyperlink{oC33}{\color{Ochre}33}}{Onto Nineveh add 14 and you find the entrance of the Fast; add 11 and you find Mount of Olives; add 2 and you find Hosanna; 9 for Easter; 3 for Assembly of the Priests; 18 for Ascension; 28 for Feast of the Fifty Days; 1 for the Fast of Salvation; 6 [29] for the Fast of the Apostles.}
\Pr{\AtKey{eC34}}{\hyperlink{oC34}{\color{Ochre}34}}{If the matqe falls on Saturday, there are then 142 days up to the entrance of the Fast, and if you cast out thirties there remains to you 22, which is the additive increment of the entrance of the Fast; and if it falls on Sunday, 141; on Monday, 140; on Tuesday, 139; on Wednesday, 138; on Thursday, 137; on Friday, 136; cast out thirties of days, and what remains out of 30 is the additive increment of the entrance of the Fast.}
\Pr{\AtKey{eC35}\Mk{mC35}{93}{94}{0}{0}}{\hyperlink{oC35}{\color{Ochre}35}}{Once you have found the Paschal full-moon terminus, add 20 and you find the matqe of the year in which you are; and if you add 9, you find the matqe of the year to come. From the matqe to the Paschal full-moon terminus is 190 days: cast out thirties, and 10 remains to you, which is the additive increment of the Paschal full-moon terminus. From Nineveh to the entrance of the Fast is 14 days, which \Leaf{18v}is the additive increment of the entrance of the Fast. From the entrance of the Fast to Mount of Olives is 27 days: sum with it those 14 days and cast out thirties, and 11 remains, which is the additive increment of Mount of Olives. From Mount of Olives to Hosanna is 21 days: sum with it those 11 days and it makes 32; cast out 30 and 2 remains, which is the additive increment of Hosanna. From Hosanna to Easter is 7 days: sum with it that 2 and it makes 9, which is the additive increment of Easter. From Easter to Assembly of the Priests is 24 days: sum with it that 9 and it makes 33; cast out 30 and 3 remains, which is the additive increment of Assembly of the Priests. From Assembly of the Priests to Ascension is 15 days: sum with it that 3 and it makes 18, which is the additive increment of Ascension. From Ascension to Feast of the Fifty Days is 10 days: sum with it that 18 and it makes 28, the additive increment of Feast of the Fifty Days.}
\Pr{\AtKey{eC36}\Mk{mC36}{95}{96}{0}{0}}{\hyperlink{oC36}{\color{Ochre}36}}{The matqe does not go below the 15th of Maskaram and does not pass beyond the 13th of Ṭəqəmt, and it ranges over 18 [19] days that are added to bring out the matqe. The Fast of the Jews does not go below the 24th of Maskaram and does not pass beyond the 22nd of Ṭəqəmt. Tabernacles does not go below the 29th of Maskaram and does not pass beyond the 27th of Ṭəqəmt. Mount of Olives does not go below the 28th of Yakkātit and does not pass beyond the 2nd of Miyāzyā. Assembly of the Priests does not go below the 20th of Miyāzyā and does not pass beyond the 24th of Gənbot. Ascension does not go below the 5th of Gənbot and does not pass beyond the 9th of Sane. \Leaf{19r}Feast of the Fifty Days does not go below the 15th of Gənbot and does not pass beyond the 19th of Sane.}
\Pr{\AtKey{eC37}\Mk{mC37}{97}{97}{0}{0}}{\hyperlink{oC37}{\color{Ochre}37}}{And so that you may know the Day of John: divide the Years of the World, 4 into 4, and add onto it the amount of its fourth part, and further add onto it the 2 days of the sages, and cast out sevens; and what remains out of 7 is the Day of John: if 1 remains to you, Sunday; 2, Monday; 3, Tuesday; and likewise up to Saturday. So that you may find the tentayon, remove 1.}
\Pr{\AtKey{eC38}}{\hyperlink{oC38}{\color{Ochre}38}}{And again, by which you know Pāgʷəmen: holding the Years of the World, divide it into 4 parts; if it comes out exact, John; if 1 comes out, Matthew; 2, Mark; 3, Luke; 4, John.}
\Pr{\AtKey{eC39}\Mk{mC39}{98}{99}{0}{0}}{\hyperlink{oC39}{\color{Ochre}39}}{The matqe by the night count falls always on the 1st of Ṭəqəmt. And the entrance of the Fast at night [\ldots{}] does not go below the 12th of Yakkātit and does not pass above the 17th.}
\Pr{\AtKey{eC40}\Mk{mC40}{100}{108}{0}{0}}{\hyperlink{oC40}{\color{Ochre}40}}{From the morrow of the matqe to the entrance of the Fast is 142: cast out thirties, and if 22 remains to you, it is the additive increment of Saturday; if 21 remains, the additive increment of Sunday; and likewise down to Friday. If the matqe falls on Saturday, from then to Nineveh is 128 days: cast out thirties and 8 remains, which is the increment for finding Nineveh when the matqe falls on Saturday, the First Sabbath; if it falls on Sunday, 127; on Monday, 126; on Tuesday, 125; on Wednesday, 124; on Thursday, 123; and on Friday, 122.}
\HeadC{s7}{The cycle of 532 years, and the nineteen years of the epact}{Passages 41–45}{The cycle of 532 years, and the nineteen years of the epact}{}{አንቀጽ፡አበቅቴ፡ዘ፲ወ፱ዓመት፡}
\OrigHead{\SA{አንቀጽ፡አበቅቴ፡ዘ፲ወ፱ዓመት፡}}
\Guide{The great cycle is shared among the evangelists and measured against the 7,000 years of the world. Then two lists follow: the day on which each new epact is born, and the matqe that belongs to each epact.}
\Pr{\AtKey{eC41}\Mk{mC41}{109}{109}{0}{0}}{\hyperlink{oC41}{\color{Ochre}41}}{Nineteen is called the cycle of qamar, and by this count of the cycle there falls to Matthew \Leaf{19v}7 cycles by the count of the 7 weekdays, which are Sunday, Monday, Tuesday, Wednesday, Thursday, Friday, and Saturday, and it makes 133 years, which is a fourth of a qamar; and likewise for Mark, for Luke, and for John; and summed together they make 532 years, which is 1 qamar, and qamar means measure.}
\Pr{\AtKey{eC42}\Mk{mC42}{110}{112}{0}{0}}{\hyperlink{oC42}{\color{Ochre}42}}{When they divide 7,000 years by this measure, it makes 13 qamar, which is 6,916 years, and 84 years remained; and what remains of the qamar they call the 70 years of the Evangelists; and when they summed it with the 13 qamar, it filled out 7,000 years, and it ended when King Naʿod died; and from then until the 1st year of the reign of King Za-Dəngəl is 7 and 6 [96] years. And when the 7,000 years come to pass, or whether it be more or less, there is none who knows.}
\Pr{\AtKey{eC43}\Mk{mC43}{113}{113}{0}{0}}{\hyperlink{oC43}{\color{Ochre}43}}{Sum the double, the half, and the day of the month, and cast out sevens; and what remains is the Christian Sabbath.}
\Pr{\AtKey{eC44}\Mk{mC44}{114}{116}{0}{0}}{\hyperlink{oC44}{\color{Ochre}44}}{Section on the epact of the 19 years: in the first year, the epact is born on the 25th of Naḥase; in the second year, it is born on the 14th of Naḥase; in the third year, it is born on the 3rd of Pāgʷəmen; in the fourth year, it is born on the 22nd of Naḥase; in the fifth year, it is born on the 11th of Naḥase; in the sixth year, it is born on the 30th of Naḥase; in the seventh year, it is born on the 19th of Naḥase; in the eighth year, it is born on the 8th of Naḥase; in the ninth \Leaf{20r}year, it is born on the 27th of Naḥase; in the 10th year, it is born on the 16th of Naḥase; in the 11th year, it is born on the 5th of Pāgʷəmen; in the 12th year, it is born on the 24th of Naḥase; in the 13th year, it is born on the 13th of Naḥase; in the 14th year, it is born on the 2nd of Pāgʷəmen; in the 15th year, it is born on the 21st of Naḥase; in the 16th year, it is born on the 10th of Naḥase; in the 17th year, it is born on the 29th of Naḥase; in the 18th year, it is born on the 18th of Naḥase; in the 19th year, the epact becomes 29.}
\Pr{\AtKey{eC45}\Mk{mC45}{117}{117}{0}{0}}{\hyperlink{oC45}{\color{Ochre}45}}{In a year of no epact, the matqe is on the 30th of Maskaram; at epact 11, the matqe is on the 19th of Maskaram; at epact 22, the matqe is on the 8th of Ṭəqəmt; at epact 3, the matqe is on the 27th of Maskaram; at epact 14, the matqe is on the 17th [16th] of Maskaram; at epact 25, the matqe is on the 5th of Ṭəqəmt; at epact 6, the matqe is on the 24th of Maskaram; at epact 17, the matqe is on the 13th of Ṭəqəmt; at epact 28, the matqe is on the 2nd of Ṭəqəmt; at epact 9, the matqe is on the 21st of Maskaram; at epact 20, the matqe is on the 10th of Ṭəqəmt; at epact 1, the matqe is on the 29th of Maskaram; at epact 12, the matqe is on the 18th of Maskaram; at epact 23, the matqe is on the 7th of Ṭəqəmt; at epact 4, the matqe is on the 26th of Maskaram; at epact 15, \Leaf{20v}the matqe is on the 15th of Maskaram; at epact 26, the matqe is on the 4th of Ṭəqəmt; at epact 7, the matqe is on the 23rd of Maskaram; at epact 18, the matqe is on the 12th of Ṭəqəmt.}
\HeadC{s8}{Thirteen great cycles, the Sundays of 7,000 years, and the order of the months}{Passages 46–52}{Thirteen great cycles, the Sundays of 7,000 years, and the order of the months}{}{በዘተአምር፡ኍልቈ፡ዓመታት፡ዘ፲ወ፫አቅማር፡}
\OrigHead{\SA{በዘተአምር፡ኍልቈ፡ዓመታት፡ዘ፲ወ፫አቅማር፡}}
\Guide{Large numbers and small helps: the multiples of 532, the Sundays in 7,000 years, the bounds of the feasts by the sun and by the moon, and the months that begin on the same weekday.}
\Pr{\AtKey{eC46}\Mk{mC46}{118}{118}{0}{0}}{\hyperlink{oC46}{\color{Ochre}46}}{And again, by which you know the Indiction: take the Year of Mercy in which you are, cast out fifteens, and add 2 onto it; and what remains to you out of 15, that is indeed the Indiction.}
\Pr{\AtKey{eC47}\Mk{mC47}{119}{120}{0}{0}}{\hyperlink{oC47}{\color{Ochre}47}}{By which you know the count of the years of the 13 qamar: for 1 qamar, 532 years; for 2 qamar, 1,064 years; for 3 qamar, 1,596 years; for 4 qamar, 2,128 years; for 5 qamar, 2,660 years; for 6 qamar, 3,192 years; for 7 qamar, 3,724 years; for 8 qamar, 4,256 years; for 9 qamar, 4,788 years; for 10 qamar, 5,320 years; for 11 qamar, 5,852 years; for 12 qamar, 6,384 years; for 13 qamar, 6,916 years; add onto them 84, the remainder beyond the qamar cycles, and it fills out 7,000 years. The Nativity of Christ took place in the 11th qamar.}
\Pr{\AtKey{eC48}\Mk{mC48}{121}{123}{0}{0}}{\hyperlink{oC48}{\color{Ochre}48}}{One qamar is 28 by nineteens, and 19 by twenty-eights. Four cycles of qamar is called the Seal; and the count of the Seals is 7, by the count of the 7 weekdays. Twenty-eight cycles of qamar is called the Cycle of the Sun; and 7 Seals fill out 1 qamar. Thirteen qamar make 91 Seals.}
\Pr{\AtKey{eC49}\Mk{mC49}{124}{125}{0}{0}}{\hyperlink{oC49}{\color{Ochre}49}}{And again, by which you know the Sundays of the 7,000 years: thirty \Leaf{21r}and six myriads, 5,200, and 50 days, and likewise for each of the 7 weekdays; and when you have summed the merya days and the sagr days of the 7,000 years, it makes 2,556,750.}
\Pr{\AtKey{eC50}\Mk{mC50}{126}{128}{0}{0}}{\hyperlink{oC50}{\color{Ochre}50}}{And again, by which you know the matqe: it does not go below the 15th of Maskaram and does not pass beyond the 13th of Ṭəqəmt. As for Nineveh, it does not go below the 17th of Ṭərr and does not pass beyond the 21st of Yakkātit by the day of the month; and by the night count, it does not go below the 11th of Ṭərr and does not pass beyond the 5th of Yakkātit. The entrance of the Fast, by the day of the month, does not go below the 1st of Yakkātit and does not pass beyond the 5th of Magābit; and by the night count, it does not go below the 19th and does not pass beyond the 24th. Easter does not go below the 26th of Magābit and does not pass beyond the 30th of Miyāzyā; and by the night count, it does not go below the 15th of Magābit and does not pass beyond the 21st of Miyāzyā.}
\Pr{\AtKey{eC51}\Mk{mC51}{129}{130}{0}{0}}{\hyperlink{oC51}{\color{Ochre}51}}{The name of Pāgʷəmen in Aǧam is Iyānmāḥa, in Coptic Ansəy, and in Roman Lawāḫəq. Completed for the 7,000 years are 142 Jubilees.}
\Pr{\AtKey{eC52}\Mk{mC52}{131}{132}{0}{0}}{\hyperlink{oC52}{\color{Ochre}52}}{How the months agree in initial weekday: Maskaram with Miyāzyā; Ṭəqəmt with Gənbot; Ḫədār with Sane; Tāḫśāś with Ḥamle; Ṭərr with Naḥase; Yakkātit with Pāgʷəmen; Magābit by itself. And again, they follow one another thus: Maskaram on Sunday, Ṭərr on Monday, Ṭəqəmt on Tuesday, Yakkātit on Wednesday, Ḫədār on Thursday, Magābit on Friday, Ḥamle on Saturday, Miyāzyā on Sunday, Ṭərr on Monday, Gənbot on Tuesday, Yakkātit on Wednesday, Ḫədār on Thursday, Magābit on Friday, Ḥamle on Saturday, \Leaf{21v}Miyāzyā on Sunday, Naḥase on Monday: thus they alternate and thus they follow one another forever.}
\HeadC{s9}{The epacts by evangelist, the Syrian months, and Sibyl}{Passages 53–57}{The epacts by evangelist, the Syrian months, and Sibyl}{}{}
\Guide{The epacts are arranged by evangelist, four years apart. The first days of the Syrian months, a short sum, and the nine ages of the prophetess Sibyl follow.}
\Pr{\AtKey{eC53}\Mk{mC53}{133}{133}{0}{0}}{\hyperlink{oC53}{\color{Ochre}53}}{And on the morrow of the matqe falls the Paschal full-moon terminus; from the matqe to the Paschal full-moon terminus is 190 days.}
\Pr{\AtKey{eC54}\Mk{mC54}{134}{135}{0}{0}}{\hyperlink{oC54}{\color{Ochre}54}}{Of Matthew: none, 14, 28, 12, 16, 1 [26, 11], 25, 9, 23, 7, 22, 6, 20, 4, 18, 3, 17, 1, 15. Of Mark: 11, 25, 9, 23, 6, 22, 7 [7, 22, 6], 20, 4, 18, [3,] 17, 1, 15, none, 14, 28, 12, 27 [26]. Of Luke: 22, 6, 20, 4, 18, 3, 17, 1, 15, none. Of John: 3, 17, 1, 15, none, 14, 28, 12, 27 [26], 11, 25, 9, 23, 7, 22, 6, 20, 4, 18. Thus it revolves forever and ever.}
\Pr{\AtKey{eC55}\Mk{mC55}{136}{136}{0}{0}}{\hyperlink{oC55}{\color{Ochre}55}}{Rising [of the months] of Syria: on the fourth of Maskaram; on the 4th of Ṭəqəmt; Ḫədār on the 5th; Tāḫśāś on the 5th; Ṭərr on the 6th; Yakkātit on the 6th [7th]; Magābit on the 5th; Miyāzyā on the 7th [6th]; Gənbot on the 7th [6th]; Sane on the 7th; Ḥamle on the 7th; Naḥase on the 8th.}
\Pr{\AtKey{eC56}\Mk{mC56}{137}{137}{0}{0}}{\hyperlink{oC56}{\color{Ochre}56}}{And again, by which you know the Thrones of Christ: the double of the months is 24, the halves of the months 6, and the Passover of the Law by the night count 14; summing the 3 of them together, this is 44.}
\Pr{\AtKey{eC57}\Mk{mC57}{138}{139}{0}{0}}{\hyperlink{oC57}{\color{Ochre}57}}{And again, by which you know the Reckoning of Sibyl, daughter of Heraclius, chief of Ephesus, concerning the men who dreamed what they saw regarding the 9 ages of the sun that come to pass in each age of theirs, and she interpreted for them all that shall come to pass: 1 age of the sun yields 6,000 years and 78 years [778 years], and likewise yield all 8 ages of the sun, whereas the ninth age yields 777; all of them make 7,000 years, 7 days, and each single one yields 1,000 apiece; and this is the Reckoning of Sibyl.}
\HeadC{s10}{The world week, and the sons of Noah}{Passages 58–59}{The world week, and the sons of Noah}{}{}
\Guide{A thousand years count as one day of the great week of the world. Then the text tells how the sons of Noah divided the earth, and how mankind received its seventy-two tongues.}
\Pr{\AtKey{eC58}\Mk{mC58}{140}{141}{0}{0}}{\hyperlink{oC58}{\color{Ochre}58}}{The years of this world are 1,000 years for a single Sabbath-day \Leaf{22r}by itself, and 7 days, dividing them by 1,000 years apiece: its days are 364,000, its months 12,000, its weeks 52,000, and its hours 4,478,000 [4,368,000] until the Resurrection of the Dead for a single Sabbath-day by itself. The count of the days of the weeks is 2,548,000; the total of the days from their beginning to their end is 2,540,000 [2,548,000] for the 7 days and their count.}
\Pr{\AtKey{eC59}\Mk{mC59}{142}{143}{0}{0}}{\hyperlink{oC59}{\color{Ochre}59}}{After God brought Noah and his sons down to the land of Surā, having dwelt 8 years, he rested, and his kinsmen buried him. His sons divided the earth into 3 parts, Shem, Ham, and Japheth, and their sons with them: for the sons of Shem there were 33 kingdoms; for the sons of Ham, 15 kingdoms; and for the sons of Japheth, 37 kingdoms. And they said, “Come, let us build a tower, lest we perish again in a flood.” And in the land of Shinar God scattered the tongue of mankind into 72: Shem’s was 25 tongues; for Ham, 30; for Japheth, 17. And those who know books of written Law: from the seed of Shem, 5: Hebrew, Syriac, Babylonian, Persian, and Elamite; what God gave to Ham, 4: Egyptian, Agʿazi, Phoenician, and Indian; and what God gave to Japheth, 4: Greek, Roman, Median, and Ionian; in all, 13 who know books of written Law, each in its own script.}
\HeadC{s11}{The years from Adam to the time of the writer}{Passages 60–62}{The years from Adam to the time of the writer}{}{}
\Guide{A chronicle that counts the years from one great event to the next and sets them beside the great cycles. At the end the writer says when he wrote. Two tables follow, by which the hour is told from the length of a shadow.}
\Pr{\AtKey{eC60}\Mk{mC60}{144}{156}{0}{0}}{\hyperlink{oC60}{\color{Ochre}60}}{From Adam to Noah, 2,128; from the Flood to the building of the Tower, 569; from the building of the Tower to \Leaf{22v}Abraham, 502; from Abraham to the Exodus of Moses from Egypt, 425, up to the coming of the Law; and the sum in all from Adam was 3,430. From the coming of the Law to the building of Jerusalem, which Solomon built, 440; from the building of Jerusalem to the Exile of Babylon, 530; from the Exile to Ṭalmos, King of Persia, 400; and the sum from Adam to Ṭalmos was 5,000 years. From Ṭalmos to Alexander, King of Greece, 320; and then 10 qamar were completed. From Alexander to the Coming of Christ, 17 [117] years; and the sum from Adam to the Coming of Christ was 5,437. From the Nativity of Christ to Diocletian, 277 years; from Diocletian to Constantine and to the Finding of the Cross, 300 years; from Constantine to the Council of Nicaea of the 318 Orthodox, 29 years; from the Council of Nicaea to the Council of Ephesus, 55; from the Council of Ephesus to the Council of Constantinople and until the Nine Saints, Abba Garimā and those with him, came forth, 112 years; from then to Najrān, 67; from Najrān to the dynasty of Zagwe, 144, and it reigned 133; and God restored the kingdom of Israel, and Yəkunno Amlāk reigned; up to the 5th year of the reign of King Sayfa Arʿad, 78; and then 12 qamar were completed.}
\Pr{\AtKey{eC61}\Mk{mC61}{157}{158}{0}{0}}{\hyperlink{oC61}{\color{Ochre}61}}{Now so that you may know the computus-era of Diocletian, which Julius of Aqfahs completed in year 100 and called the computus-era of Diocletian: Yared also wrote in Ethiopia in the 170th year, and called it the computus-era of King Gabra Masqal; and for this reason the people of Ethiopia say the computus-era of Gabra Masqal, whereas the Egyptians \Leaf{23r}say the computus-era of Diocletian.}
\Pr{\AtKey{eC62}\Mk{mC62}{159}{165}{0}{0}}{\hyperlink{oC62}{\color{Ochre}62}}{And for this reason there are those to whom it seemed, in the country of Ethiopia, that 13 qamar were completed, whereas the third qamar was begun in the 5th year of the reign of King Sayfa Arʿad. From then until now is 105 years; and I wrote this in the 30th year of the reign of King Zarʾa Yāʿqob, orthodox in faith. And from then until the 12th year of the reign of King ʾƏskəndər is 20 years; 374,000.}
\TabRow{\hss \TabPiece{164.00mm}{The length of the shadow, in feet: at the beginning of the manuscript}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{25.62mm}>{\raggedleft\arraybackslash}p{17.11mm}>{\raggedleft\arraybackslash}p{18.72mm}>{\raggedleft\arraybackslash}p{16.52mm}>{\raggedleft\arraybackslash}p{11.62mm}>{\raggedleft\arraybackslash}p{18.42mm}>{\raggedleft\arraybackslash}p{18.12mm}>{\raggedleft\arraybackslash}p{11.62mm}>{\raggedleft\arraybackslash}p{7.86mm}}{\toprule  & \TabHead{Magābit, and} & \TabHead{Ṭəqəmt, equal} & \TabHead{Ḫədār, equal} & \TabHead{Tāḫśāś} & \TabHead{Naḥase, equal} & \TabHead{Gənbot, equal} & \TabHead{Sane} & \\[2pt]\midrule
morning & 24 & 26 & 27 & 29 & 23 & 21 & 20 & 1\\
lesser [\ldots{}] & 14 & 16 & 17 & 19 & 13 & 11 & 10 & 2\\
greater third hour & 10 & 12 & 13 & 15 & 9 & 7 & 6 & 3\\
{}[\ldots{}] third hour & 5 [7] & 7 [9] & 9 [10] & 10 [12] & 12 [6] & 6 [4] & 4 [3] & 3 [4]\\
lesser [\ldots{}] & 5 & 7 & 8 & 10 & 4 & 2 & 1 & 5\\
greater noon & 4 & 6 & 7 & 9 & 3 & 1 & none & 6\\
decline of noon & 7 [5] & 9 [7] & 10 [8] & 12 [10] & 6 [4] & 2 & 3 [1] & 4 [7]\\
lesser hour & 7 & 9 & 10 & 12 & 6 & 4 & 3 & 8\\
greater hour & 10 & 12 & 13 & 15 & 9 & 7 & 6 & 9\\
lesser evening & 14 & 16 & 17 & 19 & 13 & 11 & 10 & 10\\
greater evening & 24 & 26 & 27 & 29 & 23 & 21 & 20 & 11\\
{}[\ldots{}] & 100 & 100 & 100 & 100 & 100 & 100 & 100 & 12\\
\midrule
 & Maskaram & and Yakkātit & and Ṭərr & by itself & and Miyāzyā & and Ḥamle & by itself & \\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{The length of the shadow, in feet: at the end of the manuscript}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.15mm}>{\raggedleft\arraybackslash}p{19.87mm}>{\raggedleft\arraybackslash}p{20.40mm}>{\raggedleft\arraybackslash}p{18.50mm}>{\raggedleft\arraybackslash}p{12.58mm}>{\raggedleft\arraybackslash}p{20.13mm}>{\raggedleft\arraybackslash}p{19.96mm}>{\raggedleft\arraybackslash}p{15.48mm}>{\raggedleft\arraybackslash}p{7.53mm}}{\toprule  & \TabHead{{}[Magābit, and]} & \TabHead{{}[Ṭəqəmt, equal]} & \TabHead{{}[Ḫədār, equal]} & \TabHead{{}[Tāḫśāś]} & \TabHead{{}[Naḥase, equal]} & \TabHead{{}[Gənbot, equal]} & \TabHead{{}[Sane]} & \\[2pt]\midrule
{}[\ldots{}] & {}[24] & {}[26] & {}[27] & 29 & 23 & 21 & {}[20] & {}[1]\\
{}[\ldots{}] & {}[14] & {}[16] & 17 & 19 & 13 & 11 & 10 & 2\\
{}[\ldots{}] & {}[10] & {}[12] & 13 & 15 & 9 & 7 & 6 & 3\\
{}[\ldots{}] & {}[7] & {}[9] & 10 & 12 & 6 & {}[4] & 3 & 4\\
{}[\ldots{}] & {}[5] & {}[7] & 8 & 10 & 4 & 2 & 1 & 5\\
{}[\ldots{}] & {}[4] & {}[6] & 7 & 9 & 3 & 1 & none & 6\\
{}[\ldots{}] & {}[5] & 7 & {}[8] & 10 & 4 & 2 & 1 & 7\\
{}[\ldots{}] & {}[7] & 9 & {}[10] & 12 & 6 & 4 & 3 & 8\\
{}[\ldots{}] & {}[10] & 12 & 13 & 15 & 9 & 7 & 6 & 9\\
{}[\ldots{}] & {}[14] & 16 & {}[17] & {}[19] & {}[13] & 11 & 10 & 10\\
{}[\ldots{}] & {}[24] & 26 & {}[27] & {}[29] & {}[23] & {}[21] & 20 & 11\\
{}[\ldots{}] & {}[100] & {}[100] & {}[100] & {}[100] & {}[100] & {}[100] & {}[100] & {}[12]\\
\midrule
 & Maskaram & Yakkātit & Ṭərr & by itself & Miyāzyā & Ḥamle & {}[by itself] & \\
\bottomrule}{The leaf is badly rubbed. What stands in brackets can no longer be read and is supplied from the table before.}\hss}

%% file: notes.tex
\Ptitle{notes}{Notes}{AFTER THE TEXT}{Notes}{}{}
\Full{One year, the year 7500 of the world, serves as the example throughout. In the formulas $A$ is the number of the year; $x\bmod 30$ is what is left of $x$ when thirties are cast out. A click on the number of a page leads back to the passage.}
\NtHead{s0}{Passages 1–4}{The epact and the matqe}
\Nt{1}{eC01}{1: take the Years of the World}{The years are counted from the creation. The year $A$ of the world is the Ethiopian year plus 5500; in our time it begins on 11 or 12 September of our year $A-5493$. The notes use the year 7500 as their example. It began on 12 September 2007.}
\Nt{2}{eC01}{1: cast out nineteens of years}{To cast out nineteens is to divide by 19 and keep the remainder. If nothing remains, the year is the nineteenth. Nineteen years hold 235 moons, so after them the new moons fall on the same dates again. Since $7500=394\cdot 19+14$, the year 7500 is the fourteenth of its cycle.}
\Nt{3}{eC01}{1: remove 1 year}{The current year is not yet complete and has not yet added its days; the next passage explains this. The number of completed years is $w=(A-1)\bmod 19$, which runs from 0 to 18. For 7500 it is 13.}
\Nt{4}{eC01}{1: and cast out thirties}{The epact is $e=11\,w\bmod 30$. It tells by how many days the moon has run ahead of the sun when the year begins. The rule holds for every year of the world. For 7500: $11\cdot 13=143=4\cdot 30+23$, so the epact is 23.}
\Nt{5}{eC02}{2: the night count is reckoned}{The day of the moon, counted by its nights; in Geʿez \emph{śarqa lelit}, “the rising of the night.” It is another number than the epact. On the day $d$ of a month it is $(e+d+h)\bmod 30$, where $h$ is 1 in the first two months, 2 in the next two, and so on up to 6. In a year without epact only $d+h$ is left.}
\Nt{6}{eC02}{2: by the halves}{The word is \emph{manāfəq}, halves. The months of the calendar have 30 days, those of the moon 30 and 29 by turns, so on average the moon is half a day short in each month. Two halves make a day: for every pair of months one day is added.}
\Nt{7}{eC02}{2: falls the day of extinction}{The night on which no moon is seen. A month of 29 days has 28 nights of moonlight, and the 29th is dark; a month of 30 days has 29, and the 30th is dark.}
\Nt{8}{eC02}{2: that fall short are 6 in 1 year}{A month that falls short has 29 days, a full one 30. Six of each make $6\cdot 29+6\cdot 30=354$ days, the moon’s year, which the text names a little further on.}
\Nt{9}{eC02}{2: do not carry it over}{In the nineteenth year the epact is 18, and 11 more would make 29. The count makes it 30, a whole month of the moon, and throws it away, so that the next cycle begins with no epact again. This one day is the leap of the moon.}
\Nt{10}{eC02}{2: does not fall below the 8th of Naḥase}{The epact of a new year is “born” in the old one, on the day from which its days are counted to the year’s end. Passage 44 lists these days: the earliest is 8 Naḥase, the latest 5 Pāgʷəmen, the last day of the year.}
\Nt{11}{eC02}{2: which are the 6 of the shortfall}{$365-354=11$. Twelve months of the calendar have 360 days. The moon falls short of them by 6, one for each month of 29 days, and the year goes 5 beyond them, the days of Pāgʷəmen. The sixth day that every fourth year has is left out of this count.}
\Nt{12}{eC03}{3: multiply it by 19 days each}{The matqe is $q=19\,w\bmod 30$, with 30 where nothing remains. Because $11+19=30$, epact and matqe always make 30 together, so $q=30-e$. For 7500: $19\cdot 13=247=8\cdot 30+7$, and the matqe is 7.}
\Nt{13}{eC03}{3: a gong of bronze or of stone}{In Ethiopia bells and slabs of ringing stone call people to church. The word \emph{maṭqəʿ} names such an instrument. By the calendar the matqe is the first day of the seventh moon, the New Year of the Jews, on which the Law has a horn blown (Leviticus 23:24). The name may come from this; the text gives an explanation of its own.}
\Nt{14}{eC03}{3: 11 days of Maskaram and 8 days}{The matqe is also a date. From 15 upward it is a day of Maskaram, the first month; up to 13 it is a day of Ṭəqəmt, the second. The number 14 never comes up. In nineteen years it takes nineteen values, 11 in one month and 8 in the other. In 7500 it is 7 Ṭəqəmt.}
\Nt{15}{eC03}{3: between the matqe that has passed}{From one year to the next the matqe grows by 19, and 30 is cast out when the sum is larger. After the matqe 30, for example, comes $30+19=49$, and $49-30=19$. Only at the turn of the nineteen years is the step 18, from 12 to 30.}
\Nt{16}{eC04}{4: the Paschal full-moon terminus}{In Geʿez \emph{fəśḥ}: the Passover as the reckoning finds it, the fourteenth day of the spring moon. Easter is the Sunday after it. Its earliest date, 25 Magābit, is 21 March of the Julian calendar; its latest, 23 Miyāzyā, is 18 April.}
\NtHead{s1}{Passages 5–10}{The names of the feasts, and the beginning of the sun}
\Nt{17}{eC05}{5: when Joseph was sold}{The Fast of the Jews is the Day of Atonement, the tenth day of the seventh moon. That it recalls Jacob’s mourning for Joseph is told in the Book of Jubilees, which belongs to the Ethiopian Bible.}
\Nt{18}{eC06}{6: Feast of Shading means shade}{The feast of booths, on the fifteenth day of the seventh moon. For seven days people live under green branches, in memory of the way out of Egypt. The text explains the name by the word for shade.}
\Nt{19}{eC07}{7: Pascha means passing over}{Three words for one thing: \emph{fəśḥ} is the date that the reckoning finds, \emph{fāsikā} the feast, and \emph{fəlsat} the passing over, from slavery into freedom.}
\Nt{20}{eC07}{7: It does not go outside Passion Week}{The Paschal terminus always falls on one of the seven days before Easter, from Palm Sunday to Holy Saturday. If it is itself a Sunday, Easter is the Sunday after it.}
\Nt{21}{eC07}{7: Abolished Saturday}{Holy Saturday, the day before Easter. It is called so because its rest and joy are set aside: it is the only Saturday of the year on which people fast.}
\Nt{22}{eC07}{7: what is grief to them is joy}{These hard words are the writer’s own. The point for the reckoning is that Easter must come after the Passover of the Jews, never on the same day, and that Christians are still fasting while the Jews keep their feast.}
\Nt{23}{eC08}{8: the beginning is the day of Sunday}{The “2 days of the sages” are a constant that comes back in many rules. Weekdays are numbered from Sunday, but the first year of the world began on a Tuesday. The two days before it, Sunday and Monday, must be added.}
\Nt{24}{eC09}{9: the tentayon, which is the beginning of the sun}{The word is Greek: \emph{tōn theōn}, “of the gods,” from the old name for the days of the week, the days of the gods (Neugebauer). The text itself explains it by the Geʿez words for “beginning of the sun.”}
\Nt{25}{eC09}{9: add to it 1 further part}{Write $A=4k+r$. Then the tentayon is $t=(5k+r-1)\bmod 7$, with 7 where nothing remains. It holds for every year. For 7500: $k=1875$ and $r=0$; $5\cdot 1875-1=9374=1339\cdot 7+1$, so the tentayon is 1.}
\Nt{26}{eC09}{9: 1 year or 2 remaining}{The remainder can also be 3, as in the year 7503. The rule stays the same; the text names only 1 and 2.}
\Nt{27}{eC10}{10: when John falls on Wednesday}{“John” is the first day of the year, 1 Maskaram, which bears the name of Saint John. The tentayon is 1 on a Wednesday because, by the first chapter of Genesis, the sun was created on the fourth day. If $J$ is the number of the weekday, Sunday being 1, then $t=J-3$, or $J+4$ where that is less than 1.}
\NtHead{s2}{Passages 11–13}{The gates of the sun, the hours, and the growing moon}
\Nt{28}{eC11}{11: through 6 gates}{This is the sky of the Book of Enoch, which belongs to the Ethiopian Bible. The sun rises through six gates on the eastern horizon and sets through six on the western. From month to month it moves on by one gate, northward until midsummer and then back.}
\Nt{29}{eC11}{11: 12 months and 5 days in 1 year}{$12\cdot 30+5=365$. The way north takes 6 months and 3 days, 183 days; for the way back 182 are left.}
\Nt{30}{eC11}{11: there are 60 kentros}{From the Greek \emph{kentron}, a point. Six gates of 60 points each make 360 along the horizon.}
\Nt{31}{eC11}{11: it enters in Tāḫśāś and in Ṭərr}{The first gate belongs to the two months around the shortest day, the sixth to the two around the longest. Each gate between them has one month on the way north and one on the way south.}
\Nt{32}{eC11}{11: it stays 2 days}{Ninety-one days are a quarter of a year of 52 weeks. The words “2 days” are added above the line. The meaning is not certain. Perhaps the sun stands at one point for two days in every quarter, so that 90 steps fill 91 days. This is a guess.}
\Nt{33}{eC11}{11: is swifter than the moon}{The moon sets later behind the sun every evening, by 4 kekros, as passage 13 says. That is four fifths of an hour. In this sense the sun is the faster of the two.}
\Nt{34}{eC12}{12: 5 kekros is 1 hour}{The word comes from the Greek \emph{kairos}, time. An hour has 5 kekros, so one kekros is 12 of our minutes, and the twelve hours from east to west are 60.}
\Nt{35}{eC13}{13: the moon appears behind it at 4 kekros}{On the day $d$ of the moon, from 1 to 15, the moon stands $4d$ kekros behind the setting sun, and $d/15$ of it is lit. On the fifteenth day this makes 60 kekros, or 12 hours: the moon rises when the sun sets.}
\Nt{36}{eC13}{13: 10 [1] out of the light}{The scribe has garbled the first fraction; the right numbers stand in brackets. The days that follow show the rule: on the day $d$ the moon gives $\frac{1}{7(16-d)}$ of the light of the sun, so $\frac{1}{105}$, $\frac{1}{98}$, $\frac{1}{91}$, $\frac{1}{84}$, and so on to $\frac{1}{7}$ at the full moon.}
\Nt{37}{eC13}{13: On the eighth day it appears}{The two counts do not go together. By the first, $\frac{8}{15}$ of the moon is lit, which would be $\frac{8}{105}$ of the light of the sun if the full moon gives a seventh. The text has $\frac{1}{56}$, because it lets the lower number of the fraction fall evenly by 7 each day.}
\Nt{38}{eC13}{13: On the ninth day it appears}{The rule asks for $7\cdot(16-9)=49$ here. The 39 is a slip of the scribe.}
\Nt{39}{eC13}{13: On the 13th day it appears}{The rule asks for $7\cdot(16-13)=21$. The 24 is a slip; the signs for 1 and 4 are easily confused.}
\Nt{40}{eC13}{13: On the 15th day it appears}{The full moon gives a seventh of the light of the sun: $7\cdot(16-15)=7$. The sign in the manuscript looks more like a 6. In this hand 6 and 7 differ only in the foot.}
\Nt{41}{eC13}{13: darkness appears in the whole world}{The word “no” is not in the manuscript. The scribe left out the one letter that means “not.” The full moon rises when the sun sets and sets when it rises, so on that day no darkness appears at evening or at dawn.}
\NtHead{s3}{Passages 14–17}{The weekday of any day, and why the rules hold}
\Nt{42}{eC14}{14: Christian Sabbath and the weekday}{The Christian Sabbath is Sunday. Saturday, the older Sabbath, is called the First Sabbath further on.}
\Nt{43}{eC14}{14: take the tentayon of that year}{The weekday of the day $d$ of the $m$-th month is $(t+d+2(m-1)+2)\bmod 7$, where 1 is Sunday and a remainder of 0 is Saturday. It holds for every day of every year. For 19 Miyāzyā, the eighth month, in 7500: $1+19+14+2=36=5\cdot 7+1$, a Sunday.}
\Nt{44}{eC14}{14: 2 days each from every single month}{Every month has 30 days, and $30=4\cdot 7+2$. Each month that has passed therefore moves the weekday on by two.}
\Nt{45}{eC15}{15: First Day of Thoth}{Thoth is the first month of the Egyptian year and the same as Maskaram. The Ethiopian calendar is that of Alexandria with its own names of months.}
\Nt{46}{eC15}{15: divide it into 4 parts}{With $A=4k+r$, the weekday of the first day of the year is $J=(5k+r+2)\bmod 7$, where 1 is Sunday and 0 counts as 7, Saturday. For 7500: $5\cdot 1875+2=9377=1339\cdot 7+4$, so the year began on a Wednesday.}
\Nt{47}{eC16}{16: when you cast out sevens, 1 day remains}{$365=52\cdot 7+1$ and $366=52\cdot 7+2$. In four years the beginning of the year moves on by $1+1+1+2=5$ weekdays, one more than the number of years. So one day is added for every four years: a fifth part beside the four.}
\Nt{48}{eC16}{16: that is the day of merya}{\emph{Merya}, the revolving one, is the day that is left over in every year of 365 days. \emph{Sagr} is the name for the year that has 6 days of Pāgʷəmen, our leap year.}
\Nt{49}{eC16}{16: In 8 years 10 days remain}{Five days for every four years: 10 in 8 years, 50 in 40, and 100 in 80. Shared among the five parts, this gives 2, 10, and 20 days to each.}
\Nt{50}{eC17}{17: the qamar was begun}{The great cycle of 532 years, $19\cdot 28$. When it is over, the age of the moon, the weekday, and the evangelist come back together, and Easter falls on the same dates again in the same order. The word comes from the Arabic for moon; the text explains it as “measure.”}
\Nt{51}{eC17}{17: set the turning of their year}{The Egyptian year begins with Thoth, the Maskaram of the Ethiopians. In the list of passage 19 this is a month in which day and night are equal.}
\Nt{52}{eC17}{17: you discard that initial day of the qamar}{This is the reason for taking away 1. The first year of the world began on a Tuesday, but the tentayon is counted from the day after it, Wednesday, the day of the sun.}
\Nt{53}{eC17}{17: 3 for the Day of John}{The rules tried on the first year, $A=1$, where $k=0$ and $r=1$. The Day of John is $1+2=3$, Tuesday. The tentayon is $1-1=0$, which is written as 7. The day of the qamar is counted from that Tuesday itself and is 1.}
\NtHead{s4}{Passages 18–20}{The evangelists, day and night, and the great tables}
\Nt{54}{eC18}{18: If the division comes out equal}{$A\bmod 4$ gives the evangelist: 0 is John, 1 Matthew, 2 Mark, 3 Luke. The year 7500 belongs to John, because $7500=4\cdot 1875$.}
\Nt{55}{eC18}{18: and Pāgʷəmen is 6}{By the text’s own rule for the Day of John, and by the tables after passage 20, the sixth day stands at the end of the year of Luke, just before the year of John begins. The sentence is right only if the Pāgʷəmen that leads into the year of John is meant.}
\Nt{56}{eC19}{19: has 12 hours for its daytime}{This is a scheme and no measurement. From month to month the day grows or shrinks by one hour, between 9 hours in Tāḫśāś and 15 in Sane. Day and night together always make 24. Other Ethiopian manuscripts have the scheme of the Book of Enoch, in which the longest day is twice as long as the shortest.}
\Nt{57}{eC19}{19: 10 [14] its daytime}{The day of Ḥamle should have 14 hours, as in Gənbot: $14+10=24$. The scribe left out the 4.}
\Nt{58}{eC20}{20}{The first fourteen tables go through all 532 years of the great cycle, two cycles of nineteen years on a page. Each row is a year: the weekday on which it begins, with the evangelist; the epact; the weekday of the matqe, which the manuscript has in red under the epact; the first day of the Fast; the Paschal terminus and its weekday; Easter. Weekdays are numbered from 1 for Sunday.}
\Nt{59}{eC20}{20}{The first row fits the years 6537, 7069, and 7601 of the world. Counted from 7069, which began in 1576, the year 7500 is the 432nd: the fourteenth row on the left of the table for the years 419 to 456. It has the same numbers as the calculation in the notes to passage 40. Only the Fast is wrong, 21 for 24.}
\Nt{60}{eC20}{20}{The scribe seldom names the month. A terminus of 25 or more is in Magābit, a smaller one in Miyāzyā. Easter is in Miyāzyā, except when it is 26 or more and the terminus 25 or more: then it is in Magābit. The Fast begins in Yakkātit, except when it is 5 or less and Easter is in Miyāzyā: then it begins in Magābit. M. is Magābit, Ṭ. is Ṭərr, “latest” the latest possible date.}
\Nt{61}{eC20}{20}{Two leaves are bound in the wrong place in the manuscript. Here the tables stand in the order of the years. Every 28 years a new cycle of the sun begins, and in eleven places the scribe has set a sign for it in the margin. Each stands exactly at its year.}
\Nt{62}{eC20}{20}{All 4,218 numbers of these twenty tables were compared with a calculation. In 99 places the scribe has another number than the right one, which stands beside it in brackets. Most of these are signs that look alike, such as 1 and 4, or a last digit left out, such as 20 for 25.}
\Nt{63}{eC20}{20}{The last six tables serve every year. One looks for the weekday on which the year begins and then for its place among the nineteen years, and reads off Nineveh, the Fast, the terminus, and Easter. A table for years that begin on a Tuesday is missing; it may have stood on a leaf that is lost.}
\Nt{64}{eC20}{20}{The first row is well chosen. In this year there is no epact, the evangelist is Matthew, and the year begins on a Wednesday, tentayon 1: all three counts start together, which happens only once in 532 years. The great tables of other manuscripts begin 152 years earlier, with the years 5853, 6385, and 6917 (Neugebauer).}
\Nt{65}{eC20}{20: the Sabbaths of Sabbaths}{Ninety-one days are thirteen weeks, $13\cdot 7=91$, a quarter of a year of 52 weeks. What exactly one finds in them is not said.}
\Nt{66}{eC20}{20: take the 24th of Maskaram}{What these days are for is not said. Divided by 7, the numbers from 24 to 30 leave the number of the weekday itself: 24 leaves 3, Tuesday; 28 leaves nothing, Saturday; 30 leaves 2, Monday.}
\Nt{67}{eC20}{20: That by which the sun exceeds the moon}{If the day has 60 kekros, and the kekros again 60 parts, the numbers 1, 52, and 30 fit two months. A year of $365\frac{1}{4}$ days is $11\frac{1}{4}$ longer than twelve moons of 354 days, so in two months the sun gains $1\frac{7}{8}$ days, or 1 day and $52\frac{1}{2}$ kekros. The end of the line is rubbed, and the last kekros remains unexplained.}
\NtHead{s5}{Passages 21–28}{From the matqe to the feasts, and from one feast to the next}
\Nt{68}{eC21}{21: you find Easter}{Hosanna is Palm Sunday. Easter is the first Sunday after the Paschal terminus, never the terminus itself. If the weekday of the terminus has the number $v$, Sunday being 1, add $8-v$. In 7500 the terminus is 17 Miyāzyā, a Friday, and Easter is $17+2=19$ Miyāzyā.}
\Nt{69}{eC22}{22: the age of the moon}{The rule is $(e+d+h+2)\bmod 30$. If $h$ is the number of month pairs already complete, from 0 to 5, the result is one more than the night count of passage 2: the matqe gets 2, where passage 27 gives it 1. The text does not explain the difference.}
\Nt{70}{eC23}{23: If the matqe falls on Saturday, add 22}{The Fast always begins on a Monday, so its distance from the matqe depends only on the weekday of the matqe: 142 days after a Saturday, 141 after a Sunday, and so on to 136 after a Friday. With the thirties cast out, 22 to 16 remain. In 7500 the matqe is 7, a Thursday: $7+17=24$, and the Fast begins on 24 Yakkātit.}
\Nt{71}{eC23}{23: you find Mount of Olives}{A Sunday in the middle of the great Fast, 28 days before Easter. It is named after the Gospel reading of the day, the speech of Jesus on the Mount of Olives in Matthew 24.}
\Nt{72}{eC23}{23: you find Assembly of the Priests}{In Geʿez \emph{rakb}, the meeting. It is a Wednesday, 24 days after Easter, half way to Pentecost.}
\Nt{73}{eC23}{23: Feast of the Forty Days}{The Ascension, on the fortieth day when Easter is counted as the first. The number agrees: Nineveh has the addition 8 after a Saturday, the Ascension 18 from Nineveh, and $8+18=26$. The sentence after it is about Pentecost, the fiftieth day.}
\Nt{74}{eC23}{23: add 8 and you find Nineveh}{The Fast of Nineveh is the first of the movable dates of the year, a Monday 69 days before Easter. All the others follow from it. The full rule stands in passage 31.}
\Nt{75}{eC24}{24: add 8 and you find that}{The matqe of the second year from now: $2\cdot 19=38$, and $38-30=8$. In the treatise that Joseph Scaliger printed in the sixteenth century the sentence reads “add 8: you find that of the 2nd year.” In our manuscript the numeral has dropped out.}
\Nt{76}{eC24}{24: add 10 and you find the Paschal}{The terminus comes 190 days after the matqe, and $190=6\cdot 30+10$. For 7500: $7+10=17$. A terminus of 25 or more is a day of Magābit, a smaller one a day of Miyāzyā. Here it is 17 Miyāzyā.}
\Nt{77}{eC24}{24: add 11 and you find the matqe}{To go back one year one takes away 19, and with thirties cast out this is the same as adding 11. Neither rule holds across the turn from one cycle of nineteen years to the next, where the step is 18.}
\Nt{78}{eC24}{24: you find Rogation}{The Wednesday after Pentecost, a day of prayer and fasting. By its number it is the same day as the Fast of Salvation in passage 33.}
\Nt{79}{eC24}{24: add 25 and you find Easter}{From the first day of the Fast to Easter are 55 days, and $55-30=25$. To go back one adds 5, because $25+5=30$.}
\Nt{80}{eC24}{24: you find the Fast of the Jews}{The matqe is the first day of the seventh moon. Nine days later is the tenth, the Day of Atonement, and five more lead to the fifteenth, Tabernacles. In 7500 these are $7+9=16$ and $16+5=21$ Ṭəqəmt.}
\Nt{81}{eC25}{25: As for the entrance of the Fast}{The weekday meant is that of the matqe, as passage 34 says. The Fast itself always begins on a Monday.}
\Nt{82}{eC26}{26: keep it on the 13th}{Elias is 1 Tāḫśāś, and the weekday is that of his day. The “Preaching” is the Sunday from 7 to 13 Tāḫśāś, in the weeks before the Nativity. If the first of the month is a Tuesday, the 13th is a Sunday; if it is a Wednesday, the 12th; and so on. All seven dates are right.}
\Nt{83}{eC27}{27: falls always on the 1st}{Now the days are counted by the moon. By the night count of passage 2, $(e+d+h)\bmod 30$, the matqe always has the moon’s day 1, the Fast of the Jews 10, Tabernacles 15, and the Paschal terminus 14.}
\Nt{84}{eC27}{27: the Fast of Salvation falls on the 27th}{The treatise that Scaliger printed has the same date and takes it as a day of the moon in the month of Naḥase. It does not agree with the Fast of Salvation of the other passages, the Wednesday after Pentecost.}
\Nt{85}{eC27}{27: and Judith falls always on the 10th}{These are days of the spring moon. On the tenth the Passover lamb was chosen (Exodus 12:3). The treatise that Scaliger printed calls this day \emph{Badri}, and in one place there, too, a scribe has written “Judith” for it. The fifteenth is the first day of the Unleavened Bread, when Jesus lay in the tomb; “Heart of the Earth” recalls Matthew 12:40.}
\Nt{86}{eC28}{28: in year 35, in year 130}{The years are counted from the first year of Diocletian, the year 5777 of the world. Counted so, all eight years are right, and no other beginning of the great cycle fits them. They follow one another at 95 years, five cycles of nineteen.}
\NtHead{s6}{Passages 29–40}{The feasts once more, with the reasons and the bounds}
\Nt{87}{eC29}{29: cast out the Years of the World}{This is a way of multiplying by 11 in the head: ten times the number, and the number itself. For 7500: $130+13=143$. The Geʿez has only “set 1.” It is understood here as “set 1 aside,” the one year that passage 1 takes away.}
\Nt{88}{eC30}{30: add 18 [19] for each}{It must be 19, as in passage 3, where the matqe is explained. The slip is older than our manuscript: the treatise that Scaliger printed also has 18 here, and he already put it right.}
\Nt{89}{eC31}{31: add 8 and you find Nineveh}{After a matqe on a Saturday, Nineveh comes 128 days later, and $128=4\cdot 30+8$. Let $k$ be 8, 7, 6, 5, 4, 3, 2 from Saturday to Friday. Nineveh is the day $(q+k)\bmod 30$: of Ṭərr, if the matqe is in Maskaram and $q+k$ is not above 30, and otherwise of Yakkātit. For 7500: $7+3=10$ Yakkātit.}
\Nt{90}{eC32}{32: When the epact and the Paschal full-moon terminus}{The terminus is the matqe plus 10, or minus 20 when that is more than 30, and epact and matqe make 30. So the epact and the date of the terminus together are always either 40 or 10. In 7500 they are $23+17=40$.}
\Nt{91}{eC33}{33: Onto Nineveh add 14}{From Nineveh to each feast there is a fixed number of days: 14 to the Fast, 41 to the Mount of Olives, 62 to Hosanna, 69 to Easter, 93 to the Assembly of the Priests, 108 to the Ascension, 118 to Pentecost, 119 to the Fast of the Apostles, 121 to the Fast of Salvation. The text gives what is left when thirties are cast out.}
\Nt{92}{eC33}{33: 6 [29] for the Fast of the Apostles}{This fast begins on the Monday after Pentecost, 119 days after Nineveh, so the addition is 29. The 6 of the scribe is a slip; if he meant 7, that number belongs to Good Friday, 67 days after Nineveh.}
\Nt{93}{eC35}{35: add 20 and you find the matqe}{Ten leads from the matqe to the terminus, and 20 more complete the thirty and lead back. The matqe of the next year is 19 further: $20+19=39$, and $39-30=9$.}
\Nt{94}{eC35}{35: sum with it those 14 days}{Each addition is the one before it and the days between the two feasts, with thirties cast out: $14+27=41$, leaves 11; $11+21=32$, leaves 2; $2+7=9$; $9+24=33$, leaves 3; $3+15=18$; $18+10=28$.}
\Nt{95}{eC36}{36: it ranges over 18 [19] days}{Passage 3 counts nineteen days, 11 in Maskaram and 8 in Ṭəqəmt, and nineteen is right.}
\Nt{96}{eC36}{36: The Fast of the Jews does not go}{The first bounds are those of the matqe, moved on by 9 and by 14 days. From the Mount of Olives onward they depend on Easter, which falls between 26 Magābit and 30 Miyāzyā. A calculation through all 532 years gives the same bounds.}
\Nt{97}{eC37}{37: you may find the tentayon, remove 1}{Take 1 away where the rule before adds the 2 days of the sages. Both start from the same sum $s=5k+r$: the Day of John is $s+2$, the tentayon $s-1$, each with sevens cast out.}
\Nt{98}{eC39}{39: falls always on the 1st of Ṭəqəmt}{The first day of the moon is meant. The name of the month does not belong here, since by the calendar the matqe moves from 15 Maskaram to 13 Ṭəqəmt.}
\Nt{99}{eC39}{39: does not go below the 12th of Yakkātit}{The end of a line is lost before these words. The numbers do not fit what the text says elsewhere: by the calendar the Fast begins between 1 Yakkātit and 5 Magābit, and by the moon not before the 19th day.}
\Nt{100}{eC40}{40}{The year 7500 calculated through. First, the sun. $7500=4\cdot 1875$, nothing remains: a year of John. Day of John: $5\cdot 1875+2=9377$, sevens cast out leave 4, so the year begins on a Wednesday. Tentayon: $5\cdot 1875-1=9374$, sevens cast out leave 1.}
\Nt{101}{eC40}{40}{Second, the moon. $7499=394\cdot 19+13$, so $w=13$. Epact: $11\cdot 13=143$, leaves 23. Matqe: $19\cdot 13=247$, leaves 7; together they are 30. Because 7 is less than 15, the matqe is 7 Ṭəqəmt. Its weekday is $1+7+2+2=12$, leaves 5, a Thursday. The Fast of the Jews is on 16 Ṭəqəmt, Tabernacles on 21 Ṭəqəmt.}
\Nt{102}{eC40}{40}{Third, up to Easter. The addition for a Thursday is 3, so Nineveh is on $7+3=10$ Yakkātit. From there: the Fast begins on $10+14=24$ Yakkātit; the Mount of Olives is on $10+11=21$ Magābit, Hosanna on $10+2=12$ Miyāzyā, Easter on $10+9=19$ Miyāzyā.}
\Nt{103}{eC40}{40}{Fourth, after Easter. The Assembly of the Priests is on $10+3=13$ Gənbot, the Ascension on $10+18=28$ Gənbot, Pentecost on $10+28-30=8$ Sane. The Fast of the Apostles begins on $10+29-30=9$ Sane, and the Fast of Salvation is on $10+1=11$ Sane.}
\Nt{104}{eC40}{40}{How to find the months. Number the days of the year: the day $d$ of the $m$-th month is the day $30(m-1)+d$. In 7500 Nineveh is the day 160. Easter, 69 days later, is the day 229, and $229=7\cdot 30+19$, the 19th of the eighth month, Miyāzyā. Every other feast is found in the same way from its distance to Nineveh.}
\Nt{105}{eC40}{40}{A check by another way. The Paschal terminus of 7500 is $7+10=17$ Miyāzyā. It falls one weekday after the matqe, on a Friday, and after a Friday one adds 2: again 19 Miyāzyā. In our calendar this is Sunday, 27 April 2008.}
\Nt{106}{eC40}{40}{For this book the rules were run through the years 5501 to 7096, three full cycles of 532 years, and compared with the Easter of the Julian calendar. They agree in every year.}
\Nt{107}{eC40}{40: From the morrow of the matqe}{If the day after the matqe is counted as the first, the first day of the Fast is the 142nd after a matqe on a Saturday.}
\Nt{108}{eC40}{40: from then to Nineveh is 128 days}{Counting the days of the year is the surest way to the right month. In 7500 the matqe, 7 Ṭəqəmt, is the 37th day of the year, and a Thursday; 123 days later is the 160th day, and $160=5\cdot 30+10$, so 10 Yakkātit.}
\NtHead{s7}{Passages 41–45}{The cycle of 532 years, and the nineteen years of the epact}
\Nt{109}{eC41}{41: there falls to Matthew 7 cycles}{A cycle of nineteen years for each of the seven weekdays: $7\cdot 19=133$ years, a fourth of 532. In the years of one evangelist every weekday for the beginning of the year meets every one of the nineteen epacts exactly once.}
\Nt{110}{eC42}{42: When they divide 7,000 years by this measure}{$7000=13\cdot 532+84$. The words “and 84 years remained” stand in the upper margin, with a sign that shows where they belong. They are right. The “70 years of the Evangelists” that follow are not.}
\Nt{111}{eC42}{42: and it ended when King Naʿod died}{Naʿod died in 1508, in the year 7000 of the world. The world was thought to have seven days of a thousand years each, as passages 57 and 58 say. The writer adds that nobody knows whether that is so.}
\Nt{112}{eC42}{42: King Za-Dəngəl}{He came to the throne in 1603, in the year 7096 of the world, 96 years after the year 7000. The scribe wrote “7 and 6” for 96. This passage was therefore written after 1603, long after the closing words of the book.}
\Nt{113}{eC43}{43: Sum the double, the half}{The double is twice the number of the month. With the tentayon and the day of the month it gives the weekday, $(t+2m+d)\bmod 7$, which is the rule of passage 14 in a shorter form. The half belongs to the age of the moon. The sentence seems to mix two rules.}
\Nt{114}{eC44}{44: the epact is born on the 25th}{From 25 Naḥase to the end of the year are 6 days of Naḥase and 5 of Pāgʷəmen, together 11: the epact of the second year. So it is in every line. From the day named to the end of the year there are as many days as the next epact has. All eighteen dates are right.}
\Nt{115}{eC44}{44: in the second year}{The years in this list are written over erasures, and what is left of the first writing shows that each was lowered by one. The first writer named the year for which the epact counts; the corrector names the year in which it is born.}
\Nt{116}{eC44}{44: in the 19th year, the epact becomes 29}{$18+11=29$. One day is added, the 30 are thrown away, and the next cycle begins without an epact.}
\Nt{117}{eC45}{45: In a year of no epact}{The list is $q=30-e$ for the nineteen years in order. The epacts are 0, 11, 22, 3, 14, 25, 6, 17, 28, 9, 20, 1, 12, 23, 4, 15, 26, 7, 18, each 11 more than the last with thirties cast out. All nineteen dates are right.}
\NtHead{s8}{Passages 46–52}{Thirteen great cycles, the Sundays of 7,000 years, and the order of the months}
\Nt{118}{eC46}{46: by which you know the Indiction}{The indiction is a cycle of fifteen years, by which the Romans and Byzantines dated. The Year of Mercy here is the year since Diocletian, $Y=A-5776$, as Scaliger saw in the treatise that he printed. Then $(Y+2)\bmod 15$, with 15 for 0, is the Roman indiction. For 7500: $1724+2=1726=115\cdot 15+1$, the first year.}
\Nt{119}{eC47}{47: for 1 qamar, 532 years}{The multiples of 532 up to the thirteenth. All are right, and $6916+84=7000$. Sylvain Grébaut published the same list, with a French translation, from a manuscript in Paris (Éthiopien 64).}
\Nt{120}{eC47}{47: took place in the 11th qamar}{The eleventh cycle has the years 5321 to 5852. The usual Ethiopian count puts the birth of Christ in the year 5500; the chronicle at the end of this book has 5437. Both lie in it.}
\Nt{121}{eC48}{48: 28 by nineteens, and 19 by twenty-eights}{$28\cdot 19=19\cdot 28=532$. After 19 years the days of the moon come back, after $28=4\cdot 7$ years the weekdays and the evangelists. Because 19 and 28 have no common divisor, both come back together only after 532 years.}
\Nt{122}{eC48}{48: is called the Seal}{By “cycle of qamar” the text means the nineteen years. Four of them are 76 years, after which epact and evangelist come back together. $7\cdot 76=532$, and $13\cdot 7=91$.}
\Nt{123}{eC48}{48: is called the Cycle of the Sun}{The cycle of the sun has 28 years. Twenty-eight cycles of nineteen years would already be a whole qamar. Probably the 28 in $19\cdot 28$ is meant.}
\Nt{124}{eC49}{49: 5,200, and 50 days}{A myriad is 10,000. So there are $360{,}000+5{,}200+50=365{,}250$ Sundays in 7,000 years, and as many Mondays, and so on.}
\Nt{125}{eC49}{49: it makes 2,556,750}{$7000\cdot 365\frac{1}{4}=2{,}556{,}750=7\cdot 365{,}250$. Without the merya and sagr days every year would have 364 days, and 7,000 years $2{,}548{,}000$; the merya days add 7,000 and the sagr days 1,750.}
\Nt{126}{eC50}{50: not go below the 11th of Ṭərr}{These are days of the moon, not of the months named. Nineveh falls from the 5th to the 11th day of the moon; the scribe has put the larger number first.}
\Nt{127}{eC50}{50: it does not go below the 19th and}{By the night count of passage 2, $(e+d+h)\bmod 30$, the first day of the Fast falls from the 19th to the 26th day of the moon. The 26th is rare, 12 years in 532, but the 25th is as common as the others.}
\Nt{128}{eC50}{50: not go below the 15th of Magābit}{Again the days of the moon are meant. Easter falls from the 15th to the 21st, because the Paschal terminus is the 14th and Easter comes within the next seven days.}
\Nt{129}{eC51}{51: The name of Pāgʷəmen in Aǧam}{The names for the days at the end of the year among the Persians, the Copts, and the Romans. Such lists came to Ethiopia with the calendar book of the Copt Abū Shākir, written in 1257.}
\Nt{130}{eC51}{51: Completed for the 7,000 years}{A jubilee has 49 years. The manuscript has 142 jubilees: $142\cdot 49=6958$, and 42 years are left over.}
\Nt{131}{eC52}{52: How the months agree in initial weekday}{Seven months of 30 days are 210 days, or thirty weeks. So months that stand seven apart begin on the same weekday: the first and the eighth, the second and the ninth, and so on to the sixth and the thirteenth. The seventh, Magābit, has no partner.}
\Nt{132}{eC52}{52: Maskaram on Sunday, Ṭərr on Monday}{If the year begins on a Sunday, the $m$-th month begins $2(m-1)$ weekdays later. The list puts the months in the order of these weekdays and goes round again with their partners.}
\NtHead{s9}{Passages 53–57}{The epacts by evangelist, the Syrian months, and Sibyl}
\Nt{133}{eC53}{53: on the morrow of the matqe}{The next day of the week is meant. From the matqe to the terminus are $190=27\cdot 7+1$ days, so the terminus always falls one weekday later.}
\Nt{134}{eC54}{54: Of Matthew:}{The epacts of the years of one evangelist, four years apart. Each is 14 more than the last, because $4\cdot 11=30+14$, and 15 more where a cycle of nineteen years turns. The full row for Matthew is 0, 14, 28, 12, 26, 11, 25, 9, 23, 7, 22, 6, 20, 4, 18, 3, 17, 1, 15.}
\Nt{135}{eC54}{54: Of Mark:}{The other rows are the same ring of nineteen numbers, begun at 11, 22, and 3, the epacts of the second, third, and fourth year. The brackets show where the scribe slipped. The row of Luke breaks off after “none,” with nine numbers missing: 14, 28, 12, 26, 11, 25, 9, 23, 7.}
\Nt{136}{eC55}{55: [of the months] of Syria}{The months of the Syrians are those of the Julian calendar, from September to August. The list gives the day of the Ethiopian month on which each begins: 1 September is 4 Maskaram, 1 October 4 Ṭəqəmt, 1 January 6 Ṭərr, 1 August 8 Naḥase. In three places the scribe has exchanged 6 and 7.}
\Nt{137}{eC56}{56: by which you know the Thrones of Christ}{Twice twelve months are 24, half of twelve is 6, and 14 is the moon’s day of the Passover: $24+6+14=44$, the sum in the text. The use of the number is not told.}
\Nt{138}{eC57}{57: the Reckoning of Sibyl}{Sibyl is a prophetess. Men have seen nine suns in a dream, and she explains them as nine ages of the world.}
\Nt{139}{eC57}{57: yields 6,000 years and 78 years}{The manuscript has 60 hundreds and 78 where 7 hundreds and 78 are meant, for $7000/9=777\frac{7}{9}$. Eight ages of 778 years and one of 777 make 7,001, one year too many; the ninth has to be 776. So it stands in the same reckoning of the Paris manuscript Éthiopien 64, which Grébaut published: the ninth sun is smaller than the others by 2 years.}
\NtHead{s10}{Passages 58–59}{The world week, and the sons of Noah}
\Nt{140}{eC58}{58: its months 12,000}{The year here has 52 weeks. A thousand years then have $364{,}000$ days, 12,000 months, and 52,000 weeks, and with twelve hours to a day $4{,}368{,}000$ hours. In the last number the scribe wrote two signs wrongly.}
\Nt{141}{eC58}{58: The count of the days of the weeks}{$7\cdot 364{,}000=2{,}548{,}000$ days in seven thousand years of 52 weeks. The total in the next line leaves out the last 8,000.}
\Nt{142}{eC59}{59: the tongue of mankind into 72}{The three numbers that follow give this sum: $25+30+17=72$. The peoples of Shem, Ham, and Japheth are likewise $33+15+37=85$ kingdoms.}
\Nt{143}{eC59}{59: Agʿazi}{The speakers of Geʿez, the language of this book. They are counted here among the peoples of Ham. Five, four, and four peoples make the thirteen.}
\NtHead{s11}{Passages 60–62}{The years from Adam to the time of the writer}
\Nt{144}{eC60}{60: From Adam to Noah, 2,128}{Exactly four great cycles, $4\cdot 532$. By “Noah” the Flood is meant, since the next number is counted from there.}
\Nt{145}{eC60}{60: the sum in all from Adam was 3,430}{The numbers in the manuscript do not give this sum: $2128+569+502+425=3624$. At least one of them must be wrong.}
\Nt{146}{eC60}{60: from Adam to Ṭalmos was 5,000 years}{$3430+440+530+400=4800$, so 200 years are missing. Ṭalmos is the name Ptolemy; the text makes him a king of Persia.}
\Nt{147}{eC60}{60: and then 10 qamar were completed}{$5000+320=5320=10\cdot 532$. By this count a great cycle ends exactly with Alexander.}
\Nt{148}{eC60}{60: From Alexander to the Coming of Christ}{The sum that follows shows that 117 is meant: $5320+117=5437$. A sign for 100 has dropped out.}
\Nt{149}{eC60}{60: From the Nativity of Christ to Diocletian}{From the year 5500, in which the usual Ethiopian count puts the birth of Christ, to 5777, the first year of Diocletian, are exactly 277 years. The chronicle itself has 5437 for the birth of Christ, so that its own numbers do not lead there.}
\Nt{150}{eC60}{60: from Diocletian to Constantine}{The 300 years are far too many: from 284 to the finding of the Cross under Constantine, about 326, are some forty. Perhaps 30 was meant.}
\Nt{151}{eC60}{60: Council of Nicaea of the 318 Orthodox}{The council of the year 325; tradition counts 318 fathers there. The councils named after it are Ephesus, 431, and Constantinople, the second of that name, in 553. The intervals in the text do not agree with these dates.}
\Nt{152}{eC60}{60: until the Nine Saints}{Nine holy men who, by Ethiopian tradition, came to the kingdom of Aksum from abroad. Abba Garimā is one of them.}
\Nt{153}{eC60}{60: from then to Najrān}{The killing of the Christians of Najrān and the war that King Kālēb of Aksum fought because of it, about 523 to 525.}
\Nt{154}{eC60}{60: the dynasty of Zagwe}{The kings who ruled before 1270. In that year Yəkunno Amlāk took the throne. His house traced itself back to King Solomon, and therefore the text speaks of the “kingdom of Israel.”}
\Nt{155}{eC60}{60: up to the 5th year of the reign}{$1270+78=1348$, and the fifth year of Sayfa Arʿad, who became king in 1344, did begin in 1348. It is the year 6841 of the world.}
\Nt{156}{eC60}{60: and then 12 qamar were completed}{Counted from Adam, twelve cycles end with the year 6384, not with 6840. But from Diocletian’s first year, 5777, to the year 6840 there are exactly two: $6840-5776=2\cdot 532$. The ten cycles up to Alexander and these two together make twelve. The chronicle of the Paris manuscript Éthiopien 64 says the same: the twelfth cycle ended with the fourth year of Sayfa Arʿad, and the thirteenth, the last, began with his fifth.}
\Nt{157}{eC61}{61: Julius of Aqfahs}{A saint of the Coptic Church, known for writing down the lives of the martyrs who died under Diocletian.}
\Nt{158}{eC61}{61: Yared also wrote in Ethiopia}{Saint Yared, to whom the Ethiopian Church ascribes its hymns. Gabra Masqal was king of Aksum in the sixth century, the son of Kālēb. The 170th year of Diocletian would be earlier, 453 of our era.}
\Nt{159}{eC62}{62}{Of the two tables at the end, one stands in the manuscript before the first page of the text and one after the last. They tell the hour by the length of one’s own shadow, measured in one’s own feet. The day has twelve hours, and the sixth is noon. Months in which the sun stands equally high share a column.}
\Nt{160}{eC62}{62}{The numbers follow a plan. At noon the shadow has 4, 6, 7, 9, 3, 1, and 0 feet in the seven columns. One hour before or after noon 1 foot is added, two hours 3, three hours 6, four hours 10, five hours 20. In Sane the sun stands overhead at noon and there is no shadow. The 100 of the twelfth hour stands for a shadow without end.}
\Nt{161}{eC62}{62}{In the fourth row of the first table every number stands one column too far to the right. The scribe began with the 5 of the row below, so that his last number, 3, came to stand under the hours. In the seventh row he wrote the numbers of the eighth in most places. The second table, though badly rubbed, has the right numbers in both rows.}
\Nt{162}{eC62}{62: the third qamar was begun}{Probably “the thirteenth” is meant; in the chronicle of the Paris manuscript Éthiopien 64 it begins in this very year. Then the sentence says: some believed that thirteen cycles were over, but the thirteenth had only begun. Counted from Diocletian it is the third. It began with the year $5777+2\cdot 532=6841$, in 1348, which was indeed the fifth year of Sayfa Arʿad.}
\Nt{163}{eC62}{62: From then until now is 105 years}{From 1348 to the thirtieth year of Zarʾa Yāʿqob, 1463, are 115 years. A sign for 10 may have dropped out.}
\Nt{164}{eC62}{62: I wrote this in the 30th year}{The writer of the older text speaks here, in 1463 or 1464. The manuscript in Munich is a later copy; passage 42 already names King Za-Dəngəl, who came to the throne in 1603.}
\Nt{165}{eC62}{62: King ʾƏskəndər}{He reigned from 1478 to 1494, so this sentence was added later. The year of his reign is written over an erasure and is probably the 12th. From 1463 to his twelfth year are 26 years, not 20. What the last number counts is not said.}

%% file: words.tex
\Ptitle{words}{Glossary}{AFTER THE TEXT}{Glossary}{}{}
\Full{The words of the reckoning, with the English of this book. The numbers in brackets are those of passages.}
\GGroup{The year and its numbers}
\GRow{\SA{ዓመተ፡ ዓለም}}{ʿāmata ʿālam}{Years of the World}{The years counted from the creation: the Ethiopian year plus 5500. Every rule begins with this number (passage 1).}
\GRow{\SA{አበቅቴ}}{abaqte}{epact}{The number of days by which the moon is ahead of the sun when the year begins; from the Greek \emph{epaktē}. The text explains it as “remainder of the year” (passage 1).}
\GRow{\SA{መጥቅዕ}}{maṭqəʿ}{matqe}{Thirty less the epact, and at the same time a date in the first or second month, from which all fasts and feasts are found. The word means a gong (passage 3).}
\GRow{\SA{ተውሳክ}}{tawsāk}{additive increment}{A number that is added to one date to find another, with thirties cast out. Each weekday and each feast has its own (passages 2, 3, 34, 35, and 40).}
\GRow{\SA{፪ዕለተ፡ ጠቢባን}}{2 ʿəlata ṭabibān}{2 days of the sages}{The constant 2 in many rules: Sunday and Monday, the days before the Tuesday on which the first year of the world began (passages 8, 14, 22, and 37).}
\GRow{\SA{ዓመተ፡ ወንጌላውያን}}{ʿāmata wangelāwəyān}{year of the Evangelists}{The year named after Matthew, Mark, Luke, or John, in this order, according to the remainder when the year of the world is divided by 4 (passage 18).}
\GRow{\SA{ልደተ፡ አበቅቴ}}{lədata abaqte}{birth of the epact}{The day near the end of a year from which the next epact is counted to the end of the year (passages 2, 29, and 44).}
\GRow{\SA{ዓመተ፡ ምሕረት}}{ʿāmata məḥrat}{Year of Mercy}{In the rule for the indiction, the year counted from Diocletian (passage 46). Elsewhere the same words can name other counts of years.}
\GRow{\SA{እንድቅትዮን}}{əndəqtəyon}{Indiction}{The number of the year in a cycle of fifteen years, a Roman and Byzantine count (passage 46).}
\GGroup{The moon}
\GRow{\SA{ሠርቀ፡ ሌሊት}}{śarqa lelit}{night count}{Literally “the rising of the night”: the day of the moon, counted by nights; not the epact. The matqe is always 1, the Paschal terminus 14 (passages 2, 4, 27, 39, 50, and 56).}
\GRow{\SA{ሠርቀ፡ መዓልት}}{śarqa maʿālt}{day of the month}{Literally “the rising of the day”: the date in the calendar month, as distinct from the day of the moon (passages 4, 14, and 50).}
\GRow{\SA{ልደተ፡ ወርኅ}}{lədata warḫ}{age of the moon}{The number of days since the new moon, by the rule of passage 22.}
\GRow{\SA{መናፍቅ}}{manāfəq}{halves}{The half day that the moon is short in each month, one day for every two months (passages 2, 22, and 56).}
\GRow{\SA{ወርኅ፡ ሕፁፅ}}{warḫ ḥəṣuṣ}{hollow month}{A month of the moon with 29 days (passage 2).}
\GRow{\SA{ሕፀፀ፡ ወርኅ}}{ḥəṣaṣa warḫ}{shortfall of the moon}{What the moon lacks because every second month has 29 days: six days in a year (passage 2).}
\GRow{\SA{ዕለተ፡ ጠፍዕ}}{ʿəlata ṭafʿ}{day of extinction}{The last day of the moon’s month, on which no moon is seen (passage 2).}
\GRow{\SA{ዓውደ፡ ወርኅ}}{ʿawda warḫ}{cycle of the moon}{Here the number 30, by which the remainders are taken (passage 1).}
\GRow{\SA{ፍሥሕ}}{fəśḥ}{Paschal full-moon terminus}{The Passover of the reckoning, the fourteenth day of the spring moon, 190 days after the matqe. Easter is the Sunday after it (passages 4, 7, 21, 24, and 53).}
\GGroup{The great cycles}
\GRow{\SA{ቀመር}}{qamar}{qamar}{The cycle of 532 years. The text explains the word as “measure” (passages 17, 41, 42, 47, and 48).}
\GRow{\SA{ዓውደ፡ ቀመር}}{ʿawda qamar}{cycle of qamar}{The nineteen years after which the epacts come back. Twenty-eight of them make one qamar (passages 41 and 48).}
\GRow{\SA{ማኅተም}}{māḫtam}{Seal}{Four cycles of nineteen years, 76 years, after which epact and evangelist come back together. Seven make one qamar (passage 48).}
\GRow{\SA{ዓውደ፡ ፀሐይ}}{ʿawda ṣaḥay}{Cycle of the Sun}{The 28 years after which weekdays and evangelists come back (passage 48).}
\GRow{\SA{ኢዮቤልዩ}}{iyobelyu}{Jubilees}{Spans of 49 years, seven times seven (passage 51).}
\GRow{\SA{ሱባኤ}}{subāʾe}{weeks}{Weeks of seven days, 52 to the year in this count (passage 58).}
\GGroup{The beginning of the year and the weekday}
\GRow{\SA{ዕለተ፡ ዮሐንስ}}{ʿəlata Yoḥannəs}{Day of John}{The first day of the year, 1 Maskaram, and the number of its weekday, from 1 for Sunday to 7 for Saturday (passages 15, 17, and 37).}
\GRow{\SA{ሠርቀ፡ ቲቶ}}{śarqa Tito}{First Day of Thoth}{Another name for the Day of John; Thoth is the Egyptian name of the first month (passage 15).}
\GRow{\SA{ጥንተ፡ ዕለት}}{ṭənta ʿəlat}{root-day}{Literally “the beginning, the day”: a name for the Day of John (passages 15 and 17).}
\GRow{\SA{ጥንትዮን}}{ṭəntəyon}{tentayon}{The number of the weekday on which the year begins, counted from 1 for Wednesday, the day on which the sun was created (passages 9, 10, and 37).}
\GRow{\SA{ዕለተ፡ ምርያ}}{ʿəlata mərya}{merya}{“The day of the revolving one”: the one day that a year of 365 days has beyond 52 weeks (passages 16 and 49).}
\GRow{\SA{ሰግር}}{sagr}{sagr}{The year with a sixth day of Pāgʷəmen, when two days are left over (passages 16 and 49).}
\GRow{\SA{ሰንበተ፡ ክርስቲያን}}{sanbata krəstiyān}{Christian Sabbath}{Sunday (passages 14 and 43).}
\GRow{\SA{ቀዳሚት፡ ዕለት፡ ሰንበት}}{qadāmit ʿəlat sanbat}{First Sabbath}{Saturday (passage 40).}
\GGroup{Words of calculation}
\GRow{\SA{ገደፈ}}{gadafa}{cast out}{To take away a number as often as possible, so that the remainder is left. The numbers cast out are 7, 15, 19, and 30.}
\GRow{\SA{ተረፈ}}{tarafa}{remains}{To be left over after casting out or after a division.}
\GRow{\SA{ደመረ}}{dammara}{sum}{To add several numbers together.}
\GRow{\SA{ወሰከ}}{wassaka}{add}{To add one number to another. The word for the additions, \emph{tawsāk}, comes from it.}
\GRow{\SA{አእተተ}}{aʾtata}{remove}{To take away, mostly the one year that is not yet complete (passages 1, 2, 9, and 17).}
\GRow{\SA{ከፈለ}}{kafala}{divide}{To share a number into equal parts; the years of the world are divided into 4 (passages 9, 15, 18, and 38).}
\GRow{\SA{ፈረየ}}{faraya}{multiply}{Literally “to bear fruit” (passage 3). Of the ages of the sun in passage 57 it means to yield.}
\GRow{\SA{አልቦ}}{albo}{none}{Literally “there is not in it”: the word that stands where nothing remains, in place of a zero (passage 54).}
\GRow{\SA{ኢይወርድ}}{i-yəwarrəd}{does not go below}{Names the earliest possible date of a feast (passages 30, 31, 36, and 50).}
\GRow{\SA{ኢየዓዱ}}{i-yaʿaddu}{does not pass beyond}{Names the latest possible date of a feast (passages 30, 31, 36, and 50).}
\GGroup{The sky and the hours}
\GRow{\SA{ኆኅት}}{ḫoḫt}{gate}{One of the six openings on the eastern or western horizon through which sun, moon, and stars come and go; in the plural \emph{ḫawāḫəw} (passage 11).}
\GRow{\SA{ኬንትሮስ}}{kentros}{kentros}{A point on the horizon, from the Greek \emph{kentron}. Each gate has 60 (passage 11).}
\GRow{\SA{ኬክሮስ}}{kekros}{kekros}{The fifth part of an hour, 12 minutes, from the Greek \emph{kairos}. Sixty make the twelve hours from east to west (passages 11, 12, and 13).}
\GGroup{The fasts and feasts}
\GRow{\SA{ነነዌ}}{Nanawe}{Nineveh}{The fast that recalls the people of Nineveh in the Book of Jonah. It begins on a Monday, 69 days before Easter (passages 23, 31, 33, and 40).}
\GRow{\SA{በአተ፡ ጾም}}{baʾata ṣom}{entrance of the Fast}{The first day of the great Fast, a Monday, 14 days after Nineveh and 55 before Easter (passages 23, 24, 25, 33, and 34).}
\GRow{\SA{ደብረ፡ ዘይት}}{Dabra Zayt}{Mount of Olives}{The Sunday in the middle of the great Fast, 41 days after Nineveh and 28 before Easter (passages 23, 24, 33, 35, and 36).}
\GRow{\SA{ሆሣዕና}}{Hośāʿnā}{Hosanna}{Palm Sunday, 62 days after Nineveh and seven before Easter (passages 21, 33, and 35).}
\GRow{\SA{ቀዳም፡ ሥዑር}}{Qadām śəʿur}{Abolished Saturday}{Holy Saturday, the day before Easter and the only Saturday on which people fast (passage 7).}
\GRow{\SA{ፋሲካ}}{Fāsikā}{Easter}{The Sunday after the Paschal terminus, 69 days after Nineveh (passages 21, 23, 24, 33, 35, and 50).}
\GRow{\SA{ረክብ}}{rakb}{Assembly of the Priests}{A Wednesday, 24 days after Easter and 93 after Nineveh (passages 23, 24, 33, 35, and 36).}
\GRow{\SA{ዕርገት}}{ʿƏrgat}{Ascension}{A Thursday, the fortieth day of Easter, 108 days after Nineveh (passages 24, 33, 35, and 36).}
\GRow{\SA{በዐለ፡ ፵}}{baʿāla ʾarbəʿā}{Feast of the Forty Days}{Another name of the Ascension, the fortieth day of Easter (passage 23).}
\GRow{\SA{በዐለ፡ ፶}}{baʿāla ḫamsā}{Feast of the Fifty Days}{Pentecost, a Sunday, the fiftieth day of Easter, 118 days after Nineveh (passages 23, 24, 33, 35, and 36).}
\GRow{\SA{ምሕላ}}{məḥəllā}{Rogation}{The Wednesday after Pentecost, three days after it (passage 24).}
\GRow{\SA{ጾመ፡ ድኅነት}}{ṣoma dəḫnat}{Fast of Salvation}{The fast that begins on the Wednesday after Pentecost, 121 days after Nineveh (passages 27 and 33).}
\GRow{\SA{ጾመ፡ ሐዋርያት}}{ṣoma ḥawārəyāt}{Fast of the Apostles}{The fast that begins on the Monday after Pentecost, 119 days after Nineveh (passage 33).}
\GRow{\SA{ጾመ፡ አይሁድ}}{ṣoma Ayhud}{Fast of the Jews}{The Day of Atonement, nine days after the matqe (passages 5, 24, 27, and 36).}
\GRow{\SA{መጸለት}}{maṣallat}{Tabernacles}{The feast of booths, fourteen days after the matqe (passages 6, 24, 27, and 36).}
\GRow{\SA{ስብከተ፡ ገና}}{səbkata Gannā}{Preaching}{The Sunday from 7 to 13 Tāḫśāś, before the Nativity (passage 26).}
\GGroup{The months}
\GRow{\SA{መስከረም}}{Maskaram}{Maskaram}{First month. It begins on 11 or 12 September. Day 12 hours; the sun is in the fourth gate.}
\GRow{\SA{ጥቅምት}}{Ṭəqəmt}{Ṭəqəmt}{Second month, from 11 or 12 October. Day 11 hours; third gate.}
\GRow{\SA{ኅዳር}}{Ḫədār}{Ḫədār}{Third month, from 10 or 11 November. Day 10 hours; second gate.}
\GRow{\SA{ታኅሣሥ}}{Tāḫśāś}{Tāḫśāś}{Fourth month, from 10 or 11 December. Day 9 hours, the shortest; first gate.}
\GRow{\SA{ጥር}}{Ṭərr}{Ṭərr}{Fifth month, from 9 or 10 January. Day 10 hours; first gate.}
\GRow{\SA{የካቲት}}{Yakkātit}{Yakkātit}{Sixth month, from 8 or 9 February. Day 11 hours; second gate.}
\GRow{\SA{መጋቢት}}{Magābit}{Magābit}{Seventh month, from 10 March. Day 12 hours; third gate.}
\GRow{\SA{ሚያዝያ}}{Miyāzyā}{Miyāzyā}{Eighth month, from 9 April. Day 13 hours; fourth gate.}
\GRow{\SA{ግንቦት}}{Gənbot}{Gənbot}{Ninth month, from 9 May. Day 14 hours; fifth gate.}
\GRow{\SA{ሰኔ}}{Sane}{Sane}{Tenth month, from 8 June. Day 15 hours, the longest; sixth gate.}
\GRow{\SA{ሐምሌ}}{Ḥamle}{Ḥamle}{Eleventh month, from 8 July. Day 14 hours (the text has 10 by a slip); sixth gate.}
\GRow{\SA{ነሐሴ}}{Naḥase}{Naḥase}{Twelfth month, from 7 August. Day 13 hours; fifth gate.}
\GRow{\SA{ጳጉሜን}}{Pāgʷəmen}{Pāgʷəmen}{The five days after the twelfth month, from 6 September, and six every fourth year. The name comes from the Greek for added days.}
\GGroup{The days of the week}
\GRow{\SA{እሁድ}}{əḥud}{Sunday}{Number 1. A matqe on this day has the addition 7 for Nineveh.}
\GRow{\SA{ሰኑይ}}{sanuy}{Monday}{Number 2; addition for Nineveh 6.}
\GRow{\SA{ሠሉስ}}{śalus}{Tuesday}{Number 3; addition for Nineveh 5.}
\GRow{\SA{ረቡዕ}}{rabuʿ}{Wednesday}{Number 4, and the first in the count of the tentayon; addition for Nineveh 4.}
\GRow{\SA{ሐሙስ}}{ḥamus}{Thursday}{Number 5; addition for Nineveh 3.}
\GRow{\SA{ዓርብ}}{ʿarb}{Friday}{Number 6; addition for Nineveh 2.}
\GRow{\SA{ቀዳም}}{qadām}{Saturday}{Number 7; addition for Nineveh 8.}
\GGroup{Words of the tables}
\GRow{\SA{ዕለተ፡ ፍሥሕ}}{ʿəlata fəśḥ}{Day of the terminus}{The number of the weekday on which the Paschal terminus falls, from 1 for Sunday to 7 for Saturday.}
\GRow{\SA{ላቅ}}{lāq}{latest}{Beside a date: no later one is possible.}
\GRow{\SA{ነግህ}}{nagh}{morning}{The first hour of the day in the tables of shadows.}
\GRow{\SA{ቀትር}}{qatr}{noon}{The sixth hour, when the shadow is shortest.}
\GRow{\SA{ሰርክ}}{sark}{evening}{The tenth hour, “lesser,” and the eleventh, “greater.”}
\GRow{\SA{እሩይ}}{ʾəruy}{equal}{Said of two months in which the sun stands equally high.}
\GRow{\SA{ለባህቲቱ}}{la-bāḥtitu}{by itself}{Said of a month that has no equal, the one with the shortest days and the one with the longest.}

%% file: original.tex
\Or{\AtKey{oC01}}{\hyperlink{eC01}{\color{Ochre}1}}{\Leaf{4r}ነጽር፡ ለዝንቱ፡ መጽሐፍ፡ በዘተአምር፡ አበቅቴ፡ ትእኅዝ፡ ዓመተ፡ ዓለም፡ እስከ፡ ኀበ፡ ሀሎከ፡ ቦቱ ወትገድፍ፡ በበ፲ወ፱ዓመት፡ ዘውእቱ፡ ዓውደ፡ አበቅቴ፡ ወእምዝ፡ ተረፈከ፡ እም፲ወ፱ታአትት፡ እምኔሁ ፩ዓመተ፡ ወዓዲ፡ ትነሥእ እምኔሁ፡ እም፩፩ዓመት ፲ወ፩ዕለት፡ ወትዲምር፡ ኵሎ፡ አሐተኒ፡ ወትገድፍ፡ በበ፴ዘውእቱ፡ ዓውደ፡ ወርኅ፡ ወዘተረፈከ፡ እም፴ውእቱኒ ዓበቅቴ፡ ዘበትርጓሜሁ፡ ተረፈ፡ ዓመት፡ ወዓዲ፡ ኍልቍኒ፡ ይትበሀል፡ ወበቀዳማይ ዓመት፡ አልቦአበቅቴ፡ እስከ፡ አመ፡ ይትፌጸም፡ ውእቱ፡ ዓመት። ወይተርፉ፡ እምኔሁ፡ ፲ወ፩ዕለተት፡ ለካልዕ ዓመት፡ ዘይመጽእ፡}
\Or{\AtKey{oC02}}{\hyperlink{eC02}{\color{Ochre}2}}{ወአመ ከነ፡ አልቦ፡ አበቅቴ፡ አሜሃ፡ ይትሐሰብ፡ ሠርቀ፡ ሌሊት፡ በመዓልት፡ ወበመናፍቅ፡ ዘውእቱ፡ ሕፀፀ፡ ወርኅ፡ እስመ፡ ወርኅ፡ ያበርኅ፡ በበ፳ወወ፰ዕለታት፡ ወ፩ጊዜ፡ በበ፳ወ፱። ወለእመ፡ ኮነ፡ በ፳ወ፰አመ፳ወ፱ይከውን፡ ዕለተ፡ ጠፍዕ፡ ወለእመ፡ ኮነ፡ በ፳ወ፱አመ፡ ፴ይከውን፡ ዕለተ፡ ጠፍዕ። ኅፀፀ፡ ወርኅሰ፡ ይከውን፡ አመ፡ ፳ወ፱ሶበ፡ ይከውን፡ ዕለተ፡ ጠፍዕ፡ እስመ፡ ኢመልዓ፡ ፴ወባሕቱ፡ አመ፡ ፴ሁ፡ ይትወለድ፡ ካልዕ፡ ወርኅ፡ ወእለ፡ የሐፅፁ፡ ፮ በ፩ዓመት። ወለእመ፡ ኮነ አመ፴ሁ፡ ይከውን፡ ዕለተ ጠፍዕ፡ ኢይሰመይ፡ ኅፀፀ፡ እስመ፡ መልዓ፡ ፴ከመ መዋዕለ፡ ፀሐይ። ወበውእቱ፡ ዓመት፡ ይትወለድ፡ አበቅቴ፡ እምነሐሴ፡ ትገድፎ ወኢታመጽኦ፡ ኀበ፡ ፳ዓመት፡ እስመ፡ መጠነ፡ ኍልቁ፡ ወርኅ፡ ሕፁፅ፡ ልደተ፡ አበቅቴ፡ እም፰ለነሐሴ፡ ኢይውሕድ፡ ወእም፭ለጳጉሜ፡ ኢይበዝኅ፡ ወኢይተርፍ፡ በበ፲ወ፩ዕለት፡ እም፩፩ዓመት፡ እምእሉ፡ ፲ወ፰ዓመታት፡ እስመ፡ ለወርኅ፡ ኍልቁ፡ መዋዕለ፡ ዓመቱ \Leaf{4v}፫፻፶ወ፬ዕለት፡ ወለፀሐይ መዋዕሊሁ፡ ፫፻፷ወ፭ዕለት፡ እንበለ፡ ያብጽሕ፡ ፀሐይ፡ ዓውደ ዓመቱ፡ ይወጥን፡ ቦቱ፡ ወርኅ፡ ካልዓ፡ ዓመተ፡ እምቅድመ፡ ፲ወ፩ዕለት፡ ዘውእቶሙ፡ ፮ሕፀፀ፡ ወርኅ፡ ወ፭ጳጉሜን፡ ወከመዝ፡ ይከውን፡ በኵሉ፡ ዓመት፡ ወኪያሆሙ፡ ይሬስዩ፡ ተውሳከ፡ አበቅቴ፡ ወዘታአትት፡ ፩ዓመተ፡ ውእቱኬ፡ ዓመት፡ ዘሀሎከ፡ ቦቱ፡ ዘተወጥነ፡ እስመ፡ ኢሀለዎ፡ አሜሃ፡ ተውሳክ፡ ወኢተፈጸመ፡ ጸዕሙ። ትነሥእ፡ እምኔሁ፡ ፩፩ መናፍቀ፡ እም፪፪አውራኅ፡ እስከ፡ አመ፡ ይትፌጸም ወዝውእቱ፡ ሥርዓተ፡ አበቅቴ፡ ዘይከውን፡ ለዓለም።}
\Or{\AtKey{oC03}}{\hyperlink{eC03}{\color{Ochre}3}}{ከመ፡ ታእምር፡ ለእመ፡ ፈቀድከ፡ እምኀበ፡ ዘይመጽእ መጥቅዕ፡ እምድኅረ፡ ገደፍከ፡ ኵሎ፡ ዓመታተ፡ ዓለም፡ በበ፲ወ፱ወድኅረ፡ አዕተትከ፡ እምኔሁ፡ ፩ዓመተ፡ ትፈሪ፡ ኪያሁ፡ በበ፲ወ፱ዕለታት፡ ትዲምር፡ ኵሎ፡ ወተአምር፡ መጠነ፡ ኮነ፡ ወትገድፍ፡ በበ፴ ከመ፡ ቀዳሚ፡ ወዘተርፈ፡ እም፴ውእቱኬ፡ መጥቅዕ፡ ወትርጓሜ፡ ስሙ፡ ለመጥቅዕ፡ አስተጋባኢ፡ ብሂል፡ እስመ፡ በከመ፡ መጥቅዕ፡ ዘብርት፡ ወዘዕብን፡ ያስተጋብእ፡ ሰብአ፡ ከማሁኬ፡ ውእቱኒ፡ ያስተጋብእ፡ አጽዋማተ፡ ወበዓላተ፡ ዘኵሉ፡ ዓመት። ወይውዕል፡ ፲ወ፱ዕለት፡ ፲ወ፩ዕለት፡ እመስከረም፡ ወ፰ዕለት፡ እምጥቅምት፡ ወእሎንቱ፡ ፲ወ፱ዕለታተ፡ ይሬስዩ፡ ተውሳከ፡ ለአውጽኦ፡ መጥቅዕ፡ ዓዲ፡ ይቤሉ፡ ማዕከለ፡ መጥቅዕ፡ ዘኀለፈ፡ ወዘማዕከለ፡ መጥቅዕ፡ ዘይመጽእ፡ ይከውን፡ በበ፲ወ፱ዕለት፡ ቦጊዜ፡ በበ፵ወ፱ወይገድፉ፡ ፴ሁ፡ ወይተርፉ፡ ፲ወ፱ዕለታት፡ ወእሉ፡ ይከውኑ፡ ተውሳክ። ወዓዲ፡ ዓበቅቴ፡ ወመጥቅዕ፡ ኢይበዝኁ፡ ወኢይውህዱ፡ ፪ኢሆሙ፡ እም፴ወትረ።}
\Or{\AtKey{oC04}}{\hyperlink{eC04}{\color{Ochre}4}}{ዓዲ፡ ፍሥሕ፡ በሠርቀ፡ መዓልት፡ እም፳ወ፭ለመጋቢት፡ ኢይውህድ \Leaf{5r}ወእም፳ወ፫ለሚያዝያ፡ ኢይበዝኅ፡ ወበሠርቀ፡ ሌሊት፡ አመ፡ ፲ወ፬ወትረ፡ ይከውን፡}
\Or{\AtKey{oC05}}{\hyperlink{eC05}{\color{Ochre}5}}{ጾመ፡ አይሁድ፡ ብሂል፡ አመ ተሰይጠ፡ ዮሴፍ፡ ያዕቆብ፡ ፩ዕለተ፡ ጾመ፡ ወውእቶሙ፡ ያዕቆብ፡ አቡነ፡ ጾመ፡ እንዘ፡ ይብሉ፡ እምዓመት፡ ፩፩ዕለተ፡ ይጸውሙ}
\Or{\AtKey{oC06}}{\hyperlink{eC06}{\color{Ochre}6}}{በዓለ፡ መጸለት፡ ብሂል፡ በዓለ ምጽላል፡ በዓለ፡ ምጽላል፡ ብሂል፡ ጽላ፡ ጽላ፡ ብሂል፡ እግዚአብሔር፡ ለእስራኤል፡ እምቅንየተ፡ ፈርዖን፡ አመ፡ አውጽኦሙ ደመና፡ በላዕሌነ፡ ወበውስጥ ለሊሆሙኒ፡ እግዚአብሔር፡ ቅድመ፡ ለአበዊነ፡ ኂርውና፡ ገብረ፡ እግዚአብሔር፡ ዝክረ፡ ነገሩ፡ ከመ፡ ኢይትርፍ፡ እንዘ፡ ይብሉ፡ በውስጥ፡ ቍጽለ፡ ወበላዕለ፡ እምቤቶሙ፡ ወጺኦሙ፡ ፯ዕለተ፡ እንዘ፡ ይበልዑ፡ ወይሰትዩ፡ በዓለ፡ ይገብሩ።}
\Or{\AtKey{oC07}}{\hyperlink{eC07}{\color{Ochre}7}}{ፍሥሕ ብሂል፡ ፋሲካ፡ ብሂል፡ ፋሲካ፡ ብሂል፡ ፍልሰት፡ ፍልሰት፡ ብሂል፡ እምቅንየተ፡ ፈርዖን፡ ወጻዕነ ወፈለስነ፡ ወተሌለይነ፡ እንዘ፡ ይብሉ፡ አብዓሉ፡ ለለዕለቱ። እምሕማማት፡ ኢይወጽእ፡ ወእምቀዳም፡ ሥዑር፡ ኢይወጽእ፡ መንገለ፡ ፍሥሐ፡ እምክንያተ፡ ምንት፡ አይሁድ፡ ሌሉያን፡ እምኒነ፡ ሰቃልያነ፡ አምላክ፡ በውእቶሙ፡ ሐዘን፡ ዘለነ፡ ፍሥሐ፡ በዘለነ፡ ፍሥሐ፡ ዘውእቶሙ፡ ሐዘን፡ ምሑረ፡ ኦሪት፡ ውእቶሙ።}
\Or{\AtKey{oC08}}{\hyperlink{eC08}{\color{Ochre}8}}{፪ዕለተ፡ ጠቢባን፡ ብሂል፡ ጥንተ፡ ዕለተ፡ እሁድ፡ እሁድሃ፡ ወሰኑየ፡ አዕዲዎ፡ ሰሉስ፡ እስመ፡ ተናገረ፡ ፪ዕለተ፡ ጠቢባን፡ በእንተ፡ ተብሀለ፡ እግዚአብሔር፡ ከሠተ፡ ሎቱ፡ በሠሉስ፡ ሐሳብ።}
\Or{\AtKey{oC09}}{\hyperlink{eC09}{\color{Ochre}9}}{በዘተአምር፡ ጥንትዮን፡ ዘውእቱ፡ ጥንተ፡ ፀሐይ፡ ትእኅዝ፡ ዓመተ፡ ዓለም፡ እስከ፡ አመ፡ ትፈቅድ፡ ወትከፍሎ፡ ኀበ፡ ፬እድ፡ ለእመ፡ ተዓረየ፡ ክፍል፡ ወኢተረፈ፡ ትዲምር፡ ቦቱ፡ ፩እደ፡ እምካልዕ፡ መጠነ፡ ራብዒት፡ ወእመሰ፡ ቦቱ፡ ዘተርፈከ፡ ፩ዓመት፡ አው፡ ፪ታነብር፡ ባሕቲቶ፡ ወእምዝ፡ ትገድፍ፡ በበ፯፯ዘውእቱ፡ ዓውደ፡ ዕለት፡ እስከ፡ ትዌድዕ፡ ኵሎ፡ ፭ክፍለ፡ ወላዕለ፡ ዘተርፈ፡ እም፯ደምር፡ ቦቱ፡ ውእቱ፡ ተረፈ፡ ክፍል ዘአንበርከ፡ ወአዕትትት፡ እምኔሁ፡ ፩ወዘተርፈ፡ እም፯ጥ\Leaf{5v}ንትዮን፡}
\Or{\AtKey{oC10}}{\hyperlink{eC10}{\color{Ochre}10}}{ጥንትዮን፡ ዮሐንስ፡ በረቡዕ፡ አመ፡ ኮነ፡ ፩ጥንትዮን፡ እስመ፡ በይእቲ፡ ዕለት፡ ኮነ፡ ጥንተ ፍጥረቱ፡ ለፀሐይ፡ በምሴተ፡ ሠሉስ፡ ለጸቢሐ፡ ረቡዕ፡ በመንገለ፡ ምዕራብ፡ ዮሐንስ፡ አመ፡ ይከውን፡ ባሐሙስ፡ ፪ጥንትዮን፡ በዓርብ፡ ፫በቀዳም፡ ፬በእሁድ፡ ፭ሰኑይ፡ ፮በሠሉስ፡ ፯፡ ወተፈጸመ ምዕዋዲሁ፡ ወይትመየጥ፡ ኀበ፡ ዘቀዳሚ፡ ምሕዋሩ፡ በእንተዝ፡ ይግድፉ፡ በበ፯።}
\Or{\AtKey{oC11}}{\hyperlink{eC11}{\color{Ochre}11}}{ወካዕበ፡ ለእመ፡ ፈቀድከ፡ ታእምር፡ ዑደተ፡ ፀሐይ፡ ወዓውዱ። በ፮፡ ኀዋኅው፡ ፮አውራኅ፡ ወ፫ዕለተ፡ እንዘ፡ የሐውር፡ መንገለ፡ መስዕ፡ እንዘ፡ ይትመየጥ፡ መንገለ፡ አዜብ፡ ወይፌጽም፡ ፲ወ፪አውራኃ፡ ወ፭ዕለተ፡ በ፩ዓመት። ወሀለው፡ ፮ኀዋኅው፡ በበ፩፩ኀዋኅው፡ ሀለው፡ ፷፷ኬንትሮስ፡ ወሀለው፮ኀዋኅው፡ በምሥራቅ እለ፡ ይወጽኡ፡ ቦሙ፡ ፀሐይ፡ ወወርኅ፡ ወከዋክብት። ወ፮ኀዋኅው፡ በምዕራብ፡ እለ፡ የዓርቡ፡ ቦሙ፡ ወበ፩፩ኆኅት ሀለው፡ ፷፷ኬንትሮስ፡ እምሥራቅ፡ እስከ፡ ምዕራብ፡ ወበበ፩፩ኆኅት፡ ይበውዕ፡ ፀሐይ ፪፪ጊዜ፡ ውስተ፡ ቀዳሚ፡ ኆኅት፡ ዘሀሎ፡ በጽንፈ፡ አዜብ፡ ይበውዕ፡ በታኅሣሥ፡ ወበጥር፡ ወውስተ፡ ካልዕ፡ ኆኅት፡ በኅዳር፡ ወበየካቲት። ወውስተ፡ ሣልስ፡ ኆኅት፡ በጥቅምት፡ ወበመጋቢት፡ ወውስተ፡ ራብዕ፡ ኆኅት፡ በሚያዝያ፡ ወመስከረም። ወውስተ፡ ሐምስ፡ ኆኅት፡ በግንቦት ወበነሐሴ። ወውስተ፡ ሳድስ፡ ኆኅት፡ ዘሀሎ፡ በጽንፈ፡ መስዕ፡ በሰኔ፡ ወበሐምሌ። ከመዝ፡ የዓውድ፡ ወትረ፡ ወኢይወጽእ፡ እምዝንቱ፡ እስከ፡ ለዓለም። ወበ፩ኬንትሮስ፡ በ፺፩ዕለት፡ ፪ዕለት፡ ትውዕል፡ ባቲ፡ ወወርኅሰ፡ ይፌጽሞሙ፡ ለ፮ኀዋኅው በ፩ወርኅ፡ እንዘ፡ የሐውር፡ ግድመ፡ ወኢየሐውር፡ ርቱዓ፡ ከመ፡ ፀሐይ፡ በእንተዝ፡ ይፈጥን፡ ዑደተ፡ ፀሐይ፡ እምወርኅ፡ በመዓልት፡ ወበሌሊት፡ በባዓቱ፡ ኬክሮስ።}
\Or{\AtKey{oC12}}{\hyperlink{eC12}{\color{Ochre}12}}{ወለእመ፡ ፈቀድከ፡ ታእምር፡ ኍልቁ፡ ኬክሮስ፡ ዘበትርጓሜሁ፡ ዐቢይ፡ ክፍል፡ ሰዓት፡ ዘመዓልት፡ \Leaf{6r}ወዘሌሊት። ወኍላቌሁኒ፡ እምሥራቅ፡ እስከ፡ ምዕራብ፡ ፷ ወየሐውሩ፡ ቦቱ፡ ፀሐይ፡ ወወርኅ፡ ወከዋክብት፡ ወትረ፡ ወይፌጽምዎ፡ ዘበበ፩፩ዕለት፡ ወፆታ፡ ክፍሉሂ፡ ከመዝ፡ ውእቱ፡ ፭ኬክሮስ፡ ፩ሰዓት፡ ውእቱ፡ ወ፲ኬክሮስ፡ ፪ሰዓት፡ ፲ወ፭ኬክሮስ፡ ፫ሰዓት፡ ፳ኬክሮስ፡ ፬ሰዓት፡ ፳ወ፭ኬክሮስ፡ ፭ሰዓት፡ ፴ኬክሮስ፡ ፮ሰዓት፡ ፴ወ፭ኬክሮስ፡ ፯ሰዓት፡ ፵ኬክሮስ፡ ፰ሰዓት፡ ፵፭ኬክሮስ፡ ፱ሰዓት፡ ፶ኬክሮስ፡ ፲ሰዓት፡ ፶፭ኬክሮስ፡ ፲ወ፩ሰዓት፡ ፷ኬክሮስ፡ ፲ወ፪ሰዓት፡ በመዓልት ወበሌሊት፡ ከመዝ፡ ውእቱ።}
\Or{\AtKey{oC13}}{\hyperlink{eC13}{\color{Ochre}13}}{ወካልዕታ፡ ፆታ፡ ክፍልሂ፡ ጊዜ፡ ይትወለድ፡ ወርኅ፡ እንዘ፡ የዓርብ፡ ፀሐይ፡ ያስተርኢ፡ ወርኅ፡ እምድኅሬሁ፡ በ፬ኬክሮስ፡ ወያበርህ፡ በይእቲ፡ ዕለት፡ ፩፩እደ፡ እም፲ወ፭እደ፡ ብርሃነ፡ ዚአሁ፡ ወ፲እምብርሃነ፡ ፀሐይ፡ ፻ወ፭፻እደ። ወበሣኒታ ዕለት፡ ይርኅቅ፡ እምፀሐይ፡ ወያስተርኢ፡ በ፰ኬክሮስ፡ ወያበርህ፡ ፪እደ፡ እምነ፡ ፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፺ወ፰ብርሃነ፡ ፀሐይ፡ ወበሣልስ፡ ዕለት፡ በ፲ወ፪ኬክሮስ፡ ወያበርህ፡ ፫እደ፡ እም፲ወ፭እደብርሃኑ፡ ወ፩እደ፡ እም፺ወ፩ብርሃነ፡ ፀሐይ፡ ወበራብዕ፡ ዕለት፡ በ፲ወ፮ኬክሮስ፡ ወያበርህ፡ ፬እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፹ወ፬እደ፡ ፀሐይ። ወበሐምስ፡ ዕለት፡ ያስተርኢ፡ በ፳ኬክሮስ፡ ወያበርህ፡ ፭እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፸ወ፯እደ፡ ፀሐይ። ወበሳድስ፡ ዕለት፡ ያስተርኢ በ፳ወ፬ኬክሮስ፡ ወያበርህ፡ ፮እደእም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፸ብርሃነ፡ ፀሐይ። ወበሳብዕ፡ ዕለት፡ ያስተርኢ፡ በ፳፰ኬክሮስ፡ ወያበርህ፡ ፯እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፷ወ፫እደ፡ ፀሐይ። ወበሳምን፡ ዕለት፡ ያስተርኢ፡ በ፴ወ፪ኬክሮስ፡ ያበርህ፡ ፰እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፶ወ፮እደ፡ ፀሐይ። ወበታስዕ፡ ዕለት፡ ያስተርኢ፡ በ፴፮ኬክሮስ፡ ወያበርህ፡ ፱እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፴ወ፱እደ፡ ፀሐይ። በ፲ዕለት፡ ያስተርኢ፡ በ፵\Leaf{6v}ኬክሮስ፡ ወያበርህ፡ ፲እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፵ወ፪እደ፡ ፀሐይ፡ ወበ፲ወ፩ዕለት፡ ያስተርኢ፡ በ፵ወ፬ኬክሮስ፡ ወያበርህ፡ ፲ወ፩እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ እም፴ወ፭እደ፡ ፀሐይ። ወበ፲ወ፪ዕለት፡ ያስተርኢ፡ በ፵ወ፰ኬክሮስ፡ ወያበርህ፡ ፲ወ፪እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፳፰ብርሃነ፡ ፀሐይ። ወበ፲ወ፫ዕለት፡ ያስተርኢ፡ በ፶ወ፪ኬክሮስ፡ ወያበርህ፡ ፲ወ፫እደ፡ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፳ወ፬እደ፡ ፀሐይ፡ ወበ፲ወ፬ዕለት፡ ያስተርኢ፡ በ፶ወ፮ኬክሮስ፡ ወያበርህ፡ ፲ወ፬እደ እም፲ወ፭እደ፡ ብርሃኑ፡ ወ፩እደ፡ እም፲ወ፬እደ፡ ፀሐይ። ወበ፲ወ፭ዕለት፡ ያስተርኢ፡ በ፷ኬክሮስ፡ ይፌጽም፡ ወይመልዕ፡ ኵሎ፡ ብርሃኑ፡ ወያበርህ፡ ፩እደ፡ እም፮ብርሃነ፡ ፀሐይ፡ እንዘ፡ የዓርብ፡ ፀሐይ፡ ያስተርኢ፡ ወርኅ፡ በምሥራቅ፡ በይእቲ፡ ዕለት፡ ያስተርኢ፡ ጽልመት፡ ውስተ፡ ኵሉ፡ ዓለም፡ በምሴት፡ ወበጽባሕ።}
\Or{\AtKey{oC14}}{\hyperlink{eC14}{\color{Ochre}14}}{ወካዕበ፡ በዘተአምር፡ ሰንበተ፡ ክርስቲያን፡ ወዕለተ፡ በዓል፡ ዘኀለፈ፡ ወዘይመጽእ፡ ትእኅዝ፡ ጥንትዮን፡ ዘውእቱ፡ ዓመት፡ ወሠርቀ፡ መዓልት፡ ኀበ ዘበጽሐከ፡ ወርኅ፡ ወ፪፪ዕለታት፡ እም፩፩ወርኅ፡ እለ፡ ኀለፉ፡ ዘውእቱ፡ አውራኅ፡ ዘይተርፉ እም፴ሶበ፡ ትገድፍ፡ በበ፯ወ፪ዕለተ፡ ጠቢባን፡ ወ፬ዕቲሆሙ፡ ትገድፍ፡ በበ፯፯ለእመ፡ ተርፈ፡ ፩እሁድ፡ ወ፪አመ፡ ይተርፍ፡ ሰኑይ፡ ወ፫ሠሉስ፡ ወ፬ረቡዕ፡ ወ፭ሐሙስ፡ ወ፮ዓርብ፡ ወ፯ቀዳም፡ ወካዕበ፡ ይገብዕ፡ ኀበ፡ ዘቀዳሚ።}
\Or{\AtKey{oC15}}{\hyperlink{eC15}{\color{Ochre}15}}{ለእመ፡ ፈቀድከ፡ ታእምር፡ ዕለተ፡ ዮሐንስ፡ ዘውእቱ፡ ጥንተ፡ ዕለት፡ ወኪያሁ፡ ዓዲ፡ ይብልዎ፡ ሠርቀ፡ ቲቶ፡ ትእኅዝ፡ ዓመተ፡ ዓለም፡ እስከ፡ ኀበ፡ ሀሎከ፡ ወትከፍሎ፡ ኀበ፡ ፬እድ፡ ወመጠነ፡ ራብዒቱ፡ ትዌስክ፡ ዲቤሁ፡ ፩እደ፡ ወትገድድፍ ኵሎ፡ በበ፯ወላዕለ፡ ዘተርፈ፡ እም፯ወስክ፡ ቦቱ፡ ፪ዕለተ፡ ወውእቱኬ፡ ዕለተ፡ ዮሐንስ። ወለእመ ኮነ፡ ፩እሁድ፡ ወ፪ሰኑይ፡ ከማሁ እስከ፡ ቀዳም።}
\Or{\AtKey{oC16}}{\hyperlink{eC16}{\color{Ochre}16}}{ወካዕበ፡ ለእመ፡ ፈቀድከ፡ ታእምር፡ እም\Leaf{7r}ኀበ፡ ይመጽእ፡ ወዘከመ፡ ይከውን፡ ክፍለ፡ ሐምሳይ፡ እድ፡ ዘይትዌሰክ፡ ላዕለ፡ ኍልቍ ፬መክፈልታት፡ ዓመታት፡ ተብህለ፡ እስመ፡ ለመዋዕለ፡ ፩ዓመት፡ ዘውእቱ፡ ፫፻፷ወ፭ሶበ፡ ትገድፎ በበ፯ትተርፍ፡ አሐቲ፡ ዕለት። ወይእቲ፡ ዕለተ፡ ምርያ ዘውእቱ፡ ዓዋዲት፡ ወበ፫ዓመት፡ ይተርፉ፡ ፫ዕለታት፡ ወእመ፡ ኮነ፡ ፮ጳጉሜን፡ በ፬ዓመት፡ ይተርፉ፡ ፪ዕለታት። ወአሜሃ፡ ይሰመይ፡ ሰግር። ወእሉ፡ እለ፡ ይተርፉ፡ ይከውኑ፡ ፭ዕለታት፡ ወያበጽሐሙ፡ ለለ፩እምኔሆሙ፡ ለ፭እድ፡ በበ፩ዕለት፡ ዕሩየ። ወበ፰ዓመት፡ ይተርፉ፡ ፲ዕለታት፡ ወይበጽሕዎሙ፡ በበ፪ ወበበ፵ዓመት፡ ይተርፉ፡ ፶ዕለታት፡ ወይከውኑ፡ በበ፲ወበ፹ዓመት፡ ይተርፉ፡ ፻ዕለታት። ወእምዝንቱኒ፡ ይበጽሐሙ፡ ፭እድ፡ በ፳ዕለት። ወከመዝ፡ ይከውን፡ እስከ፡ ለዓለም፡ ወትረ።}
\Or{\AtKey{oC17}}{\hyperlink{eC17}{\color{Ochre}17}}{ወዘኒ፡ ዘተአትት፡ ፩እምእለ፡ ተርፉ፡ ዝውእቱ፡ እስመ፡ በቀዳማይ፡ ዓመቱ፡ ለአዳም፡ አመ፡ ፈጠረ፡ እግዚአብሔር፡ ዓለመ፡ እንዘ፡ ይትዌጠን፡ ቀመር፡ ዘበትርጓሜሁ፡ መስፈርት፡ ብሂል፡ ኀበዝ፡ ገጽ፡ ዘውእቱ፡ ፭፻፴ወ፪ዓመት፡ አሜሃ፡ ሠረቀ፡ መስከረም፡ ዘረሰዩ ቦቱ፡ ግብፃውያን፡ ዓውደ፡ ዓመቶሙ፡ በእንተ፡ ዘኮነ፡ ዕሩየ፡ መዓልቱ፡ ፲ወ፪ሰዓት፡ ወሌሊቱ፡ ፲ወ፪ኮነ፡ በዕለተ፡ ሠሉስ። ወእምይእቲ፡ ዕለት፡ እንዘ፡ ትእኅዝ፡ ኍልቈ፡ ዕለት፡ ዘኵሉ፡ ዓመተ፡ ዓለም፡ ትበጽሕ፡ እስከ፡ አመ፡ ትፈቅድ። ወሶበ፡ ትገድፎ፡ ለዝኩ፡ ጥንተ፡ ቀመር፡ ከመ ይኩን፡ ጥንተ፡ ፀሐይ፡ አመ፡ ሣኒታሁ፡ በዕለተ፡ ረቡዕ። ዓዲ፡ ይቤሉ፡ ዘተወጥነ፡ ዓመት፡ ይእዜ፡ ኪያሁ፡ ያአትቱ፡ በእንተ፡ ዘኢተፈጸመ፡ ወእሉኒ፡ ፪ዕለታት፡ ዘይትዌሰኩ፡ ለረኪበ፡ ዕለተ፡ ዮሐንስ፡ እሉ፡ እሙንቱ፡ ዘቀደሙ፡ እምዕለተ፡ ቀመር፡ ዘውእቶሙ፡ ዕለተ፡ እ\Leaf{7v}ሁድ፡ ወሰኑይ፡ ወእንዘ፡ ተሐሥሥ፡ ጥንተ፡ ዕለት፡ ትገብዕ፡ ወታመጽኦሙ፡ ለ፪ኤሆሙ፡ ወትዌስኮሙ፡ ላዕለ፡ ዕለተ፡ ሠሉስ፡ ዘተወጥነ፡ ቦቱ፡ ቀመር ወትብል፡ ዮም፡ በዛቲ፡ ዕለት፡ ፫ዕለተ፡ ዮሐንስ፡ ወ፩ዕለተ፡ ቀመር፡ ወ፯ጥንትዮን፡ ዘኵሉ፡ ዓመታት።}
\Or{\AtKey{oC18}}{\hyperlink{eC18}{\color{Ochre}18}}{ወለእመ፡ ፈቀድከ፡ ታእምር፡ ዓመተ፡ ወንጌላውያን፡ ትከፍሎ፡ ለዓመተ፡ ዓለም፡ ኀበ፡ ፬እድ፡ ለእመ፡ ተዓረየ፡ ክፍል፡ ወኢተረፈ፡ አሜሃ፡ ዮሐንስ፡ ይከ፡ ወጳጉሜሂ፡ ፮ወለእመ፡ ተረፈ፡ ፩ማቴዎስ፡ ወጳጉሜን፡ ፭፡ ወለእመ፡ ተረፈ፡ ፪ማርቆስ፡ ወጳጉሜን፡ ፭፡ ወለእመ፡ ተፈ፡ ፫ሉቃስ፡ ወጳጉሜን፡ ፭፡ ወ፫ይታለዉ፡ በበ፭።}
\Or{\AtKey{oC19}}{\hyperlink{eC19}{\color{Ochre}19}}{ወካዕበ፡ ለእመ፡ ፈቀድከ፡ ከመ፡ ታእምር፡ ዘይነውኅ፡ መዓልት፡ ወሌሊት፡ ወርኃ፡ መስከረም፡ ፲ወ፪መዓልቱ፡ ወሌሊቱ፡ ዕሩይ። ጥቅምት፡ ፲ወ፩መዓልቱ፡ ፲ወ፫ሌሊቱ። ኅዳር፡ ፲መዓልቱ፡ ፲ወ፬ሌሊቱ፡ ታኅሣሥ፡ ፱መዓልቱ፡ ፲ወ፭ሌሊቱ ጥር፡ ፲መዓልቱ፡ ፲ወ፬ሌሊቱ፡ የካቲት፡ ፲ወ፩መዓልቱ፡ ፲ወ፫ሌሊቱ፡ መጋቢት፡ ፲ወ፪መዓልቱ፡ ወሌሊቱ፡ ዕሩይ፡ ሚያዝያ፡ ፲ወ፫መዓልቱ፡ ፲ወ፩ሌሊቱ፡ ግንቦት፡ ፲ወ፬መዓልቱ፡ ፲ሌሊቱ፡ ሰኔ፡ ፲ወ፭መዓልቱ፡ ፱ሌሊቱ፡ ሐምሌ፡ ፲መዓልቱ፡ ፲ሌሊቱ፡ ነሐሴ፡ ፲ወ፫መዓልቱ፡ ፲ወ፩ሌሊቱ፡ ጳጉሜን።}
\Or{\AtKey{oC20}}{\hyperlink{eC20}{\color{Ochre}20}}{በሰንበታተ ሰንበታት፡ በ፺ወ፩ዕለት፡ ትረክብ፤ ቅዱስ፡ ዮሐንስ፡ ለእመ፡ ኮነ፡ በሠሉስ፡ አኅዝ፡ ፳ወ፬፡ እመስከረም፡ በረቡዕ፡ ፳ወ፭፡ በሐሙስ፡ ፳ወ፮፡ በዓርብ፡ ፳፯በቀዳም፡ ፳ወ፰ በእሁድ፡ ፳ወ፱በሰኑይ፡ ፴ እምወርኅ፡ ዘተዓቢ፡ ፀሐይ፡ በ፩ዕለት፡ ፶ወ፪፡ ወ፴[…]ወ፩ኬክሮስ፡}
\TabRow{\hss \TabPiece{164.00mm}{\SA{\Leaf{8r} years 1 to 38}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{16.73mm}>{\raggedleft\arraybackslash}p{6.75mm}>{\raggedleft\arraybackslash}p{11.67mm}>{\raggedleft\arraybackslash}p{11.30mm}>{\raggedleft\arraybackslash}p{9.77mm}>{\raggedleft\arraybackslash}p{12.18mm}>{\raggedleft\arraybackslash}p{10.15mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.82mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{8.51mm}>{\raggedleft\arraybackslash}p{7.86mm}>{\raggedleft\arraybackslash}p{10.76mm}>{\raggedleft\arraybackslash}p{7.82mm}}{\toprule \TabHead{\SA{ዓውደ፡ ቀመር}} &  & \TabHead{\SA{ዕለተ መጥቅዕ}} & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ረቡዕ ማቴዎ} & \SA{አልቦ} & \SA{፭} & \SA{፲፯} & \SA{፲} & \SA{፮} & \SA{፲፪} &  & \SA{ቀዳ ዮሐ} & \SA{አልቦ} & \SA{፩} & \SA{፳፩} & \SA{፲} & \SA{፪} & \SA{፲፮}\\
\SA{ሐሙስ ማርቆ} & \SA{፲፩} & \SA{፪} & \SA{፱} & \SA{፳፱} & \SA{፫} & \SA{፬} &  & \SA{እሁ ማቴ} & \SA{፲፩} & \SA{፭} & \SA{፮} & \SA{፳፱} & \SA{፮} & \SA{፩}\\
\SA{ዓርብ ሉቃስ} & \SA{፳፪} & {}\SA{[፩]} & \SA{፲፰ [፳፱]} & \SA{፲፰} & \SA{፪} & \SA{፳፬} &  & \SA{ሰኑይ ማር} & \SA{፳፪} & \SA{፬} & \SA{፳፮} & \SA{፲፰} & \SA{፭} & \SA{፳፩}\\
\SA{እሁድ ዮሐ} & \SA{፫} & \SA{፩ [፮]} & \SA{፲፫} & \SA{፯} & \SA{፯} & \SA{፰} &  & \SA{ስሉስ ሉቃ} & \SA{፫} & \SA{፩} & \SA{፲፰} & \SA{፯} & \SA{፪} & \SA{፲፫}\\
\SA{ሰኑይ ማቴዎስ} & \SA{፲፬} & \SA{፮ [፫]} & \SA{፭} & \SA{፳፮} & \SA{፬} & \SA{፴} &  & \SA{ሐሙ ዮሐ} & \SA{፲፬} & \SA{፮} & \SA{፪} & \SA{፳፮} & \SA{፯} & \SA{፳፯}\\
\SA{ሠሉስ ማርቆ} & \SA{፳፭} & \SA{፪} & \SA{፳፭} & \SA{፲፭} & \SA{፫} & \SA{፳} &  & \SA{ዓር ማቴ} & \SA{፳፭} & \SA{፭} & \SA{፳፪} & \SA{፲፭} & \SA{፮} & \SA{፲፯}\\
\SA{ረቡዕ ሉቃስ} & \SA{፮} & \SA{፮} & \SA{፲} & \SA{፬} & \SA{፯} & \SA{፭} &  & \SA{ቀዳ ማር} & \SA{፮} & \SA{፪} & \SA{፲፬} & \SA{፬} & \SA{፫} & \SA{፱}\\
\SA{ዓርብ ዮሐንስ} & \SA{፲፯} & \SA{፮} & \SA{፳፱} & \SA{፳፫} & \SA{፯} & \SA{፳፬} &  & \SA{እሁድ ሉቃ} & \SA{፲፯} & \SA{፩} & \SA{፬} & \SA{፳፫} & \SA{፪} & \SA{፳፱}\\
\SA{ቀዳም ማቴዎ} & \SA{፳፰} & \SA{፫} & \SA{፳፩} & \SA{፲፪} & \SA{፬} & \SA{፲፮} &  & \SA{ሠሉ ዮሐ} & \SA{፳፰} & \SA{፮} & \SA{፲፰} & \SA{፲፪} & \SA{፯} & \SA{፲፫}\\
\SA{እሁድ ማርቆ} & \SA{፱} & \SA{፯} & \SA{፲፫} & \SA{፩} & \SA{፩} & \SA{፰} &  & \SA{ረቡ ማቴ} & \SA{፱} & \SA{፫} & \SA{፲} & \SA{፩} & \SA{፬} & \SA{፭}\\
\SA{ሰኑይ ሉቃስ} & \SA{፳} & \SA{፮} & \SA{፳፮} & \SA{፳} & \SA{፯} & \SA{፳፩} &  & \SA{ሐሙ ማር} & \SA{፳} & \SA{፪} & \SA{፴} & \SA{፳} & \SA{፫} & \SA{፳፭}\\
\SA{ረቡዕ ዮሐንስ} & \SA{፩} & \SA{፬} & \SA{፲፯} & \SA{፱} & \SA{፭} & \SA{፲፪} &  & \SA{ዓርብ ሉቃ} & \SA{፩} & \SA{፮} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፲}\\
\SA{ሐሙስ ማቴዎ} & \SA{፲፪} & \SA{፩} & \SA{፱} & \SA{፳፰ ጋ} & \SA{፪} & \SA{፬} &  & \SA{እሁ ዮሐ} & \SA{፲፪} & \SA{፬} & \SA{፮} & \SA{፳፰} & \SA{፭} & \SA{፩}\\
\SA{ዓርብ ማርቆ} & \SA{፳፫} & \SA{፯} & \SA{፳፱} & \SA{፲፯} & \SA{፩} & \SA{፳፬} &  & \SA{ሰኑይ ማቴ} & \SA{፳፫} & \SA{፫} & \SA{፳፮} & \SA{፲፯} & \SA{፬} & \SA{፳፩}\\
\SA{ቀዳም ሉቃስ} & \SA{፬} & \SA{፬} & \SA{፲፬} & \SA{፮} & \SA{፭} & \SA{፱} &  & \SA{ሠሉ ማር} & \SA{፬} & \SA{፯} & \SA{፲፰} & \SA{፮} & \SA{፩} & \SA{፲፫}\\
\SA{ሰኑይ ዮሐንስ} & \SA{፲፭} & \SA{፪} & \SA{፭} & \SA{፳፭ ጋ} & \SA{፪፡፫ [፫]} & \SA{፴} &  & \SA{ረቡ ሉቃ} & \SA{፲፭} & \SA{፬} & \SA{፫} & \SA{፳፭ ጋ} & \SA{፭} & \SA{፳፰ ጋ}\\
\SA{ሠሉስ ማቴዎ} & \SA{፳፮} & \SA{፩} & \SA{፳፭} & \SA{፲፬} & \SA{፪} & \SA{፳} &  & \SA{ዓርብ ዮሐ} & \SA{፳፮} & \SA{፬} & \SA{፳፪} & \SA{፲፬} & \SA{፭} & \SA{፲፯}\\
\SA{ረቡዕ ማርቆስ} & \SA{፯} & \SA{፭} & \SA{፲} & \SA{፫} & \SA{፮} & \SA{፭} &  & \SA{ቀዳ ማቴ} & \SA{፯} & \SA{፩} & \SA{፲፬} & \SA{፫} & \SA{፪} & \SA{፱}\\
\SA{ሐሙስ ሉቃስ} & \SA{፲፰} & \SA{፬} & \SA{፴} & \SA{፳ [፳፪]} & \SA{፭} & \SA{፳ [፳፭]} &  & \SA{እሁ ማር} & \SA{፲፰} & \SA{፯} & \SA{፬} & \SA{፳፪} & \SA{፩} & \SA{፳፱}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{\Leaf{8v} years 39 to 76}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{27.01mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{7.10mm}>{\raggedleft\arraybackslash}p{7.28mm}>{\raggedleft\arraybackslash}p{7.97mm}>{\raggedleft\arraybackslash}p{9.23mm}>{\raggedleft\arraybackslash}p{14.85mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{16.73mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{7.28mm}>{\raggedleft\arraybackslash}p{7.86mm}>{\raggedleft\arraybackslash}p{7.23mm}>{\raggedleft\arraybackslash}p{6.70mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ሰኑይ ሉቃ} & \SA{አልቦ} & \SA{፫} & \SA{፲፱} & \SA{፲} & \SA{፬} & \SA{፲፬} &  & \SA{ሐሙ ማር} & \SA{አልቦ} & \SA{፮} & \SA{፲፮} & \SA{፲} & \SA{፯} & \SA{፲፩}\\
\SA{ረቡ ዮሐንስ} & \SA{፲፩} & \SA{፩} & \SA{፲} & \SA{፳፱} & \SA{፪} & \SA{፭} &  & \SA{ዓርብ ሉቃ} & \SA{፲፩} & \SA{፫} & \SA{፰} & \SA{፳፱} & \SA{፬} & \SA{፫}\\
\SA{ሐሙስ ማቴ} & \SA{፳፪} & \SA{፯} & \SA{፴} & \SA{፲፰} & \SA{፩} & \SA{፳፭} &  & \SA{እሁ ዮሐ} & \SA{፳፪} & \SA{፫} & \SA{፳፯} & \SA{፲፰} & \SA{፬} & \SA{፳፪}\\
\SA{ዓርብ ማርቆ} & \SA{፫} & \SA{፮ [፬]} & \SA{፲፭} & \SA{፯} & \SA{፭} & \SA{፲} &  & \SA{ሰኑይ ማቴ} & \SA{፫} & \SA{፯} & \SA{፲፱} & \SA{፯} & \SA{፩} & \SA{፲፬}\\
\SA{ቀዳም ሉቃስ} & \SA{፲፬} & \SA{፩} & \SA{፯} & \SA{፳፮} & \SA{፪} & \SA{፪} &  & \SA{ሠሉ ማር} & \SA{፲፬} & \SA{፬} & \SA{፬} & \SA{፳፮ ጋ} & \SA{፭} & \SA{፳፱}\\
\SA{ሰኑይ ዮሐን} & \SA{፳፭} & \SA{፩} & \SA{፳፮} & \SA{፲፭} & \SA{፪} & \SA{፳፩} &  & \SA{ረቡ ሉቃስ} & \SA{፳፭} & \SA{፫} & \SA{፳፬} & \SA{፲፭} & \SA{፬} & \SA{፲፱}\\
\SA{ሠሉስ ማቴ} & \SA{፮} & \SA{፭} & \SA{፲፩} & \SA{፬} & \SA{፮} & \SA{፮} &  & \SA{ዓርብ ዮሐ} & \SA{፮} & \SA{፩} & \SA{፲፭} & \SA{፬} & \SA{፪} & \SA{፲}\\
\SA{ረቡ ማርቆስ} & \SA{፲፯} & \SA{፬} & \SA{፩} & \SA{፳፫} & \SA{፭} & \SA{፳፮} &  & \SA{ቀዳ ማቴ} & \SA{፲፯} & \SA{፯} & \SA{፭} & \SA{፳፫} & \SA{፩} & \SA{፴}\\
\SA{እሙስ [ሐሙስ] ሉቃስ} & \SA{፳፰} & \SA{፩} & \SA{፳፫} & \SA{፲፪} & \SA{፪} & \SA{፲፰} &  & \SA{እሁድ ማር} & \SA{፳፰} & \SA{፬} & \SA{፳} & \SA{፲፪} & \SA{፭} & \SA{፲፭}\\
\SA{ቀዳም ዮሐን} & \SA{፱} & \SA{፮} & \SA{፯} & \SA{፴ [፩]} & \SA{፯} & \SA{፪} &  & \SA{ሰኑይ ሉቃ} & \SA{፱} & \SA{፩} & \SA{፲፪} & \SA{፩} & \SA{፪} & \SA{፯}\\
\SA{እሁድ ማቴ} & \SA{፳} & \SA{፭} & \SA{፳፯} & \SA{፳} & \SA{፮} & \SA{፳፪} &  & \SA{ረቡዕ ዮሐን} & \SA{፳} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፪} & \SA{፳፮}\\
\SA{ሰኑይ ማርቆ} & \SA{፩} & \SA{፪} & \SA{፲፱} & \SA{፱} & \SA{፫} & \SA{፲፬} &  & \SA{ሐሙስ ማቴዎ} & \SA{፩} & \SA{፭} & \SA{፲፮} & \SA{፱} & \SA{፮} & \SA{፲፩}\\
\SA{ሠሉስ ሉቃስ} & \SA{፲፪} & \SA{፮} & \SA{፬} & \SA{፳፰ ጋ} & \SA{፯} & \SA{፳፰ ጋ [፳፱]} &  & \SA{ዓርብ ማር} & \SA{፲፪} & \SA{፪} & \SA{፰} & \SA{፳፰} & \SA{፫} & \SA{፫}\\
\SA{ሐሙ ዮሐን} & \SA{፳፫} & \SA{፮} & \SA{፳፫} & \SA{፲፯} & \SA{፯} & \SA{፲፰} &  & \SA{ቀዳም ሉቃስ} & \SA{፳፫} & \SA{፩} & \SA{፳፰} & \SA{፲፯} & \SA{፪} & \SA{፳፫}\\
\SA{ዓርብ ማቴዎ} & \SA{፬} & \SA{፫} & \SA{፲፭} & \SA{፮} & \SA{፬} & \SA{፲} &  & \SA{ሰኑይ ዮሐን} & \SA{፬} & \SA{፮} & \SA{፲፪} & \SA{፮} & \SA{፯} & \SA{፯}\\
\SA{ቀዳም ማርቆ} & \SA{፲፭} & \SA{፯} & \SA{፯} & \SA{፳፭} & \SA{፩} & \SA{፪} &  & \SA{ሠሉ ማቴ} & \SA{፲፭} & \SA{፫} & \SA{፬} & \SA{፳፭} & \SA{፬} & \SA{፳፱}\\
\SA{እሁድ ሉቃስ} & \SA{፳፮} & \SA{፮} & \SA{፳} & \SA{፲፬} & \SA{፯} & \SA{፲፭} &  & \SA{ረቡዕ ማር} & \SA{፳፮} & \SA{፪} & \SA{፳፬} & \SA{፲፬} & \SA{፫} & \SA{፲፱}\\
\SA{ሠሉስ ዮሐን} & \SA{፯} & \SA{፬} & \SA{፲፩} & \SA{፫} & \SA{፭} & \SA{፮} &  & \SA{ሐሙ ሉቃ} & \SA{፯} & \SA{፮} & \SA{፱} & \SA{፫} & \SA{፯} & \SA{፬}\\
\SA{ረቡ ማቴዎስ} & \SA{፲፰} & \SA{፫} & \SA{፩} & \SA{፳፪} & \SA{፬} & \SA{፳፮} &  & \SA{ቀዳ ዮሐ} & \SA{፲፰} & \SA{፮} & \SA{፳፰} & \SA{፳፪} & \SA{፯} & \SA{፳፫}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{\Leaf{10r} years 77 to 114}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.55mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{10.30mm}>{\raggedleft\arraybackslash}p{10.79mm}>{\raggedleft\arraybackslash}p{12.98mm}>{\raggedleft\arraybackslash}p{6.70mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.92mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{10.30mm}>{\raggedleft\arraybackslash}p{11.91mm}>{\raggedleft\arraybackslash}p{12.98mm}>{\raggedleft\arraybackslash}p{11.16mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{እሁድ ማቴ} & \SA{አልቦ} & \SA{፪} & \SA{፳} & \SA{፲} & \SA{፫} & \SA{፲፭} &  & \SA{ረቡ ዮሐ} & \SA{አልቦ} & \SA{፭} & \SA{፲፯} & \SA{፲} & \SA{፮} & \SA{፲፪}\\
\SA{ሰኑይ ማርቆ} & \SA{፲፩} & \SA{፮} & \SA{፭} & \SA{፲፱ [፳፱]} & \SA{፯} & \SA{፴} &  & \SA{ሐሙ ማቴ} & \SA{፲፩} & \SA{፪} & \SA{፱} & \SA{፳፰ [፳፱]} & \SA{፫} & \SA{፬}\\
\SA{ሠሉስ ሉቃስ} & \SA{፳፪} & \SA{፭} & \SA{፳፭} & \SA{፲፰} & \SA{፮} & \SA{፳} &  & \SA{ዓር ማር} & \SA{፳፪} & \SA{፩} & \SA{፳፱} & \SA{፲፰} & \SA{፪} & \SA{፳፬}\\
\SA{ሐሙ ዮሐን} & \SA{፫} & \SA{፫} & \SA{፲፮} & \SA{፯} & \SA{፬} & \SA{፲፩} &  & \SA{ቀዳ ሉቃ} & \SA{፫} & \SA{፭} & \SA{፲፬} & \SA{፯} & \SA{፮} & \SA{፱}\\
\SA{ዓርብ ማቴ} & \SA{፲፬} & \SA{፯} & \SA{፰} & \SA{፳፮} & \SA{፩} & \SA{፫} &  & \SA{ሰኑ ዮሐ} & \SA{፲፬} & \SA{፫} & \SA{፭} & \SA{፳፮} & \SA{፬} & \SA{፴}\\
\SA{ቀዳም ማርቆ} & \SA{፳፭} & \SA{፮} & \SA{፳፩} & \SA{፲፭} & \SA{፯} & \SA{፲፮} &  & \SA{ሠሉ ማቴ} & \SA{፳፭} & \SA{፪} & \SA{፳፭} & \SA{፲፭} & \SA{፫} & \SA{፳}\\
\SA{እሁድ ሉቃስ} & \SA{፮} & \SA{፫} & \SA{፲፫} & \SA{፬} & \SA{፬} & \SA{፰} &  & \SA{ረቡ ማር} & \SA{፮} & \SA{፮} & \SA{፲} & \SA{፬} & \SA{፯} & \SA{፭}\\
\SA{ሠሉስ ዮሐን} & \SA{፲፯} & \SA{፫} & \SA{፪} & \SA{፳፫} & \SA{፬} & \SA{፳፯} &  & \SA{ሐሙ ሉቃ} & \SA{፲፯} & \SA{፭} & \SA{፴} & \SA{፳፫} & \SA{፮} & \SA{፳፭}\\
\SA{ረቡ ማቴዎ} & \SA{፳፰} & \SA{፯} & \SA{፳፬} & \SA{፲፪} & \SA{፩} & \SA{፲፱} &  & \SA{ቀዳ ዮሐ} & \SA{፳፰} & \SA{፫} & \SA{፳፩} & \SA{፲፪} & \SA{፬} & \SA{፲፮}\\
\SA{ሐሙ ማርቆ} & \SA{፱} & \SA{፬} & \SA{፱} & \SA{፩} & \SA{፭} & \SA{፬} &  & \SA{እሁ ማቴ} & \SA{፱} & \SA{፯} & \SA{፲፫} & \SA{፩} & \SA{፩} & \SA{፰}\\
\SA{ዓርብ ሉቃስ} & \SA{፳} & \SA{፫} & \SA{፳፱} & \SA{፳} & \SA{፬} & \SA{፳፬} &  & \SA{ሰኑይ ማር} & \SA{፳} & \SA{፮} & \SA{፳፮} & \SA{፳} & \SA{፯} & \SA{፳፬ [፳፩]}\\
\SA{እሁድ ዮሐን} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፱} & \SA{፪} & \SA{፲፭} &  & \SA{ሠሉ ሉቃ} & \SA{፩} & \SA{፫} & \SA{፲፰} & \SA{፱} & \SA{፬} & \SA{፲፫}\\
\SA{ሰኑይ ማቴ} & \SA{፲፪} & \SA{፭} & \SA{፭} & \SA{፳፰} & \SA{፮} & \SA{፴} &  & \SA{ሐሙ ዮሐ} & \SA{፲፪} & \SA{፩} & \SA{፱} & \SA{፳፰} & \SA{፪} & \SA{፬}\\
\SA{ሠሉስ ማር} & \SA{፳፫} & \SA{፬} & \SA{፳፭} & \SA{፲፯} & \SA{፭} & \SA{፳} &  & \SA{ዓርብ ማቴ} & \SA{፳፫} & \SA{፯} & \SA{፳፱} & \SA{፲፯} & \SA{፩} & \SA{፳፬}\\
\SA{ረቡ ሉቃስ} & \SA{፬} & \SA{፩} & \SA{፲፯} & \SA{፮} & \SA{፪} & \SA{፲፪} &  & \SA{ቀዳ ማር} & \SA{፬} & \SA{፬} & \SA{፲፬} & \SA{፮} & \SA{፭} & \SA{፱}\\
\SA{ዓርብ ዮሐን} & \SA{፲፭} & \SA{፮} & \SA{፩} & \SA{፳፭} & \SA{፯} & \SA{፳፮} &  & \SA{እሁ ሉቃ} & \SA{፲፭} & \SA{፩} & \SA{፮} & \SA{፳፭} & \SA{፪} & \SA{፩}\\
\SA{ቀዳም ማቴዎ} & \SA{፳፮} & \SA{፭} & \SA{፳፩} & \SA{፲፬} & \SA{፮} & \SA{፲፮} &  & \SA{ሠሉ ዮሐ} & \SA{፳፮} & \SA{፩} & \SA{፳፭} & \SA{፲፬} & \SA{፪} & \SA{፳}\\
\SA{እሁድ ማርቆ} & \SA{፯} & \SA{፪} & \SA{፲፫} & \SA{፫} & \SA{፫} & \SA{፰} &  & \SA{ረቡ ማቴ} & \SA{፯} & \SA{፭} & \SA{፲} & \SA{፫} & \SA{፮} & \SA{፭}\\
\SA{ሰኑይ ሉቃስ} & \SA{፲፰} & \SA{፩} & \SA{፫} & \SA{፳፪} & \SA{፪} & \SA{፳፰} &  & \SA{ሐሙ ማር} & \SA{፲፰} & \SA{፬} & \SA{፴} & \SA{፳፪} & \SA{፭} & \SA{፳፭}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{\Leaf{10v} years 115 to 152}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{16.73mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{10.09mm}>{\raggedleft\arraybackslash}p{10.15mm}>{\raggedleft\arraybackslash}p{12.71mm}>{\raggedleft\arraybackslash}p{7.82mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.94mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{10.09mm}>{\raggedleft\arraybackslash}p{10.15mm}>{\raggedleft\arraybackslash}p{12.71mm}>{\raggedleft\arraybackslash}p{12.21mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ዓርብ ሉቃስ} & \SA{አልቦ} & \SA{፯} & \SA{፳፪} & \SA{፲} & \SA{፩} & \SA{፲፯} &  & \SA{ሰኑይ ማር} & \SA{አልቦ} & \SA{፫} & \SA{፲፱} & \SA{፲} & \SA{፬} & \SA{፲፬}\\
\SA{እሁድ ዮሐን} & \SA{፲፩} & \SA{፭} & \SA{፮} & \SA{፳፱ ጋ} & \SA{፮} & \SA{፩} &  & \SA{ሠሉስ ሉቃ} & \SA{፲፩} & \SA{፯} & \SA{፲፩} & \SA{፳፱ ጋ} & \SA{፩} & \SA{፮}\\
\SA{ሰኑይ ማቴ} & \SA{፳፪} & \SA{፬} & \SA{፳፮} & \SA{፲፰} & \SA{፭} & \SA{፳፩} &  & \SA{ሐሙ ዮሐ} & \SA{፳፪} & \SA{፯} & \SA{፴} & \SA{፲፰} & \SA{፩} & \SA{፳፰ [፳፭]}\\
\SA{ሠሉስ ማርቆ} & \SA{፫} & \SA{፩} & \SA{፲፰} & \SA{፯} & \SA{፪} & \SA{፲፫} &  & \SA{ዓርብ ማቴ} & \SA{፫} & \SA{፬} & \SA{፲፭} & \SA{፯} & \SA{፭} & \SA{፲}\\
\SA{ረቡ ሉቃስ} & \SA{፲፬} & \SA{፭} & \SA{፫} & \SA{፳፮} & \SA{፮} & \SA{፳፰ ጋ} &  & \SA{ቀዳ ማር} & \SA{፲፬} & \SA{፩} & \SA{፯} & \SA{፳፮} & \SA{፬ [፪]} & \SA{፪}\\
\SA{ዓርብ ዮሐን} & \SA{፳፭} & \SA{፭} & \SA{፳፪} & \SA{፲፭} & \SA{፮} & \SA{፲፯} &  & \SA{እሁ ሉቃ} & \SA{፳፭} & \SA{፯} & \SA{፳፯} & \SA{፲፭} & \SA{፩} & \SA{፳፪}\\
\SA{ቀዳም ማቴ} & \SA{፮} & \SA{፪} & \SA{፲፬} & \SA{፬} & \SA{፫} & \SA{፱} &  & \SA{ስሉ ዮሐ} & \SA{፮} & \SA{፭} & \SA{፲፩} & \SA{፬} & \SA{፮} & \SA{፮}\\
\SA{እሁድ ማርቆ} & \SA{፲፯} & \SA{፩} & \SA{፬} & \SA{፳፫} & \SA{፪} & \SA{፳፱} &  & \SA{ረቡ ማቴ} & \SA{፲፯} & \SA{፬} & \SA{፩} & \SA{፳፫} & \SA{፭} & \SA{፳፮}\\
\SA{ሰኑይ ሉቃስ} & \SA{፳፰} & \SA{፭} & \SA{፲፱} & \SA{፲፪} & \SA{፮} & \SA{፲፬} &  & \SA{ሐሙ ማር} & \SA{፳፰} & \SA{፩} & \SA{፳፫} & \SA{፲፪} & \SA{፪} & \SA{፲፰}\\
\SA{ረቡ ዮሐንስ} & \SA{፱} & \SA{፫} & \SA{፲} & \SA{፩} & \SA{፬} & \SA{፭} &  & \SA{ዓር ሉቃ} & \SA{፱} & \SA{፭} & \SA{፰} & \SA{፩} & \SA{፮} & \SA{፫}\\
\SA{ሐሙስ ማቴዎ} & \SA{፳} & \SA{፪} & \SA{፴} & \SA{፳} & \SA{፫} & \SA{፳፭} &  & \SA{እሁ ዮሐ} & \SA{፳} & \SA{፭} & \SA{፳፯} & \SA{፳} & \SA{፮} & \SA{፳፪}\\
\SA{ዓርብ ማርቆ} & \SA{፩} & \SA{፮} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፲} &  & \SA{ሰኑይ ማቴ} & \SA{፩} & \SA{፪} & \SA{፲፱} & \SA{፱} & \SA{፫} & \SA{፲፬}\\
\SA{ቀዳም ሉቃስ} & \SA{፲፪} & \SA{፫} & \SA{፯} & \SA{፳፰ ጋ} & \SA{፬} & \SA{፪} &  & \SA{ሠሉ ማር} & \SA{፲፪} & \SA{፮} & \SA{፬} & \SA{፳፰ ጋ} & \SA{፯} & \SA{፳፱ ጋ}\\
\SA{ሰኑይ ዮሐን} & \SA{፳፫} & \SA{፫} & \SA{፳፮} & \SA{፲፯} & \SA{፬} & \SA{፳፩} &  & \SA{ረቡዕ ሉቃ} & \SA{፳፫} & \SA{፭} & \SA{፳፬} & \SA{፲፯} & \SA{፮} & \SA{፲፱}\\
\SA{ሠሉስ ማቴ} & \SA{፬} & \SA{፯} & \SA{፲፰} & \SA{፮} & \SA{፩} & \SA{፲፫} &  & \SA{ዓርብ ዮሐ} & \SA{፬} & \SA{፫} & \SA{፲፭} & \SA{፮} & \SA{፬} & \SA{፲}\\
\SA{ረቡ ማርቆስ} & \SA{፲፭} & \SA{፬} & \SA{፫} & \SA{፳ [፳፭]} & \SA{፭} & \SA{፳፰} &  & \SA{ቀዳ ማቴ} & \SA{፲፭} & \SA{፯} & \SA{፯} & \SA{፳ [፳፭]} & \SA{፩} & \SA{፪}\\
\SA{ሐሙ ሉቃስ} & \SA{፳፮} & \SA{፫} & \SA{፳፫} & \SA{፲፬} & \SA{፬} & \SA{፲፰} &  & \SA{እሁ ማር} & \SA{፳፮} & \SA{፮} & \SA{፳} & \SA{፲፬} & \SA{፯} & \SA{፲፭}\\
\SA{ቀዳም ዮሐን} & \SA{፯} & \SA{፩} & \SA{፲፬} & \SA{፫} & \SA{፪} & \SA{፱} &  & \SA{ሰኑይ ሉቃ} & \SA{፯} & \SA{፫} & \SA{፲፪} & \SA{፫} & \SA{፬} & \SA{፯}\\
\SA{እሁድ ማቴ} & \SA{፲፰} & \SA{፯} & \SA{፬} & \SA{፳፪} & \SA{፩} & \SA{፳፱} &  & \SA{ረቡ ዮሐ} & \SA{፲፰} & \SA{፫} & \SA{፩} & \SA{፳፪} & \SA{፬} & \SA{፳፮}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{\Leaf{12ar} years 153 to 190}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.81mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{10.90mm}>{\raggedleft\arraybackslash}p{7.86mm}>{\raggedleft\arraybackslash}p{13.53mm}>{\raggedleft\arraybackslash}p{6.70mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.05mm}>{\raggedleft\arraybackslash}p{8.06mm}>{\raggedleft\arraybackslash}p{7.33mm}>{\raggedleft\arraybackslash}p{10.74mm}>{\raggedleft\arraybackslash}p{7.86mm}>{\raggedleft\arraybackslash}p{13.53mm}>{\raggedleft\arraybackslash}p{8.95mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ሐሙስ ማቴዎ} & \SA{አልቦ} & \SA{፮} & \SA{፲፮} & \SA{፲} & \SA{፬ [፯]} & \SA{፲፩} &  & \SA{እሁ ዮሐ} & \SA{አልቦ} & \SA{፪} & \SA{፳} & \SA{፲} & \SA{፫} & \SA{፲፭}\\
\SA{ዓርብ ማርቆ} & \SA{፲፩} & \SA{፫} & \SA{፰} & \SA{፳፱} & \SA{፬} & \SA{፫} &  & \SA{ሰኑይ ማቴ} & \SA{፲፩} & \SA{፮} & \SA{፭} & \SA{፳፱} & \SA{፯} & \SA{፴ ጋ}\\
\SA{ቀዳም ሉቃስ} & \SA{፳፪} & \SA{፪} & \SA{፳፰} & \SA{፲፰} & \SA{፫} & \SA{፳፫} &  & \SA{ሠሉ ማር} & \SA{፳፪} & \SA{፭} & \SA{፳፭} & \SA{፲፰} & \SA{፮} & \SA{፳}\\
\SA{ሰኑይ ዮሐንስ} & \SA{፫} & \SA{፯} & \SA{፲፱} & \SA{፯} & \SA{፩} & \SA{፲፬} &  & \SA{ረቡ ሉቃ} & \SA{፫} & \SA{፪} & \SA{፲፯} & \SA{፯} & \SA{፫} & \SA{፲፪}\\
\SA{ሠሉስ ማቴዎ} & \SA{፲፬} & \SA{፬} & \SA{፬} & \SA{፳፮} & \SA{፭} & \SA{፳፱} &  & \SA{ዓርብ ዮሐ} & \SA{፲፬} & \SA{፯} & \SA{፰} & \SA{፳፮ ጋ} & \SA{፩} & \SA{፫}\\
\SA{ረቡዕ ማርቆስ} & \SA{፳፭} & \SA{፫} & \SA{፳፬} & \SA{፲፭} & \SA{፬} & \SA{፲፱} &  & \SA{ቀዳ ማቴ} & \SA{፳፭} & \SA{፮} & \SA{፳፩} & \SA{፲፭} & \SA{፯} & \SA{፲፮}\\
\SA{ሐሙስ ሉቃስ} & \SA{፮} & \SA{፯} & \SA{፲፮} & \SA{፬} & \SA{፩} & \SA{፲፩} &  & \SA{እሁ ማር} & \SA{፮} & \SA{፫} & \SA{፲፫} & \SA{፬} & \SA{፬} & \SA{፰}\\
\SA{ቀዳም ዮሐንስ} & \SA{፲፯} & \SA{፯} & \SA{፭} & \SA{፳፫} & \SA{፬ [፩]} & \SA{፴} &  & \SA{ሰኑይ ሉቃ} & \SA{፲፯} & \SA{፪} & \SA{፫} & \SA{፳፫} & \SA{፫} & \SA{፳፰}\\
\SA{እሁ ማቴዎስ} & \SA{፳፰} & \SA{፬} & \SA{፳} & \SA{፲፪} & \SA{፭} & \SA{፲፭} &  & \SA{ረቡ ዮሐ} & \SA{፳፰} & \SA{፯} & \SA{፳፬} & \SA{፲፪} & \SA{፩} & \SA{፲፱}\\
\SA{ሰኑይ ማርቆስ} & \SA{፱} & \SA{፩} & \SA{፲፪} & \SA{፩} & \SA{፪} & \SA{፯} &  & \SA{ሐሙ ማቴ} & \SA{፱} & \SA{፬} & \SA{፱} & \SA{፩} & \SA{፭} & \SA{፬}\\
\SA{ሠሉስ ሉቃስ} & \SA{፳} & \SA{፯} & \SA{፪} & \SA{፳} & \SA{፩} & \SA{፳፯} &  & \SA{ዓርብ ማር} & \SA{፳} & \SA{፫} & \SA{፳፱} & \SA{፬ [፳]} & \SA{፪ [፬]} & \SA{፲ [፳፬]}\\
\SA{ሐሙስ ዮሐንስ} & \SA{፩} & \SA{፭} & \SA{፲፮} & \SA{፱} & \SA{፮} & \SA{፲፩} &  & \SA{ቀዳ ሉቃ} & \SA{፩} & \SA{፯} & \SA{፳፩} & \SA{፱} & \SA{፩} & \SA{፲፮}\\
\SA{ዓርብ ማቴዎስ} & \SA{፲፪} & \SA{፪} & \SA{፰} & \SA{፳፰} & \SA{፫} & \SA{፫} &  & \SA{ሰኑይ ዮሐ} & \SA{፲፪} & \SA{፭} & \SA{፭} & \SA{፳፰ ጋ} & \SA{፮} & \SA{፴}\\
\SA{ቀዳም ማርቆ} & \SA{፳፫} & \SA{፩} & \SA{፳፰} & \SA{፲፯} & \SA{፪} & \SA{፳፫} &  & \SA{ሰሉ ማቴ} & \SA{፳፫} & \SA{፬} & \SA{፳፭} & \SA{፲፯} & \SA{፭} & \SA{፳}\\
\SA{እሁድ ሉቃስ} & \SA{፬} & \SA{፭} & \SA{፲፫} & \SA{፮} & \SA{፮} & \SA{፰} &  & \SA{ረቡ ማር} & \SA{፬} & \SA{፩} & \SA{፲፯} & \SA{፮} & \SA{፪} & \SA{፲፪}\\
\SA{ሠሉስ ዮሐንስ} & \SA{፲፭} & \SA{፫} & \SA{፬} & \SA{፳፭} & \SA{፬} & \SA{፳፱} &  & \SA{ሐሙ ሉቃ} & \SA{፲፭} & \SA{፭} & \SA{፪} & \SA{፳፭ ጋ} & \SA{፮} & \SA{፳፯}\\
\SA{ረቡዕ ማቴዎስ} & \SA{፳፮} & \SA{፪} & \SA{፳፬} & \SA{፲፬} & \SA{፫} & \SA{፲፱} &  & \SA{ቀዳ ዮሐ} & \SA{፳፮} & \SA{፭} & \SA{፳፩} & \SA{፲፬} & \SA{፮} & \SA{፲፮}\\
\SA{ሐሙስ ማርቆስ} & \SA{፯} & \SA{፮} & \SA{፱} & \SA{፫} & \SA{፯} & \SA{፬} &  & \SA{እሁ ማቴ} & \SA{፯} & \SA{፪} & \SA{፲፫} & \SA{፫} & \SA{፫} & \SA{፰}\\
\SA{ዓርብ ሉቃስ} & \SA{፲፰} & \SA{፭} & \SA{፳ [፳፱]} & \SA{፳፪} & \SA{፮} & \SA{፳፬} &  & \SA{ሰኑይ ማር} & \SA{፲፰} & \SA{፪ [፩]} & \SA{፫} & \SA{፳፪} & \SA{፪} & \SA{፳፰}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{12av} years 191 to 228}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.29mm}>{\raggedleft\arraybackslash}p{8.21mm}>{\raggedleft\arraybackslash}p{2.81mm}>{\raggedleft\arraybackslash}p{11.10mm}>{\raggedleft\arraybackslash}p{10.95mm}>{\raggedleft\arraybackslash}p{13.93mm}>{\raggedleft\arraybackslash}p{11.04mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.77mm}>{\raggedleft\arraybackslash}p{8.21mm}>{\raggedleft\arraybackslash}p{2.81mm}>{\raggedleft\arraybackslash}p{11.10mm}>{\raggedleft\arraybackslash}p{8.01mm}>{\raggedleft\arraybackslash}p{11.64mm}>{\raggedleft\arraybackslash}p{7.98mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ሠሉ ሉቃ} & \SA{አልቦ} & \SA{፬} & \SA{፲፰} & \SA{፲} & \SA{፭} & \SA{፲፫} &  & \SA{ዓርብ ማር} & \SA{አልቦ} & \SA{፯} & \SA{፳፪} & \SA{፲} & \SA{፭ [፩]} & \SA{፲፯}\\
\SA{ሐሙ ዮሐ} & \SA{፲፩} & \SA{፪} & \SA{፱} & \SA{፲፱ [፳፱]} & \SA{፫} & \SA{፬} &  & \SA{ቀዳ ሉቃስ} & \SA{፲፩} & \SA{፬} & \SA{፯} & \SA{፳፱} & \SA{፭} & \SA{፪}\\
\SA{ዓርብ ማቴ} & \SA{፳፪} & \SA{፩} & \SA{፳፱} & \SA{፲፰} & \SA{፫ [፪]} & \SA{፳፬} &  & \SA{ሰኑይ ዮሐ} & \SA{፳፪} & \SA{፬} & \SA{፳፮} & \SA{፲፰} & \SA{፭} & \SA{፳፩}\\
\SA{ቀዳ ማር} & \SA{፫} & \SA{፭} & \SA{፲፬} & \SA{፯} & \SA{፮} & \SA{፱} &  & \SA{ሠሉ ማቴ} & \SA{፫} & \SA{፩} & \SA{፲፰} & \SA{፯} & \SA{፪} & \SA{፲፫}\\
\SA{እሁድ ሉቃስ} & \SA{፲፬} & \SA{፪} & \SA{፮} & \SA{፳፮} & \SA{፫} & \SA{፩} &  & \SA{ረቡ ማር} & \SA{፲፬} & \SA{፭} & \SA{፫} & \SA{፳፮} & \SA{፮} & \SA{፳፰ ጋ}\\
\SA{ሠሉስ ዮሐን} & \SA{፳፭} & \SA{፪} & \SA{፳፭} & \SA{፲፭} & \SA{፫} & \SA{፳} &  & \SA{ሐሙ ሉቃስ} & \SA{፳፭} & \SA{፬} & \SA{፳፫} & \SA{፲፭} & \SA{፭} & \SA{፲፰}\\
\SA{ረቡዕ ማቴ} & \SA{፮} & \SA{፮} & \SA{፲} & \SA{፬} & \SA{፯} & \SA{፭} &  & \SA{ቀዳም ዮሐን} & \SA{፮} & \SA{፪} & \SA{፲፬} & \SA{፬} & \SA{፫} & \SA{፱}\\
\SA{ሐሙ ማር} & \SA{፲፯} & \SA{፭} & \SA{፴} & \SA{፳፫} & \SA{፮} & \SA{፳፭} &  & \SA{እሁድ ማቴ} & \SA{፲፯} & \SA{፩} & \SA{፬} & \SA{፳፫} & \SA{፪} & \SA{፳፱}\\
\SA{ዓርብ ሉቃስ} & \SA{፳፰} & \SA{፪} & \SA{፳፪} & \SA{፲፪} & \SA{፫} & \SA{፲፯} &  & \SA{ሰኑይ ማር} & \SA{፳፰} & \SA{፭} & \SA{፲፱} & \SA{፲፪} & \SA{፮} & \SA{፲፬}\\
\SA{እሁድ ዮሐን} & \SA{፱} & \SA{፯} & \SA{፲፫} & \SA{፩} & \SA{፩} & \SA{፰} &  & \SA{ሠሉ ሉቃስ} & \SA{፱} & \SA{፪} & \SA{፲፩} & \SA{፩} & \SA{፫} & \SA{፮}\\
\SA{ሰኑይ ማቴ} & \SA{፳} & \SA{፮} & \SA{፳፮} & \SA{፳} & \SA{፯} & \SA{፲፩ [፳፩]} &  & \SA{ሐሙ ዮሐ} & \SA{፳} & \SA{፪} & \SA{፴} & \SA{፳} & \SA{፫} & \SA{፳፭}\\
\SA{ሠሉስ ማርቆ} & \SA{፩} & \SA{፫} & \SA{፲፰} & \SA{፱} & \SA{፬} & \SA{፲፫} &  & \SA{ዓርብ ማቴ} & \SA{፩} & \SA{፮} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፲}\\
\SA{ረቡ ሉቃስ} & \SA{፲፪} & \SA{፯} & \SA{፲} & \SA{፳፰} & \SA{፩} & \SA{፭} &  & \SA{ቀዳ ማር} & \SA{፲፪} & \SA{፫} & \SA{፯} & \SA{፳፰} & \SA{፬} & \SA{፪}\\
\SA{ዓርብ ዮሐን} & \SA{፳፫} & \SA{፯} & \SA{፳፱} & \SA{፲፯} & \SA{፩} & \SA{፳፬} &  & \SA{እሁድ ሉቃ} & \SA{፳፫} & \SA{፪} & \SA{፳፯} & \SA{፲፯} & \SA{፫} & \SA{፳፪}\\
\SA{ቀዳም ማቴ} & \SA{፬} & \SA{፬} & \SA{፲፬} & \SA{፮} & \SA{፭} & \SA{፱} &  & \SA{ሠሉ ዮሐ} & \SA{፬} & \SA{፯} & \SA{፲፰} & \SA{፮} & \SA{፩} & \SA{፲፫}\\
\SA{እሁድ ማር} & \SA{፲፭} & \SA{፩} & \SA{፮} & \SA{፳፭} & \SA{፪} & \SA{፩} &  & \SA{ረቡዕ ማቴ} & \SA{፲፭} & \SA{፬} & \SA{፫} & \SA{፳፭} & \SA{፭} & \SA{፳፰ ጋ}\\
\SA{ሰኑይ ሉቃስ} & \SA{፳፮} & \SA{፯} & \SA{፳፮} & \SA{፲፬} & \SA{፩} & \SA{፳፩} &  & \SA{ሐሙ ማር} & \SA{፳፮} & \SA{፫} & \SA{፳፫} & \SA{፲፬} & \SA{፬} & \SA{፲፰}\\
\SA{ረቡ ዮሐንስ} & \SA{፯} & \SA{፭} & \SA{፲} & \SA{፫} & \SA{፮} & \SA{፭} &  & \SA{ዓርብ ሉቃ} & \SA{፯} & \SA{፯} & \SA{፲፭} & \SA{፫} & \SA{፩} & \SA{፲}\\
\SA{ሐሙ ማቴ} & \SA{፲፰} & \SA{፬} & \SA{፴} & \SA{፳፪} & \SA{፭} & \SA{፳፭} &  & \SA{እሁድ ዮሐ} & \SA{፲፰} & \SA{፯} & \SA{፬} & \SA{፳፪} & \SA{፩} & \SA{፳፱}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{13r} years 229 to 266}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{16.35mm}>{\raggedleft\arraybackslash}p{8.10mm}>{\raggedleft\arraybackslash}p{2.69mm}>{\raggedleft\arraybackslash}p{10.99mm}>{\raggedleft\arraybackslash}p{7.90mm}>{\raggedleft\arraybackslash}p{13.82mm}>{\raggedleft\arraybackslash}p{7.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.84mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.15mm}>{\raggedleft\arraybackslash}p{8.10mm}>{\raggedleft\arraybackslash}p{2.69mm}>{\raggedleft\arraybackslash}p{10.91mm}>{\raggedleft\arraybackslash}p{9.81mm}>{\raggedleft\arraybackslash}p{13.82mm}>{\raggedleft\arraybackslash}p{11.26mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በዓተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ሰኑይ ማቴ} & \SA{አልቦ} & \SA{፫} & \SA{፲፱} & \SA{፲} & \SA{፬} & \SA{፲፬} &  & \SA{ሐሙ ዮሐ} & \SA{አልቦ} & \SA{፮} & \SA{፲፮} & \SA{፲} & \SA{፯} & \SA{፲፩}\\
\SA{ሠሉስ ማርቆ} & \SA{፲፩} & \SA{፯} & \SA{፲፩} & \SA{፳፱} & \SA{፩} & \SA{፮} &  & \SA{ዓርብ ማቴ} & \SA{፲፩} & \SA{፫} & \SA{፰} & \SA{፳፱} & \SA{፬} & \SA{፫}\\
\SA{ረቡዕ ሉቃስ} & \SA{፳፪} & \SA{፮} & \SA{፳፬} & \SA{፲፰} & \SA{፯} & \SA{፲፱} &  & \SA{ቀዳ ማር} & \SA{፳፪} & \SA{፪} & \SA{፳፰} & \SA{፲፰} & \SA{፫} & \SA{፳፫}\\
\SA{ዓርብ ዮሐን} & \SA{፫} & \SA{፬} & \SA{፲፭} & \SA{፯} & \SA{፭} & \SA{፲} &  & \SA{እሁ ሉቃ} & \SA{፫} & \SA{፮} & \SA{፲፫} & \SA{፯} & \SA{፯} & \SA{፰}\\
\SA{ቀዳም ማቴ} & \SA{፲፬} & \SA{፩} & \SA{፯} & \SA{፳፮} & \SA{፪} & \SA{፪} &  & \SA{ሠሉ ዮሐ} & \SA{፲፬} & \SA{፬} & \SA{፬} & \SA{፳፮ ጋ} & \SA{፭} & \SA{፳፱}\\
\SA{እሁድ ማር} & \SA{፳፭} & \SA{፯} & \SA{፳፯} & \SA{፲፭} & \SA{፩} & \SA{፳፪} &  & \SA{ረቡ ማቴ} & \SA{፳፭} & \SA{፫} & \SA{፳፬} & \SA{፲፭} & \SA{፬} & \SA{፲፱}\\
\SA{ሰኑይ ሉቃስ} & \SA{፮} & \SA{፬} & \SA{፲፪} & \SA{፬} & \SA{፭} & \SA{፯} &  & \SA{ሐሙ ማር} & \SA{፮} & \SA{፯} & \SA{፲፮} & \SA{፬} & \SA{፩} & \SA{፲፩}\\
\SA{ረቡዕ ዮሐን} & \SA{፲፯} & \SA{፬} & \SA{፩} & \SA{፳፫} & \SA{፭} & \SA{፳፮} &  & \SA{ዓር ሉቃ} & \SA{፲፯} & \SA{፮} & \SA{፳፱} & \SA{፳፫} & \SA{፯} & \SA{፳፬}\\
\SA{ሐሙ ማቴ} & \SA{፳፰} & \SA{፩} & \SA{፳፫} & \SA{፲፪} & \SA{፪} & \SA{፲፰} &  & \SA{እሁ ዮሐ} & \SA{፳፰} & \SA{፬} & \SA{፳} & \SA{፲፪} & \SA{፭} & \SA{፲፭}\\
\SA{ዓርብ ማርቆ} & \SA{፱} & \SA{፭} & \SA{፰} & \SA{፩} & \SA{፮} & \SA{፫} &  & \SA{ሰኑ ማቴ} & \SA{፱} & \SA{፩} & \SA{፲፪} & \SA{፩} & \SA{፪} & \SA{፯}\\
\SA{ቀዳም ሉቃስ} & \SA{፳} & \SA{፬} & \SA{፳፰} & \SA{፳} & \SA{፭} & \SA{፳፫} &  & \SA{ሠሉ ማር} & \SA{፳} & \SA{፯} & \SA{፪} & \SA{፳} & \SA{፩} & \SA{፲፯ [፳፯]}\\
\SA{ሰኑይ ዮሐን} & \SA{፩} & \SA{፪} & \SA{፲፱} & \SA{፱} & \SA{፫} & \SA{፲፬} &  & \SA{ረቡ ሉቃ} & \SA{፩} & \SA{፬} & \SA{፯ [፲፯]} & \SA{፱} & \SA{፭} & \SA{፲፪}\\
\SA{ስሉሥ ማቴዎ} & \SA{፲፪} & \SA{፮} & \SA{፬} & \SA{፳፰ ጋ} & \SA{፯} & \SA{፳፱ ጋ} &  & \SA{ዓርብ ዮሐ} & \SA{፲፪} & \SA{፪} & \SA{፰} & \SA{፳፰} & \SA{፫} & \SA{፫}\\
\SA{ረቡዕ ማርቆ} & \SA{፳፫} & \SA{፭} & \SA{፳፬} & \SA{፲፯} & \SA{፮} & \SA{፲፱} &  & \SA{ቀዳ ማቴ} & \SA{፳፫} & \SA{፩} & \SA{፳፰} & \SA{፲፯} & \SA{፪} & \SA{፳፫}\\
\SA{ሐሙስ ሉቃ} & \SA{፬} & \SA{፪} & \SA{፲፮} & \SA{፮} & \SA{፫} & \SA{፲፩} &  & \SA{እሁ ማር} & \SA{፬} & \SA{፭} & \SA{፲፫} & \SA{፮} & \SA{፮} & \SA{፰}\\
\SA{ቀዳም ዮሐንስ} & \SA{፲፭} & \SA{፯} & \SA{፯} & \SA{፳፭} & \SA{፩} & \SA{፪} &  & \SA{ሰኑይ ሉቃ} & \SA{፲፭} & \SA{፪} & \SA{፭} & \SA{፳፭} & \SA{፫} & \SA{፴ ጋ}\\
\SA{እሁድ ማቴ} & \SA{፳፮} & \SA{፮} & \SA{፳} & \SA{፲፬} & \SA{፯} & \SA{፲፭} &  & \SA{ረቡ ዮሐ} & \SA{፳፮} & \SA{፪} & \SA{፳፬} & \SA{፲፬} & \SA{፫} & \SA{፲፱}\\
\SA{ሰኑይ ማርቆ} & \SA{፯} & \SA{፫} & \SA{፲፪} & \SA{፫} & \SA{፬} & \SA{፯} &  & \SA{ሐሙ ማቴ} & \SA{፯} & \SA{፮} & \SA{፱} & \SA{፫} & \SA{፯} & \SA{፬}\\
\SA{ሠሉስ ሉቃስ} & \SA{፲፰} & \SA{፪} & \SA{፪} & \SA{፳፪} & \SA{፫} & \SA{፳፯} &  & \SA{ዓር ማር} & \SA{፲፰} & \SA{፭} & \SA{፳፱} & \SA{፳ [፳፪]} & \SA{፮} & \SA{፳፬}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{13v} years 267 to 304}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.95mm}>{\raggedleft\arraybackslash}p{8.68mm}>{\raggedleft\arraybackslash}p{7.62mm}>{\raggedleft\arraybackslash}p{11.57mm}>{\raggedleft\arraybackslash}p{8.48mm}>{\raggedleft\arraybackslash}p{12.11mm}>{\raggedleft\arraybackslash}p{8.15mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.73mm}>{\raggedleft\arraybackslash}p{8.68mm}>{\raggedleft\arraybackslash}p{3.28mm}>{\raggedleft\arraybackslash}p{11.57mm}>{\raggedleft\arraybackslash}p{10.98mm}>{\raggedleft\arraybackslash}p{9.25mm}>{\raggedleft\arraybackslash}p{7.33mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ቀዳ ሉቃ} & \SA{አልቦ} & \SA{፩} & \SA{፳፩} & \SA{፲} & \SA{፪} & \SA{፲፮} &  & \SA{ስሉ ማር} & \SA{አልቦ} & \SA{፬} & \SA{፲፰} & \SA{፲} & \SA{፭} & \SA{፲፫}\\
\SA{ሰኑይ ዮሐ} & \SA{፲፩} & \SA{፮} & \SA{፭} & \SA{፳፱} & \SA{፯} & \SA{፴ ጋ} &  & \SA{ረቡ ሉቃ} & \SA{፲፩} & \SA{፩} & \SA{፲} & \SA{፳፱} & \SA{፪} & \SA{፭}\\
\SA{ሠሉ ማቴ} & \SA{፳፪} & \SA{፭} & \SA{፳፭} & \SA{፲፰} & \SA{፫ [፮]} & \SA{፳} &  & \SA{ዓር ዮሐ} & \SA{፳፪} & \SA{፩} & \SA{፳፱} & \SA{፲፰} & \SA{፪} & \SA{፳፬}\\
\SA{ረቡዕ ማር} & \SA{፫} & \SA{፪} & \SA{፲፯} & \SA{፯} & \SA{፫} & \SA{፲፪} &  & \SA{ቀዳ ማቴ} & \SA{፫} & \SA{፭} & \SA{፲፬} & \SA{፯} & \SA{፮} & \SA{፱}\\
\SA{ሐሙ ሉቃስ} & \SA{፲፬} & \SA{፮} & \SA{፪} & \SA{፳፮} & \SA{፯} & \SA{፳፯} &  & \SA{እሁ ማር} & \SA{፲፬} & \SA{፪} & \SA{፮} & \SA{፳፮} & \SA{፫} & \SA{፩}\\
\SA{ቀዳም ዮሐን} & \SA{፳፭} & \SA{፮} & \SA{፳፩} & \SA{፲፭} & \SA{፯} & \SA{፲፮} &  & \SA{ሰኑ ሉቃ} & \SA{፳፭} & \SA{፩} & \SA{፳፮} & \SA{፲፭} & \SA{፪} & \SA{፳፩}\\
\SA{እሁድ ማቴ} & \SA{፮} & \SA{፫} & \SA{፲፫} & \SA{፬} & \SA{፬} & \SA{፰} &  & \SA{ረቡ ዮሐ} & \SA{፮} & \SA{፮} & \SA{፲} & \SA{፬} & \SA{፯} & \SA{፭}\\
\SA{ሰኑይ ማር} & \SA{፲፯} & \SA{፪} & \SA{፫} & \SA{፳፫} & \SA{፫} & \SA{፳፰} &  & \SA{ሐሙ ማቴ} & \SA{፲፯} & \SA{፭} & \SA{፴} & \SA{፳፫} & \SA{፮} & \SA{፳፭}\\
\SA{ሠሉስ ሉቃስ} & \SA{፳፰} & \SA{፮} & \SA{፲፰} & \SA{፲፪} & \SA{፯} & \SA{፲፫} &  & \SA{ዓር ማር} & \SA{፳፰} & \SA{፪} & \SA{፳፪} & \SA{፲፪} & \SA{፫} & \SA{፲፯}\\
\SA{ሐሙ ዮሐ} & \SA{፱} & \SA{፪ [፬]} & \SA{፲፮ [፱]} & \SA{፩} & \SA{፭} & \SA{፬} &  & \SA{ቀዳ ሉቃ} & \SA{፱} & \SA{፮} & \SA{፯} & \SA{፩} & \SA{፯} & \SA{፪}\\
\SA{ዓርብ ማቴ} & \SA{፳} & \SA{፫} & \SA{፳፱} & \SA{፳} & \SA{፬} & \SA{፳፬} &  & \SA{ሰኑ ዮሐ} & \SA{፳} & \SA{፮} & \SA{፳፮} & \SA{፳} & \SA{፯} & \SA{፳፩}\\
\SA{ቀዳ ማር} & \SA{፩} & \SA{፯} & \SA{፳፩} & \SA{፱} & \SA{፩} & \SA{፲፮} &  & \SA{ሠሉ ማቴ} & \SA{፩} & \SA{፫} & \SA{፲፰} & \SA{፱} & \SA{፬} & \SA{፲፫}\\
\SA{እሁድ ሉቃ} & \SA{፲፪} & \SA{፬} & \SA{፮} & \SA{፳፰} & \SA{፭} & \SA{፩} &  & \SA{ረቡ ማር} & \SA{፲፪} & \SA{፯} & \SA{፲} & \SA{፳ [፳፰]} & \SA{፮ [፩]} & \SA{፭}\\
\SA{ስሉስ ዮሐን} & \SA{፳፫} & \SA{፬} & \SA{፳፭} & \SA{፲፯} & \SA{፭} & \SA{፳} &  & \SA{ሐሙ ሉቃ} & \SA{፳፫} & \SA{፮} & \SA{፳፫} & \SA{፲፯} & \SA{፯} & \SA{፲፰}\\
\SA{ረቡዕ ማቴ} & \SA{፬} & \SA{፩} & \SA{፲፯} & \SA{፮} & \SA{፪} & \SA{፲፪} &  & \SA{ቀዳ ዮሐ} & \SA{፬} & \SA{፬} & \SA{፲፬} & \SA{፮} & \SA{፭} & \SA{፱}\\
\SA{ሐሙ ማር} & \SA{፲፭} & \SA{፭} & \SA{፪} & \SA{፳፭} & \SA{፮} & \SA{፳፯ ጋ} &  & \SA{እሁ ማቴ} & \SA{፲፭} & \SA{፩} & \SA{፮} & \SA{፳፭} & \SA{፪} & \SA{፩}\\
\SA{ዓርብ ሉቃስ} & \SA{፳፮} & \SA{፬} & \SA{፳፪} & \SA{፲፬} & \SA{፭} & \SA{፲፯} &  & \SA{ሰኑይ ማር} & \SA{፳፮} & \SA{፯} & \SA{፳፮} & \SA{፲፱ [፲፬]} & \SA{፮ [፩]} & \SA{፳፩}\\
\SA{እሁድ ዮሐን} & \SA{፯} & \SA{፪} & \SA{፲፫} & \SA{፫} & \SA{፫} & \SA{፰} &  & \SA{ሠሉ ሉቃ} & \SA{፯} & \SA{፬} & \SA{፲፩} & \SA{፫} & \SA{፭} & \SA{፮}\\
\SA{ሰኑይ ማቴ} & \SA{፲፰} & \SA{፩} & \SA{፫} & \SA{፳፪} & \SA{፪} & \SA{፳፰} &  & \SA{ሐሙ ዮሐ} & \SA{፲፰} & \SA{፬} & \SA{፴} & \SA{፳፪} & \SA{፭} & \SA{፳፭}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{12r} years 305 to 342}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{16.73mm}>{\raggedleft\arraybackslash}p{8.75mm}>{\raggedleft\arraybackslash}p{3.35mm}>{\raggedleft\arraybackslash}p{11.64mm}>{\raggedleft\arraybackslash}p{8.55mm}>{\raggedleft\arraybackslash}p{12.18mm}>{\raggedleft\arraybackslash}p{8.52mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.50mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.80mm}>{\raggedleft\arraybackslash}p{8.75mm}>{\raggedleft\arraybackslash}p{3.35mm}>{\raggedleft\arraybackslash}p{11.64mm}>{\raggedleft\arraybackslash}p{11.59mm}>{\raggedleft\arraybackslash}p{9.42mm}>{\raggedleft\arraybackslash}p{8.03mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ዓርብ ማቴዎ} & \SA{አልቦ} & \SA{፯} & \SA{፳፪} & \SA{፲} & \SA{፩} & \SA{፲፯} &  & \SA{ሰኑ ዮሐ} & \SA{አልቦ} & \SA{፫} & \SA{፲፱} & \SA{፲} & \SA{፬} & \SA{፲፬}\\
\SA{ቀዳም ማርቆ} & \SA{፲፩} & \SA{፬} & \SA{፯} & \SA{፳፱} & \SA{፭} & \SA{፪} &  & \SA{ሠሉ ማቴ} & \SA{፲፩} & \SA{፯} & \SA{፲፩} & \SA{፳፱} & \SA{፩} & \SA{፮}\\
\SA{እሁድ ሉቃስ} & \SA{፳፪} & \SA{፫} & \SA{፳፯} & \SA{፲፰} & \SA{፬} & \SA{፳፪} &  & \SA{ረቡ ማር} & \SA{፳፪} & \SA{፮} & \SA{፳፬} & \SA{፲፯ [፲፰]} & \SA{፯} & \SA{፲፱}\\
\SA{ሠሉስ ዮሐንስ} & \SA{፫} & \SA{፩} & \SA{፲፰} & \SA{፯} & \SA{፪} & \SA{፲፫} &  & \SA{ሐሙ ሉቃ} & \SA{፫} & \SA{፫} & \SA{፲፮} & \SA{፯} & \SA{፬} & \SA{፲፩}\\
\SA{ረቡዕ ማቴዎስ} & \SA{፲፬} & \SA{፭} & \SA{፫} & \SA{፳፮} & \SA{፮} & \SA{፳፰ ጋ} &  & \SA{ቀዳ ዮሐ} & \SA{፲፬} & \SA{፩} & \SA{፯} & \SA{፳፮} & \SA{፪} & \SA{፪}\\
\SA{ሐሙስ ማርቆ} & \SA{፳፭} & \SA{፬} & \SA{፳፫} & \SA{፲፭} & \SA{፭} & \SA{፲፰} &  & \SA{እሁ ማቴ} & \SA{፳፭} & \SA{፯} & \SA{፳፯} & \SA{፲፭} & \SA{፩} & \SA{፳፪}\\
\SA{ዓርብ ሉቃስ} & \SA{፮} & \SA{፩} & \SA{፲፭} & \SA{፬} & \SA{፪} & \SA{፲} &  & \SA{ሰኑ ማር} & \SA{፮} & \SA{፬} & \SA{፲፪} & \SA{፬} & \SA{፭} & \SA{፯}\\
\SA{እሁድ ዮሐንስ} & \SA{፲፯} & \SA{፩} & \SA{፬} & \SA{፳፫} & \SA{፪} & \SA{፳፱} &  & \SA{ሠሉ ሉቃ} & \SA{፲፯} & \SA{፫} & \SA{፪} & \SA{፳፫} & \SA{፬} & \SA{፳፯}\\
\SA{ሰኑይ ማቴዎስ} & \SA{፳፰} & \SA{፭} & \SA{፲፱} & \SA{፲፪} & \SA{፮} & \SA{፲፬} &  & \SA{ሐሙ ዮሐ} & \SA{፳፰} & \SA{፩} & \SA{፳፫} & \SA{፲፪} & \SA{፪} & \SA{፲፰}\\
\SA{ሠሉስ ማርቆ} & \SA{፱} & \SA{፪} & \SA{፲፩} & \SA{፩} & \SA{፫} & \SA{፮} &  & \SA{ዓር ማቴ} & \SA{፱} & \SA{፭} & \SA{፰} & \SA{፩} & \SA{፮} & \SA{፫}\\
\SA{ረቡዕ ሉቃስ} & \SA{፳} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፪} & \SA{፳፮} &  & \SA{ቀዳ ማር} & \SA{፳} & \SA{፬} & \SA{፳፰} & \SA{፳} & \SA{፭} & \SA{፳፫}\\
\SA{ዓርብ ዮሐንስ} & \SA{፩} & \SA{፮} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፲} &  & \SA{እሁ ሉቃ} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፱} & \SA{፪} & \SA{፲፭}\\
\SA{ቀዳም ማቴዎ} & \SA{፲፪} & \SA{፫} & \SA{፯} & \SA{፳፰} & \SA{፬} & \SA{፪} &  & \SA{ሠሉ ዮሐ} & \SA{፲፪} & \SA{፮} & \SA{፬} & \SA{፳፰} & \SA{፯} & \SA{፳፱ ጋ}\\
\SA{እሁድ ማርቆ} & \SA{፳፫} & \SA{፪} & \SA{፳፯} & \SA{፲፯} & \SA{፫} & \SA{፳፪} &  & \SA{ረቡ ማቴ} & \SA{፳፫} & \SA{፭} & \SA{፳፬} & \SA{፲፯} & \SA{፰ [፮]} & \SA{፲፱}\\
\SA{ሰኑይ ሉቃስ} & \SA{፬} & \SA{፮} & \SA{፲፪} & \SA{፮} & \SA{፯} & \SA{፯} &  & \SA{ሐሙ ማር} & \SA{፬} & \SA{፪} & \SA{፲፮} & \SA{፮} & \SA{፫} & \SA{፲፩}\\
\SA{ረቡዕ ዮሐንስ} & \SA{፲፭} & \SA{፬} & \SA{፫} & \SA{፳፭} & \SA{፭} & \SA{፳፰ ጋ} &  & \SA{ዓር ሉቃ} & \SA{፲፭} & \SA{፮} & \SA{፩} & \SA{፳ [፳፭]} & \SA{፪ [፯]} & \SA{፳፮ ጋ}\\
\SA{ሐሙስ ማቴዎ} & \SA{፳፮} & \SA{፫} & \SA{፳፫} & \SA{፲፬} & \SA{፬} & \SA{፲፰} &  & \SA{እሁ ዮሐ} & \SA{፳፮} & \SA{፮} & \SA{፳} & \SA{፲፬} & \SA{፯} & \SA{፲፭}\\
\SA{ዓርብ ማርቆስ} & \SA{፯} & \SA{፯} & \SA{፲፭} & \SA{፫} & \SA{፩} & \SA{፲} &  & \SA{ሰኑ ማቴ} & \SA{፯} & \SA{፫} & \SA{፲፪} & \SA{፫} & \SA{፬} & \SA{፯}\\
\SA{ቀዳም ሉቃስ} & \SA{፲፰} & \SA{፮} & \SA{፳፰} & \SA{፳፪} & \SA{፯} & \SA{፳፫} &  & \SA{ሠሉ ማር} & \SA{፲፰} & \SA{፪} & \SA{፳፰ [፪]} & \SA{፳፪} & \SA{፯ [፫]} & \SA{፳፯}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{12v} years 343 to 380}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.10mm}>{\raggedleft\arraybackslash}p{9.11mm}>{\raggedleft\arraybackslash}p{8.68mm}>{\raggedleft\arraybackslash}p{12.00mm}>{\raggedleft\arraybackslash}p{8.91mm}>{\raggedleft\arraybackslash}p{9.67mm}>{\raggedleft\arraybackslash}p{7.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.86mm}>{\raggedright\arraybackslash\hangindent=2mm}p{15.41mm}>{\raggedleft\arraybackslash}p{9.11mm}>{\raggedleft\arraybackslash}p{8.18mm}>{\raggedleft\arraybackslash}p{9.14mm}>{\raggedleft\arraybackslash}p{6.62mm}>{\raggedleft\arraybackslash}p{9.67mm}>{\raggedleft\arraybackslash}p{8.58mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአጾም}} & \TabHead{\SA{ፍሥ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ረቡ ሉቃ} & \SA{አልቦ} & \SA{፭} & \SA{፲፯} & \SA{፲} & \SA{፮} & \SA{፲፪} &  & \SA{ቀዳ ማር} & \SA{አልቦ} & \SA{፬ [፩]} & \SA{፳፩} & \SA{፲} & \SA{፪} & \SA{፲፮}\\
\SA{ዓር ዮሐ} & \SA{፲፩} & \SA{፫} & \SA{፰} & \SA{፳፱} & \SA{፬} & \SA{፫} &  & \SA{እሁ ሉቃ} & \SA{፲፩} & \SA{፭} & \SA{፮} & \SA{፳፱} & \SA{፮} & \SA{፩}\\
\SA{ቀዳ ማቴ} & \SA{፳፪} & \SA{፪} & \SA{፳፰} & \SA{፲፰} & \SA{፫} & \SA{፳፫} &  & \SA{ሠሉ ዮሐ} & \SA{፳፪} & \SA{፭} & \SA{፳፭} & \SA{፲፰} & \SA{፮} & \SA{፳}\\
\SA{እሁ ማር} & \SA{፫} & \SA{፮} & \SA{፲፫} & \SA{፯} & \SA{፯} & \SA{፰} &  & \SA{ረቡ ማቴ} & \SA{፫} & \SA{፪} & \SA{፲፯} & \SA{፯} & \SA{፫} & \SA{፲፪}\\
\SA{ሰኑ ሉቃ} & \SA{፲፬} & \SA{፫} & \SA{፭} & \SA{፳፮} & \SA{፬} & \SA{፴ ጋ} &  & \SA{ሐሙ ማር} & \SA{፲፬} & \SA{፮} & \SA{፪} & \SA{፳፮} & \SA{፯} & \SA{፳፯}\\
\SA{ረቡ ዮሐ} & \SA{፳፭} & \SA{፫} & \SA{፳፬} & \SA{፲፭} & \SA{፬} & \SA{፲፱} &  & \SA{ዓርብ ሉቃስ} & \SA{፳፭} & \SA{፭} & \SA{፳፪} & \SA{፲፭} & \SA{፮} & \SA{፲፯}\\
\SA{ሐሙ ማቴ} & \SA{፮} & \SA{፯} & \SA{፲፮} & \SA{፬} & \SA{፩} & \SA{፲፩} &  & \SA{እሁ ዮሐ} & \SA{፮} & \SA{፫} & \SA{፲፫} & \SA{፬} & \SA{፬} & \SA{፰}\\
\SA{ዓር ማር} & \SA{፲፯} & \SA{፮} & \SA{፳፱} & \SA{፳፫} & \SA{፯} & \SA{፳፬} &  & \SA{ሰኑ ማቴ} & \SA{፲፯} & \SA{፪} & \SA{፫} & \SA{፳፫} & \SA{፫} & \SA{፳፰}\\
\SA{ቀዳ ሉቃ} & \SA{፳፰} & \SA{፫} & \SA{፳፩} & \SA{፲፪} & \SA{፬} & \SA{፲፮} &  & \SA{ሠሉ ማር} & \SA{፳፰} & \SA{፮} & \SA{፲፰} & \SA{፲፪} & \SA{፯} & \SA{፲፫}\\
\SA{ሰኑ ዮሐ} & \SA{፱} & \SA{፩} & \SA{፲፪} & \SA{፩} & \SA{፪} & \SA{፯} &  & \SA{ረቡ ሉቃ} & \SA{፱} & \SA{፫} & \SA{፲} & \SA{፩} & \SA{፬} & \SA{፭}\\
\SA{ሠሉ ማቴ} & \SA{፳} & \SA{፯} & \SA{፪} & \SA{፳} & \SA{፩} & \SA{፳፯} &  & \SA{ዓርብ ዮሐ} & \SA{፳} & \SA{፫} & \SA{፳፱} & \SA{፳} & \SA{፬} & \SA{፳፬}\\
\SA{ረቡ ማር} & \SA{፩} & \SA{፬} & \SA{፲፯} & \SA{፱} & \SA{፭} & \SA{፲፪} &  & \SA{ቀዳ ማቴ} & \SA{፩} & \SA{፯} & \SA{፳፩} & \SA{፱} & \SA{፩} & \SA{፲፮}\\
\SA{ሐሙ ሉቃ} & \SA{፲፪} & \SA{፩} & \SA{፱} & \SA{፳፰} & \SA{፪} & \SA{፬} &  & \SA{እሁ ማር} & \SA{፲፪} & \SA{፬} & \SA{፮} & \SA{፳፰} & \SA{፭} & \SA{፩}\\
\SA{ቀዳ ዮሐ} & \SA{፳፫} & \SA{፩} & \SA{፳፰} & \SA{፲፯} & \SA{፪} & \SA{፳፫} &  & \SA{ሰኑ ሉቃ} & \SA{፳፫} & \SA{፫} & \SA{፳፮} & \SA{፲፯} & \SA{፬} & \SA{፳፩}\\
\SA{እሁ ማቴ} & \SA{፬} & \SA{፭} & \SA{፲፫} & \SA{፮} & \SA{፮} & \SA{፰} &  & \SA{ረቡ ዮሐ} & \SA{፬} & \SA{፩} & \SA{፲፯} & \SA{፮} & \SA{፪} & \SA{፲፪}\\
\SA{ሰኑይ ማር} & \SA{፲፭} & \SA{፪} & \SA{፭} & \SA{፳፭} & \SA{፫} & \SA{፴ ጋ} &  & \SA{ሐሙ ማቴ} & \SA{፲፭} & \SA{፭} & \SA{፪} & \SA{፳፭} & \SA{፮} & \SA{፳፯ ጋ}\\
\SA{ሠሉ ሉቃስ} & \SA{፳፮} & \SA{፯ [፩]} & \SA{፳፭} & \SA{፲፬} & \SA{፪} & \SA{፳} &  & \SA{ዓርብ ማር} & \SA{፳፮} & \SA{፬} & \SA{፳፪} & \SA{፲፬} & \SA{፭} & \SA{፲፯}\\
\SA{ሐሙ ዮሐ} & \SA{፯} & \SA{፮} & \SA{፱} & \SA{፫} & \SA{፯} & \SA{፬} &  & \SA{ቀዳ ሉቃ} & \SA{፯} & \SA{፩} & \SA{፲፬} & \SA{፫} & \SA{፪} & \SA{፱}\\
\SA{ዓርብ ማቴ} & \SA{፲፰} & \SA{፭} & \SA{፳፱} & \SA{፳፪} & \SA{፮} & \SA{፳፬} &  & \SA{ሰኑ ዮሐ} & \SA{፲፰} & \SA{፩} & \SA{፫} & \SA{፳፪} & \SA{፪} & \SA{፳፰}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{16r} years 381 to 418}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.29mm}>{\raggedleft\arraybackslash}p{9.36mm}>{\raggedleft\arraybackslash}p{3.96mm}>{\raggedleft\arraybackslash}p{9.39mm}>{\raggedleft\arraybackslash}p{12.10mm}>{\raggedleft\arraybackslash}p{9.93mm}>{\raggedleft\arraybackslash}p{8.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.11mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.07mm}>{\raggedleft\arraybackslash}p{9.36mm}>{\raggedleft\arraybackslash}p{3.96mm}>{\raggedleft\arraybackslash}p{9.39mm}>{\raggedleft\arraybackslash}p{12.84mm}>{\raggedleft\arraybackslash}p{9.93mm}>{\raggedleft\arraybackslash}p{9.13mm}}{\toprule \TabHead{\SA{ዓውደ ቀመ}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውቀመ}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ስሉስ ማቴ} & \SA{አልቦ} & \SA{፬} & \SA{፲፰} & \SA{፲} & \SA{፭} & \SA{፲፫} &  & \SA{ዓር ዮሐ} & \SA{አልቦ} & \SA{፯} & \SA{፳፪} & \SA{፲} & \SA{፩} & \SA{፲፯}\\
\SA{ረቡዕ ማርቆ} & \SA{፲፩} & \SA{፩} & \SA{፲} & \SA{፲፱ [፳፱]} & \SA{፪} & \SA{፭} &  & \SA{ቀዳ ማቴ} & \SA{፲፩} & \SA{፬} & \SA{፯} & \SA{፳፱ ጋ} & \SA{፭} & \SA{፪}\\
\SA{ሐሙ ሉቃስ} & \SA{፳፪} & \SA{፯} & \SA{፴} & \SA{፲፰} & \SA{፩} & \SA{፳፭} &  & \SA{እሁ ማር} & \SA{፳፪} & \SA{፫} & \SA{፳፯} & \SA{፲፰} & \SA{፬} & \SA{፳፪}\\
\SA{ቀዳም ዮሐን} & \SA{፫} & \SA{፭} & \SA{፲፬} & \SA{፯} & \SA{፮} & \SA{፱} &  & \SA{ሰኑ ሉቃ} & \SA{፫} & \SA{፯} & \SA{፲፱} & \SA{፯} & \SA{፩} & \SA{፲፬}\\
\SA{እሁድ ማቴ} & \SA{፲፬} & \SA{፪} & \SA{፮} & \SA{፳፮} & \SA{፫} & \SA{፩} &  & \SA{ረቡ ዮሐ} & \SA{፲፬} & \SA{፭} & \SA{፫} & \SA{፳፮ ጋ} & \SA{፮} & \SA{፳፰ ጋ}\\
\SA{ሰኑይ ማርቆ} & \SA{፳፭} & \SA{፩} & \SA{፳፮} & \SA{፲፭} & \SA{፪} & \SA{፳፩} &  & \SA{ሐሙ ማቴ} & \SA{፳፭} & \SA{፬} & \SA{፳፫} & \SA{፲፭} & \SA{፭} & \SA{፲፰}\\
\SA{ሠሉስ ሉቃስ} & \SA{፮} & \SA{፭} & \SA{፲፩} & \SA{፬} & \SA{፮} & \SA{፮} &  & \SA{ዓር ማር} & \SA{፮} & \SA{፩} & \SA{፲፭} & \SA{፬} & \SA{፪} & \SA{፲}\\
\SA{ሐሙ ዮሐን} & \SA{፲፯} & \SA{፭} & \SA{፴} & \SA{፳፫} & \SA{፮} & \SA{፳፭} &  & \SA{ቀዳ ሉቃ} & \SA{፲፯} & \SA{፯} & \SA{፭ ላቅ} & \SA{፳፫} & \SA{፩} & \SA{፴ ላቅ}\\
\SA{ዓርብ ማቴ} & \SA{፳፰} & \SA{፪} & \SA{፳፪} & \SA{፲፪} & \SA{፫} & \SA{፲፯} &  & \SA{ሰኑ ዮሐ} & \SA{፳፰} & \SA{፭} & \SA{፲፱} & \SA{፲፪} & \SA{፮} & \SA{፲፬}\\
\SA{ቀዳም ማርቆ} & \SA{፱} & \SA{፮} & \SA{፯} & \SA{፩} & \SA{፯} & \SA{፪} &  & \SA{ሠሉ ማቴ} & \SA{፱} & \SA{፪} & \SA{፲፩} & \SA{፩} & \SA{፫} & \SA{፮}\\
\SA{እሁድ ሉቃስ} & \SA{፳} & \SA{፭} & \SA{፳፯} & \SA{፳} & \SA{፮} & \SA{፳፪} &  & \SA{ረቡ ማር} & \SA{፳} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፪} & \SA{፳፮}\\
\SA{ሠሉስ ዮሐን} & \SA{፩} & \SA{፫} & \SA{፲፰} & \SA{፱} & \SA{፬} & \SA{፲፫} &  & \SA{ሐሙ ሉቃ} & \SA{፩} & \SA{፭} & \SA{፲፮} & \SA{፱} & \SA{፮} & \SA{፲፩}\\
\SA{ረቡዕ ማቴ} & \SA{፲፪} & \SA{፯} & \SA{፲} & \SA{፳፰ ጋ} & \SA{፩} & \SA{፭} &  & \SA{ቀዳ ዮሐ} & \SA{፲፪} & \SA{፫} & \SA{፯} & \SA{፳፰} & \SA{፬} & \SA{፪}\\
\SA{ሐሙ ማር} & \SA{፳፫} & \SA{፮} & \SA{፳፫} & \SA{፲፯} & \SA{፯} & \SA{፲፰} &  & \SA{እሁ ማቴ} & \SA{፳፫} & \SA{፪} & \SA{፳፯} & \SA{፲፯} & \SA{፫} & \SA{፳፪}\\
\SA{ዓርብ ሉቃስ} & \SA{፬} & \SA{፫} & \SA{፲፭} & \SA{፮} & \SA{፬} & \SA{፲} &  & \SA{ሰኑ ማር} & \SA{፬} & \SA{፮} & \SA{፲፪} & \SA{፮} & \SA{፯} & \SA{፯}\\
\SA{እሁ ዮሐን} & \SA{፲፭} & \SA{፩} & \SA{፮} & \SA{፳፭ ጋ} & \SA{፩ [፪]} & \SA{፩} &  & \SA{ሠሉ ሉቃ} & \SA{፲፭} & \SA{፫} & \SA{፬} & \SA{፳፭} & \SA{፬} & \SA{፳፱ ጋ}\\
\SA{ሰኑይ ማቴ} & \SA{፳፮} & \SA{፯} & \SA{፳፮} & \SA{፲፬} & \SA{፩} & \SA{፳፩} &  & \SA{ሐሙ ዮሐ} & \SA{፳፮} & \SA{፫} & \SA{፳፫} & \SA{፲፬} & \SA{፬} & \SA{፲፰}\\
\SA{ሠሉስ ማርቆ} & \SA{፯} & \SA{፬} & \SA{፲፩} & \SA{፫} & \SA{፭} & \SA{፮} &  & \SA{ዓር ማቴ} & \SA{፯} & \SA{፯} & \SA{፲፭} & \SA{፫} & \SA{፩} & \SA{፲}\\
\SA{ረቡዕ ሉቃስ} & \SA{፲፰} & \SA{፫} & \SA{፩} & \SA{፳፪} & \SA{፬} & \SA{፳፮} &  & \SA{ቀዳ ማር} & \SA{፲፰} & \SA{፮} & \SA{፳፰} & \SA{፳፯ [፳፪]} & \SA{፯} & \SA{፳፫}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{16v} years 419 to 456}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{16.73mm}>{\raggedleft\arraybackslash}p{8.07mm}>{\raggedleft\arraybackslash}p{7.29mm}>{\raggedleft\arraybackslash}p{11.17mm}>{\raggedleft\arraybackslash}p{7.87mm}>{\raggedleft\arraybackslash}p{11.49mm}>{\raggedleft\arraybackslash}p{11.00mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.81mm}>{\raggedright\arraybackslash\hangindent=2mm}p{15.30mm}>{\raggedleft\arraybackslash}p{8.07mm}>{\raggedleft\arraybackslash}p{2.66mm}>{\raggedleft\arraybackslash}p{11.92mm}>{\raggedleft\arraybackslash}p{7.87mm}>{\raggedleft\arraybackslash}p{8.63mm}>{\raggedleft\arraybackslash}p{9.91mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{እሁድ ሉቃስ} & \SA{አልቦ} & \SA{፫ [፪]} & \SA{፳} & \SA{፲} & \SA{፫} & \SA{፲፭} &  & \SA{ረቡ ማር} & \SA{አልቦ} & \SA{፭} & \SA{፲፯} & \SA{፲} & \SA{፮} & \SA{፲፪}\\
\SA{ሠሉስ ዮሐን} & \SA{፲፩} & \SA{፯} & \SA{፲፩} & \SA{፳፱} & \SA{፩} & \SA{፮} &  & \SA{ሐሙ ሉቃ} & \SA{፲፩} & \SA{፪} & \SA{፱} & \SA{፳፱} & \SA{፫} & \SA{፬}\\
\SA{ረቡዕ ማቴዎ} & \SA{፳፪} & \SA{፮} & \SA{፳፬} & \SA{፲፰} & \SA{፯} & \SA{፲፱} &  & \SA{ቀዳ ዮሐ} & \SA{፳፪} & \SA{፪} & \SA{፳፱ [፳፰]} & \SA{፲፰} & \SA{፫} & \SA{፳፫}\\
\SA{ሐሙ ማር} & \SA{፫} & \SA{፫} & \SA{፲፮} & \SA{፯} & \SA{፬} & \SA{፲፩} &  & \SA{እሁ ማቴ} & \SA{፫} & \SA{፮} & \SA{፲፫} & \SA{፯} & \SA{፯} & \SA{፰}\\
\SA{ዓርብ ሉቃስ} & \SA{፲፬} & \SA{፯} & \SA{፰} & \SA{፳፮} & \SA{፩} & \SA{፫} &  & \SA{ሰኑይ ማር} & \SA{፲፬} & \SA{፫} & \SA{፭} & \SA{፳፮} & \SA{፬} & \SA{፴ ጋ}\\
\SA{እሁድ ዮሐን} & \SA{፳፭} & \SA{፯} & \SA{፳፯} & \SA{፲፭} & \SA{፩} & \SA{፳፪} &  & \SA{ሠሉ ሉቃ} & \SA{፳፭} & \SA{፪} & \SA{፳፭} & \SA{፲፭} & \SA{፫} & \SA{፳}\\
\SA{ሰኑይ ማቴ} & \SA{፮} & \SA{፬} & \SA{፲፪} & \SA{፬} & \SA{፭} & \SA{፯} &  & \SA{ሐሙ ዮሐ} & \SA{፮} & \SA{፯} & \SA{፲፮} & \SA{፬} & \SA{፩} & \SA{፲፩}\\
\SA{ሠሉስ ማርቆ} & \SA{፲፯} & \SA{፫} & \SA{፪} & \SA{፳፫} & \SA{፬} & \SA{፳፯} &  & \SA{ዓርብ ማቴ} & \SA{፲፯} & \SA{፮} & \SA{፳፬ [፳፱]} & \SA{፳፫} & \SA{፯} & \SA{፳፬}\\
\SA{ረቡዕ ሉቃስ} & \SA{፳፰} & \SA{፯} & \SA{፳፬} & \SA{፲፪} & \SA{፩} & \SA{፲፱} &  & \SA{ቀዳም ማር} & \SA{፳፰} & \SA{፫} & \SA{፳፩} & \SA{፲፪} & \SA{፬} & \SA{፲፮}\\
\SA{ዓርብ ዮሐን} & \SA{፱} & \SA{፭} & \SA{፰} & \SA{፩} & \SA{፮} & \SA{፫} &  & \SA{እሁድ ሉቃስ} & \SA{፱} & \SA{፯} & \SA{፲፫} & \SA{፩} & \SA{፩} & \SA{፰}\\
\SA{ቀዳም ማቴዎ} & \SA{፳} & \SA{፬} & \SA{፳፰} & \SA{፳} & \SA{፭} & \SA{፳፫} &  & \SA{ሠሉ ዮሐ} & \SA{፳} & \SA{፯} & \SA{፪} & \SA{፳} & \SA{፩} & \SA{፳፯}\\
\SA{እሁድ ማርቆ} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፱} & \SA{፪} & \SA{፲፰ [፲፭]} &  & \SA{ረቡዕ ማቴ} & \SA{፩} & \SA{፬} & \SA{፲፯} & \SA{፱} & \SA{፭} & \SA{፲፪}\\
\SA{ሰኑይ ሉቃስ} & \SA{፲፪} & \SA{፭} & \SA{፭} & \SA{፳፰} & \SA{፮} & \SA{፴ ጋ} &  & \SA{ሐሙ ማር} & \SA{፲፪} & \SA{፩} & \SA{፱} & \SA{፳፰ ጋ} & \SA{፪} & \SA{፬}\\
\SA{ረቡዕ ዮሐንስ} & \SA{፳፫} & \SA{፭} & \SA{፳፩ [፳፬]} & \SA{፲፯} & \SA{፮} & \SA{፲፱} &  & \SA{ዓርብ ሉቃ} & \SA{፳፫} & \SA{፯} & \SA{፳፱} & \SA{፲፯} & \SA{፩} & \SA{፳፬}\\
\SA{ሐሙስ ማቴዎ} & \SA{፬} & \SA{፪} & \SA{፲፮} & \SA{፮} & \SA{፫} & \SA{፲፩} &  & \SA{እሁ ዮሐ} & \SA{፬} & \SA{፭} & \SA{፲፫} & \SA{፮} & \SA{፮} & \SA{፰}\\
\SA{ዓርብ ማርቆ} & \SA{፲፭} & \SA{፮} & \SA{፩} & \SA{፳፭} & \SA{፯} & \SA{፳፮} &  & \SA{ሰኑይ ማቴ} & \SA{፲፭} & \SA{፪} & \SA{፭} & \SA{፳፭} & \SA{፫} & \SA{፴ ጋ}\\
\SA{ቀዳም ሉቃስ} & \SA{፳፮} & \SA{፭} & \SA{፳፩} & \SA{፲፬} & \SA{፮} & \SA{፲፮} &  & \SA{ሠሉ ማር} & \SA{፳፮} & \SA{፩} & \SA{፳፭} & \SA{፲፬} & \SA{፪} & \SA{፳፩ [፳]}\\
\SA{ሰኑይ ዮሐንስ} & \SA{፯} & \SA{፫} & \SA{፲፪} & \SA{፫} & \SA{፬} & \SA{፯} &  & \SA{ረቡ ሉቃ} & \SA{፯} & \SA{፭} & \SA{፲} & \SA{፫} & \SA{፮} & \SA{፭}\\
\SA{ሰሉስ ማቴዎ} & \SA{፲፰} & \SA{፪} & \SA{፪} & \SA{፳፪} & \SA{፫} & \SA{፳፯} &  & \SA{ዓር ዮሐ} & \SA{፲፰} & \SA{፭} & \SA{፳፱} & \SA{፳፪} & \SA{፮} & \SA{፳፬}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{\Leaf{14r} years 457 to 494}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.53mm}>{\raggedleft\arraybackslash}p{9.37mm}>{\raggedleft\arraybackslash}p{7.58mm}>{\raggedleft\arraybackslash}p{10.15mm}>{\raggedleft\arraybackslash}p{10.98mm}>{\raggedleft\arraybackslash}p{9.32mm}>{\raggedleft\arraybackslash}p{14.45mm}>{\raggedright\arraybackslash\hangindent=2mm}p{0.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.07mm}>{\raggedleft\arraybackslash}p{9.37mm}>{\raggedleft\arraybackslash}p{2.65mm}>{\raggedleft\arraybackslash}p{7.34mm}>{\raggedleft\arraybackslash}p{9.87mm}>{\raggedleft\arraybackslash}p{8.62mm}>{\raggedleft\arraybackslash}p{6.70mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለፍሥ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ቀዳም ማቴዎ} & \SA{አልቦ} & \SA{፩} & \SA{፳፩} & \SA{፲} & \SA{፪} & \SA{፲፮} &  & \SA{ሠሉ ዮሐ} & \SA{አልቦ} & \SA{፬} & \SA{፲፰} & \SA{፲} & \SA{፭} & \SA{፲፫}\\
\SA{እሁድ ማርቆ} & \SA{፲፩} & \SA{፭} & \SA{፮} & \SA{፳፱} & \SA{፮} & \SA{፩} &  & \SA{ረቡዕ ማቴ} & \SA{፲፩} & \SA{፩} & \SA{፲} & \SA{፳፱} & \SA{፪} & \SA{፭}\\
\SA{ሰኑይ ሉቃስ} & \SA{፳፪} & \SA{፬} & \SA{፳፮} & \SA{፲፰} & \SA{፭} & \SA{፳፩} &  & \SA{ሐሙ ማር} & \SA{፳፪} & \SA{፯} & \SA{፴} & \SA{፲፰} & \SA{፩} & \SA{፳፭}\\
\SA{ረቡዕ ዮሐንስ} & \SA{፫} & \SA{፪} & \SA{፲፯} & \SA{፯} & \SA{፫} & \SA{፲፪} &  & \SA{ዓርብ ሉቃ} & \SA{፫} & \SA{፬} & \SA{፲፭} & \SA{፯} & \SA{፭} & \SA{፲}\\
\SA{ሐሙስ ማቴዎ} & \SA{፲፬} & \SA{፮} & \SA{፪} & \SA{፳፮} & \SA{፯} & \SA{፲፰ ጋ [፳፯]} &  & \SA{እሁ ዮሐ} & \SA{፲፬} & \SA{፪} & \SA{፮} & \SA{፳ [፳፮]} & \SA{፫} & \SA{፩}\\
\SA{ዓርብ ማርቆስ} & \SA{፳፭} & \SA{፭} & \SA{፳፪} & \SA{፲፰ [፲፭]} & \SA{፮} & \SA{፲፯} &  & \SA{ሰኑይ ማቴ} & \SA{፳፭} & \SA{፩} & \SA{፳፮} & \SA{፲፭} & \SA{፪} & \SA{፳፩}\\
\SA{ቀዳም ሉቃስ} & \SA{፮} & \SA{፪} & \SA{፲፱ [፲፬]} & \SA{፬} & \SA{፫} & \SA{፱} &  & \SA{ሠሉስ ማር} & \SA{፮} & \SA{፭} & \SA{፲፩} & \SA{፬} & \SA{፮} & \SA{፮}\\
\SA{ሰኑይ ዮሐንስ} & \SA{፲፯} & \SA{፪} & \SA{፫} & \SA{፳፫} & \SA{፫} & \SA{፳፰} &  & \SA{ረቡዕ ሉቃ} & \SA{፲፯} & \SA{፬} & \SA{፩} & \SA{፳፫} & \SA{፭} & \SA{፳፮}\\
\SA{ሠሉስ ማቴዎ} & \SA{፳፰} & \SA{፮} & \SA{፲፰} & \SA{፳፪ [፲፪]} & \SA{፯} & \SA{፲፫} &  & \SA{ዓርብ ዮሐ} & \SA{፳፰} & \SA{፪} & \SA{፳፪} & \SA{፲፪} & \SA{፫} & \SA{፲፯}\\
\SA{ረቡዕ ማርቆስ} & \SA{፱} & \SA{፫} & \SA{፲} & \SA{፩} & \SA{፬} & \SA{፭} &  & \SA{ቀዳ ማቴ} & \SA{፱} & \SA{፮} & \SA{፯} & \SA{፩} & \SA{፯} & \SA{፪}\\
\SA{ሐሙስ ሉቃስ} & \SA{፳} & \SA{፪} & \SA{፴} & \SA{፳} & \SA{፫} & \SA{፳፭} &  & \SA{እሁ ማር} & \SA{፳} & \SA{፭} & \SA{፳፯} & \SA{፳} & \SA{፮} & \SA{፳፪}\\
\SA{ቀዳም ዮሐንስ} & \SA{፩} & \SA{፯} & \SA{፳፩} & \SA{፱} & \SA{፩} & \SA{፲፮} &  & \SA{ሰኑይ ሉቃስ} & \SA{፩} & \SA{፪} & \SA{፲፱} & \SA{፱} & \SA{፫} & \SA{፲፬}\\
\SA{እሁድ ማቴዎ} & \SA{፲፪} & \SA{፬} & \SA{፮} & \SA{፳፰} & \SA{፭} & \SA{፩} &  & \SA{ረቡ ዮሐ} & \SA{፲፪} & \SA{፯} & \SA{፲} & \SA{፳፰} & \SA{፩} & \SA{፭}\\
\SA{ሰኑይ ማርቆ} & \SA{፳፫} & \SA{፫} & \SA{፳፮} & \SA{፲፯} & \SA{፩ [፬]} & \SA{፳፩} &  & \SA{ሐሙ ማቴ} & \SA{፳፫} & \SA{፮} & \SA{፳፫} & \SA{፲፯} & \SA{፯} & \SA{፲፰}\\
\SA{ሠሉስ ሉቃስ} & \SA{፬} & \SA{፯} & \SA{፲፰} & \SA{፱ [፮]} & \SA{፬ [፩]} & \SA{፲፫} &  & \SA{ዓርብ ማር} & \SA{፬} & \SA{፫} & \SA{፲፭} & \SA{፮} & \SA{፬} & \SA{፲}\\
\SA{ሐሙስ ዮሐንስ} & \SA{፭ [፲፭]} & \SA{፪ [፭]} & \SA{፪} & \SA{፳፭} & \SA{፮} & \SA{፲፯ ጋ [፳፯]} &  & \SA{ቀዳም ሉቃ} & \SA{፭ [፲፭]} & \SA{፯} & \SA{፯} & \SA{፮ [፳፭]} & \SA{፬ [፩]} & \SA{፪}\\
\SA{ዓርብ ማቴዎስ} & \SA{፳፮} & \SA{፬} & \SA{፳፪} & \SA{፲፬} & \SA{፭} & \SA{፲፯} &  & \SA{ሰኑይ ዮሐ} & \SA{፳፮} & \SA{፯} & \SA{፳፮} & \SA{፲፬} & \SA{፩} & \SA{፳፩}\\
\SA{ቀዳም ማርቆስ} & \SA{፯} & \SA{፩} & \SA{፲፬} & \SA{፫} & \SA{፪} & \SA{፱} &  & \SA{ሠሉ ማቴ} & \SA{፯} & \SA{፬} & \SA{፲፩} & \SA{፫} & \SA{፭} & \SA{፮}\\
\SA{እሁድ ሉቃስ} & \SA{፲፰} & \SA{፯} & \SA{፬} & \SA{፳፪} & \SA{፩} & \SA{፳፱} &  & \SA{ረቡዕ ማር} & \SA{፲፰} & \SA{፫} & \SA{፩} & \SA{፳፪} & \SA{፬} & \SA{፳፮}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{14v} years 495 to 532}}{\TabType{\SAset}{8.8}{13.4}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.81mm}>{\raggedleft\arraybackslash}p{8.39mm}>{\raggedleft\arraybackslash}p{2.98mm}>{\raggedleft\arraybackslash}p{11.28mm}>{\raggedleft\arraybackslash}p{8.19mm}>{\raggedleft\arraybackslash}p{14.11mm}>{\raggedleft\arraybackslash}p{7.82mm}>{\raggedright\arraybackslash\hangindent=2mm}p{1.14mm}>{\raggedright\arraybackslash\hangindent=2mm}p{16.56mm}>{\raggedleft\arraybackslash}p{8.39mm}>{\raggedleft\arraybackslash}p{2.98mm}>{\raggedleft\arraybackslash}p{11.28mm}>{\raggedleft\arraybackslash}p{8.95mm}>{\raggedleft\arraybackslash}p{11.25mm}>{\raggedleft\arraybackslash}p{7.67mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}} &  & \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{አበቅቴ}} &  & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{ሐሙ ሉቃስ} & \SA{አልቦ} & \SA{፮} & \SA{፲፮} & \SA{፲} & \SA{፯} & \SA{፲፩} &  & \SA{እሁ ማር} & \SA{አልቦ} & \SA{፪} & \SA{፳፬ [፳]} & \SA{፲፫ [፲]} & \SA{፯ [፫]} & \SA{፲፭}\\
\SA{ቀዳም ዮሐንስ} & \SA{፲፩} & \SA{፬} & \SA{፯} & \SA{፳፱} & \SA{፭} & \SA{፪} &  & \SA{ሰኑይ ሉቃ} & \SA{፲፩} & \SA{፮} & \SA{፭} & \SA{፳፱ ጋ} & \SA{፯} & \SA{፴ ጋ}\\
\SA{እሁድ ማቴዎ} & \SA{፳፪} & \SA{፫} & \SA{፳፯} & \SA{፲፰} & \SA{፬} & \SA{፳፪} &  & \SA{ረቡዕ ዮሐ} & \SA{፳፪} & \SA{፮} & \SA{፳፬} & \SA{፲፰} & \SA{፯} & \SA{፲፱}\\
\SA{ሰኑይ ማርቆ} & \SA{፫} & \SA{፯} & \SA{፲፱} & \SA{፯} & \SA{፩} & \SA{፲፬} &  & \SA{ሐሙ ማቴ} & \SA{፫} & \SA{፫} & \SA{፲፰ [፲፮]} & \SA{፯} & \SA{፬} & \SA{፲፩}\\
\SA{ሠሉስ ሉቃስ} & \SA{፲፬} & \SA{፬} & \SA{፬} & \SA{፳፮} & \SA{፭} & \SA{፳፱ ጋ} &  & \SA{ዓር ማር} & \SA{፲፬} & \SA{፯} & \SA{፰} & \SA{፳፮} & \SA{፩} & \SA{፫}\\
\SA{ሐሙስ ዮሐንስ} & \SA{፳፭} & \SA{፬} & \SA{፳፫} & \SA{፲፭} & \SA{፭} & \SA{፲፰} &  & \SA{ቀዳ ሉቃ} & \SA{፳፭} & \SA{፮} & \SA{፳፩} & \SA{፲፭} & \SA{፯} & \SA{፲፮}\\
\SA{ዓርብ ማቴዎ} & \SA{፮} & \SA{፩} & \SA{፲፭} & \SA{፬} & \SA{፯ [፪]} & \SA{፲} &  & \SA{ሰኑይ ዮሐ} & \SA{፮} & \SA{፬} & \SA{፲፪} & \SA{፬} & \SA{፭} & \SA{፯}\\
\SA{ቀዳም ማርቆስ} & \SA{፲፯} & \SA{፯} & \SA{፭} & \SA{፳፫} & \SA{፩} & \SA{፴ ላቅ} &  & \SA{ሠሉ ማቴ} & \SA{፲፯} & \SA{፫} & \SA{፪} & \SA{፳፫} & \SA{፬} & \SA{፳፯}\\
\SA{እሁድ ሉቃስ} & \SA{፳፰} & \SA{፬} & \SA{፳} & \SA{፲፪} & \SA{፭} & \SA{፲፭} &  & \SA{ረቡዕ ማር} & \SA{፳፰} & \SA{፯} & \SA{፳፬} & \SA{፲፪} & \SA{፩} & \SA{፲፱}\\
\SA{ሠሉስ ዮሐንስ} & \SA{፱} & \SA{፪} & \SA{፳፩ [፲፩]} & \SA{፩} & \SA{፫} & \SA{፮} &  & \SA{ሐሙ ሉቃ} & \SA{፱} & \SA{፬} & \SA{፱} & \SA{፩} & \SA{፭} & \SA{፬}\\
\SA{ረቡዕ ማቴዎስ} & \SA{፳} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፪} & \SA{፳፮} &  & \SA{ቀዳ ዮሐ} & \SA{፳} & \SA{፬} & \SA{፳፰} & \SA{፳} & \SA{፭} & \SA{፳፫}\\
\SA{ሐሙስ ማርቆስ} & \SA{፩} & \SA{፭} & \SA{፲፮} & \SA{፱} & \SA{፮} & \SA{፲፩} &  & \SA{እሁ ማቴ} & \SA{፩} & \SA{፩} & \SA{፳} & \SA{፱} & \SA{፪} & \SA{፲፭}\\
\SA{ዓርብ ሉቃስ} & \SA{፲፪} & \SA{፪} & \SA{፰} & \SA{፳፰} & \SA{፫} & \SA{፫} &  & \SA{ሰኑይ ማር} & \SA{፲፪} & \SA{፭} & \SA{፭} & \SA{፳፰} & \SA{፮} & \SA{፴ ጋ}\\
\SA{እሁድ ዮሐንስ} & \SA{፳፫} & \SA{፪} & \SA{፳፯} & \SA{፲፯} & \SA{፫} & \SA{፳፪} &  & \SA{ሠሉ ሉቃስ} & \SA{፳፫} & \SA{፬} & \SA{፳፭} & \SA{፲፯} & \SA{፭} & \SA{፳}\\
\SA{ሰኑይ ማቴዎስ} & \SA{፬} & \SA{፮} & \SA{፲፪} & \SA{፮} & \SA{፯} & \SA{፯} &  & \SA{ሐሙ ዮሐን} & \SA{፬} & \SA{፪} & \SA{፲፮} & \SA{፮} & \SA{፫} & \SA{፲፩}\\
\SA{ሠሉስ ማርቆስ} & \SA{፲፭} & \SA{፫} & \SA{፬} & \SA{፳፭} & \SA{፬} & \SA{፳፱ ጋ} &  & \SA{ዓርብ ማቴ} & \SA{፲፭} & \SA{፮} & \SA{፩} & \SA{፳፭} & \SA{፯} & \SA{፳፮ ጋ}\\
\SA{ረቡዕ ሉቃስ} & \SA{፳፮} & \SA{፪} & \SA{፳፬} & \SA{፲፬} & \SA{፫} & \SA{፲፱} &  & \SA{ቀዳ ማር} & \SA{፳፮} & \SA{፭} & \SA{፳፩} & \SA{፲፬} & \SA{፮} & \SA{፲፮}\\
\SA{ዓርብ ዮሐንስስ} & \SA{፯} & \SA{፯} & \SA{፲፭} & \SA{፫} & \SA{፩} & \SA{፲} &  & \SA{እሁድ ሉቃ} & \SA{፯} & \SA{፪} & \SA{፲፫} & \SA{፫} & \SA{፫} & \SA{፰}\\
\SA{ቀዳም ማቴዎ} & \SA{፲፰} & \SA{፮} & \SA{፳፰} & \SA{፳፪} & \SA{፯} & \SA{፳፫} &  & \SA{ሠሉስ ዮሐንስ} & \SA{፲፰} & \SA{፪} & \SA{፪} & \SA{፳፪} & \SA{፫} & \SA{፳፯}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{9r} ዓርብ (Friday)}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{19.43mm}>{\raggedleft\arraybackslash}p{14.80mm}>{\raggedleft\arraybackslash}p{16.59mm}>{\raggedleft\arraybackslash}p{12.93mm}>{\raggedleft\arraybackslash}p{9.52mm}>{\raggedleft\arraybackslash}p{16.03mm}>{\raggedleft\arraybackslash}p{12.71mm}>{\raggedleft\arraybackslash}p{19.08mm}>{\raggedleft\arraybackslash}p{25.31mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{ጥንትዮን}} & \TabHead{\SA{ሠርቀ ቲቶ}} & \TabHead{\SA{አበቅቴ}} & \TabHead{\SA{ነነዌ}} & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{፩} & \SA{፫} & \SA{፮} & \SA{አልቦ} & \SA{፰} & \SA{፳፪} & \SA{፲} & \SA{፩} & \SA{፲፯}\\
\SA{፪} & \SA{፫} & \SA{፮} & \SA{፲፩} & \SA{፳፬} & \SA{፰} & \SA{፳፱} & \SA{፬} & \SA{፫}\\
\SA{፫} & \SA{፫} & \SA{፮} & \SA{፳፪} & \SA{፲፭} & \SA{፳፱} & \SA{፲፰} & \SA{፪} & \SA{፳፬}\\
\SA{፬} & \SA{፫} & \SA{፮} & \SA{፫} & \SA{፩} & \SA{፲፭} & \SA{፯} & \SA{፭} & \SA{፲}\\
\SA{፭} & \SA{፫} & \SA{፮} & \SA{፲፬} & \SA{፳፬} & \SA{፰} & \SA{፳፮} & \SA{፩} & \SA{፫}\\
\SA{፮} & \SA{፫} & \SA{፮} & \SA{፳፭} & \SA{፰} & \SA{፳፪} & \SA{፲፭} & \SA{፮} & \SA{፲፯}\\
\SA{፯} & \SA{፫} & \SA{፮} & \SA{፮} & \SA{፩} & \SA{፲፭} & \SA{፬} & \SA{፪} & \SA{፲}\\
\SA{፰} & \SA{፫} & \SA{፮} & \SA{፲፯} & \SA{፲፭} & \SA{፳፱} & \SA{፳፫} & \SA{፯} & \SA{፳፬ ጋ [ሚያዝያ]}\\
\SA{፱} & \SA{፫} & \SA{፮} & \SA{፳፰} & \SA{፰} & \SA{፳፪} & \SA{፲፪} & \SA{፫} & \SA{፲፯}\\
\SA{፲} & \SA{፫} & \SA{፮} & \SA{፱} & \SA{፳፬} & \SA{፰} & \SA{፩} & \SA{፮} & \SA{፫}\\
\SA{፲፩} & \SA{፫} & \SA{፮} & \SA{፳} & \SA{፲፭} & \SA{፳፱} & \SA{፳} & \SA{፬} & \SA{፳፬}\\
\SA{፲፪} & \SA{፫} & \SA{፮} & \SA{፩} & \SA{፩} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፲}\\
\SA{፲፫} & \SA{፫} & \SA{፮} & \SA{፲፪} & \SA{፳፬} & \SA{፰} & \SA{፳፰} & \SA{፫} & \SA{፫}\\
\SA{፲፬} & \SA{፫} & \SA{፮} & \SA{፳፫} & \SA{፲፭} & \SA{፳፱} & \SA{፲፯} & \SA{፩} & \SA{፲፬ [፳፬]}\\
\SA{፲፭} & \SA{፫} & \SA{፮} & \SA{፬} & \SA{፩} & \SA{፲፭} & \SA{፮} & \SA{፬} & \SA{፲}\\
\SA{፲፮} & \SA{፫} & \SA{፮} & \SA{፲፭} & \SA{፲፯} & \SA{፩} & \SA{፳፭} & \SA{፯} & \SA{፳፮}\\
\SA{፲፯} & \SA{፫} & \SA{፮} & \SA{፳፮} & \SA{፰} & \SA{፳፪} & \SA{፲፬} & \SA{፭} & \SA{፲፯}\\
\SA{፲፰} & \SA{፫} & \SA{፮} & \SA{፯} & \SA{፩} & \SA{፲ [፲፭]} & \SA{፫} & \SA{፩} & \SA{፲}\\
\SA{፲፱} & \SA{፫} & \SA{፮} & \SA{፲፰} & \SA{፲፭} & \SA{፳፱} & \SA{፳፪} & \SA{፮} & \SA{፲፬ [፳፬]}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{9v} ቀዳም (Saturday)}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{20.06mm}>{\raggedleft\arraybackslash}p{15.42mm}>{\raggedleft\arraybackslash}p{17.22mm}>{\raggedleft\arraybackslash}p{13.56mm}>{\raggedleft\arraybackslash}p{13.71mm}>{\raggedleft\arraybackslash}p{18.45mm}>{\raggedleft\arraybackslash}p{16.18mm}>{\raggedleft\arraybackslash}p{19.70mm}>{\raggedleft\arraybackslash}p{12.10mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{ጥንትዮን}} & \TabHead{\SA{ሠርቀ ቲቶ}} & \TabHead{\SA{አበቅቴ}} & \TabHead{\SA{ነነዌ}} & \TabHead{\SA{በአተ፡ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{፩} & \SA{፬} & \SA{፯} & \SA{አልቦ} & \SA{፯} & \SA{፳፩} & \SA{፲} & \SA{፪} & \SA{፲፮}\\
\SA{፪} & \SA{፬} & \SA{፯} & \SA{፲፩} & \SA{፳፫ ጥ} & \SA{፯} & \SA{፳፱} & \SA{፭} & \SA{፪}\\
\SA{፫} & \SA{፬} & \SA{፯} & \SA{፳፪} & \SA{፲፬} & \SA{፳፰} & \SA{፲፰} & \SA{፫} & \SA{፳፫}\\
\SA{፬} & \SA{፬} & \SA{፯} & \SA{፫} & \SA{፴ ጥ} & \SA{፲፬} & \SA{፯} & \SA{፮} & \SA{፱}\\
\SA{፭} & \SA{፬} & \SA{፯} & \SA{፲፬} & \SA{፳፫} & \SA{፯} & \SA{፳፮} & \SA{፪} & \SA{፪}\\
\SA{፮} & \SA{፬} & \SA{፯} & \SA{፳፭} & \SA{፰ [፯]} & \SA{፳፪ [፳፩]} & \SA{፲፭} & \SA{፯} & \SA{፲፮}\\
\SA{፯} & \SA{፬} & \SA{፯} & \SA{፮} & \SA{፴ ጥ} & \SA{፲፬} & \SA{፬} & \SA{፫} & \SA{፱}\\
\SA{፰} & \SA{፬} & \SA{፯} & \SA{፲፯} & \SA{፳፩} & \SA{፭} & \SA{፳፫} & \SA{፩} & \SA{፴}\\
\SA{፱} & \SA{፬} & \SA{፯} & \SA{፳፰} & \SA{፰ [፯]} & \SA{፳፩} & \SA{፲፪} & \SA{፬} & \SA{፲፮}\\
\SA{፲} & \SA{፬} & \SA{፯} & \SA{፱} & \SA{፳፫} & \SA{፯} & \SA{፩} & \SA{፯} & \SA{፪}\\
\SA{፲፩} & \SA{፬} & \SA{፯} & \SA{፳} & \SA{፲፬} & \SA{፳፰} & \SA{፳} & \SA{፭} & \SA{፳፫}\\
\SA{፲፪} & \SA{፬} & \SA{፯} & \SA{፩} & \SA{፯} & \SA{፳፩} & \SA{፱} & \SA{፩} & \SA{፲፮}\\
\SA{፲፫} & \SA{፬} & \SA{፯} & \SA{፲፪} & \SA{፳፫ ጥ} & \SA{፯} & \SA{፳ [፳፰]} & \SA{፬} & \SA{፪}\\
\SA{፲፬} & \SA{፬} & \SA{፯} & \SA{፳፫} & \SA{፲፬} & \SA{፳፰} & \SA{፲፯} & \SA{፪} & \SA{፳፫}\\
\SA{፲፭} & \SA{፬} & \SA{፯} & \SA{፬} & \SA{፴ ጥ} & \SA{፲፬} & \SA{፮} & \SA{፭} & \SA{፱}\\
\SA{፲፮} & \SA{፬} & \SA{፯} & \SA{፲፭} & \SA{፳፫ ጥ} & \SA{፯} & \SA{፳፭} & \SA{፩} & \SA{፪}\\
\SA{፲፯} & \SA{፬} & \SA{፯} & \SA{፳፮} & \SA{፯} & \SA{፳፩} & \SA{፲፩ [፲፬]} & \SA{፮} & \SA{፲፮}\\
\SA{፲፰} & \SA{፬} & \SA{፯} & \SA{፯} & \SA{፴ ጥ} & \SA{፲፬} & \SA{፫} & \SA{፪} & \SA{፱}\\
\SA{፲፱} & \SA{፬} & \SA{፯} & \SA{፲፰} & \SA{፲፬} & \SA{፳፰} & \SA{፳፪} & \SA{፯} & \SA{፳፫}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{11r} እሁድ (Sunday)}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{20.27mm}>{\raggedleft\arraybackslash}p{15.63mm}>{\raggedleft\arraybackslash}p{17.42mm}>{\raggedleft\arraybackslash}p{13.76mm}>{\raggedleft\arraybackslash}p{16.68mm}>{\raggedleft\arraybackslash}p{16.87mm}>{\raggedleft\arraybackslash}p{13.55mm}>{\raggedleft\arraybackslash}p{19.91mm}>{\raggedleft\arraybackslash}p{12.31mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{ጥንትዮን}} & \TabHead{\SA{ሠርቀ ቲቶ}} & \TabHead{\SA{አበቅቴ}} & \TabHead{\SA{ነነዌ}} & \TabHead{\SA{በአተ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{፩} & \SA{፭} & \SA{፩} & \SA{አልቦ} & \SA{፮} & \SA{፳} & \SA{፲} & \SA{፫} & \SA{፲፭}\\
\SA{፪} & \SA{፭} & \SA{፩} & \SA{፲፩} & \SA{፳፪} & \SA{፮} & \SA{፳፱} & \SA{፮} & \SA{፩}\\
\SA{፫} & \SA{፭} & \SA{፩} & \SA{፳፪} & \SA{፲፫} & \SA{፳፯} & \SA{፲፰} & \SA{፬} & \SA{፳፪}\\
\SA{፬} & \SA{፭} & \SA{፩} & \SA{፫} & \SA{፳፱} & \SA{፲፫} & \SA{፯} & \SA{፯} & \SA{፰}\\
\SA{፭} & \SA{፭} & \SA{፩} & \SA{፲፬} & \SA{፪ [፳፪]} & \SA{፲፮ [፮]} & \SA{፳፮} & \SA{፫} & \SA{፩}\\
\SA{፮} & \SA{፭} & \SA{፩} & \SA{፳፭} & \SA{፲፫} & \SA{፳፯} & \SA{፲፭} & \SA{፩} & \SA{፳፪}\\
\SA{፯} & \SA{፭} & \SA{፩} & \SA{፮} & \SA{፳፱} & \SA{፲፫} & \SA{፬} & \SA{፬} & \SA{፰}\\
\SA{፰} & \SA{፭} & \SA{፩} & \SA{፲፯} & \SA{፳} & \SA{፬} & \SA{፳፫} & \SA{፪} & \SA{፳፱}\\
\SA{፱} & \SA{፭} & \SA{፩} & \SA{፳፰} & \SA{፮} & \SA{፳} & \SA{፲፪} & \SA{፭} & \SA{፲፭}\\
\SA{፲} & \SA{፭} & \SA{፩} & \SA{፱} & \SA{፱ [፳፱]} & \SA{፲፫} & \SA{፩} & \SA{፩} & \SA{፰}\\
\SA{፲፩} & \SA{፭} & \SA{፩} & \SA{፳} & \SA{፲፫} & \SA{፳፯} & \SA{፳} & \SA{፮} & \SA{፳፪}\\
\SA{፲፪} & \SA{፭} & \SA{፩} & \SA{፩} & \SA{፮} & \SA{፳} & \SA{፱} & \SA{፪} & \SA{፲፭}\\
\SA{፲፫} & \SA{፭} & \SA{፩} & \SA{፲፪} & \SA{፳፪} & \SA{፮} & \SA{፳፰} & \SA{፭} & \SA{፩}\\
\SA{፲፬} & \SA{፭} & \SA{፩} & \SA{፳፫} & \SA{፲፫} & \SA{፳፯} & \SA{፲፯} & \SA{፫} & \SA{፳፪}\\
\SA{፲፭} & \SA{፭} & \SA{፩} & \SA{፬} & \SA{፳፱} & \SA{፲፫} & \SA{፮} & \SA{፮} & \SA{፰}\\
\SA{፲፮} & \SA{፭} & \SA{፩} & \SA{፲፭} & \SA{፲፪ [፳፪]} & \SA{፳፮ [፮]} & \SA{፳፭} & \SA{፪} & \SA{፩}\\
\SA{፲፯} & \SA{፭} & \SA{፩} & \SA{፳፮} & \SA{፮} & \SA{፳} & \SA{፲፬} & \SA{፯} & \SA{፲፭}\\
\SA{፲፰} & \SA{፭} & \SA{፩} & \SA{፯} & \SA{፳፱} & \SA{፲፫} & \SA{፫} & \SA{፫} & \SA{፰}\\
\SA{፲፱} & \SA{፭} & \SA{፩} & \SA{፲፰} & \SA{፳} & \SA{፬} & \SA{፳፪} & \SA{፬ [፩]} & \SA{፳፱}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{11v} ሰኑይ (Monday)}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{20.17mm}>{\raggedleft\arraybackslash}p{15.53mm}>{\raggedleft\arraybackslash}p{17.33mm}>{\raggedleft\arraybackslash}p{13.67mm}>{\raggedleft\arraybackslash}p{10.31mm}>{\raggedleft\arraybackslash}p{18.56mm}>{\raggedleft\arraybackslash}p{13.45mm}>{\raggedleft\arraybackslash}p{21.60mm}>{\raggedleft\arraybackslash}p{15.79mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{ጥንትዮን}} & \TabHead{\SA{ሠርቀ ቲቶ}} & \TabHead{\SA{አበቅቴ}} & \TabHead{\SA{ነነዌ}} & \TabHead{\SA{በአተ፡ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ፡ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{፩} & \SA{፮} & \SA{፪} & \SA{አልቦ} & \SA{፭} & \SA{፲፱} & \SA{፲} & \SA{፬} & \SA{፲፬}\\
\SA{፪} & \SA{፮} & \SA{፪} & \SA{፲፩} & \SA{፳፩} & \SA{፭} & \SA{፳፱} & \SA{፯} & \SA{፴}\\
\SA{፫} & \SA{፮} & \SA{፪} & \SA{፳፪} & \SA{፲፪} & \SA{፳፫ [፳፮]} & \SA{፲፰} & \SA{፭} & \SA{፳፩}\\
\SA{፬} & \SA{፮} & \SA{፪} & \SA{፫} & \SA{፭} & \SA{፲፱} & \SA{፯} & \SA{፩} & \SA{፲፬}\\
\SA{፭} & \SA{፮} & \SA{፪} & \SA{፲፬} & \SA{፳፩} & \SA{፭} & \SA{፳፮} & \SA{፬} & \SA{፴ ጋ}\\
\SA{፮} & \SA{፮} & \SA{፪} & \SA{፳፭} & \SA{፲፪} & \SA{፳፮} & \SA{፲፭} & \SA{፪} & \SA{፳፩}\\
\SA{፯} & \SA{፮} & \SA{፪} & \SA{፮} & \SA{፳፰} & \SA{፲፪} & \SA{፬} & \SA{፭} & \SA{፯}\\
\SA{፰} & \SA{፮} & \SA{፪} & \SA{፲፯} & \SA{፲፱} & \SA{፫} & \SA{፳፫} & \SA{፫} & \SA{፳፰}\\
\SA{፱} & \SA{፮} & \SA{፪} & \SA{፳፰} & \SA{፭} & \SA{፲፱} & \SA{፲፪} & \SA{፮} & \SA{፲፬}\\
\SA{፲} & \SA{፮} & \SA{፪} & \SA{፱} & \SA{፳፰} & \SA{፲፪} & \SA{፩} & \SA{፪} & \SA{፯}\\
\SA{፲፩} & \SA{፮} & \SA{፪} & \SA{፳} & \SA{፲፪} & \SA{፳፮} & \SA{፳} & \SA{፯} & \SA{፳፩}\\
\SA{፲፪} & \SA{፮} & \SA{፪} & \SA{፩} & \SA{፭} & \SA{፲፱} & \SA{፱} & \SA{፫} & \SA{፲፬}\\
\SA{፲፫} & \SA{፮} & \SA{፪} & \SA{፲፪} & \SA{፳፩} & \SA{፭} & \SA{፳፰} & \SA{፮} & \SA{፴ ጋ}\\
\SA{፲፬} & \SA{፮} & \SA{፪} & \SA{፳፫} & \SA{፲፪} & \SA{፳፮} & \SA{፲፯} & \SA{፬} & \SA{፳ [፳፩]}\\
\SA{፲፭} & \SA{፮} & \SA{፪} & \SA{፬} & \SA{፳፰} & \SA{፲፪} & \SA{፮} & \SA{፯} & \SA{፯}\\
\SA{፲፮} & \SA{፮} & \SA{፪} & \SA{፲፭} & \SA{፳፩} & \SA{፭} & \SA{፳፭} & \SA{፫} & \SA{፴}\\
\SA{፲፯} & \SA{፮} & \SA{፪} & \SA{፳፮} & \SA{፲፪} & \SA{፳፮} & \SA{፲፬} & \SA{፩} & \SA{፳፩}\\
\SA{፲፰} & \SA{፮} & \SA{፪} & \SA{፯} & \SA{፳፰} & \SA{፲፪} & \SA{፫} & \SA{፬} & \SA{፯}\\
\SA{፲፱} & \SA{፮} & \SA{፪} & \SA{፲፰} & \SA{፲፱} & \SA{፫} & \SA{፳፪} & \SA{፪} & \SA{፳፰}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{15r} ረቡዕ (Wednesday)}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{21.54mm}>{\raggedleft\arraybackslash}p{15.11mm}>{\raggedleft\arraybackslash}p{18.69mm}>{\raggedleft\arraybackslash}p{13.25mm}>{\raggedleft\arraybackslash}p{9.84mm}>{\raggedleft\arraybackslash}p{18.14mm}>{\raggedleft\arraybackslash}p{13.03mm}>{\raggedleft\arraybackslash}p{21.18mm}>{\raggedleft\arraybackslash}p{15.61mm}}{\toprule \TabHead{\SA{ዓውደ፡ ቀመር}} & \TabHead{\SA{ጥንትዮን}} & \TabHead{\SA{ሠርቀ፡ ቲቶ}} & \TabHead{\SA{አበቅቴ}} & \TabHead{\SA{ነነዌ}} & \TabHead{\SA{በአተ፡ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ፡ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{፩} & \SA{፩} & \SA{፬} & \SA{አልቦ} & \SA{፫} & \SA{፲፯} & \SA{፲} & \SA{፮} & \SA{፲፪}\\
\SA{፪} & \SA{፩} & \SA{፬} & \SA{፲፩} & \SA{፳፮} & \SA{፲} & \SA{፳፱} & \SA{፪} & \SA{፭}\\
\SA{፫} & \SA{፩} & \SA{፬} & \SA{፳፪} & \SA{፲} & \SA{፳፬} & \SA{፲፰} & \SA{፯} & \SA{፲፱}\\
\SA{፬} & \SA{፩} & \SA{፬} & \SA{፫} & \SA{፫} & \SA{፲፯} & \SA{፯} & \SA{፫} & \SA{፲፪}\\
\SA{፭} & \SA{፩} & \SA{፬} & \SA{፲፬} & \SA{፲፱} & \SA{፫} & \SA{፳፮} & \SA{፮} & \SA{፳፰ ጋ}\\
\SA{፮} & \SA{፩} & \SA{፬} & \SA{፳፭} & \SA{፲} & \SA{፳፬} & \SA{፲፭} & \SA{፬} & \SA{፲፱}\\
\SA{፯} & \SA{፩} & \SA{፬} & \SA{፮} & \SA{፳፮} & \SA{፲} & \SA{፬} & \SA{፯} & \SA{፭}\\
\SA{፰} & \SA{፩} & \SA{፬} & \SA{፲፯} & \SA{፲፯} & \SA{፩} & \SA{፳፫} & \SA{፭} & \SA{፳፮}\\
\SA{፱} & \SA{፩} & \SA{፬} & \SA{፳፰} & \SA{፲} & \SA{፳፬} & \SA{፲፪} & \SA{፩} & \SA{፲፱}\\
\SA{፲} & \SA{፩} & \SA{፬} & \SA{፱} & \SA{፳፮} & \SA{፲} & \SA{፩} & \SA{፬} & \SA{፭}\\
\SA{፲፩} & \SA{፩} & \SA{፬} & \SA{፳} & \SA{፲፯} & \SA{፩} & \SA{፳} & \SA{፪} & \SA{፳፮}\\
\SA{፲፪} & \SA{፩} & \SA{፬} & \SA{፩} & \SA{፫} & \SA{፲፯} & \SA{፱} & \SA{፭} & \SA{፲፪}\\
\SA{፲፫} & \SA{፩} & \SA{፬} & \SA{፲፪} & \SA{፳፮} & \SA{፲} & \SA{፳፰} & \SA{፩} & \SA{፭}\\
\SA{፲፬} & \SA{፩} & \SA{፬} & \SA{፳፫} & \SA{፲} & \SA{፳፬} & \SA{፲፯} & \SA{፮} & \SA{፲፱}\\
\SA{፲፭} & \SA{፩} & \SA{፬} & \SA{፬} & \SA{፫} & \SA{፲፯} & \SA{፮} & \SA{፪} & \SA{፲፮ [፲፪]}\\
\SA{፲፮} & \SA{፩} & \SA{፬} & \SA{፲፭} & \SA{፲፱} & \SA{፲፫ [፫]} & \SA{፳፭} & \SA{፭} & \SA{፳፰ ጋ}\\
\SA{፲፯} & \SA{፩} & \SA{፬} & \SA{፳፮} & \SA{፲} & \SA{፳፬} & \SA{፲፬} & \SA{፫} & \SA{፲፱}\\
\SA{፲፰} & \SA{፩} & \SA{፬} & \SA{፯} & \SA{፳፮} & \SA{፲} & \SA{፫} & \SA{፮} & \SA{፭}\\
\SA{፲፱} & \SA{፩} & \SA{፬} & \SA{፲፰} & \SA{፲፯} & \SA{፩} & \SA{፳፪} & \SA{፬} & \SA{፳፮}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{15v} ሐሙስ (Thursday)}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{18.86mm}>{\raggedleft\arraybackslash}p{14.22mm}>{\raggedleft\arraybackslash}p{16.01mm}>{\raggedleft\arraybackslash}p{12.35mm}>{\raggedleft\arraybackslash}p{16.10mm}>{\raggedleft\arraybackslash}p{17.25mm}>{\raggedleft\arraybackslash}p{15.80mm}>{\raggedleft\arraybackslash}p{20.29mm}>{\raggedleft\arraybackslash}p{15.52mm}}{\toprule \TabHead{\SA{ዓውደ ቀመር}} & \TabHead{\SA{ጥንትዮን}} & \TabHead{\SA{ሠርቀ ቲቶ}} & \TabHead{\SA{አበቅቴ}} & \TabHead{\SA{ነነዌ}} & \TabHead{\SA{በአተ፡ ጾም}} & \TabHead{\SA{ፍሥሕ}} & \TabHead{\SA{ዕለተ፡ ፍሥሕ}} & \TabHead{\SA{ፋሲካ}}\\[2pt]\midrule
\SA{፩} & \SA{፪} & \SA{፭} & \SA{አልቦ} & \SA{፪} & \SA{፲፮} & \SA{፲} & \SA{፯} & \SA{፲፩}\\
\SA{፪} & \SA{፪} & \SA{፭} & \SA{፲፩} & \SA{፳፭} & \SA{፱} & \SA{፳፬ [፳፱]} & \SA{፫} & \SA{፬}\\
\SA{፫} & \SA{፪} & \SA{፭} & \SA{፳፪} & \SA{፲፮} & \SA{፴} & \SA{፲፰} & \SA{፩} & \SA{፳፭}\\
\SA{፬} & \SA{፪} & \SA{፭} & \SA{፫} & \SA{፪} & \SA{፲፮} & \SA{፯} & \SA{፬} & \SA{፳፮ [፲፩]}\\
\SA{፭} & \SA{፪} & \SA{፭} & \SA{፲፬} & \SA{፲፰} & \SA{፪} & \SA{፳፮} & \SA{፯} & \SA{፳፯ ጋ}\\
\SA{፮} & \SA{፪} & \SA{፭} & \SA{፳፭} & \SA{፱} & \SA{፳፫} & \SA{፲፭} & \SA{፭} & \SA{፲፰}\\
\SA{፯} & \SA{፪} & \SA{፭} & \SA{፮} & \SA{፪} & \SA{፲፮} & \SA{፬} & \SA{፩} & \SA{፲፩}\\
\SA{፰} & \SA{፪} & \SA{፭} & \SA{፲፯} & \SA{፲፮} & \SA{፴} & \SA{፳፫} & \SA{፮} & \SA{፳፭}\\
\SA{፱} & \SA{፪} & \SA{፭} & \SA{፳፰} & \SA{፪ [፱]} & \SA{፳፫} & \SA{፲፪} & \SA{፪} & \SA{፲፰}\\
\SA{፲} & \SA{፪} & \SA{፭} & \SA{፱} & \SA{፳፭} & \SA{፱} & \SA{፩} & \SA{፭} & \SA{፬}\\
\SA{፲፩} & \SA{፪} & \SA{፭} & \SA{፳} & \SA{፲፮} & \SA{፴} & \SA{፳} & \SA{፫} & \SA{፳፭}\\
\SA{፲፪} & \SA{፪} & \SA{፭} & \SA{፩} & \SA{፪} & \SA{፲፮} & \SA{፱} & \SA{፮} & \SA{፲፩}\\
\SA{፲፫} & \SA{፪} & \SA{፭} & \SA{፲፪} & \SA{፲፭ [፳፭]} & \SA{፳፱ [፱]} & \SA{፳፰} & \SA{፪} & \SA{፬}\\
\SA{፲፬} & \SA{፪} & \SA{፭} & \SA{፳፫} & \SA{፱} & \SA{፳፫} & \SA{፲፯} & \SA{፯} & \SA{፲፰}\\
\SA{፲፭} & \SA{፪} & \SA{፭} & \SA{፬} & \SA{፪} & \SA{፲፮} & \SA{፮} & \SA{፫} & \SA{፲፩}\\
\SA{፲፮} & \SA{፪} & \SA{፭} & \SA{፲፭} & \SA{፲፰} & \SA{፪} & \SA{፳፭} & \SA{፮} & \SA{፳፯ ጋ}\\
\SA{፲፯} & \SA{፪} & \SA{፭} & \SA{፳፮} & \SA{፱} & \SA{፳፫} & \SA{፲፬} & \SA{፩ [፬]} & \SA{፲፰}\\
\SA{፲፰} & \SA{፪} & \SA{፭} & \SA{፯} & \SA{፳፭} & \SA{፱} & \SA{፫} & \SA{፯} & \SA{፬}\\
\SA{፲፱} & \SA{፪} & \SA{፭} & \SA{፲፰} & \SA{፲፮} & \SA{፴} & \SA{፳፪} & \SA{፭} & \SA{፳፭}\\
\bottomrule}{}\hss}
\Or{\AtKey{oC21}}{\hyperlink{eC21}{\color{Ochre}21}}{\Leaf{17r}በሆሣዕና፡ ለእመ፡ ኮነ፡ ፍሥሕ፡ ፯ወስክ፡ ፋሲካ፡ ትረክብ፡ በሰኑይ፡ ፮ወስክ፡ በሠሉስ፡ ፭ወስክ፡ በረቡዕ፡ ፬ወስክ፡ በሐሙስ፡ ፫በዓርብ፡ ፪በቀዳም፡ ፩ወስክ።።}
\Or{\AtKey{oC22}}{\hyperlink{eC22}{\color{Ochre}22}}{ከመ፡ ታእምር፡ ልደተ፡ ወርኅ፡ ላዕለ፡ መናፍቅ፡ ወአበቅቴ፡ ወሠርቀ፡ ዕለት፡ ወስክ፡ ፪ዕለተ፡ ጠቢባን፡ ግድፍ፡ በ፴ወዘተርፈከ፡ ውእቱ፡ ልደተ፡ ወርኅ።}
\Or{\AtKey{oC23}}{\hyperlink{eC23}{\color{Ochre}23}}{መጥቅዕ፡ በቀዳም፡ ለእመ፡ ኮነ፡ ፳፪ወስክ፡ በአተጾም፡ ትረክብ፡ በእሁድ፡ ፳፩በሰኑይ፡ ፳በሠሉስ፡ ፲፱በረቡዕ፡ ፲፰በሐሙስ፡ ፲፯በዓርብ፡ ፲፮። መጥቅዕ፡ በቀዳም፡ ለእመ፡ ኮነ፡ ፲ወ፱ወስክ፡ ደብረዘይት፡ ትረክብ፡ በእሁድ፡ ፲ወ፰ በሰኑይ፡ ፲ወ፯በሠሉስ፡ ፲፮በረቡዕ፡ ፲፭፡ በሐሙስ፡ ፲፬በዓርብ ፲፫። መጥቅ፡ በቀዳም፡ ለእመ፡ ኮነ፡ ፲፯ወስክ፡ ፋሲካ፡ ትረክብ፡ ወከማሁ፡ አዕትት፡ ፩እስከ፡ ዓርብ። መጥቅዕ፡ በቀዳም፡ ለእመ፡ ኮነ፡ ፲፩ወስክ፡ ረክበ፡ ትረክብ፡ ወከማሁ፡ ግበር፡ እስከ፡ ዓርብ። መጥቅዕ፡ ለእመ፡ ኮነ፡ በቀዳም፡ ፳፮ወስክ በዐለ፡ ፵ትረክብ፡ ወከማሁ፡ ተአትት፡ እስከ፡ ዓርብ። መጥቅዕ በቀዳም፡ ለእመ፡ ኮነ፡ ፮ወስ፡ በዐለ፡ ፶ትረክ፡ ወከማሁ፡ አዕትት፡ እስከ፡ ዓር። መጥቅዕ፡ በቀዳም፡ ለእመ፡ ኮነ፡ ፰ወስክ፡ ነነዌ፡ ትረክ፡ ወከማሁ፡ አዕት፡ ለለ፩እስከ፡ ዓርብ።}
\Or{\AtKey{oC24}}{\hyperlink{eC24}{\color{Ochre}24}}{መጥቅዕ፡ ለእመረከብከ፡ ፲ወ፱ወስክ፡ ዘይመጽእ፡ መጥቅዕ፡ ትረክ፡ ፰ወስክ፡ ዘዓመቱ፡ ትረ፡ ፲ወስክ፡ ፍሥሕ፡ ትረክ፡ ፲፩ወስ፡ ዘኅለፈ፡ መጥቅዕ፡ ትረ። በአተ፡ ጾም፡ ለእመ፡ ረከብከ፡ ፳፯ወስ፡ ደብረ፡ ዘይት፡ ትረ፡ ደብረ፡ ዘይት፡ ለእመ፡ ረከብከ፡ ፳፰ወስ፡ ፋሲካ፡ ትረ። ፋሲካ፡ ለእመ፡ ረከብከ፡ ፳፬፡ ወስ፡ ረክብ፡ ትረ። ረክበ፡ ለእመ፡ ረከብከ፡ ፲፭ወስ፡ ዕርገተ፡ ትረ፡ ዕርገተ፡ \Leaf{17v}ለእመ፡ ረከብከ፡ ፲ወስክ፡ በዐለ፡ ፶ትረ። በዐለ፡ ፶ለእመ፡ ረከብከ፡ ፫ወስክ፡ ምሕላ፡ ትረክ። በአተ፡ ጾም፡ ለእመ፡ ረከብከ፡ ፳፭ወስክ፡ ፋሲካ፡ ትረ። ፋሲካ፡ ለእመ፡ ረከብከ፡ ፭ወስክ፡ በአተ፡ ጾም፡ ትረክ። መጥቅዐ፡ ለእመ፡ ረከብከ፡ ፱ወስክ፡ ጾመ፡ አይሁድ፡ ትረ። ጾመ፡ አይሁድ፡ ለእመ፡ ረከብከ፡ ፭ወስክ፡ መጸለተ ትረ። በአተ፡ ጾም፡ ለእመ፡ ረከብከ፡ ፬ወስ፡ ዕርገተ፡ ትረ። ፍሥሕ፡ ለእመ፡ ረከብከ፡ ፲ወ፱ወስ፡ ዘይመጽእ፡ ፍሥሕ፡ ትረ፡ እመጥቅዕ፡ እስከ፡ ፍሥሕ፡ ፻፺ዕለት።}
\Or{\AtKey{oC25}}{\hyperlink{eC25}{\color{Ochre}25}}{በአተ፡ ጾም፡ በቀዳም፡ ለእመ፡ ኮነ፡ እመጥቅዕ፡ እስከ፡ በአተ፡ ጾም፡ ፻፵፪ዕለት፡ በእሁድ፡ ለእመ፡ ኮነ፡ ፻፵፩ወከመዝ፡ ተአትት፡ ፩፩እስከ፡ ዓርብ።}
\Or{\AtKey{oC26}}{\hyperlink{eC26}{\color{Ochre}26}}{ስብከተ፡ ገና፡ ኤልያስ፡ ለእመ፡ ኮነ፡ በሠሉስአመ፡ ፲ወ፫ግበር፡ በረቡዕ፡ ለእመ፡ ኮነ፡ በ፲፪በሐሙስ፡ ፲ወ፩በዓርብ፡ ፲በቀዳም፱በእሁድ፡ ፰በሰኑይ፡ ፯።}
\Or{\AtKey{oC27}}{\hyperlink{eC27}{\color{Ochre}27}}{መጥቅዕ፡ በሠርቀ፡ ሌሊት፡ አመ፡ ፩ወትረ፡ ይከውን። ጾመ፡ አይሁድ፡ አመ፡ ፲መጸለት፡ አመ፡ ፲ወ፭ፍሥሕ፡ አመ፡ ፲ወ፬ጾመ፡ ድኅነት፡ አመ፡ ፳ወ፯ለነሐሴ፡ ይከውን፡ ወትረ፡ ይከውን፡ ዮዲት፡ አመ፡ ፲ልበ፡ ምድር፡ አመ፡ ፲ወ፭በሠርቀ፡ ሌሊት።}
\Or{\AtKey{oC28}}{\hyperlink{eC28}{\color{Ochre}28}}{በ፩ቀመር ይከውን፡ በአተ፡ ጾም፡ አመ፡ ፩፡ ለየካቲት፡ ፬ጊዜ። ወበ፴፭ዓመት፡ ወበ፻፴ዓመት፡ ወ፪፻፳ወ፭ዓመት፡። ወ፫፻፳ዓመት። ወፋሲካሂ፡ አመ፴ሁ፡ ለሚያዝያ፡ ፬ጊዜ፡ ይከውን፡ በ፻ወ፫ዓመት፡ ወበ፻፺፰ዓመት፡ ወ፪፻፺ወ፫ዓመት፡ ወበ፫፻፹ወ፰ዓመት።።}
\Or{\AtKey{oC29}}{\hyperlink{eC29}{\color{Ochre}29}}{ከመ፡ ታእምር፡ ልደተ፡ አበቅቴ፡ ወግድፍ፡ ዓመተ፡ ዓለም፡ በ፲ወ፱ዘውእቱ፡ ዓውድ፡ ወዘተርፈከ፡ አንብር፡ ፩ወአሥሮን፡ ወደምር፡ ዘአሠርከ፡ ምስለ፡ \Leaf{18r}እምን፡ ወግድፍ፡ በበ፴ወዘተርፈከ፡ እም፴ውእቱ፡ አበቅቴ፡}
\Or{\AtKey{oC30}}{\hyperlink{eC30}{\color{Ochre}30}}{ወከመ፡ ትርከብ፡ መጥቅዓ፡ ለእሉ፡ ዘተርፉ፡ እምአመተ፡ ዓለም፡ ድኅረ፡ አዕተትከ፡ ፩እምኒሆሙ፡ ወስክ ላዕሌሆሙ፡ በበ፲፰ወግድ፡ በበ፴ወዘተርፈከ፡ እም፴ውእቱ፡ መጥቅዕ። መጥቅዕሰ፡ አመ፡ ፲ወ፭ለመስከረም፡ ኢይወርድ፡ ወአመ፲ወ፫ለጥቅምት፡ ኢየዓዱ።}
\Or{\AtKey{oC31}}{\hyperlink{eC31}{\color{Ochre}31}}{ለእመ፡ ኮነ፡ መጥቅዕ፡ በቀዳም፡ ፰ወስ፡ ነነዌ፡ ትረክብ፡ በእሁድ፡ ፯ በሰኑይ፡ ፮በሠሉስ፡ ፭በረቡዕ፡ ፬በሐሙስ፡ ፫በዓርብ፡ ፪፤ ነነዌሰ፡ አመ፡ ፲ወ፯ለጥር፡ ኢይወርድ፡ አመ፡ ፳ወ፩ለየካቲት፡ ኢየዓዱ።።}
\Or{\AtKey{oC32}}{\hyperlink{eC32}{\color{Ochre}32}}{አበቅቴ፡ ወፍሥሕ፡ አመ፡ ይበዝኅ፡ ይከውኑ፡ ፵ወአመ፡ ይውኅዱ፡ ፲}
\Or{\AtKey{oC33}}{\hyperlink{eC33}{\color{Ochre}33}}{ላዕለ፡ ነነዌ፡ ወስክ፡ ፲ወ፬በአተ፡ ጾም፡ ትረክብ፡፡ ፲ወ፩ወስክ፡ ደብረ፡ ዘይት፡ ትረክብ፡ ፪ወስ፡ ሆሣዕና፡ ትረ፡ ፱ለፋሲካ፡ ፫ለረክብ፡ ፲፰ለዕርገት፡ ፳፰ለበዐለ፡ ፶፡ ፩ለጾመ፡ ድኅነት፡ ፮ለጾመ፡ ሐዋርያት፡}
\Or{\AtKey{oC34}}{\hyperlink{eC34}{\color{Ochre}34}}{መጥቅዕ፡ በቀዳም፡ ለእመ፡ ኮነ፡ ይከውን፡ አሜሃ፡ እስከ፡ በአተ፡ ጾም፡ ፻፵፪ዕለት፡ ወለእመ፡ ገደፍከ፡ በበ፴ሁ፡ ይተርፈከ፡ ፳ወ፪ውእቱ፡ ተውሳከ፡ በአተ፡ ጾም፡ ወለእመ፡ ኮነ፡ በእሁድ፡ ፻፵ወ፩በሰኑይ፡ ፻፵በሠሉስ፡ ፻፴፱በረቡዕ፡ ፻፴፰በሐሙስ፡ ፻፴፯በዓርብ፡ ፻፴፮ወግድፍ፡ በበ፴ዕለቱ፡ ወዘተርፈ፡ እም፴ውእቱ፡ ተውሳከ፡ በአተ፡ ጾም።}
\Or{\AtKey{oC35}}{\hyperlink{eC35}{\color{Ochre}35}}{ወእምከመ፡ ረከብከ፡ ፍሥሕ፡ ፳ወስክ፡ ወትረክብ፡ መጥቅዓ፡ አመት፡ ዘሀሎከ፡ ቦቱ፡ ወለእመ፡ ወስከ፡ ፱፡ ትረ፡ መጥቅዓ፡ ዓመት፡ ዘይመጽእ፡ እመጥቅዕ፡ እስከ፡ ፍሥሕ፡ ፻፺ዕለት ወግድፍ፡ በበ፴ይተርፈከ፡ ለከ፡ ፲ውእቱ፡ ተውሳከ፡ ፍሥሕ። እመነነዌ፡ እስከ፡ በአተ፡ ጾም፡ ፲ወ፬ዕለት፡ ው\Leaf{18v}እቱ፡ ተውሳከ፡ በአተ፡ ጾም፡ እምበአተ፡ ጾም፡ እስከ፡ ደብረ፡ ዘይት፡ ፳፯ዕለት፡ ወደምር፡ ቦቱ፡ ውእተ፡ ፲ወ፬ዕለተ ወግድፍ፡ በበ፴ሁ፡ ወይተርፍ፡ ፲ወ፩ውእቱ፡ ተውሳከ ደብረ፡ ዘይት። እምደብረ፡ ዘይት፡ እስከ፡ ሆሣዕና፡ ፳ወ፩ዕለት፡ ወደምር፡ ቦቱ፡ ውእተ፡ ፲ወ፩ዕለተ፡ ወይከውን፡ ፴ወ፪ወግድፍ፡ ፴ሁ፡ ወይተርፍ፡ ፪ውእቱ፡ ተውሳከ፡ ሆሣዕና። ወእምሆሳዕና፡ እስከ፡ ፋሲካ፡ ፯ዕለተ፡ ወደምር፡ ቦቱ፡ ውእተ፡ ፪ወይከውን፡ ፱፡ ውእቱ ተውሳከ፡ ፋሲካ፡ እምፋሲካ፡ እስከ፡ ረክብ፡ ፳ወ፬ዕለት፡ ወደምር፡ ቦቱ፡ ውእተ፡ ፱ወይከውን፡ ፴ወ፫ወግድፍ፡ ፴ሁ፡ ወይተርፍ፡ ፫ውእቱ፡ ተውሳከ፡ ረክብ፡ እምረክብ፡ እስከ፡ ዕርገት፡ ፲ወ፭ዕለት፡ ወደምር፡ ቦቱ፡ ውእተ፡ ፫ወይከውን፡ ፲ወ፰ውእቱ፡ ተውሳከ፡ ዕርገት፡ እምዕርገት፡ እስከ፡ በዐለ፡ ፶፲ዕለት፡ ወደምር፡ ቦቱ ውእተ፡ ፲ወ፰ወይከውን፡ ፳ወ፰ተውሳከ፡ በዐለ፡ ፶፤}
\Or{\AtKey{oC36}}{\hyperlink{eC36}{\color{Ochre}36}}{መጥቅዕ፡ አመ፡ ፲ወ፭፡ ለመስከረም፡ ኢይወርድ፡ ወአመ፡ ፲ወ፫ለጥቅምት፡ ኢየዓዱ፡ ወይውዕል፡ በ፲ወ፰ዕለት፡ ይትዌሰክ፡ ለአውጽኡ፡ መጥቅዕ፡ ጾመ፡ አይሁድ፡ አመ፡ ፳ወ፬ለመስከረም፡ ኢይወርድ፡ ወእም፳ወ፪ለጥቅምት፡ ኢየዓዱ። መጸለት፡ አመ፡ ፳ወ፱ለመስከረም፡ ኢይወርድ፡ ወእም፳ወ፯ለጥቅምት፡ ኢየዓዱ፡ ደብረ፡ ዘይት፡ አመ፡ ፳ወ፰ለየካቲት፡ ኢይወርድ፡ ወእም፪ለሚያዝያ፡ ኢየዓዱ፡ ረክብ፡ እም፳ለሚያዝያ፡ ኢይወርድ፡ ወእም፳ወ፬ለግንቦት፡ ኢየዓዱ። ዕርገት፡ እም፭ለግንቦት፡ ኢይወርድ፡ ወእም፱፡ ለሰኔ፡ ኢየዓዱ፤ \Leaf{19r}በዐለ፡ ፶እም፲ወ፭ለግንቦት፡ ኢይወርድ፡ ወአመ፡ ፲ወ፱ለሰኔ፡ ኢየዓዱ።፨}
\Or{\AtKey{oC37}}{\hyperlink{eC37}{\color{Ochre}37}}{ወከመ፡ ታእምር፡ ዕለተ፡ ዮሐንስ፡ ክፍል፡ ዓመተ፡ ዓለም፡ ፬ኅበ፬ወወስክ፡ ዲቤሁ፡ መጠነ፡ ራብዕታ፡ ወዓዲ፡ ወስክ፡ ዲቤሁ፡ ፪ዕለተ፡ ጠቢባን፡ ወግድፍ፡ በበ፯ወዘተርፈ፡ እም፯ውእቱ፡ ዕለተ፡ ዮሐንስ፡ ለእመ፡ ፩ተርፈከ፡ እሁድ፡ ወ፪ሰኑይ፡ ወ፫ሠሉስ፡ ወከማሁ፡ እስከ፡ ቀዳም። ከመ፡ ትርከብ፡ ጥንትዮን፡ አዕትት፡ ፩}
\Or{\AtKey{oC38}}{\hyperlink{eC38}{\color{Ochre}38}}{ወካዕበ፡ በዘተአምር፡ ጳጉሜን፡ እኂዘከ፡ ዓመተ፡ ዓለም፡ ወክፍሎ፡ ለ፬እድ፡ ወለእመ፡ ጠንቀቀ፡ ዮሐንስ፡ ወለእመ፡ ወጽአ፡ ፩ማቴዎስ፡ ወ፪ማርቆስ፡ ወ፫ሉቃስ፡ ወ፬የሐንስ፡}
\Or{\AtKey{oC39}}{\hyperlink{eC39}{\color{Ochre}39}}{መጥቅዕ፡ በሠርቀ፡ ሌሊት፡ አመ፡ ፩ለጥቅምት፡ ወትረ፡ ይከውን። ወበአተ፡ ጾም፡ በሌሊ[…]እም፲ወ፪ለየካቲት፡ ታሕተ፡ ኢይወርድ፡ ወእም፲ወ፯፡ ላዕለ፡ ኢየዓዱ፡}
\Or{\AtKey{oC40}}{\hyperlink{eC40}{\color{Ochre}40}}{ወእምሳኒታ፡ መጥቅዕ፡ እስከ፡ በአተ፡ ጾም፡ ፻፵ወ፪ወግድፍ፡ በበ፴ወለእመ፡ ተርፈከ፡ ፳ወ፪ውእቱ፡ ተውሳከ፡ ቀዳም፡ ወለእመ፡ ተርፈ፡ ፳ወ፩ተውሳከ፡ እሁድ፡ ወከማሁ፡ እስከ፡ ዓርብ። ለእመ፡ ኮነ፡ መጥቅዕ፡ በቀዳም፡ እምአሜሃ፡ እስከ፡ ነነዌ፡ ፻፳ወ፰ዕለት፡ ወግድፍ፡ በበ፴ወይተርፍ፡ ፰ውእቱ፡ ወስክ፡ ለረኪበ፡ ነነዌ፡ በቀዳሚት፡ ዕለት፡ ሰንበት፡ ወለእመ፡ ኮነ፡ በእሁድ፡ ፻፳ወ፯ወበሰኑይ፡ ፻፳፮ወበሠሉስ፡ ፻፳ወ፭ወበረቡዕ፡ ፻፳ወ፬ወበሐሙስ፡ ፻፳ወ፫ ወበዓርብ፡ ፻፳ወ፪፡፡}
\Or{\AtKey{oC41}}{\hyperlink{eC41}{\color{Ochre}41}}{፲ወ፱ዓውደ፡ ቀመር፡ ይሰመይ፡ ወበዝ፡ ኍልቍ፡ ዓውድ፡ ይበጽሖ፡ ለማቴዎስ፡ ፯ዓው \Leaf{19v}ይበጽሖ፡ ለማቴዎስ፡ ፯ዓውድ፡ በኍልቍ፡ ፯ዕለታት፡ ዘውእቶሙ፡ እሁድ፡ ሰኑይ፡ ሠሉስ፡ ረቡዕ፡ ሐሙስ፡ ዓርብ፡ ቀዳም፡ ወይከውን፡ ፻፴ወ፫ዓመት። ዘውእቱ፡ መንፈቀ፡ መንፈቁ፡ ቀመር። ወማሁ፡ ለማርቆስ፡ ወለሉቃስ፡ ወለዮሐንስ፡ ወተደሚሮሙ፡ ይከውኑ፡ ፭፻፴ወ፪ዓመተ፡ ዘውእቱ፡ ፩ቀመር፡ ወቀመርሰ፡ መስፈርት፡ ብሂል።}
\Or{\AtKey{oC42}}{\hyperlink{eC42}{\color{Ochre}42}}{ወበዝንቱ፡ መስፈርት፡ ሶበ፡ ይከፍልዎ፡ ለ፸፻ዓመት፡ ኮነ፡ ፲ወ፫ቀመር፡ ዘውእቱ፡ ፷፻ወ፱፻፲ወ፮ዓመት፡ ወተረፈ፡ ፹ወ፬ዓመት፡፡ ወዘንተ፡ ተርፈ፡ ቀመር፡ ይሰመዩ፡ ፸ዓመተ፡ ወንጌላውያን፡ ወሶበ፡ ደመርዎ፡ ምስለ፡ ፲ወ፫ቀመር፡ ይመልዕ፡ ፸፻ዓመት፡ ወኀልቀ፡ አመ፡ ሞተ፡ ንጉሥ፡ ናዖድ፡ ወእምአአሜሃ፡ እስከ፡ ፩ዓመተ፡ መንግሥቱ፡ ለንጉሥ፡ ዘድንግል፡ ፯ወ፮ዓመት። ወአመ፡ ይከውን፡ ፸፻ዓመት፡ አው፡ ይበዝኅ፡ ወይውኅድ፡ አልቦ፡ ዘየአምር፡}
\Or{\AtKey{oC43}}{\hyperlink{eC43}{\color{Ochre}43}}{ወደምር፡ አጽፈ፡ ወመንፈቀ፡ ወሠርቀ፡ ዕለት፡ ወግድፍ፡ በበ፯ወዘተርፈ፡ ውእቱ፡ ሰንበተ፡ ክርስቲያን።}
\Or{\AtKey{oC44}}{\hyperlink{eC44}{\color{Ochre}44}}{አንቀጽ፡ አበቅቴ፡ ዘ፲ወ፱ዓመት፡ በቀዳሚ፡ ዓመት፡ አበቅቴ፡፡ አመ፡ ፳ወ፭ለነሐሴ፡ ይትወለድ፡ በካልዕ፡ ዓመት፡ አመ፡ ፲ወ፬ለነሐሴ፡ ይትወለድ፡ በሣልስ፡ ዓመት፡ አመ፡ ፫ለጳጉሜ፡ ይትወለድ፡ በራብዕ፡ ዓመት፡ አመ፡ ፳ወ፪ለነሐሴ፡ ይትወለድ፡ በሐምስ፡ ዓመት፡ አመ፡ ፲ወ፩ለነሐሴ፡ ይትወለድ፡ በሳድስ፡ ዓመት፡ አመ፡ ፴ሁ፡ ለነሐሴ፡ ይትወለድ፡ በሳብእ፡ ዓመት፡ አመ፡ ፲ወ፱ለነሐሴ፡ ይትወለድ በሳምን፡ ዓመት፡ አመ፡ ፰ለነሐሴ፡ ይትወለድ፤ በታስዕ፡ \Leaf{20r}ዓመት፡ አመ፡ ፳ወ፯ለነሐሴ፡ ይትወለድ፡ በ፲ዓመት፡ አመ፡ ፲ወ፮ለነሐሴ፡ ይትወለድ። በ፲ወ፩ዓመት፡ አመ፡ ፭ለጳጉሜ፡ ይትወለድ። በ፲ወ፪ዓመት፡ አመ፡ ፳ወ፬ለነሐሴ፡ ይትወለድ፡ በ፲ወ፫ዓመት፡ አመ፡ ፲ወ፫ለነሐሴ፡ ይትወለድ፡ በ፲ወ፬ዓመት፡ አመ፡ ፪ለጳጉሜ፡ ይትወለድ፡ በ፲ወ፭ዓመት፡ አመ፡ ፳ወ፩ለነሐሴ፡ ይትወለድ፡ በ፲ወ፮ዓመት፡ አመ፲ለነሐሴ፡ ይትወለድ፡ በ፲ወ፯ዓመት፡ አመ፡ ፳ወ፱ለነሐሴ፡ ይትወለድ፡ አመ ፲ወ፰ዓመት፡ አመ፡ ፲ወ፰ለነሐሴ፡ ይትወለድ፡ በ፲ወ፱ዓመት፡ ይከውን፡ ፳ወ፱አበቅቴ፨፨}
\Or{\AtKey{oC45}}{\hyperlink{eC45}{\color{Ochre}45}}{በአልቦ፡ አበቅቴ፡ ዘመን፡ አመ፡ ፴ለመስከረም፡ መጥቅዕ፡ በ፲ወ፩አበቅቴ፡ አመ፡ ፲ወ፱ለመሥከረም፡ መጥቅዕ፡ በ፳ወ፪አበቅቴ፡ አመ፡ ፰ለጥቅምት፡ መጥቅዕ፡ በ፫አበቅቴ፡ አመ፡ ፳ወ፯ለመስከረም፡ መጥቅዕ፡ በ፲ወ፬አበቅቴ፡ አመ፡ ፲ወ፯ለመስከረም፡ መጥቅዕ፡ በ፳ወ፭አበቅቴ፡ አመ፡ ፭ለጥቅምት፡ መጥቅዕ፡ በ፮አበቅቴ፡ አመ፡ ፳ወ፬ለመስከረም፡ መጥቅዕ፡ በ፲ወ፯አበቅቴ፡ አመ፲ወ፫ለጥቅምት፡ መጥቅዕ፡ በ፳ወ፰አበቅቴ፡ አመ፡ ፪ለጥቅምት፡ መጥቅዕ፡ በ፱አበቅቴ፡ አመ፡ ፳ወ፩ለመስከረም፡ መጥቅዕ፡ በ፳አበቅቴ፡ አመ፡ ፲ለጥቅምት፡ መጥቅዕ፡ በ፩አበቅቴ፡ አመ፳ወ፱ለመስከረም፡ መጥቅዕ፡ በ፲ወ፪አበቅቴ፡ አመ፡ ፲ወ፰ለመስከረም፡ መጥቅዕ፡ በ፳፫አበቅቴ፡ አመ፡ ፯ለጥቅምት፡ መጥቅዕ፡ በ፬አበቅቴ፡ አመ፡ ፳ወ፮ለመስከረም፡ መጥቅዕ፡ በ፲ወ፭\Leaf{20v}አበቅቴ፡ አመ፲ወ፭ለመስከረም፡ መጥቅዕ፡ በ፳ወ፮አበቅቴ፡ አመ፡ ፬ለጥቅምት፡ መጥቅዕ፡ በ፯አበቅቴ፡ አመ፡ ፳ወ፫ለመስከረም፡ መጥቅዕ፡ በ፲ወ፰አበቅቴ፡ አመ፡ ፲ወ፪ለጥቅምት፡ መጥቅዕ፨፨}
\Or{\AtKey{oC46}}{\hyperlink{eC46}{\color{Ochre}46}}{ወካዕበ፡ በዘተአምር፡ አንድቅትዮን፡ አመተ፡ ምሕረት፡ በዘሀሎከ፡ ትእኅዝ፡ ወበበ፲ወ፭ትገድፍ፡ ወ፪ትዊስ፡ ላዕሌሁ፡ ወዘተርፈከ፡ እም፲ወ፭ውእቱኬ፡ እንድቅትዮን፨፨}
\Or{\AtKey{oC47}}{\hyperlink{eC47}{\color{Ochre}47}}{በዘተአምር፡ ኍልቈ፡ ዓመታት፡ ዘ፲ወ፫አቅማር፡ ለ፩ቀመር፡ ፭፻፴ወ፪ዓመት፡ ዘ፪ቀመር፡ ፲፻፷ወ፬ዓመት፡ ዘ፫ቀመር፡ ፲፻ወ፭፻፺ወ፮ዓመት። ዘ፬ቀመር፡ ፳፻ወ፩፻፳ወ፰ዓመት፤ ዘ፭ቀመር፡ ፳፻ወ፮፻ወ፷ዓመት፤ ዘ፮ቀመር፡ ፴፻ወ፩፻፺ወ፪ዓመት፤ ዘ፯ቀመር፡ ፴፻ወ፯፻፳ወ፬ዓመት፤ ዘ፰ቀመር፡ ፵፻ወ፪፻፶ወ፮ዓመት። ዘ፱ቀመር፡ ፵፻ወ፯፻፹ወ፰ዓመት። ዘ፲ቀመር፡ ፶፻ወ፫፻ወ፳ዓመት፡ ዘ፲ወ፩ቀመር፡ ፶፻ወ፰፻፶ወ፪ዓመት። ዘ፲ወ፪ቀመር፡ ፷፻ወ፫፻፹ወ፬ዓመት። ዘ፲ወ፫ቀመር፡ ፷፻ወ፱፻፲ወ፮ዓመት፡ ወስክ፡ ላዕሌሆሙ፡ ፹ወ፬ተረፈ፡ አቅማር፡ ወይመልዕ፡ ፸፻ዓመት፨ ወልደተ፡ ክርስቶስ፡ ኮነ፡ በ፲ወ፩ቀመር።}
\Or{\AtKey{oC48}}{\hyperlink{eC48}{\color{Ochre}48}}{፩ቀመር፡ በበ፲ወ፱፳ወ፰ወበበ፳ወ፰፲ወ፱ ፬ዓውደ፡ ቀመር፡ ማኅተም፡ ይሰመይ። ወኍልቈ፡ ማኅተም፡ ፯ውእቱ፡ በኍልቈ፡ ፯ዕለታት። ወ፳ወ፰ዓውደ፡ ቀመር፡ ዓውደ፡ ፀሐይ፡ ይሰመይ፡ ወ፯ማኅተም፡ ይመልዕ፡ ፩ቀመረ። ፲፫ቀመር፡ ይከውን፡ ፺፩ማኅተም፤}
\Or{\AtKey{oC49}}{\hyperlink{eC49}{\color{Ochre}49}}{ወካዕበ፡ በዘተአምር፡ ዕለተ፡ እሁድ፡ ዘ፸፻ዓመት፡ ፴\Leaf{21r}ወ፮፻፻፶ወ፪፻ወ፶ዕለት፡ ወከማሁ፡ ፯ዕለታት። ወደሚረከ፡ ዕለተ፡ ማርያ፡ ወዕለተ፡ ሰግር፡ ዘ፸፻ዓመት፡ ይከውን፡ ፪፻፻፻፶ወ፭፻፻፷ወ፯፻ወ፶፨}
\Or{\AtKey{oC50}}{\hyperlink{eC50}{\color{Ochre}50}}{ወካዕበ፡ በዘተአምር፡ መጥቅዕ፡ አመ፡ ፲ወ፭ለመስከረም፡ ኢይወርድ፡ ወእም፲ወ፫ለጥቅምት፡ ኢየዓዱ። ነነዌሰ፡ እም፲ወ፯ለጥር፡ ኢይወርድ፡ ወእም፳ወ፩ለየካቲት፡ ኢየዓዱ። በሠርቀ፡ መዓልት፡ ወሠርቀ፡ ሌሊት። አመ፡ ፲ወ፩ለጥር፡ ኢይወርድ፡ ወእም፭ለየካቲት፡ ኢየዓዱ፨ በአተ፡ ጾም፡ በመዓልት፡ እም፩ለየካቲት፡ ኢይወርድ፡ ወእም፭ለመጋቢት፡ ኢየዓዱ። ወበሠርቀ፡ ሌሊት፡ እም፲ወ፱ኢይወርድ፡ ወእም፳ወ፬ኢየዓዱ፨ ፋሲካ፡ እም፳ወ፮ለመጋቢት፡ ኢይወርድ፡ ወእም፴ለሚያዝያ፡ ኢየዓዱ፨ ወበሠርቀ፡ ሌሊት፡ አመ፡ ፲ወ፭ለመጋቢት፡ ኢይወርድ፡ ወእም፳ወ፩ለሚያዝያ፡ ኢየዓዱ፨፨}
\Or{\AtKey{oC51}}{\hyperlink{eC51}{\color{Ochre}51}}{ስመ፡ ጳጉሜ፡ በአጀም፡ ኢያንማሐ፡ ወበቅብጥ፡ አንስይ፡ ወበሮም፡ ለዋኅቅ፡ ተፈጸመ፡ ዘ፸፻ዓመት፡ ፻፵ወ፪ኢዮቤልዩ፨፨}
\Or{\AtKey{oC52}}{\hyperlink{eC52}{\color{Ochre}52}}{በዘየኅብሩ፡ ዕለተ፡ መስከረም ምስለ፡ ሚያዝያ፡ ጥቅምት፡ ምስለ፡ ግንቦት፡ ኅዳር፡ ምስለ፡ ሰኔ፡ ታሕሣሥ፡ ምስለ፡ ሐምሌ፡ ጥር፡ ምስለ፡ ነሐሴ፡ የካቲት፡ ምስለ፡ ጳጉሜ፡ መጋቢት፡ ባሕቲቱ፨ ወካዕበ፡ ይታለው፡ መስከረም፡ በእሁድ፡ ጥር፡ በሰኑይ፡ ጥቅምት፡ በሠሉስ፡ የካቲት፡ በረቡዕ። ኅዳር፡ በሐሙስ፡ መጋቢት፡ በዓርብ፡ ሐምሌ፡ በቀዳም፡ ሚያዝያ፡ በእሁድ፡ ጥር፡ በሰኑይ፡ ግንቦት፡ በሠሉስ፡ የካቲት፡ በረቡዕ፡ ኅዳር፡ በሐሙስ፡ መጋቢት፡ በዓርብ፡ ሐምሌ፡ በቀዳም፡ ሚ\Leaf{21v}ያዝያ፡ በእሁድ፡ ነሐሴ፡ በሰኑይ። ከመዝ፡ ይትባረዩ፡ ወከመዝ፡ ይታለው፡ እስከ፡ ለዓለም።}
\Or{\AtKey{oC53}}{\hyperlink{eC53}{\color{Ochre}53}}{ወበሣኒታሁ፡ ለመጥቅዕ፡ ይከውን፡ ፍሥሕ፡ እመጥቅዕ፡ እስከ፡ ፍሥሕ ፻ወ፺ዕለት።}
\Or{\AtKey{oC54}}{\hyperlink{eC54}{\color{Ochre}54}}{ዘማቴዎስ፡ አልቦ፡ ፲ወ፬ ፳፰ ፲፪ ፲፮ ፩ ፳፭ ፱ ፳፫ ፯ ፳፪ ፮ ፳ ፬ ፲፰ ፫ ፲፯ ፩ ፲፭። ዘማርቆስ፡ ፲፩ ፳፭ ፱ ፳፫ ፮ ፳፪ ፯ ፳ ፬ ፲፰ ፲፯ ፩ ፲፭ አልቦ፡ ፲፬ ፳፰ ፲፪ ፳፯። ዘሉቃስ፡ ፳፪ ፮ ፳ ፬ ፲፰ ፫ ፲፯ ፩ ፲፭ አልቦ። ዘዮሐንስ፡ ፫ ፲፯ ፩ ፲፭ አልቦ፡ ፲፬ ፳፰ ፲፪ ፳፯ ፲፩ ፳፭ ፱ ፳፫ ፯ ፳፪ ፮ ፳ ፬ ፲፰ከመዝ፡ የዓዱ፡ ለዓለመ፡ ዓለም።}
\Or{\AtKey{oC55}}{\hyperlink{eC55}{\color{Ochre}55}}{ሠረቀ፡ ወሶርያ፡ አመ፡ ረቡዑ፡ ለመስከረም፡ አመ፡ ፬ለጥቅምት፡ ኅዳር፡ አመ፡ ፭። ታሕሣሥ፡ አመ፡ ፭ጥር፡ አመ ፮፤ የካቲት፡ አመ፡ ፮፤ መጋቢት፡ አመ፡ ፭፤ ወሚያዝያ እመ፡ ፯ግንቦት፡ አመ፡ ፯ሰኔ፡ አመ፡ ፯ሐምሌ፡ አመ፡ ፯ነሐሴ፡ አመ፡ ፰፨፨}
\Or{\AtKey{oC56}}{\hyperlink{eC56}{\color{Ochre}56}}{ወካዕበ፡ በዘተአምር፡ መናብርተ፡ ክርስቶስ፡ ዓጽፈ፡ አውራኅ፡ ፳ወ፬ወመናፍቀ፡ አውራኅ፡ ፮ፍሥሐ፡ ኦሪት፡ በሠርቀ፡ ሌሊት፡ ፲ወ፬ወ፫ቲሆሙ፡ ደሚረከ፡ ፵ወ፬ዝውእቱ።}
\Or{\AtKey{oC57}}{\hyperlink{eC57}{\color{Ochre}57}}{ወካዕበ፡ በዘተአምር፡ ሐሣበ፡ ሣቤላ፡ ወለተ፡ ሕርቃል፡ ባዕለ፡ ኤፌሶን፡ እደው፡ ዘሐለሙ፡ ዘርእዩ፡ በእንተ፡ ፱አዝማን፡ ፀሐይ፡ ዘይከውን፡ በበዝማኑ፡ ወፈከረት፡ ሎሙ፡ ዘይከውን፡ ኵሎ፤ ወአሐቲ፡ ዘመነ፡ ፀሐይ፡ ተፈሪ፡ ፷፻ዓመት፡ ፸፰ዓመት፡ ወከማሁ፡ ኵሎን፡ ይፈርያ፡ ፰ዘመነ፡ ፀሐይ፡ ወታስዓይስ፡ ዘመነ፡ ትፈሪ፡ ፯፻፸፯ይከውን፡ ኵሎን፡ ፸፻ዓመት፡ ፯ዕለታት፡ ወወለለአሐቲ፡ በበ፲፻ትፈሪ፡ ወዝንቱ፡ ውእቱ፡ ሐሳበ፡ ሳቤላ፤}
\Or{\AtKey{oC58}}{\hyperlink{eC58}{\color{Ochre}58}}{ዓመታቲሃ፡ ለዛቲ፡ ዓለም፡ ፲፻ዓመት፡ ለባሕቲታ፡ ለሰንበ\Leaf{22r}ት፡ ወ፯ዕለታት፡ ክፍሎን፡ በበ፲፻ዓመት፡ ወዕለታቲሃ፡ ፴፮፻፻ወ፵፻ወአውራኂሃ፡ ፻፻ወ፳፻ወሱባኤያቲሃ፡ ፭፻፻ወ፳፻። ወሰዓታቲሃ፡ ፬፻፻፻ወ፵፻፻ወ፯፻፻፹፻እስከ፡ ትንሣኤ፡ ሙታን፡ ለባሕቲታ፡ ለሰንበት፡ ኍልቈሆን፡ ለሱባኤ፡ ዕለታት፡ ፪፻፻፻፶፻፻፬፻፻፹፻ተፍጻሜቶን፡ ለዕለታት፡ እምጥንቶን፡ እስከ፡ ተፍጻሜቶን፡ ፪፻፻፻ወ፶፻፻ወ፬፻፻ለ፯ዕለታት፡ ወኍልቈሆን።፨}
\Or{\AtKey{oC59}}{\hyperlink{eC59}{\color{Ochre}59}}{እምድኅረ፡ ወረደ፡ እግዚአብሔር፡ ለኖኅ፡ ወለደቂቁ፡ ውስተ፡ ምድረ፡ ሱራ፡ ወነቢሮ፡ ፰ዓመተ፡ ወአዕረፈ፡ ወቀበርዎ፡ አኀዊሁ፡ ወተካፈሉ፡ ደቂቁ፡ ፫ክፍለ፡ ሴም፡ ካም፡ ወያፌት፡ ወደቂቆሙ፡ ምስሌሆሙ፡ ወኮነ፡ ለደቂቀ፡ ሴም፡ ፴ወ፫መንግሥተ፤ ወለደቂቀ፡ ካም፡ ፲ወ፭መንግሥተ፤ ወለደቂቀ፡ ያፌት፡ ፴ወ፯መንግሥተ፨ ወይቤሉ፡ ንዑ፡ ንሕንፅ፡ ማኅፈደ፡ ከመ ኢንጥፋዕ፡ ደገመ፡ በአይኅ፡ ወለምድረ፡ ሰናኦር፡ ከዓወ፡ እግዚአብሔር፡ ልሳነ፡ እጓለ፡ እመሕያው፡ እም፸ወ፪ወኮነ፡ ዘሴም፡ ፳ወ፭ልሳን፤ ወለካም፡ ፴። ለያፌት፡ ፲ወ፯ወእለ፡ የአምሩ፡ መጻሕፍተ፡ ሕግ፤ እምዘርአ፡ ሴም፡ ፭አብራዳት፡ ሱርስት፡ ወባቢለይት፡ ወፋርሳይት፡ ወዓለማይት። ወእግዚአብሔር፡ ዘወሀቦ፡ ለካም፡ ፬ግብፃይት፡ አጋዛይት፡ ፈንቂ፡ ወህንደኬ፤ ወእግዚአብሔር፡ ዘወሀቦ፡ ለያፌት፡ ፬ ዮናናይን፡ ወሮም፡ እምዳይጥ፡ ዮናስጥ። ወለኵሎሙ፡ ፲ወ፫ወእለ፡ የአምሩ፡ መጻሕፍተ፡ ሕግ፡ ዘዘዚአሁ፡ ክታሉ፤}
\Or{\AtKey{oC60}}{\hyperlink{eC60}{\color{Ochre}60}}{እምአዳም፡ እስከ፡ ኖኅ፡ ፳፻ወ፩፻ወ፳፰እምአይኅ፡ እስከ፡ ሕንፃ፡ ማኅፈድ፡ ፭፻፷ወ፱፡ እምሕንፃ፡ ማኅፈድ፡ እስከ፡ አ\Leaf{22v}ብርሃም፡ ፭፻ወ፪እምአብርሃም፡ እስከ፡ ፀዓተ፡ ሙሴ፡ እምግብፅ፡ ፬፻ወ፳፭እስከ፡ ምጽአታ፡ ለኦሪት፡ ወኮነ፡ ኵሉ፡ ድሙር፡ እምአዳም፡ ፴፻ወ፬፻ወ፴፡ ወእምጽአተ፡ ኦሪት፡ እስከ፡ ሕንፀተ፡ ኢየሩሳሌም፡ ዘሐነፀ፡ ሰሎሞን፡ ፬፻ወ፵ ወእምሕንፀተ፡ ኢየሩሳሌም፡ እስከ፡ ፍልሰተብቢሎን፡ ፭፻ወ፴እምፍልሰት፡ እስከ፡ ጠልሞስ፡ ንጉሠ፡ ፋርስ፡ ፬፻፡ ወኮነ፡ ድሙር፡ እምአዳም፡ እስከ፡ ጠልሞስ፡ ፶፻ዓመት፡ ወእምጠልሞስ፡ እስከ፡ እስክንድር፡ ንጉሠ፡ ፅርዕ፡ ፫፻ወ፳ወአሜሃ፡ ተፈጸመ፡ ፲ቀመር። ወእምእስክንድር፡ እስከ፡ ምጽአተ፡ ክርስቶስ፡ ፲ወ፯ዓመት፡ ወኮነ፡ ድሙር፡ እምአዳም፡ እስከ፡ ምጽአተ፡ ክርስቶስ፡ ፶፻ወ፬፻ወ፴ወ፯። እምልደተ፡ ክርስቶስ፡ እስከ፡ ዲዮቅልጥያኖስ፡ ፪፻፸ወ፯ዓመት፡ እምዲዮቅልጥያኖስ፡ እስከ፡ ቆስጠንጢኖስ፡ ወእስከ፡ ርክበተ፡ መስቀል፡ ፫፻ዓመት፡ እምቍስጠንጢኖስ፡ እስከ፡ ጉባዔ፡ ኒቅያ፡ ፫፻፲ወ፰ርቱዓነ፡ ሃይማኖት፡ ፳ወ፱ዓመት፡ እምጉባዔ፡ ኒቅያ፡ እስከ፡ ጉባዔ፡ ኤፌሶን፡ ፶፭እምጉባዔ፡ ኤፌሶን፡ እስከ፡ ጉባዔ፡ ቍስጥንጥንያ፡ ወእስከ፡ ወጽኡ፡ ፱ቅዱሳን፡ አባ፡ ገሪማን፡ ወእለ፡ ምስሌሁ፡ ፻፲ወ፪ዓመት፡ ወእምአሜሃ፡ እስከ፡ ናግራን፡ ፷ወ፯እምናግራን፡ እስከ፡ መንግሥተ፡ ዛጌ፡ ፻፵፬ወነግሠ፡ ፻፴፫ወአግብአ፡ እግዚአብሔር፡ ለመንግሥተ፡ እስራኤል፡ ወነግሠ፡ ይኩኖ፡ አምላክ፡ እስከ፡ ፭ዓመተ፡ መንግሥቱ፡ ለሰይፈ፡ አርእድ፡ ንጉሥ፡ ፸ወ፰ወአሜሃ፡ ተፈጸመ፡ ፲ወ፪ቀመር።}
\Or{\AtKey{oC61}}{\hyperlink{eC61}{\color{Ochre}61}}{ወከመ፡ ታእምርሰ፡ ቀመረ፡ ዲዮቅልጥያኖስ፡ ዘፈጸመ፡ ዮልዮስ፡ ዘእልቅቀስ፡ በ፻ዓመት፡ ወይቤቀመረ፡ ዲዮቅልጥያኖስ፨ ወያሬድኒ፡ ጸሐፈ፡ በኢትዮጵያ፡ በ፻ወ፸ዓመት፡ ወይቤ፡ ቀመረ፡ ገብረ፡ መስቀል፡ ንጉሥ፡ ወበእንተሰ፡ ይቤሉ፡ ሰብአ፡ ኢትዮጵያ፡ ቀመረ፡ ገብረ፡ መስቀል፡ እምግብፃውያ\Leaf{23r}ንሂ፡ ቀመረ፡ ዲዮቅልጥያኖስ፡}
\Or{\AtKey{oC62}}{\hyperlink{eC62}{\color{Ochre}62}}{ወበእንተዝ፡ እለ፡ መሰሎሙ፡ በብሔረ፡ ኢትዮጵያ፡ ዘተፈጸመ፡ ፲ወ፫ቀመር፡ ወሣልሳይሂ፡ ቀመር፡ ተወጥነ፡ በ፭ዓመተ፡ መንግሥቱ፡ ለሰይፈ፡ አርእድ፡ ንጉሥ፡ እምአሜሃ፡ እስከ፡ ይእዜ፡ ፻ወ፭ዓመት፡ ወጸሐፍኩ፡ ዘንተ፡ በ፴ዓመተ፡ መንግሥቱ፡ ለዘርአ፡ ያዕቆብ፡ ንጉሥ፡ ርቱዓ፡ ሃይማኖት፡ ወእምአሜሃ፡ እስከ፡ ፲ወ፪ዓመተ፡ መንግሥቱ፡ ለእስክንድር፡ ንጉሥ፡ ፳ዓመት፡ ፴ወ፯፻፻ወ፵፻።}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{3v} }}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.42mm}>{\raggedleft\arraybackslash}p{15.68mm}>{\raggedleft\arraybackslash}p{21.43mm}>{\raggedleft\arraybackslash}p{16.09mm}>{\raggedleft\arraybackslash}p{14.36mm}>{\raggedleft\arraybackslash}p{18.21mm}>{\raggedleft\arraybackslash}p{18.10mm}>{\raggedleft\arraybackslash}p{14.36mm}>{\raggedleft\arraybackslash}p{10.76mm}}{\toprule  & \TabHead{\SA{መጋቢትና}} & \TabHead{\SA{ጥቅምት፡ እሩይ}} & \TabHead{\SA{ኅዳር እሩይ}} & \TabHead{\SA{ታሕሣሥ}} & \TabHead{\SA{ነሐሴ፡ እሩይ}} & \TabHead{\SA{ግንቦት እሩይ}} & \TabHead{\SA{ሰኔ}} & \\[2pt]\midrule
\SA{ነግህ} & \SA{፳፬} & \SA{፳፮} & \SA{፳፯} & \SA{፳፱} & \SA{፳፫} & \SA{፳፩} & \SA{፳} & \SA{፩}\\
\SA{ንውስ} & \SA{፲፬} & \SA{፲፮} & \SA{፲፯} & \SA{፲፱} & \SA{፲፫} & \SA{፲፩} & \SA{፲} & \SA{፪}\\
\SA{ዓቢይ ስልስ} & \SA{፲} & \SA{፲፪} & \SA{፲፫} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፮} & \SA{፫}\\
{}\SA{[…] ስልስ} & \SA{፭ [፯]} & \SA{፯ [፱]} & \SA{፱ [፲]} & \SA{፲ [፲፪]} & \SA{፲፪ [፮]} & \SA{፮ [፬]} & \SA{፬ [፫]} & \SA{፫ [፬]}\\
\SA{ንውስ […]} & \SA{፭} & \SA{፯} & \SA{፰} & \SA{፲} & \SA{፬} & \SA{፪} & \SA{፩} & \SA{፭}\\
\SA{ዓቢይ ቀትር} & \SA{፬} & \SA{፮} & \SA{፯} & \SA{፱} & \SA{፫} & \SA{፩} & \SA{አልቦ} & \SA{፮}\\
\SA{መስከበ ቀትር} & \SA{፯ [፭]} & \SA{፱ [፯]} & \SA{፲ [፰]} & \SA{፲፪ [፲]} & \SA{፮ [፬]} & \SA{፪} & \SA{፫ [፩]} & \SA{፬ [፯]}\\
\SA{ንውስ ሰዓት} & \SA{፯} & \SA{፱} & \SA{፲} & \SA{፲፪} & \SA{፮} & \SA{፬} & \SA{፫} & \SA{፰}\\
\SA{ዓቢይ ሰዓ} & \SA{፲} & \SA{፲፪} & \SA{፲፫} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፮} & \SA{፱}\\
\SA{ንውስ ሰርክ} & \SA{፲፬} & \SA{፲፮} & \SA{፲፯} & \SA{፲፱} & \SA{፲፫} & \SA{፲፩} & \SA{፲} & \SA{፲}\\
\SA{ዓቢይ ሰርክ} & \SA{፳፬} & \SA{፳፮} & \SA{፳፯} & \SA{፳፱} & \SA{፳፫} & \SA{፳፩} & \SA{፳} & \SA{፲፩}\\
{}\SA{[…]} & \SA{፻} & \SA{፻} & \SA{፻} & \SA{፻} & \SA{፻} & \SA{፻} & \SA{፻} & \SA{፲፪}\\
\midrule
 & \SA{መስከረም} & \SA{የካቲትና} & \SA{ጥርና} & \SA{ለባህቲቱ} & \SA{ሚያዝና} & \SA{ሐምሌና} & \SA{ለባህቲቱ} & \\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{\Leaf{23v} }}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.02mm}>{\raggedleft\arraybackslash}p{16.71mm}>{\raggedleft\arraybackslash}p{23.20mm}>{\raggedleft\arraybackslash}p{17.86mm}>{\raggedleft\arraybackslash}p{15.60mm}>{\raggedleft\arraybackslash}p{19.98mm}>{\raggedleft\arraybackslash}p{19.87mm}>{\raggedleft\arraybackslash}p{17.28mm}>{\raggedleft\arraybackslash}p{8.88mm}}{\toprule  & \TabHead{{}\SA{[መጋቢትና]}} & \TabHead{{}\SA{[ጥቅምት፡ እሩይ]}} & \TabHead{{}\SA{[ኅዳር እሩይ]}} & \TabHead{{}\SA{[ታሕሣሥ]}} & \TabHead{{}\SA{[ነሐሴ፡ እሩይ]}} & \TabHead{{}\SA{[ግንቦት እሩይ]}} & \TabHead{{}\SA{[ሰኔ]}} & \\[2pt]\midrule
{}\SA{[…]} & {}\SA{[፳፬]} & {}\SA{[፳፮]} & {}\SA{[፳፯]} & \SA{፳፱} & \SA{፳፫} & \SA{፳፩} & {}\SA{[፳]} & {}\SA{[፩]}\\
{}\SA{[…]} & {}\SA{[፲፬]} & {}\SA{[፲፮]} & \SA{፲፯} & \SA{፲፱} & \SA{፲፫} & \SA{፲፩} & \SA{፲} & \SA{፪}\\
{}\SA{[…]} & {}\SA{[፲]} & {}\SA{[፲፪]} & \SA{፲፫} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፮} & \SA{፫}\\
{}\SA{[…]} & {}\SA{[፯]} & {}\SA{[፱]} & \SA{፲} & \SA{፲፪} & \SA{፮} & {}\SA{[፬]} & \SA{፫} & \SA{፬}\\
{}\SA{[…]} & {}\SA{[፭]} & {}\SA{[፯]} & \SA{፰} & \SA{፲} & \SA{፬} & \SA{፪} & \SA{፩} & \SA{፭}\\
{}\SA{[…]} & {}\SA{[፬]} & {}\SA{[፮]} & \SA{፯} & \SA{፱} & \SA{፫} & \SA{፩} & \SA{አልቦ} & \SA{፮}\\
{}\SA{[…]} & {}\SA{[፭]} & \SA{፯} & {}\SA{[፰]} & \SA{፲} & \SA{፬} & \SA{፪} & \SA{፩} & \SA{፯}\\
{}\SA{[…]} & {}\SA{[፯]} & \SA{፱} & {}\SA{[፲]} & \SA{፲፪} & \SA{፮} & \SA{፬} & \SA{፫} & \SA{፰}\\
{}\SA{[…]} & {}\SA{[፲]} & \SA{፲፪} & \SA{፲፫} & \SA{፲፭} & \SA{፱} & \SA{፯} & \SA{፮} & \SA{፱}\\
{}\SA{[…]} & {}\SA{[፲፬]} & \SA{፲፮} & {}\SA{[፲፯]} & {}\SA{[፲፱]} & {}\SA{[፲፫]} & \SA{፲፩} & \SA{፲} & \SA{፲}\\
{}\SA{[…]} & {}\SA{[፳፬]} & \SA{፳፮} & {}\SA{[፳፯]} & {}\SA{[፳፱]} & {}\SA{[፳፫]} & {}\SA{[፳፩]} & \SA{፳} & \SA{፲፩}\\
{}\SA{[…]} & {}\SA{[፻]} & {}\SA{[፻]} & {}\SA{[፻]} & {}\SA{[፻]} & {}\SA{[፻]} & {}\SA{[፻]} & {}\SA{[፻]} & {}\SA{[፲፪]}\\
\midrule
 & \SA{መስከረም} & \SA{የካቲት} & \SA{ጥር} & \SA{ለባሕቲቱ} & \SA{ሚያዝ} & \SA{ሐምሌ} & {}\SA{[ለባሕቲቱ]} & \\
\bottomrule}{}\hss}

%% file: readings.tex
\Ptitle{readings}{Readings}{AFTER THE TEXT}{Readings}{}{}
\Full{What the scribe added or left out, and where he has a slip that the English corrects or marks. First what stands in the manuscript, then what is right or what else is to be said. At the end of passage 20 come the slips in the tables.}
\Rdg{eC01}{1}{\SA{፲ወ፩ዕለተት}}{The scribe wrote \SA{ዕለተት} for \SA{ዕለታት፡}, days.}{}
\Rdg{eC02}{2}{\SA{ዕለት፡}}{The scribe added this word, “day,” above the line.}{}
\Rdg{eC03}{3}{\SA{ዕለታት፡}}{In this word, the last “days” of the passage, a letter was added above the line.}{}
\Rdg{eC07}{7}{\SA{እምኒነ፡}}{The sense is \SA{እምኔነ፡}, “from us.”}{}
\Rdg{eC08}{8}{\SA{ከሠተ፡ሎቱ፡}}{The scribe added these words, “revealed to him,” above the line.}{}
\Rdg{eC10}{10}{\SA{ለፀሐይ፡}; \SA{በእንተዝ፡}}{In each of these words a letter was added above the line.}{}
\Rdg{eC10}{10}{\SA{ወይትመየጥ፡}}{The scribe added this word, “and it returns,” above the line.}{}
\Rdg{eC11}{11}{\SA{ወሀለው፮ኀዋኅው፡በምሥራቅ}}{The first word, “and there are,” stands in the margin.}{}
\Rdg{eC11}{11}{\SA{፪ዕለት፡}}{These words, “2 days,” stand above the line, over “it stays.”}{They may be an addition or a correction of the number.}
\Rdg{eC11}{11}{\SA{በባዓቱ፡ኬክሮስ}}{Passage 13: \SA{በ፬ኬክሮስ፡}, by 4 kekros.}{The English follows passage 13.}
\Rdg{eC12}{12}{\SA{፫ሰዓት፡}; \SA{እም፲ወ፭እደብርሃኑ፡}}{In both places a word or a letter was added above the line.}{}
\Rdg{eC13}{13}{\SA{ወ፲እምብርሃነ፡ፀሐይ፡፻ወ፭፻እደ}}{The days that follow require \SA{ወ፩እደ፡እም፻ወ፭እደ፡ፀሐይ}, 1 part out of 105 parts of the sun.}{}
\Rdg{eC13}{13}{\SA{እም፴ወ፱እደ፡ፀሐይ}}{The row of numbers requires \SA{፵ወ፱}, 49.}{}
\Rdg{eC13}{13}{\SA{እም፳ወ፬እደ፡ፀሐይ}}{The row of numbers requires \SA{፳ወ፩}, 21.}{}
\Rdg{eC13}{13}{\SA{እም፮ብርሃነ፡ፀሐይ}}{The row of numbers requires \SA{፯}, 7.}{The sign is not quite certain; 6 and 7 differ only in the foot.}
\Rdg{eC13}{13}{\SA{ያስተርኢ፡ጽልመት}}{The sense requires \SA{ኢያስተርኢ}, “does not appear.”}{}
\Rdg{eC15}{15}{\SA{እድ፡ወመጠነ፡}}{The first letter was added in the margin.}{}
\Rdg{eC16}{16}{\SA{ዘይትዌሰክ፡}; \SA{፫ዕለታት፡}}{In each of these words a letter was added above the line.}{}
\Rdg{eC18}{18}{\SA{አሜሃ፡ዮሐንስ፡}\ldots{} \SA{ወጳጉሜሂ፡፮}}{The tables of the same manuscript, and the rule for the Day of John, give the sixth day to the end of the year of Luke.}{}
\Rdg{eC19}{19}{\SA{ሐምሌ፡፲መዓልቱ፡፲ሌሊቱ}}{Day and night together require \SA{፲ወ፬መዓልቱ}, 14 hours of day.}{}
\Rdg{eC20}{20}{\SA{፶ወ፪፡ወ፴}[\ldots{}]\SA{ወ፩ኬክሮስ}}{One or two letters after \SA{፴}, 30, are rubbed out.}{}
\Rdg{eC20}{20}{Table for the years 1 to 38 – year 3, weekday of the matqe: empty; year 3, Fast: \SA{፲፰}, 18; year 4, weekday of the matqe: \SA{፩}, 1; year 5, weekday of the matqe: \SA{፮}, 6; year 16, weekday of the terminus: \SA{፪} and \SA{፫}, 2 and 3; year 19, terminus: \SA{፳}, 20; year 19, Easter: \SA{፳}, 20}{The calculation gives for the year 3: 1; 3: 29; 4: 6; 5: 3; 16: 3; 19: 22; 19: 25.}{}
\Rdg{eC20}{20}{Table for the years 39 to 76 – year 42, weekday of the matqe: \SA{፮}, 6; year 47, name: \SA{እሙስ}; year 48, terminus: \SA{፴}, 30; year 51, Easter: \SA{፳፰}, 28}{The calculation gives for the year 42: 4; 47: \SA{ሐሙስ}, Thursday; 48: 1; 51: 29.}{}
\Rdg{eC20}{20}{Table for the years 77 to 114 – year 78, terminus: \SA{፲፱}, 19; year 97, terminus: \SA{፳፰}, 28; year 106, Easter: \SA{፳፬}, 24}{The calculation gives for the year 78: 29; 97: 29; 106: 21.}{}
\Rdg{eC20}{20}{Table for the years 115 to 152 – year 130, terminus: \SA{፳}, 20; year 136, Easter: \SA{፳፰}, 28; year 138, weekday of the terminus: \SA{፬}, 4; year 149, terminus: \SA{፳}, 20}{The calculation gives for the year 130: 25; 136: 25; 138: 2; 149: 25.}{}
\Rdg{eC20}{20}{Table for the years 153 to 190 – year 153, weekday of the terminus: \SA{፬}, 4; year 160, weekday of the terminus: \SA{፬}, 4; year 171, Fast: \SA{፳}, 20; year 182, terminus: \SA{፬}, 4; year 182, weekday of the terminus: \SA{፪}, 2; year 182, Easter: \SA{፲}, 10; year 190, weekday of the matqe: \SA{፪}, 2}{The calculation gives for the year 153: 7; 160: 1; 171: 29; 182: 20; 182: 4; 182: 24; 190: 1.}{}
\Rdg{eC20}{20}{Table for the years 191 to 228 – year 192, terminus: \SA{፲፱}, 19; year 193, weekday of the terminus: \SA{፫}, 3; year 201, Easter: \SA{፲፩}, 11; year 210, weekday of the terminus: \SA{፭}, 5}{The calculation gives for the year 192: 29; 193: 2; 201: 21; 210: 1.}{}
\Rdg{eC20}{20}{Table for the years 229 to 266 – year 258, Easter: \SA{፲፯}, 17; year 259, Fast: \SA{፯}, 7; year 266, terminus: \SA{፳}, 20}{The calculation gives for the year 258: 27; 259: 17; 266: 22.}{}
\Rdg{eC20}{20}{Table for the years 267 to 304 – year 269, weekday of the terminus: \SA{፫}, 3; year 276, weekday of the matqe: \SA{፪}, 2; year 276, Fast: \SA{፲፮}, 16; year 298, terminus: \SA{፳}, 20; year 298, weekday of the terminus: \SA{፮}, 6; year 302, terminus: \SA{፲፱}, 19; year 302, weekday of the terminus: \SA{፮}, 6}{The calculation gives for the year 269: 6; 276: 4; 276: 9; 298: 28; 298: 1; 302: 14; 302: 1.}{}
\Rdg{eC20}{20}{Table for the years 305 to 342 – year 326, terminus: \SA{፲፯}, 17; year 337, weekday of the terminus: \SA{፰}, 8; year 339, terminus: \SA{፳}, 20; year 339, weekday of the terminus: \SA{፪}, 2; year 342, Fast: \SA{፳፰}, 28; year 342, weekday of the terminus: \SA{፯}, 7}{The calculation gives for the year 326: 18; 337: 6; 339: 25; 339: 7; 342: 2; 342: 3.}{}
\Rdg{eC20}{20}{Table for the years 343 to 380 – year 359, weekday of the matqe: \SA{፯}, 7; year 362, weekday of the matqe: \SA{፬}, 4}{The calculation gives for the year 359: 1; 362: 1.}{}
\Rdg{eC20}{20}{Table for the years 381 to 418 – year 382, terminus: \SA{፲፱}, 19; year 396, weekday of the terminus: \SA{፩}, 1; year 418, terminus: \SA{፳፯}, 27}{The calculation gives for the year 382: 29; 396: 2; 418: 22.}{}
\Rdg{eC20}{20}{Table for the years 419 to 456 – year 419, weekday of the matqe: \SA{፫}, 3; year 430, Easter: \SA{፲፰}, 18; year 432, Fast: \SA{፳፩}, 21; year 440, Fast: \SA{፳፱}, 29; year 445, Fast: \SA{፳፬}, 24; year 454, Easter: \SA{፳፩}, 21}{The calculation gives for the year 419: 2; 430: 15; 432: 24; 440: 28; 445: 29; 454: 20.}{}
\Rdg{eC20}{20}{Table for the years 457 to 494 – year 461, Easter: \SA{፲፰}, 18; year 462, terminus: \SA{፲፰}, 18; year 463, Fast: \SA{፲፱}, 19; year 465, terminus: \SA{፳፪}, 22; year 470, weekday of the terminus: \SA{፩}, 1; year 471, terminus: \SA{፱}, 9; year 471, weekday of the terminus: \SA{፬}, 4; year 472, epact: \SA{፭}, 5; year 472, weekday of the matqe: \SA{፪}, 2; year 472, Easter: \SA{፲፯}, 17; year 480, terminus: \SA{፳}, 20; year 491, epact: \SA{፭}, 5; year 491, terminus: \SA{፮}, 6; year 491, weekday of the terminus: \SA{፬}, 4}{The calculation gives for the year 461: 27; 462: 15; 463: 14; 465: 12; 470: 4; 471: 6; 471: 1; 472: 15; 472: 5; 472: 27; 480: 26; 491: 15; 491: 25; 491: 1.}{}
\Rdg{eC20}{20}{Table for the years 495 to 532 – year 501, weekday of the terminus: \SA{፯}, 7; year 504, Fast: \SA{፳፩}, 21; year 514, Fast: \SA{፳፬}, 24; year 514, terminus: \SA{፲፫}, 13; year 514, weekday of the terminus: \SA{፯}, 7; year 517, Fast: \SA{፲፰}, 18}{The calculation gives for the year 501: 2; 504: 11; 514: 20; 514: 10; 514: 3; 517: 16.}{}
\Rdg{eC20}{20}{Table for years that begin on a Friday – year 8, Easter: \SA{ጋ}, Magābit; year 14, Easter: \SA{፲፬}, 14; year 18, Fast: \SA{፲}, 10; year 19, Easter: \SA{፲፬}, 14}{The calculation gives for the year 8: Miyāzyā; 14: 24; 18: 15; 19: 24.}{}
\Rdg{eC20}{20}{Table for years that begin on a Saturday – year 6, Nineveh: \SA{፰}, 8; year 6, Fast: \SA{፳፪}, 22; year 9, Nineveh: \SA{፰}, 8; year 13, terminus: \SA{፳}, 20; year 17, terminus: \SA{፲፩}, 11}{The calculation gives for the year 6: 7; 6: 21; 9: 7; 13: 28; 17: 14.}{}
\Rdg{eC20}{20}{Table for years that begin on a Sunday – year 5, Nineveh: \SA{፪}, 2; year 5, Fast: \SA{፲፮}, 16; year 10, Nineveh: \SA{፱}, 9; year 16, Nineveh: \SA{፲፪}, 12; year 16, Fast: \SA{፳፮}, 26; year 19, weekday of the terminus: \SA{፬}, 4}{The calculation gives for the year 5: 22; 5: 6; 10: 29; 16: 22; 16: 6; 19: 1.}{}
\Rdg{eC20}{20}{Table for years that begin on a Monday – year 3, Fast: \SA{፳፫}, 23; year 14, Easter: \SA{፳}, 20}{The calculation gives for the year 3: 26; 14: 21.}{}
\Rdg{eC20}{20}{Table for years that begin on a Wednesday – year 15, Easter: \SA{፲፮}, 16; year 16, Fast: \SA{፲፫}, 13}{The calculation gives for the year 15: 12; 16: 3.}{}
\Rdg{eC20}{20}{Table for years that begin on a Thursday – year 2, terminus: \SA{፳፬}, 24; year 4, Easter: \SA{፳፮}, 26; year 9, Nineveh: \SA{፪}, 2; year 13, Nineveh: \SA{፲፭}, 15; year 13, Fast: \SA{፳፱}, 29; year 17, weekday of the terminus: \SA{፩}, 1}{The calculation gives for the year 2: 29; 4: 11; 9: 9; 13: 25; 13: 9; 17: 4.}{}
\Rdg{eC23}{23}{\SA{በዐለ፡፵ትረክብ}}{The numeral is written in darker ink over an erasure. In the next sentence stands \SA{በዐለ፡፶}, the Feast of the Fifty Days.}{The number 26 belongs to the Ascension, the feast of the fortieth day.}
\Rdg{eC24}{24}{\SA{፰ወስክ፡ ዘዓመቱ፡ ትረ፡}}{The treatise printed by Scaliger has \SA{፰ወስክ፡ ዘ፪ዓመት፡ ትረክብ}, “add 8: you find that of the 2nd year,” and the calculation agrees.}{The numeral has dropped out.}
\Rdg{eC25}{25}{\SA{በአተ፡ጾም፡በቀዳም፡ለእመ፡ኮነ}}{Passage 34: \SA{መጥቅዕ፡በቀዳም፡ለእመ፡ኮነ፡}, if the matqe falls on Saturday.}{The matqe is meant.}
\Rdg{eC26}{26}{\SA{በሠሉስአመ፡፲ወ፫}}{The \SA{አ} was added above the line.}{}
\Rdg{eC27}{27}{\SA{ዮዲት፡ አመ፡ ፲}}{The treatise printed by Scaliger has \SA{በድር፡}, Badri, for the tenth day of the moon; Judith, \SA{ዮዲት፡}, stands for it by mistake there too.}{}
\Rdg{eC30}{30}{\SA{በበ፲፰ወግድ፡በበ፴}}{Passage 3 has \SA{በበ፲ወ፱ዕለታት፡}, 19 days each. The \SA{ወ}, “and,” was added above the line.}{}
\Rdg{eC32}{32}{\SA{አበቅቴ፡ወፍሥሕ፡}}{The \SA{ወ}, “and,” was added above the line.}{}
\Rdg{eC33}{33}{\SA{፮ለጾመ፡ሐዋርያት}}{The number of days requires \SA{፳ወ፱}, 29.}{The sign may also be \SA{፯}, 7.}
\Rdg{eC36}{36}{\SA{በ፲ወ፰ዕለት}}{Passage 3: \SA{፲ወ፱ዕለት፡}, 19 days.}{}
\Rdg{eC39}{39}{\SA{አመ፡፩ለጥቅምት፡ወትረ፡ይከውን}}{Passage 27: \SA{አመ፡፩ወትረ፡ይከውን፡}, without the name of the month.}{The name of the month does not belong here.}
\Rdg{eC39}{39}{\SA{በሌሊ}[\ldots{}]\SA{እም፲ወ፪ለየካቲት፡}\ldots{} \SA{ወእም፲ወ፯}}{Passage 50: \SA{እም፲ወ፱}\ldots{} \SA{ወእም፳ወ፬}, from the 19th to the 24th.}{The end of the line is rubbed off after \SA{በሌሊ}; there was room for one letter.}
\Rdg{eC40}{40}{\SA{በቀዳም፡እምአሜሃ፡}}{The \SA{ቀ} was added above the line.}{}
\Rdg{eC41}{41}{\SA{ይበጽሖ፡ለማቴዎስ፡፯ዓው}}{The clause breaks off in the middle of a word at the foot of the page and is written again, complete, at the head of the next.}{The English has it once.}
\Rdg{eC42}{42}{\SA{ወተረፈ፡፹ወ፬ዓመት፡}}{These words, “and 84 years remained,” stand in the upper margin, with a sign at their place in the text.}{}
\Rdg{eC42}{42}{\SA{ይሰመዩ፡፸ዓመተ፡ወንጌላውያን}}{The calculation gives \SA{፹ወ፬}, 84.}{}
\Rdg{eC42}{42}{\SA{፯ወ፮ዓመት}}{“7 and 6.” The count of the years requires \SA{፺ወ፮}, 96.}{}
\Rdg{eC43}{43}{\SA{ወደምር፡አጽፈ፡ወመንፈቀ፡ወሠርቀ፡ዕለት}}{The rule in passage 14 has the tentayon and no half.}{}
\Rdg{eC44}{44}{\SA{በቀዳሚ፡ዓመት፡አበቅቴ፡፡}}{Between “in the first year” and “the epact” about twelve letters are rubbed out.}{A corrector rewrote this part.}
\Rdg{eC44}{44}{\SA{በካልዕ፡}\ldots{} \SA{በሣልስ፡}\ldots{} \SA{በታስዕ፡}}{Under the corrections in blacker ink stood the next higher year each time.}{The first writer counted by the year for which the epact holds.}
\Rdg{eC44}{44}{\SA{አመ፲ወ፰ዓመት}}{The other years have \SA{በ}, “in,” where here stands \SA{አመ}, “on.”}{}
\Rdg{eC45}{45}{\SA{፲ወ፯ለመስከረም፡መጥቅዕ፡በ፳ወ፭}}{Epact 14 requires \SA{፲ወ፮}, 16.}{The sign has the foot of a 7.}
\Rdg{eC49}{49}{\SA{፯ዕለታት።}}{In the second word a letter was added above the line.}{}
\Rdg{eC50}{50}{\SA{አመ፡፲ወ፩ለጥር፡ኢይወርድ፡ወእም፭ለየካቲት፡ኢየዓዱ}}{The calculation gives the days of the moon from 5 to 11, without names of months.}{}
\Rdg{eC52}{52}{\SA{መስከረም}}{The word stands in the right margin; the scribe had left it out.}{}
\Rdg{eC54}{54}{\SA{፲፪፲፮፩፳፭}}{The row for Matthew requires \SA{፲፪፳፮፲፩፳፭}, 12, 26, 11, 25.}{}
\Rdg{eC54}{54}{\SA{፳፫፮፳፪፯፳፬፲፰፲፯}}{The row for Mark requires \SA{፳፫፯፳፪፮፳፬፲፰፫፲፯}, 23, 7, 22, 6, 20, 4, 18, 3, 17.}{}
\Rdg{eC54}{54}{\SA{፲፪፳፯}}{In the rows for Mark and John the calculation requires \SA{፲፪፳፮}, 12, 26.}{}
\Rdg{eC54}{54}{\SA{፳፫፯፳፪፮}}{In the row for John the scribe added the \SA{፯}, 7, above the line.}{}
\Rdg{eC55}{55}{\SA{የካቲት፡አመ፡፮፤}\ldots{} \SA{ወሚያዝያእመ፡፯ግንቦት፡አመ፡፯}}{The calculation gives 7 Yakkātit, 6 Miyāzyā, and 6 Gənbot.}{}
\Rdg{eC57}{57}{\SA{፷፻ዓመት፡፸፰ዓመት}}{The sum of 7,000 years requires \SA{፯፻}, 700.}{}
\Rdg{eC58}{58}{\SA{፬፻፻፻ወ፵፻፻ወ፯፻፻፹፻}}{The number of days requires \SA{፬፻፻፻ወ፴፻፻ወ፮፻፻፹፻}, 4,368,000.}{}
\Rdg{eC58}{58}{\SA{፪፻፻፻ወ፶፻፻ወ፬፻፻}}{The line before has \SA{፪፻፻፻፶፻፻፬፻፻፹፻}, 2,548,000.}{The last 8,000 are missing.}
\Rdg{eC60}{60}{\SA{፲ወ፯ዓመት}}{The sum that follows in the text requires \SA{፻፲ወ፯}, 117.}{}
\Rdg{eC60}{60}{\SA{፷ወ፯እምናግራን፡}}{The first sign is not quite clear.}{}
\Rdg{eC61}{61}{\SA{ዘእልቅቀስ፡}}{The name of the place in Egypt is Aqfahs.}{}
\Rdg{eC62}{62}{\SA{፻ወ፭ዓመት}}{The reigns named in the text require \SA{፻፲ወ፭}, 115.}{}
\Rdg{eC62}{62}{\SA{እስከ፡፲ወ፪ዓመተ፡መንግሥቱ}}{The numeral is written over an erasure and is not certain.}{}
\Rdg{eC62}{62}{First table of shadows, fourth row – \SA{፭፯፱፲፲፪፮፬፫}}{The plan of the table and the second table give \SA{፯፱፲፲፪፮፬፫፬}: 7, 9, 10, 12, 6, 4, 3, and the hour 4.}{Every number stands one column too far to the right.}
\Rdg{eC62}{62}{First table of shadows, seventh row – \SA{፯፱፲፲፪፮፪፫፬}}{The plan of the table and the second table give \SA{፭፯፰፲፬፪፩፯}: 5, 7, 8, 10, 4, 2, 1, and the hour 7.}{The row is partly written over erasures; the last sign is a 4 with a foot.}

%% file: backmatter.tex
\PtitleRun{earlier}{Who worked on these texts before}{AFTER THE TEXT}{Who worked on these texts before}{}{}
\Full{Searched on 30 December 2026 in OpenAlex, Crossref, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, KoreaScience, English Wikisource, and Beta maṣāḥəft, and on the web in English, French, and German.}
\Sub{This manuscript}
\Lit{\textbf{Veronika Six}, “Beschreibung der zuletzt von der Bayerischen Staatsbibliothek, München erworbenen äthiopischen Handschriften,” \emph{Aethiopica} 21, 2018, pp. 164–216. Pages 188 and 189 describe the manuscript, its contents leaf by leaf, and its age. She points out that the date in the chronicle belongs to an older copy.}
\Sub{Treatises of this kind}
\Lit{\textbf{Joseph Scaliger}, \emph{Opus de emendatione temporum}, book VII, “Computus ecclesiae Aethiopicae,” with notes that he wrote in 1596; read in the edition of Geneva 1629, pp. 671–677 and the notes after it. A short treatise in Geʿez with a Latin translation, from a copy of the Ethiopian year 1577 (1584 or 1585). It calls itself “the right computus,” in Geʿez \emph{Ḥasāb rətuʿ}. It has the rules of our passages 3, 18, 23, 24, 26, 27, 29 to 31, 33, 36 to 38, 45, 46, and 51, often in the same words. We read it beside ours. It explains two places that were dark to us: “add 8” in passage 24 and “Judith” in passage 27. An English version of Scaliger’s Latin, made with AI, stands on the website of Walter C. Neto (\url{https://waltercneto.github.io/Scaliger/}, 2026).}
\Lit{\textbf{Sylvain Grébaut}, “Table de comput et de chronologie,” with “Les treize cycles,” \emph{Revue de l’Orient chrétien} 21, 1918–1919, pp. 323–330, and “Calculs et tables relatifs au comput,” in volume 22, 1920–1921, from p. 212. Short Geʿez texts of the manuscript Éthiopien 64 in Paris with a French translation: a chronicle of the great cycles, the list of our passage 47, and the nine suns of the Sibyl (57). They helped with passages 57, 60, and 62.}
\Lit{\textbf{Otto Neugebauer}, “Ethiopic Easter Computus,” \emph{Oriens Christianus} 63, 1979, pp. 87–102. The clearest account of the whole system in English. Our calculations agree with his. From him we have the origin of the word \emph{tentayon} and the beginning of the great tables in other manuscripts.}
\Lit{\textbf{Denis Nosnitsin} and others, the entry \emph{Ḥassāba rətuʿ} in the database Beta maṣāḥəft, University of Hamburg (\url{https://betamasaheft.eu/LIT6291HassabaRetu}), names nine manuscripts of the treatise to which large parts of our passages 21 to 56 belong.}
\Lit{\textbf{Daria Elagina} has led a research group on these texts, tables, and drawings in Münster and Hamburg since 2025. She announced it in \emph{Aethiopica} 28, 2025, pp. 209–211.}
\Sub{Not seen}
\Lit{\textbf{Otto Neugebauer}, \emph{Ethiopic Astronomy and Computus}, Vienna, Austrian Academy of Sciences, 1979; \emph{Abu Shaker’s “Chronography,”} Vienna 1988; and \emph{Chronography in Ethiopic Sources}, Vienna 1989. The first is the standard work.}
\Lit{\textbf{Marius Chaîne}, \emph{La chronologie des temps chrétiens de l’Égypte et de l’Éthiopie}, Paris, Geuthner, 1925, with rules and tables.}
\Lit{\textbf{Getatchew Haile}, \emph{Bāḥra ḥassāb}, in Amharic, on the Ethiopian reckoning of time.}
\PtitleRun{made}{How the English was made}{AFTER THE TEXT}{How the English was made}{}{}
\Full{\textbf{The text.} Google Gemini 4 Carbon typed the Geʿez and the 22 tables from the photographs, line by line, made a glossary with quotations, and translated the whole. Claude Opus 5.6 read the English beside the Geʿez. Seven mistakes had been put into its copy beforehand, to measure how closely it was read; six were found.}
\Full{\textbf{The numbers.} A check had shown that some number signs were misread. Two more readers, who did not know each other’s work, therefore compared every line with the photographs. A fourth decided between the readings with the leaves before its eyes. About 130 places of the text were changed, 46 of them numbers, and 88 times the English changed with them.}
\Full{\textbf{The tables.} The 4,218 numbers of the twenty tables of years were compared with the photographs one by one and with a calculation. In 99 of them the scribe himself has another number than the right one. The two tables for the hour were read by eye; one explains the other.}
\Full{\textbf{The rules} were run through the years 5501 to 7096, three times 532 years, and compared with the Easter of the Julian calendar. They agree in every year. All sums in the notes were calculated again by a program.}
\Full{\textbf{The division} into 62 passages is ours; in the manuscript the text runs on. Last came the comparison with the printed texts named under \Go{earlier}{Who worked on these texts before}.}
\Full{\textbf{What can still be wrong.} The signs for 6 and 7 differ only in the foot, and 1 and 4 are easily confused. Where a number belongs to a rule the calculation decides; in the chronicle (58 to 62) there is none. What the “2 days” in passage 11, the dates from 24 to 30 Maskaram in passage 20, and the last number of passage 62 mean, we do not know.}
\Full{\textbf{The instructions, the lists of changes, and the programs} are in the files that come with this book on GitHub.}
\PtitleRun{edition}{Text, sources, and credits}{AFTER THE TEXT}{Text, sources, and credits}{}{}
\Sub{The manuscript}
\Full{Munich, Bavarian State Library (Bayerische Staatsbibliothek), Cod. aethiop. 174. Parchment, 24 leaves of 16.5 by 11 centimeters between wooden boards, acquired in 2014. The text stands on leaves 4 to 7 in two columns of 27 lines and on leaves 17 to 23 in one column; the tables stand on leaves 3, 8 to 16, and 23. Veronika Six dates it, with a question mark, to the end of the eighteenth or the beginning of the nineteenth century. Photographs: \url{https://www.digitale-sammlungen.de/en/view/bsb00165462}.}
\Sub{The Geʿez text}
\Full{Our text follows the manuscript letter by letter. Words added above the line or in the margin stand in the text and are named under \Go{readings}{Readings}. The scribe divides words by two dots. Where he leaves them out at the end of a line, a plain space stands here. In passage 54 the numbers are divided by us.}
\Sub{Who did what}
\Full{Geʿez text and tables AI-transcribed from photographs of the manuscript, glossary, calculations, and first English translation by Google Gemini 4 Carbon (effort high). English read beside the Geʿez, and the whole text read twice more from the photographs, by Anthropic Claude Opus 5.6 (effort high). Decisions between the readings, comparison of all tables with the photographs and with the calculation, notes, and glossary by Claude Opus 5.6 (effort extra high). Division into passages, comparison with the older printed texts, corrections, and typesetting by Claude Opus 5.6 (effort max).}
\Full{The edition was made under the coordination of Floris Alderliefste. Corrections are welcome at \url{https://github.com/KokunoYumeto/bahra-hasab/issues}.}
\Sub{Typeface}
\Full{The outlines of the Geʿez letters come from Abyssinica SIL 2.300 by SIL Global, under the SIL Open Font License 1.1.}